\documentclass[11pt,a4paper]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb{R}}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\esssup}{\operatorname*{ess\,sup}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Lip}{\mathrm{Lip}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\sd}{\mathbin{\triangle}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Scal}{\operatorname{R}}            
\newcommand{\Riem}{\operatorname{Riem}}
\newcommand{\Lie}{\mathcal{L}}                  

\newcommand{\pf}{\mathsf{p}}                    
\newcommand{\Vf}{V_{\!\flat}}                   
\newcommand{\DD}{\mathsf{D}}                    
\newcommand{\EE}{\mathsf{E}}                    
\newcommand{\hh}{h_d}                           
\newcommand{\kd}{\kappa_d}                      
\newcommand{\Lor}{\mathrm{Lor}}                 
\newcommand{\Reg}{\mathrm{Reg}}                 
\newcommand{\dstar}{\delta^*}                   
\newcommand{\dev}{\varepsilon}                  
\newcommand{\hR}{\textup{(R)}}
\newcommand{\hRi}{\textup{(R1)}}
\newcommand{\hRii}{\textup{(R2)}}
\newcommand{\hRiii}{\textup{(R3)}}
\newcommand{\hCh}{\textup{(Ch)}}
\hypersetup{pdfauthor={Sai Vemprala},pdftitle={Einstein's vacuum equation as a statement about order and counting}}
\title{Einstein's vacuum equation as a statement\\ about order and counting}
\author{Sai Vemprala}
\date{January 2027}
\begin{document}
\maketitle
\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\newtheorem*{thmC}{Theorem C}

\begin{abstract}
Pick two events at random in a small causal diamond. In flat four-dimensional spacetime the chance that one precedes the
other is exactly $1/10$. We prove that a spacetime satisfies Einstein's vacuum equation if and only if this chance stays at its flat value
up to an error $o(V^{2/d})$, where $V$ is the volume of the diamond and $d$ the dimension, uniformly over small diamonds that are not
too thin. The order $V^{2/d}$ is that of curvature. The metric need only be $C^1$, with $\Ric=0$ in the sense of distributions, and for $d\ge3$ the
Einstein equation with a cosmological constant is characterised in the same way, with the constant read from the limit. The
condition uses the causal order and the volume measure and no proper time. We then remove the spacetime from the hypotheses. Let a
measure space with a partial order be such that events are distinguished by their pasts and futures, that related events are joined by chains of arbitrarily small steps, and that
almost every event lies in intervals of every small scale $t$, nested with controlled relative size, that agree with flat diamonds, in their volume functions, up to
$O(t^\alpha)$, with $1<\alpha\le2$. Then near almost every point
it is a Lorentzian manifold with a metric of class $C^{1,\beta}$ for every $\beta<\alpha-1$, and the vacuum equation is a condition on its
order and its volumes. Smooth spacetimes satisfy these hypotheses locally with $\alpha=2$. The flat diamond need not be put in: by a companion paper it can be replaced by an interval of a
self-similar order whose events are points and which has no preferred direction. We do not explain why an order should satisfy these conditions, and matter is not treated. AI systems found, wrote and refereed
the proofs; no human expert has read them.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection*{One number}

Take a causal diamond in Minkowski space $\R^d$, the set of events between two given events, and pick two events in it at
random, uniformly with respect to volume. Let $\pf_d$ be the probability that one of them is in the past of the other. It does not depend on
the size of the diamond or on its velocity. It is $1/2$ for $d=2$ and $1/10$ for $d=4$; the general formula is in Section~\ref{sec:flatmodel}, and Myrheim and Meyer used it to
read the dimension from an order \cite{Myrheim,Meyer}.

In a curved spacetime the same probability $\pf(x,y)$, for the diamond between $x$ and $y$, differs from $\pf_d$. In a diamond of volume $V$ the effect of curvature is
of the order $V^{2/d}$, the square of its height. We show that the vacuum equation says exactly that there is no effect at this order.

\begin{thmA}[Theorem~\ref{V:thmV}]
Let $(M,g)$ be a strongly causal spacetime of dimension $d\ge2$ with a metric of class $C^1$. Then $\Ric(g)=0$ in the sense of distributions if and only if
\[
\pf(x,y)=\pf_d+o\bigl(V(x,y)^{2/d}\bigr)
\]
for small diamonds, locally uniformly over diamonds that are not too thin.
\end{thmA}

``Not too thin'' is a condition on order and volume (Definition~\ref{def:size}). A homothety argument and a numerical integration indicate that it cannot be dropped for $d=4$: in thin diamonds along a
light ray the Weyl curvature is seen as well (Remark~\ref{V:rem:thin}). The Weyl curvature, which describes tides and gravitational waves, is not restricted at a point by the condition. So a gravitational wave changes which events precede which, but at the order
of curvature it does not change how often two events of a diamond are ordered. Matter and a cosmological constant do. For $d\ge3$ the equation $\Ric(g)=\Lambda g$ holds for some constant $\Lambda$ if and only if
\[
\frac{\pf(x,y)-\pf_d}{V(x,y)^{2/d}}
\]
has a limit that does not depend on the direction of the diamond, in the same uniform sense, and the limit is then an explicit positive multiple of $\Lambda$ (Theorem~\ref{V:thmE}).

\subsection*{From an order to a spacetime}

In Theorem~A the spacetime is given, and only the equation is read from the order. In the second part of the paper there is no spacetime at the start. We have a set of events with a
finite measure $\mu$ and a partial order, and every notion is built from these two: intervals, their volumes, and the ordering fraction. The hypotheses, stated in
Section~\ref{sec:hyp}, are the following.
\begin{itemize}
\item \emph{Flatness at small scales}, hypothesis \hR. Almost every event lies in intervals of every small scale $t$, which fit
together in a controlled way, and the volume function of such an interval agrees with that of a flat diamond of dimension $d$ up to $O(t^\alpha)$, with $1<\alpha\le2$, after the two are matched by a
coupling. No map into $\R^d$ is given.
\item \emph{No action at a distance}, hypothesis \hCh. If one event precedes another, there is a chain of events between them with arbitrarily small steps.
\item \emph{Events are distinguished} by their pasts and futures, up to null sets.
\end{itemize}

\begin{thmB}[Theorems~\ref{S:thm} and~\ref{S:conv}]
Under these hypotheses almost every event has an interval around it that is, up to null sets, an open subset of $\R^d$ with the causal order and the volume of a strongly causal Lorentzian metric
of class $C^{1,\beta}$ for every $\beta<\alpha-1$. Conversely, every strongly causal metric of class $C^{1,\alpha-1}$ satisfies the hypotheses locally. In particular smooth spacetimes satisfy them
with $\alpha=2$.
\end{thmB}

\begin{thmC}[Theorem~\ref{J:thm}]
Under the same hypotheses the metric of Theorem~B satisfies the vacuum equation if and only if the order and its volumes satisfy the vacuum condition (Definition~\ref{J:vac}):
$\pf(x,y)=\pf_d+o(V(x,y)^{2/d})$, uniformly over the small intervals that are not too thin in each of finitely many intervals that together cover the region. For $d\ge3$ the Einstein equation with a cosmological constant is characterised in the same way.
\end{thmC}

So two statements about the same small intervals, at the same scale $V^{2/d}$, stand side by side. That the volume function of small intervals is flat up to $O(V^{2/d})$, the case $\alpha=2$, makes the order a
spacetime, together with the other hypotheses. That one average of it, the ordering fraction, is flat up to $o(V^{2/d})$ makes the spacetime a solution of Einstein's vacuum equation.

\subsection*{What is assumed and what is not explained}

Theorem~B is a regularity theorem. It assumes that the order is nearly flat at small scales and concludes that it is a curved spacetime. Flatness is not derived here. Part of the assumption can be traded for a
more primitive one: the companion paper \cite{F} proves that a self-similar order whose events are points and which has no preferred direction is, in each of its typical intervals, the order of a flat diamond, with a whole
number of dimensions. So in \hR\ the flat diamond may be replaced by a typical interval of any order with these properties (Corollary~\ref{J:selfsim}). If in addition the links of this order obey the counting rule of \cite{C}, the
dimension is four (Corollary~\ref{J:four}).

Theorems~A and~C characterise the vacuum equation. They do not explain why an order should satisfy it, and they say nothing about matter, for which one would first need a definition in terms of the order. Finite orders are
not covered: the hypotheses speak of all small scales. Nor is there any quantum theory in this paper. In \cite{C} the rule
that singles out dimension four also singles out complex quantum theory among the known candidates, but there the count is an additional datum that is not taken from a causal order.

\subsection*{Earlier work}

\emph{Order and volume determine the metric.} For smooth spacetimes the causal order determines the conformal class \cite{HKM,Malament} and the volume fixes the
factor. This is the starting point of causal set theory \cite{BLMS}. In these results a manifold is given.

\emph{The vacuum equation and small diamonds.} That the vacuum equation can be read from the volumes of small causal diamonds of given proper time goes back to Myrheim \cite{Myrheim}; see also \cite{MyrheimSlides}, where the vacuum
equation in dimension four is stated as $V=\frac{\pi}{24}L^4(1+O(L^3))$ with $L$ the proper time, Gibbons and Solodukhin \cite{GS}, and Wang \cite{Wang}, who computes the volume in vacuum to the next order. Roy, Sinha and Surya \cite{RSS} computed the expansion of the abundances of chains in a
small diamond for smooth metrics; the curvature term of the ordering fraction at a point, which appears in Theorem~\ref{V:thmC}, follows from their formula. Benincasa and Dowker
\cite{BD} obtain the scalar curvature from counts of small intervals, and Madsen \cite{Madsen} the Riemann tensor from order and counts in smooth spacetimes. Gackstatter \cite{Gack} treats the algebra by which vanishing volume
coefficients in all directions give $\Ric=0$. Mondino and Suhr \cite{MoSu} characterise the Einstein equation by the
convexity of entropy along optimal transport, where the Lorentzian distance is an input. What we have not found in the literature is an equivalence that uses the ordering fraction alone, without proper time, that is uniform over diamonds, and that holds
for metrics of class $C^1$.

\emph{Flatness at small scales.} In Riemannian geometry the theorem that a metric space which is close to $\R^n$ at all points and scales is a manifold is due to
Reifenberg and to Cheeger and Colding \cite{CC}; see \cite{GV} for a recent account. For causal orders there is an unpublished draft, public since 25 December 2026 and, like this paper, written with AI
and not peer reviewed \cite{HV}. Its Theorem~A starts from an ordered measure space whose intervals at one small scale are nearly flat, and it produces a smooth Lorentzian manifold that approximates it, assuming in addition a compatible atlas and a time
function whose frames do not drift. So the idea that nearly flat small intervals force a Lorentzian manifold is not first stated here. Theorem~B differs in that the identification is exact, all small scales are used, the regularity of the metric is
determined up to the end point, and no atlas and no time function are assumed. A bound on frames is part of our hypotheses too, in the form of \hRii, a condition on volumes: the relative size of $I_m$ in $I_k$ is at most $Kt_m/t_k$. It limits the relative boost of two intervals only as long as $t_m$ is larger than the
error of position at level $k$; that the frames stay under control over all scales is proved (Propositions~\ref{S:boost} and~\ref{G:bdd}).

Our searches were made on 3 January 2027, and many of the papers found were read only in part. Statements that something was not found should be read with this in mind.

\subsection*{Plan}

Section~\ref{sec:setting} contains the definitions. Section~\ref{sec:linear} computes the ordering fraction of a nearly flat metric to first order, without using geodesics, and proves the main estimate for the direction from Einstein's equation to the ordering fraction, a linearised form of Birkhoff's theorem. Section~\ref{sec:vacuum} contains the theorems for
$C^1$ metrics. Sections~\ref{sec:charts} to~\ref{sec:G-compl} construct the spacetime from the order. Section~\ref{sec:joins} combines the two parts, and contains the replacement of the flat diamond and two
examples that show why the statements have the form they have. Section~\ref{sec:status} says how the proofs were found and checked. Sections~\ref{sec:linear}--\ref{sec:vacuum} and
\ref{sec:charts}--\ref{sec:G-compl} can be read independently of each other.
\section{Definitions}\label{sec:setting}

\subsection{Ordered measure spaces}\label{sec:oms}

An \emph{ordered measure space} $(J,<,\mu)$ is a standard Borel space $J$ with a finite measure $\mu$ and a strict
partial order $<$ whose graph is measurable. The \emph{interval} from $x$ to $y$ is $(x,y)=\{z\in J:x<z<y\}$; its
\emph{volume} is $V(x,y)=\mu((x,y))$, and $V(x,y)=0$ if $x\not<y$. A set or a pair is \emph{generic} if it avoids a null
set that depends only on the objects already chosen. The space is \emph{almost twin-free} if, off a null set, no two
different points have the same past and the same future up to null sets.

\begin{definition}[Ordering fraction]\label{def:pf}
For $V(x,y)>0$ let $\pf(x,y)$ be the probability that two independent random points of $(x,y)$, with law
$\mu(\,\cdot\mid(x,y))$, are related, in either order.
\end{definition}

\begin{definition}[Relative size, fat pairs]\label{def:size}
For an interval $Q$ with $\mu(Q)>0$ and $x,y\in J$ put
\[
s_Q(x,y)=\frac{\mu\{z\in Q:z<y,\ z\not<x\}+\mu\{z\in Q:x<z,\ y\not<z\}}{\mu(Q)} ,
\]
and $s_Q(P)=s_Q(x,y)$ for the interval $P=(x,y)$. A pair $x<y$ in $Q$ is \emph{$c$-fat in $Q$}, where $c>0$, if
$V(x,y)/\mu(Q)\ge c\,s_Q(x,y)^d$. Here $d\ge2$ is an integer that is fixed in the context.
\end{definition}

The number $s_Q(x,y)$ measures how much the past and the future, inside $Q$, change from $x$ to $y$. In a small
region of a spacetime it is comparable with the coordinate distance of $x$ and $y$, and a pair is fat when its interval is not a thin
sliver along a light ray (Lemma~\ref{V:fat}).

\begin{definition}[Nested pairs, deviation]\label{def:nested}
A \emph{nested pair} in an interval $(a,b)$ consists of two intervals $(p',q')$, $(p,q)$ with $a<p<p'<q'<q<b$. For
such a pair, $c>0$ and $v>0$, let
\[
\dev_c(v)=\sup\frac{|\pf(x,y)-\pf_d|}{V(x,y)^{2/d}} ,
\]
the supremum over all $x<y$ in $(p',q')$ that are $c$-fat in $(p,q)$ and have $0<V(x,y)\le v$; the supremum of the empty
set is $0$. The number $\pf_d$ is the ordering fraction of flat spacetime, defined next.
\end{definition}

\subsection{Flat spacetime}\label{sec:flatmodel}

Write points of $\R^d=\R\times\R^{d-1}$ as $X=(X^0,\bar X)$, let $e_0=(1,0)$ and
$\eta=-(\dd X^0)^2+|\dd\bar X|^2$, and let $Q(X)=-\eta(X,X)=(X^0)^2-|\bar X|^2$ with polar form
$\ip{\cdot}{\cdot}$. Let $F=\{X:X^0\ge|\bar X|\}$ be the closed future cone. The order of Minkowski space is $X\ll Y$ if
$Y-X\in\inter F$. The volume of an interval is
\[
\Vf(X,Y)=\kd^{\,d}\,Q(Y-X)^{d/2}\quad\text{if }Y-X\in\inter F,\qquad \Vf(X,Y)=0\quad\text{otherwise},
\]
where $\kd^{\,d}$ is the volume of the diamond $\EE$ from $0$ to $e_0$. Let $\hh=1/(2\kd)$ and let $\DD$ be the diamond
from $-\hh e_0$ to $\hh e_0$; its volume is $1$. Translations, Lorentz maps and dilations act transitively on the
intervals of Minkowski space, so the ordering fraction is the same for all of them. We call it $\pf_d$. It is
\[
\pf_d=\frac{\Gamma(d+1)\,\Gamma(d/2)}{2\,\Gamma(3d/2)} ,
\]
so $\pf_2=1/2$, $\pf_3=8/35$ and $\pf_4=1/10$ \cite{Myrheim,Meyer}. A \emph{Poincar\'e map} is a linear map in the group
$\Lor$ of Lorentz maps that preserve $F$, followed by a translation. Balls $B(X,r)$ and norms $|\cdot|$ are Euclidean.

\subsection{Metrics of low regularity}\label{sec:lowreg}

Metrics have signature $(-,+,\dots,+)$ and are time-oriented. Let $g$ be a metric of class $C^1$ on a smooth, second countable
manifold $M$ of dimension $d\ge2$. We write $x\ll y$ if there is a future timelike piecewise $C^1$ curve from $x$ to $y$ (both one-sided
derivatives at a break point are timelike and future), and $\vol_g$
for the volume. The metric is \emph{strongly causal} if every point has arbitrarily small open neighbourhoods $U$ such
that every timelike curve with both ends in $U$ stays in $U$. Then $(M,\ll,\vol_g)$, restricted to an interval of finite
volume, is an ordered measure space, and all notions of Section~\ref{sec:oms} apply with $<$ replaced by $\ll$.

The Christoffel symbols of a $C^1$ metric are continuous. The Ricci curvature is the distribution
\begin{equation}\label{eq:ric}
\Ric(g)_{ij}=\partial_k\Gamma^k_{ij}-\partial_i\partial_j\log\sqrt{|\det g|}
+\Gamma^k_{ij}\Gamma^l_{kl}-\Gamma^k_{il}\Gamma^l_{jk} ,
\end{equation}
the sum of first derivatives of continuous functions and a continuous function. Such distributions can be multiplied by
$C^1$ functions, so $\Scal(g)=g^{ij}\Ric(g)_{ij}$ is defined as well, and both transform as tensors under smooth
changes of coordinates; this remains true for changes of class $C^2$ (Proposition~\ref{G:curv}). The equation $\Ric(g)=0$ for a $C^1$ metric is meant in this sense. For a $C^2$ metric it is the usual one.

\subsection{Flatness at small scales}\label{sec:hyp}

\begin{definition}[Uniform volume distance]\label{def:dstar}
Let $I$ be an interval of $J$ with $\mu(I)>0$, $\nu=\mu(\,\cdot\mid I)$ and $V_I(z,z')=V(z,z')/\mu(I)$ for $z,z'\in I$.
Let $(M,\prec,\lambda)$ be an ordered probability space with volume function $V_M$. Put
\[
\dstar(I;M)=\inf_\pi\ \esssup\ |V_I(z,z')-V_M(\zeta,\zeta')| ,
\]
the infimum over the couplings $\pi$ of $\nu$ and $\lambda$, and the essential supremum over pairs
$((z,\zeta),(z',\zeta'))$ for $\pi\times\pi$. We write $\dstar_d(I)$ when $M$ is the diamond $\DD$ with $\ll$ and Lebesgue measure.
\end{definition}

\begin{definition}[Hypothesis \hR]\label{def:R}
Let $d\ge2$ be an integer and $\alpha>0$. The space $(J,<,\mu)$ satisfies $\hR$ with exponent $\alpha$ in dimension $d$
if there are $K\ge2$, $C_0<\infty$ and $0<t_0\le1$ and, with $t_k=t_0K^{-k}$, for almost every $w\in J$ and every integer $k\ge k_w$, where
$k_w$ is finite, an interval $I_k(w)=(x_k(w),y_k(w))$ of $J$ that contains $w$, such that the sets $\{w:k_w\le k\}$ are
measurable, the end points are measurable functions of $w$ on them, and (``$I_k(w)$ is defined'' means $k\ge k_w$)
\begin{enumerate}[leftmargin=3.2em]
\item[\hRi] $V(x_k(w),w)^{1/d}\ge t_k/K$, $V(w,y_k(w))^{1/d}\ge t_k/K$ and $\mu(I_k(w))^{1/d}\le Kt_k$;
\item[\hRii] for $w'=w$ and for almost every $w'\in I_{k+1}(w)$, and for all $m\ge k+1$: $I_m(w')$ is defined,
$I_m(w')\subset I_k(w)$ and $s_{I_k(w)}(I_m(w'))\le K\,t_m/t_k$;
\item[\hRiii] $\dstar_d(I_k(w))\le C_0\,t_k^{\alpha}$.
\end{enumerate}
\end{definition}

\begin{definition}[Hypothesis \hCh: no action at a distance]\label{def:Ch}
Let $K$, $t_0$ and the intervals $I_k(w)$ be as in $\hR$. For almost every pair $x<y$ there is $c>0$ such that for infinitely many $k$
there are $n\ge1$ and a set of positive $\mu^{n-1}$-measure of chains $x=x_0<x_1<\dots<x_n=y$ for which, for $i=1,\dots,n$, the interval
$I_k(x_{i-1})$ is defined, $x_i\in I_k(x_{i-1})$ and $V(x_{i-1},x_i)\ge c\,t_k^d$. For $n=1$ this says that the chain $x<y$ has these
properties.
\end{definition}

Both hypotheses speak of the order, of volumes, of the integer $d$ and of the flat diamond. No map to $\R^d$, topology or metric is
assumed on $J$. What is assumed is strong all the same: near almost every point, at every small scale, the space is close to a diamond of
flat spacetime.
\section{The ordering fraction of a nearly flat metric}\label{sec:linear}

This section studies the metrics $\eta+H$ with a small Lipschitz field $H$. We compare timelike curves directly with
null lines, and no geodesic is used. This gives the ordering fraction up to an error of second order in $H$; the first
order term is a linear functional $\ell(H)$. We then show that $\ell$ vanishes on infinitesimal changes of
coordinates,
compute it on quadratic fields, and bound it when the linearised Ricci tensor of $H$ is a divergence of small terms
plus a
small term (Lemma~\ref{A:lem5}). The last step is a form of the linearised Birkhoff theorem with sources.

\subsection{Conventions}\label{A:conv}

Points are written $x=(x^0,\bar x)\in\R\times\R^{d-1}$, $d\ge2$. We put $B_s=\{x\in\R^d:|x|\le s\}$. The letter
$\omega$
is used for unit vectors of $\R^{d-1}$, and $k=(1,\omega)$ is the corresponding null vector. In
this section $C$ denotes constants that depend only on $d$ and may change from line to line, and $O(\cdot)$ is meant
with such constants. Indices are raised and lowered with $\eta$, and $\Box=\eta^{ij}\partial_i\partial_j$.

A \emph{field} is a map $H$ into the symmetric $d\times d$ matrices, read as a bilinear form $H(v,w)=H_{ij}v^iw^j$.
We write $\tr H=\eta^{ij}H_{ij}$. Pointwise norms of matrices and of arrays with more indices are Euclidean (root of
the
sum of the squares of the components), so $|H(v,w)|\le|H|\,|v|\,|w|$. For $H$ on $B_8$ let $|H|_0$ be the supremum of
$|H|$ and $|H|_{\Lip}$ the sum of $|H|_0$ and the smallest Lipschitz constant of $H$.

Let $H$ be a Lipschitz field on $B_8$ with $|H|_{\Lip}\le\varepsilon$, where $0<\varepsilon\le\varepsilon_0$ and
$\varepsilon_0=\varepsilon_0(d)\le1/40$ is small. Then $\eta+H$ is a Lorentzian metric, and $e_0$ is timelike for it.
If
$v\neq0$ is causal for $\eta+H$ at some point, then $-(v^0)^2+|\bar v|^2\le\varepsilon\,((v^0)^2+|\bar v|^2)$, so
\begin{equation}\label{A:speed}
|\bar v|\le\Bigl(\frac{1+\varepsilon}{1-\varepsilon}\Bigr)^{1/2}|v^0|\le(1+2\varepsilon)|v^0| ,\qquad v^0\ne0 .
\end{equation}
We call $v$ future directed if $v^0>0$. For $x,y\in B_8$ we write $x\ll_Hy$ if there is a future timelike piecewise
$C^1$
curve for $\eta+H$ from $x$ to $y$ \emph{inside $B_8$}; at the finitely many corners both one-sided velocities are
future timelike.
By \eqref{A:speed} the coordinate $x^0$ increases along such a curve, so the curve can be written as a graph
$t\mapsto(t,\sigma(t))$ with $|\sigma'|\le1+2\varepsilon$. The relation $\ll_H$ is transitive and irreflexive, and
$\ll_0$ is the
restriction of $\ll$ to $B_8$.

The linearised curvature tensors at $\eta$ are
\begin{align}
2\Riem'(H)_{iajb}&=\partial_a\partial_jH_{ib}+\partial_i\partial_bH_{aj}-\partial_i\partial_jH_{ab}
 -\partial_a\partial_bH_{ij},\label{A:riem}\\
2\Ric'(H)_{ab}&=\partial_a\partial^iH_{ib}+\partial_b\partial^iH_{ia}-\Box H_{ab}-\partial_a\partial_b\tr
H,\label{A:ric}
\end{align}
so that $\Ric'(H)_{ab}=\eta^{ij}\Riem'(H)_{iajb}$, and $\Scal'(H)=\eta^{ab}\Ric'(H)_{ab}$. For fields that are not
$C^2$
they are distributions. For a covector field $X$ we write
$(\Lie_X\eta)_{ij}=\partial_iX_j+\partial_jX_i$; this is the Lie derivative of $\eta$ along the vector field
$X^\sharp$,
$(X^\sharp)^i=\eta^{ij}X_j$. Inserting this in \eqref{A:riem}, all third derivatives cancel, so
\begin{equation}\label{A:gaugeric}
\Riem'(\Lie_X\eta)=0,\qquad \Ric'(\Lie_X\eta)=0 .
\end{equation}

\subsection{The order without geodesics}\label{A:order}

For $x\in B_{3/2}$ and $\bar y\in\R^{d-1}$ with $|\bar y|\le3/2$ put
\[
\begin{aligned}
T^+(x,\bar y)&=\inf\{t:(t,\bar y)\in B_8,\ x\ll_H(t,\bar y)\} ,\\
T^-(x,\bar y)&=\sup\{t:(t,\bar y)\in B_8,\ (t,\bar y)\ll_Hx\} .
\end{aligned}
\]

\begin{lemma}[Arrival times]\label{A:lem1}
Let $|H|_{\Lip}\le\varepsilon\le\varepsilon_0$, $x\in B_{3/2}$, $|\bar y|\le3/2$, $r=|\bar y-\bar x|$, and, if $r>0$,
$\omega=(\bar y-\bar x)/r$ and $k=(1,\omega)$. Then $x\ll_H(t,\bar y)$ for $T^+(x,\bar y)<t\le7$, and
\begin{equation}\label{A:Tplus}
T^+(x,\bar y)=x^0+r+u(x,\bar y)+O(\varepsilon^2r),\qquad
u(x,\bar y)=\frac12\int_0^rH(k,k)(x+\theta k)\,\dd\theta .
\end{equation}
Similarly $(t,\bar y)\ll_Hx$ for $-7\le t<T^-(x,\bar y)$, and with $k^-=(1,-\omega)$
\begin{equation}\label{A:Tminus}
T^-(x,\bar y)=x^0-r-\frac12\int_0^rH(k^-,k^-)(x-\theta k^-)\,\dd\theta+O(\varepsilon^2r) .
\end{equation}
For $r=0$ the integrals are $0$ and $T^\pm(x,\bar x)=x^0$.
\end{lemma}

The integral in \eqref{A:Tplus} runs over the null segment from $x$ to $(x^0+r,\bar y)$, the integral in
\eqref{A:Tminus} over the
null segment from $(x^0-r,\bar y)$ to $x$.

\begin{proof}
If $x\ll_H(t',\bar y)$ and $t'<t\le7$, then the vertical segment from $(t',\bar y)$ to $(t,\bar y)$ is future
timelike. Its
ends lie in the convex set $B_8$, because $49+9/4<64$. Hence $x\ll_H(t,\bar y)$. This is the first claim. If $r=0$,
vertical segments give $T^+\le x^0$, and $T^+\ge x^0$ since $x^0$ increases along timelike curves. Let $r>0$; note
that $r\le3$.

\emph{Upper bound.} For $0\le t\le4$ the point $x+tk$ lies in $B_8$, since $3/2+4\sqrt2<8$. Define $f$ on $[0,4]$ by
\[
f(0)=0,\qquad f'(t)=1-\tfrac12H(k,k)(x+tk)-14\varepsilon^2 ,
\]
and let $\gamma(t)=x+(t,f(t)\omega)$. As $|H(k,k)|\le2\varepsilon$ and $14\varepsilon\le1$, we have
$|f'-1|\le2\varepsilon$ and
$|f(t)-t|\le2\varepsilon t\le8\varepsilon$. In particular $f$ is increasing and $f(4)>3\ge r$. Let $D\in(0,4)$ be the
number with
$f(D)=r$. Then $D\le r/(1-2\varepsilon)\le3.2$. For $0\le t\le D$ the space part of $\gamma(t)$ lies on the segment
from
$\bar x$ to $\bar y$, so $\gamma(t)\in B_8$. We have
\begin{align*}
f'^2=1+2(f'-1)+(f'-1)^2&\le1-H(k,k)(x+tk)-28\varepsilon^2+4\varepsilon^2,\\
\bigl|H(\gamma',\gamma')(\gamma)-H(k,k)(\gamma)\bigr|&\le\varepsilon\,|\gamma'-k|\,(|\gamma'|+|k|)\le 6\varepsilon^2,\\
\bigl|H(k,k)(\gamma)-H(k,k)(x+tk)\bigr|&\le2\varepsilon\,|f(t)-t|\le16\varepsilon^2 .
\end{align*}
So $(\eta+H)(\gamma',\gamma')=-1+f'^2+H(\gamma',\gamma')(\gamma)\le(-28+4+6+16)\varepsilon^2=-2\varepsilon^2<0$. Hence
$\gamma$ is future timelike on $[0,D]$ and $T^+(x,\bar y)\le x^0+D$. From $f(D)=r$,
\[
D=r+\frac12\int_0^DH(k,k)(x+tk)\,\dd t+14\varepsilon^2D ,
\]
and $|D-r|\le2\varepsilon D\le3\varepsilon r$, so replacing $\int_0^D$ by $\int_0^r$ costs at most $3\varepsilon^2r$.
Therefore
$D\le r+u(x,\bar y)+C\varepsilon^2r$.

\emph{Lower bound.} Let $\gamma(t)=x+(t,\sigma(t))$, $0\le t\le D$, be any future timelike curve in $B_8$ from $x$ to
$(x^0+D,\bar y)$; so $\sigma(0)=0$ and $\sigma(D)=r\omega$. We show $D\ge r+u(x,\bar y)-C\varepsilon^2r$. Since
$|u(x,\bar y)|\le\varepsilon r$, this is true if $D\ge(1+\varepsilon)r$. Let $D<(1+\varepsilon)r$. By \eqref{A:speed},
$r\le(1+2\varepsilon)D$, so $|D-r|\le2\varepsilon r$; also $D\le3.2$. Put $a=\sigma'-\omega$. The curve is timelike,
that is
\[
|\sigma'|^2<1-H(\gamma',\gamma')(\gamma) .
\]
We integrate this over $[0,D]$. Since $\int_0^Da\,\dd t=(r-D)\omega$, we have
\[
\int_0^D|\sigma'|^2\dd t=\int_0^D(1+2\,\omega\cdot a+|a|^2)\,\dd t=D+2(r-D)+\int_0^D|a|^2\dd t .
\]
Hence
\begin{equation}\label{A:lowint}
2(D-r)\ge\int_0^DH(\gamma',\gamma')(\gamma)\,\dd t+\int_0^D|a|^2\dd t .
\end{equation}
Here $\gamma'-k=(0,a)$ and $|\gamma(t)-x-tk|=|\sigma(t)-t\omega|\le\int_0^D|a|$. Moreover $|\gamma'|+|k|\le3$, and
$x+tk\in B_8$ for
$t\le D$. So
\[
H(\gamma',\gamma')(\gamma(t))\ge H(k,k)(x+tk)-3\varepsilon|a(t)|-2\varepsilon\int_0^D|a| .
\]
Inserting this in \eqref{A:lowint} and using $3+2D\le10$ and $|a|^2-10\varepsilon|a|\ge-25\varepsilon^2$ we get
\[
2(D-r)\ge\int_0^DH(k,k)(x+tk)\,\dd t+\int_0^D(|a|^2-10\varepsilon|a|)\,\dd t
\ge\int_0^DH(k,k)(x+tk)\,\dd t-25\varepsilon^2D .
\]
Replacing $\int_0^D$ by $\int_0^r$ costs at most $2\varepsilon|D-r|\le4\varepsilon^2r$. So $D\ge r+u(x,\bar
y)-C\varepsilon^2r$. This
holds for all curves, and \eqref{A:Tplus} follows.

\emph{Time reversal.} Let $\Theta(t,\bar z)=(-t,\bar z)$ and $H^\Theta=\Theta^*H$, so
$H^\Theta(v,v)(z)=H(\Theta v,\Theta v)(\Theta z)$ and $|H^\Theta|_{\Lip}=|H|_{\Lip}$. Reversing curves gives
$z\ll_Hx$ if and only if
$\Theta x\ll_{H^\Theta}\Theta z$. Hence $T^-(x,\bar y)=-T^+_{H^\Theta}(\Theta x,\bar y)$, where the subscript names
the field.
With $k=(1,\omega)$ we have $\Theta k=-k^-$ and $\Theta(\Theta x+\theta k)=x-\theta k^-$, so
$H^\Theta(k,k)(\Theta x+\theta k)=H(k^-,k^-)(x-\theta k^-)$. This gives \eqref{A:Tminus}.
\end{proof}

\subsection{The first-order formula}\label{A:first}

Recall that $\EE$ is the diamond of Minkowski space from $0$ to $e_0$ and $\kd^{\,d}$ its volume. Its closure
$\cl\EE$ is convex. Put
\[
I_H=\{x\in B_8:0\ll_Hx\ll_He_0\} ,
\]
and let $\pf[H]$ be the probability that two independent uniform points of $I_H$, for the volume measure of $\eta+H$,
are related by
$\ll_H$, in either order. So $\pf[0]=\pf_d$.

For a continuous field $H$ on $\cl\EE$ define the following quantities. The function $u(x,\bar y)$ is given by
\eqref{A:Tplus} if the null
segment from $x$ to $(x^0+|\bar y-\bar x|,\bar y)$ lies in $\cl\EE$. For $0<|\bar x|<\frac12$ and $\omega=\bar
x/|\bar x|$ let
\begin{equation}\label{A:u01}
u_0(\bar x)=\frac12\int_0^{|\bar x|}H(k,k)(\theta k)\,\dd\theta\Big|_{k=(1,\omega)},\qquad
u_1(\bar x)=\frac12\int_0^{|\bar x|}H(k,k)(e_0-\theta k)\,\dd\theta\Big|_{k=(1,-\omega)} .
\end{equation}
These are integrals over the null segments from $0$ to $(|\bar x|,\bar x)$ and from $(1-|\bar x|,\bar x)$ to $e_0$.
Let
\[
G(x)=\Vf(0,x)+\Vf(x,e_0),\qquad \Phi_0(\bar x)=\Vf\bigl((|\bar x|,\bar x),e_0\bigr)=\kd^{\,d}\,(1-2|\bar x|)_+^{d/2} ,
\]
\begin{align}
\mathcal V'(H)&=\int_{\EE}\tfrac12\tr H\,\dd x-\int_{|\bar x|<1/2}\bigl[u_0(\bar x)+u_1(\bar x)\bigr]\,\dd\bar x
,\label{A:Vp}\\
\mathcal J'(H)&=\int_{\EE}\tfrac12\tr H(x)\,G(x)\,\dd x
 -\int_{|\bar x|<1/2}\bigl[u_0(\bar x)+u_1(\bar x)\bigr]\Phi_0(\bar x)\,\dd\bar x\notag\\
&\qquad-\int_{\EE}\int_{\R^{d-1}}u(x,\bar y)\,\one\bigl[(x^0+|\bar y-\bar x|,\bar y)\in\EE\bigr]\,\dd\bar y\,\dd x
,\label{A:Jp}
\end{align}
and, with $V_0=\kd^{\,d}$ and $J_0=\frac12\pf_dV_0^2$,
\begin{equation}\label{A:ell}
\ell(H)=\pf_d\Bigl(\frac{\mathcal J'(H)}{J_0}-\frac{2\mathcal V'(H)}{V_0}\Bigr) .
\end{equation}
All segments that occur have both ends in the convex set $\cl\EE$. So $\ell$ is linear and
\begin{equation}\label{A:lbound}
|\ell(H)|\le C\sup_{\cl\EE}|H| .
\end{equation}
By the Riesz representation theorem there are finite signed measures $\ell^{ij}$ on $\cl\EE$ with
$\ell(H)=\sum_{i,j}\int H_{ij}\,\dd\ell^{ij}$ for all continuous $H$.

\begin{lemma}[First-order formula]\label{A:lem2}
There is $\varepsilon_0(d)>0$ such that for Lipschitz $H$ on $B_8$ with $|H|_{\Lip}\le\varepsilon\le\varepsilon_0$
the set $I_H$ lies in
$Z=\{|\bar x|\le\frac34,\ -\frac14\le x^0\le\frac54\}\subset B_{3/2}$, and
\[
\pf[H]=\pf_d+\ell(H)+O(\varepsilon^2) .
\]
\end{lemma}

\begin{proof}
Let $x\in I_H$. By \eqref{A:speed}, $|\bar x|\le(1+2\varepsilon)x^0$ and $|\bar x|\le(1+2\varepsilon)(1-x^0)$. So
$0<x^0<1$ and
$|\bar x|\le\frac12(1+2\varepsilon)\le\frac34$, hence $x\in Z$. Since $(3/4)^2+(5/4)^2<(3/2)^2$, we have $Z\subset
B_{3/2}$. Also $\EE\subset Z$.

\emph{Measurability.} The set $\{(x,y)\in Z\times Z:x\ll_Hy\}$ is relatively open. Indeed a timelike curve
$\gamma:[0,1]\to B_8$ from $x\in Z$ to
$y\in Z$ has time coordinate in $[-\frac14,\frac54]$ and space part of norm at most
$\frac34+\frac32(1+2\varepsilon)$, so it lies in $B_4$. Its one-sided
velocities form a compact set of future timelike vectors (each at its base point). So for $x',y'$ close to $x,y$ the
curve
$\gamma(s)+(1-s)(x'-x)+s(y'-y)$ is a future timelike curve in $B_8$ from $x'$ to $y'$. All functions below are
therefore Borel
functions, and the integrals may be computed by iterated integration. In the iterated integrals we use
Lemma~\ref{A:lem1} for fixed space parts.

\emph{Indicators.} For $x,y\in Z$ let
\[
a_1(x)=\one[0\ll_Hx],\qquad a_2(x,y)=\one[x\ll_Hy],\qquad a_3(y)=\one[y\ll_He_0] ,
\]
let $a_i^0$ be the same functions for $H=0$, and $\delta_i=a_i-a_i^0$. By Lemma~\ref{A:lem1}, for fixed $(x,\bar y)$
and up to one value of
$y^0$, $a_2(x,y)=\one[y^0>T^+(x,\bar y)]$; for fixed $(\bar x,y)$ and up to one value of $x^0$,
$a_2(x,y)=\one[x^0<T^-(y,\bar x)]$. In the same way
$a_1(x)=\one[x^0>T^+(0,\bar x)]$ and $a_3(y)=\one[y^0<T^-(e_0,\bar y)]$. The errors in Lemma~\ref{A:lem1} are
$O(\varepsilon)$ against the
flat values. So, up to null sets,
\begin{equation}\label{A:layers}
\begin{aligned}
\delta_1(x)\ne0&\ \Rightarrow\ \bigl|x^0-|\bar x|\bigr|\le C\varepsilon,\\
\delta_2(x,y)\ne0&\ \Rightarrow\ \bigl|y^0-x^0-|\bar y-\bar x|\bigr|\le C\varepsilon,\\
\delta_3(y)\ne0&\ \Rightarrow\ \bigl|1-y^0-|\bar y|\bigr|\le C\varepsilon .
\end{aligned}
\end{equation}

\emph{Density.} The density of the volume measure is
$\rho=|\det(\eta+H)|^{1/2}=1+\frac12\tr H+O(\varepsilon^2)$. Let
\[
\mathcal V(H)=\int_Za_1a_3\,\rho\,\dd x,\qquad
\mathcal J(H)=\int_Z\int_Za_1(x)a_2(x,y)a_3(y)\,\rho(x)\rho(y)\,\dd y\,\dd x .
\]
Then $\mathcal V(H)$ is the volume of $I_H$. If $0\ll_Hx\ll_Hy\ll_He_0$, then $x,y\in I_H$ by transitivity. So
$\mathcal J(H)$ is the product measure of
$\{(x,y)\in I_H^2:x\ll_Hy\}$, and $\pf[H]=2\mathcal J(H)/\mathcal V(H)^2$. For $H=0$ the values are $V_0$ and $J_0$.
We show
\begin{equation}\label{A:VJ}
\mathcal V(H)=V_0+\mathcal V'(H)+O(\varepsilon^2),\qquad \mathcal J(H)=J_0+\mathcal J'(H)+O(\varepsilon^2) .
\end{equation}
Insert $a_i=a_i^0+\delta_i$ and the formula for $\rho$, and expand the products.

\emph{Terms with at least two factors $\delta_i$.} These are $O(\varepsilon^2)$. In $\mathcal J$: for
$\delta_1(x)\delta_3(y)$ the variables are
independent, and each layer in \eqref{A:layers} has measure at most $C\varepsilon$. For $\delta_1(x)\delta_2(x,y)$
fix $x$ in its layer; then $y$ lies in
a set of measure at most $C\varepsilon$. For $\delta_2(x,y)\delta_3(y)$ fix $y$ in its layer; then $x$ lies in a set
of measure at most
$C\varepsilon$. In $\mathcal V$: $\delta_1(x)\delta_3(x)\ne0$ forces $|x^0-|\bar x||\le C\varepsilon$ and
$|1-x^0-|\bar x||\le C\varepsilon$, hence
$|x^0-\frac12|\le C\varepsilon$ and $||\bar x|-\frac12|\le C\varepsilon$, a set of measure at most $C\varepsilon^2$.

\emph{Density terms.} A product of some $\delta_i$ and of $\rho-1=O(\varepsilon)$ integrates to $O(\varepsilon^2)$.
Without $\delta_i$ the
density contributes $\int_{\EE}\frac12\tr H$ to $\mathcal V$ and
\[
\int\!\!\int_{0\ll x\ll y\ll e_0}\tfrac12\bigl(\tr H(x)+\tr H(y)\bigr)\,\dd x\,\dd y=\int_{\EE}\tfrac12\tr
H(x)\,G(x)\,\dd x
\]
to $\mathcal J$, up to $O(\varepsilon^2)$.

\emph{The term with $\delta_1$ in $\mathcal J$.} It is $\int_Z\int_Z\delta_1(x)a_2^0(x,y)a_3^0(y)\,\dd y\,\dd x$. If
$\delta_1(x)\neq0$ and $x\ll y\ll e_0$,
then $|\bar y|<|\bar x|+y^0-x^0\le y^0+C\varepsilon$ and $|\bar y|<1-y^0$, so $|\bar y|\le\frac34$ and $y\in Z$. So
the inner integral is $\Vf(x,e_0)$.
The function $x\mapsto\Vf(x,e_0)$ is Lipschitz on $Z$: on the cone $e_0-F$ it is $\kd^{\,d}Q(e_0-x)^{d/2}$, where
$Q(\cdot)$ is the quadratic form of
Section~\ref{sec:flatmodel}; its gradient is bounded since $d/2\ge1$; and it is $0$ on the boundary of the cone and
outside. For fixed $\bar x$,
\[
\begin{aligned}
\int\bigl(\one[x^0>T^+(0,\bar x)]-\one[x^0>|\bar x|]\bigr)\Vf(x,e_0)\,\dd x^0
&=-\bigl(T^+(0,\bar x)-|\bar x|\bigr)\Phi_0(\bar x)+O(\varepsilon^2)\\
&=-u_0(\bar x)\Phi_0(\bar x)+O(\varepsilon^2) .
\end{aligned}
\]
(Both $T^+(0,\bar x)$ and $|\bar x|$ lie in $[0,\frac54]$.) Here $\Phi_0(\bar x)=0$ for $|\bar x|\ge\frac12$.
Integration over $|\bar x|\le\frac34$
gives the term with $u_0\Phi_0$ in \eqref{A:Jp}.

\emph{The term with $\delta_3$ in $\mathcal J$.} This is the same after time reversal. The inner integral is
$\Vf(0,y)$, and for fixed $\bar y$
\[
\begin{aligned}
\int\bigl(\one[y^0<T^-(e_0,\bar y)]&-\one[y^0<1-|\bar y|]\bigr)\Vf(0,y)\,\dd y^0\\
&=\bigl(T^-(e_0,\bar y)-1+|\bar y|\bigr)\Vf\bigl(0,(1-|\bar y|,\bar y)\bigr)+O(\varepsilon^2) .
\end{aligned}
\]
By \eqref{A:Tminus} the first factor is $-u_1(\bar y)+O(\varepsilon^2)$. The second is $\kd^{\,d}((1-|\bar
y|)^2-|\bar y|^2)^{d/2}=\Phi_0(\bar y)$ for
$|\bar y|<\frac12$, and $0$ otherwise.

\emph{The term with $\delta_2$ in $\mathcal J$.} Fix $x\in Z$ with $0\ll x$ and $\bar y$ with $|\bar y|\le\frac34$,
$r=|\bar y-\bar x|>0$. Put
$\alpha=x^0+r$, $\alpha'=T^+(x,\bar y)$ and $m=1-|\bar y|$. These numbers are positive and $m\le1$. We have
\[
\int\delta_2(x,y)a_3^0(y)\,\dd y^0=\int\bigl(\one[y^0>\alpha']-\one[y^0>\alpha]\bigr)\one[y^0<m]\,\dd y^0 .
\]
This is $-(\alpha'-\alpha)$ if $\alpha,\alpha'\le m$, it is $0$ if $\alpha,\alpha'\ge m$, and in the remaining case
its absolute value is at most
$|\alpha'-\alpha|\le C\varepsilon$ and $|m-\alpha|\le C\varepsilon$. So it equals $-u(x,\bar
y)\one[\alpha<m]+O(\varepsilon^2)$ plus an error that is at
most $C\varepsilon$ and is nonzero only if $|1-|\bar y|-x^0-r|\le C\varepsilon$. For fixed $\bar x,\bar y$ this
restricts $x^0$ to a set of length at
most $C\varepsilon$, so the error integrates to $O(\varepsilon^2)$. Finally $\alpha<m$ means $(\alpha,\bar y)\ll
e_0$. Since $0\ll x$ and
$(\alpha,\bar y)-x\in F$, also $0\ll(\alpha,\bar y)$, so $\alpha<m$ is equivalent to $(\alpha,\bar y)\in\EE$, and
then $x\in\EE$ too. This gives the last
term of \eqref{A:Jp}.

\emph{The terms with one $\delta$ in $\mathcal V$.} For fixed $\bar x$ we have to integrate
$(\one[x^0>T^+(0,\bar x)]-\one[x^0>|\bar x|])\one[x^0<1-|\bar x|]$ over $x^0$. As in the previous step the result is
$-u_0(\bar x)\one[|\bar x|<\frac12]+O(\varepsilon^2)$ plus an error that is at most $C\varepsilon$ and nonzero only
if $|2|\bar x|-1|\le C\varepsilon$.
So the contribution is $-\int_{|\bar x|<1/2}u_0+O(\varepsilon^2)$. The term with $\delta_3$ gives $-\int_{|\bar
x|<1/2}u_1+O(\varepsilon^2)$ in the same way.

This proves \eqref{A:VJ}. By \eqref{A:Vp} and \eqref{A:Jp}, $|\mathcal V'(H)|+|\mathcal J'(H)|\le C\varepsilon$. Hence
\[
\pf[H]=\frac{2J_0}{V_0^2}\cdot\frac{1+\mathcal J'(H)/J_0+O(\varepsilon^2)}{(1+\mathcal V'(H)/V_0+O(\varepsilon^2))^2}
=\pf_d+\ell(H)+O(\varepsilon^2) .\qedhere
\]
\end{proof}

\subsection{Invariance}\label{A:inv}

The group $O(d-1)$ acts on $\R^d$ by $x\mapsto Rx=(x^0,R\bar x)$; we use the same letter for the $d\times d$ matrix.
For a field $H$ let
$(R^*H)(v,w)(x)=H(Rv,Rw)(Rx)$.

\begin{lemma}[Invariance of $\ell$]\label{A:lem3}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\ell(R^*H)=\ell(H)$ for every continuous field $H$ on $\cl\EE$ and every $R\in O(d-1)$.
\item If $X$ is a covector field of class $C^1$ in a neighbourhood of $\cl\EE$, then $\ell(\Lie_X\eta)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $\tr(R^*H)(x)=\tr H(Rx)$, and $(R^*H)(k,k)(z)=H(Rk,Rk)(Rz)$. So the functions $u_0,u_1$ of $R^*H$ at
$\bar x$ are those of $H$ at $R\bar x$,
and the function $u$ of $R^*H$ at $(x,\bar y)$ is that of $H$ at $(Rx,R\bar y)$. The set $\EE$ and the functions $G$
and $\Phi_0$ are invariant. The
change of variables $x\mapsto Rx$, $\bar y\mapsto R\bar y$ in \eqref{A:Vp} and \eqref{A:Jp} gives the claim.

(b) First let $X$ be of class $C^2$ with compact support in $\R^d$. Let $\phi_s=\id+sX^\sharp$. For small $|s|$ the
map $sX^\sharp$ is a contraction,
and $\phi_s$ is a $C^2$ diffeomorphism of $\R^d$ with $|\phi_s(x)-x|+|\dd\phi_s-\id|\le C_X|s|$. Put
$H_s=\phi_s^*\eta-\eta$. Then
\begin{equation}\label{A:Hs}
H_s=s\,\Lie_X\eta+s^2(\dd X^\sharp)^{\!\top}\eta\,\dd X^\sharp ,
\end{equation}
so $H_s$ is $C^1$ and $|H_s|_{\Lip}\le C_X|s|$ on $B_8$.

Let $x,y\in B_{3/2}$. We claim that, for small $|s|$, $x\ll_{H_s}y$ if and only if $\phi_s(x)\ll\phi_s(y)$. If
$\gamma$ is a future timelike curve
of $\eta+H_s=\phi_s^*\eta$, then $\phi_s\circ\gamma$ is timelike for $\eta$, and it is future directed because
$\dd\phi_s$ is close to the identity and
$|\bar v|\le2v^0$ for $v=\gamma'$. Conversely, if $\phi_s(x)\ll\phi_s(y)$, then the image under $\phi_s^{-1}$ of the
straight segment from $\phi_s(x)$ to
$\phi_s(y)$ is a timelike curve of $\phi_s^*\eta$ from $x$ to $y$. It is future directed for the same reason, and it
lies in $B_2$.

By Lemma~\ref{A:lem2}, $I_{H_s}\subset B_{3/2}$. If $\phi_s(0)\ll\phi_s(x)\ll\phi_s(e_0)$, then $\phi_s(x)$ is close
to $\cl\EE\subset B_1$ and
$x\in B_{3/2}$. So $\phi_s$ maps $I_{H_s}$ onto the diamond of Minkowski space from $\phi_s(0)$ to $\phi_s(e_0)$. It
preserves the order,
and it maps the volume measure of $\phi_s^*\eta$ to Lebesgue measure. The ordering fraction has the same value for
all diamonds of Minkowski space,
so $\pf[H_s]=\pf_d$. Lemma~\ref{A:lem2} with $\varepsilon=C_X|s|$ and \eqref{A:Hs}, \eqref{A:lbound} give
$0=\ell(H_s)+O(s^2)=s\,\ell(\Lie_X\eta)+O(s^2)$, where the constant
depends on $X$. Divide by $s$ and let $s\to0$.

Now let $X$ be of class $C^1$ near $\cl\EE$. Multiply $X$ by a cut-off function that is $1$ near $\cl\EE$, and
mollify. This gives smooth $X_n$
with compact support and $X_n\to X$ in $C^1(\cl\EE)$. By \eqref{A:lbound},
$\ell(\Lie_X\eta)=\lim\ell(\Lie_{X_n}\eta)=0$.
\end{proof}

In (b) the map $\phi_s$ may move the tips of the diamond. This does no harm, since the ordering fraction of a flat
diamond does not depend on
its tips or on its size.

\subsection{Quadratic fields}\label{A:quadsec}

An \emph{algebraic curvature tensor} is an array $S_{iajb}$ with $S_{iajb}=-S_{aijb}=-S_{iabj}=S_{jbia}$ and
$S_{iajb}+S_{ijba}+S_{ibaj}=0$. By \eqref{A:riem}, $\Riem'(H)$ has these symmetries at every point.

\begin{lemma}\label{A:quad}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $H$ is a field with polynomial components and $\Riem'(H)=0$, then $H=\Lie_X\eta$ for a covector field $X$
with polynomial components.
\item If $S$ is an algebraic curvature tensor and $H_{ij}=-\frac13S_{iajb}x^ax^b$, then $\Riem'(H)=S$.
\item Let $S_{ab}$ be a constant symmetric matrix, and a multiple of $\eta$ if $d=2$. Then there is a field $H$ whose
components are homogeneous quadratic
polynomials, with $\Ric'(H)=S$ and $|H(x)|\le C|S||x|^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Fix $i,j$ and consider the $1$-form $(\partial_jH_{ia}-\partial_iH_{ja})\,\dd x^a$. It is closed, because
\[
\partial_b(\partial_jH_{ia}-\partial_iH_{ja})-\partial_a(\partial_jH_{ib}-\partial_iH_{jb})=-2\Riem'(H)_{ijab}=0
\]
by \eqref{A:riem}. So there are polynomials $w_{ij}=-w_{ji}$ with
$\partial_aw_{ij}=\partial_jH_{ia}-\partial_iH_{ja}$. Now fix $i$. The $1$-form
$\frac12(H_{ia}+w_{ia})\,\dd x^a$ is closed, because
\[
\partial_b(H_{ia}+w_{ia})-\partial_a(H_{ib}+w_{ib})
=\partial_bH_{ia}+\partial_aH_{ib}-\partial_iH_{ab}-\partial_aH_{ib}-\partial_bH_{ia}+\partial_iH_{ab}=0 .
\]
So there are polynomials $X_i$ with $\partial_aX_i=\frac12(H_{ia}+w_{ia})$. Since $w$ is antisymmetric,
$\partial_aX_i+\partial_iX_a=H_{ia}$.

(b) We have $\partial_a\partial_bH_{ij}=-\frac13(S_{iajb}+S_{ibja})$. Insert this in \eqref{A:riem}:
\[
-6\Riem'(H)_{iajb}=(S_{iabj}+S_{ijba})+(S_{aijb}+S_{abji})-(S_{aibj}+S_{ajbi})-(S_{iajb}+S_{ibja}) .
\]
The first terms in the four brackets contribute $-4S_{iajb}$ together. By the symmetries $S_{abji}=S_{ijba}$ and
$S_{ajbi}=S_{ibja}$, so the
second terms contribute $2(S_{ijba}-S_{ibja})=2(S_{ijba}+S_{ibaj})=-2S_{iajb}$. The sum is $-6S_{iajb}$.

(c) For $d\ge3$ let $P=\frac1{d-2}\bigl(S-\frac{\tr S}{2(d-1)}\eta\bigr)$ and
$S'_{iajb}=\eta_{ij}P_{ab}+\eta_{ab}P_{ij}-\eta_{ib}P_{aj}-\eta_{aj}P_{ib}$. This is an algebraic curvature tensor.
Its contraction
$\eta^{ij}S'_{iajb}$ is $(d-2)P_{ab}+(\tr P)\eta_{ab}=S_{ab}$, since $\tr P=\frac{\tr S}{2(d-1)}$. For $d=2$ and
$S=\lambda\eta$ take
$S'_{iajb}=\lambda(\eta_{ij}\eta_{ab}-\eta_{ib}\eta_{aj})$, with contraction $\lambda\eta_{ab}$. Use (b) with $S'$.
\end{proof}

\begin{lemma}[Value on quadratic fields]\label{A:lem4}
If the components of $H$ are polynomials of degree at most $2$, then
\[
\ell(H)=-c_d\,\pf_d\Bigl(\Ric'(H)_{00}-\frac{2}{d+2}\Scal'(H)\Bigr),\qquad c_d=\frac{d^2}{12(d+1)(3d+2)} .
\]
\end{lemma}

This coefficient and this combination of curvatures were found in \cite{RSS} for smooth metrics in normal coordinates.

\begin{proof}
\emph{Reduction to two numbers.} The tensor $\Riem'(H)$ is constant. If it is $0$, then $\ell(H)=0$ by
Lemma~\ref{A:quad}(a) and Lemma~\ref{A:lem3}(b).
With Lemma~\ref{A:quad}(b) it follows that $\ell(H)=\lambda(\Riem'(H))$ for a well-defined linear function $\lambda$
on the algebraic curvature tensors.
Let $m=d-1$. Since $R\in O(m)$ preserves $\eta$, we have $\Riem'(R^*H)=R^*\Riem'(H)$. So $\lambda$ is invariant under
$O(m)$ by Lemma~\ref{A:lem3}(a), and
$\lambda(S)=\lambda(S_{\mathrm{av}})$, where $S_{\mathrm{av}}$ is the average of $R^*S$ over $O(m)$.

The tensor $S_{\mathrm{av}}$ is invariant under $O(m)$, which contains the reflections in the coordinate hyperplanes
of $\R^m$ and the
permutations of the axes. By the reflections, a component of $S_{\mathrm{av}}$ vanishes unless every space index
occurs an even number of times.
By the symmetries of a curvature tensor and the permutations, all nonzero components are determined by two numbers
$e,f$: for space indices,
\[
S_{\mathrm{av},0i0j}=e\,\delta_{ij},\qquad S_{\mathrm{av},0ijl}=0,\qquad
S_{\mathrm{av},ijpl}=f(\delta_{ip}\delta_{jl}-\delta_{il}\delta_{jp}) .
\]
For $m=1$ there is no $f$. Denote by $\Ric(S)_{ab}=\eta^{ij}S_{iajb}$ and $\Scal(S)$ the contractions. Then
\[
\Ric(S_{\mathrm{av}})_{00}=me,\qquad \Scal(S_{\mathrm{av}})=-2me+m(m-1)f .
\]
For $m\ge2$ these two numbers determine $e$ and $f$; for $m=1$ the second determines $e$. The numbers $\Ric(S)_{00}$
and $\Scal(S)$ do not change under averaging,
since $O(m)$ fixes $e_0$ and preserves $\eta$. So $\lambda(S)$ is a linear function of the pair
$(\Ric(S)_{00},\Scal(S))$. This pair takes all values in $\R^2$ if $d\ge3$; if $d=2$ it takes the values with
$\Ric(S)_{00}=-\frac12\Scal(S)$. So it suffices
to prove the formula for a family of fields $H$ on which $(\Ric'(H)_{00},\Scal'(H))$ takes all these values.

\emph{The family.} Let $t=x^0$, $r=|\bar x|$, and $H=2w\eta$ with $w=\frac12\bigl(b_0(t-\frac12)^2+b_1r^2\bigr)$,
$b_0,b_1\in\R$. By \eqref{A:ric},
\begin{equation}\label{A:conf}
\Ric'(2w\eta)_{ij}=-(d-2)\partial_i\partial_jw-(\Box w)\eta_{ij},\qquad \Scal'(2w\eta)=-2(d-1)\Box w .
\end{equation}
Here $\Box w=-b_0+(d-1)b_1$, so
\[
\Ric'(H)_{00}=-(d-2)b_0+\Box w,\qquad \Scal'(H)=-2(d-1)\Box w .
\]
For $d\ge3$ the map $(b_0,b_1)\mapsto(\Ric'(H)_{00},\Scal'(H))$ is invertible, and for $d=2$ the number $\Scal'(H)$
takes all real values.

\emph{The value of $\ell$.} For null vectors $H(k,k)=0$, so $u=u_0=u_1=0$. Also $\tr H=2dw$. Hence
\[
\frac{\ell(H)}{\pf_d}=d\Bigl(\frac1{J_0}\int_{\EE}w\,G\,\dd x-\frac2{V_0}\int_{\EE}w\,\dd x\Bigr) .
\]
The function $w$ and the set $\EE$ are invariant under $t\mapsto1-t$, so the two terms of $G$ contribute equally.
Moreover
$\int_{\EE}\Vf(0,x)\,\dd x=J_0$. Therefore
\[
\frac{\ell(H)}{\pf_d}=2d\,\bigl(\mathbb E_{*}[w]-\mathbb E_{1}[w]\bigr) ,
\]
where $\mathbb E_1$ is the mean for the uniform law on $\EE$ and $\mathbb E_*$ the mean for the law with density
$\Vf(0,x)/J_0$.

Let $U=t-r$ and $V=t+r$, so $\EE=\{0<U<V<1\}$, $\dd x$ is proportional to $(V-U)^{d-2}\dd U\,\dd V$ after integration
over the sphere, and
$\Vf(0,x)=\kd^{\,d}(UV)^{d/2}$. So the two laws have densities proportional to $(V-U)^{d-2}(UV)^{a-1}$ with $a=1$ and
$a=a_*:=\frac d2+1$. Write
$\mathbb E_a$ for the mean. With $U=Vs$ the density becomes proportional to $V^{2a+d-3}\,s^{a-1}(1-s)^{d-2}$ on
$(0,1)^2$. So $V$ and $s$ are independent, $s$ has the
Beta law with parameters $a,d-1$, and
\[
\begin{aligned}
\mathbb E_a[V]&=\frac{2a+d-2}{2a+d-1},&\qquad \mathbb E_a[V^2]&=\frac{2a+d-2}{2a+d},\\
\mathbb E_a[s]&=\frac a{a+d-1},&\qquad \mathbb E_a[(1-s)^2]&=\frac{d(d-1)}{(a+d-1)(a+d)} .
\end{aligned}
\]
Since $r=\frac12V(1-s)$, $UV=V^2s$ and $t=\frac12V(1+s)$,
\begin{align*}
\mathbb E_a[r^2]&=\frac{(2a+d-2)\,d(d-1)}{4(2a+d)(a+d-1)(a+d)},\qquad
\mathbb E_a[UV]=\frac{(2a+d-2)\,a}{(2a+d)(a+d-1)},\\
\mathbb E_a[t]&=\frac{2a+d-2}{2(a+d-1)} .
\end{align*}
The values are
\[
\renewcommand{\arraystretch}{1.9}
\begin{array}{c|ccc}
 & \mathbb E_a[r^2] & \mathbb E_a[UV] & \mathbb E_a[t]\\ \hline
a=1 & \dfrac{d(d-1)}{4(d+1)(d+2)} & \dfrac1{d+2} & \dfrac12\\
a=a_* & \dfrac{d(d-1)}{3(d+1)(3d+2)} & \dfrac{d+2}{3(d+1)} & \dfrac23
\end{array}
\]
Let $\Delta$ denote the value for $a_*$ minus the value for $1$. Then
\[
\begin{aligned}
\Delta[r^2]&=-\frac{d(d-1)(5d-2)}{12(d+1)(d+2)(3d+2)},\\
\Delta[UV]-\Delta[t]&=\frac{d+2}{3(d+1)}-\frac1{d+2}-\frac16=\frac{d(d-1)}{6(d+1)(d+2)} .
\end{aligned}
\]
Since $(t-\frac12)^2=r^2+UV-t+\frac14$, adding the two gives
\[
\Delta\bigl[(t-\tfrac12)^2\bigr]=\frac{d(d-1)(d+6)}{12(d+1)(d+2)(3d+2)} .
\]
So
\[
\frac{\ell(H)}{\pf_d}=d\bigl(b_0\,\Delta[(t-\tfrac12)^2]+b_1\,\Delta[r^2]\bigr)=c_d\,\frac{d-1}{d+2}\bigl((d+6)b_0-(5d-2)b_1\bigr) .
\]
On the other hand
\[
\Ric'(H)_{00}-\frac2{d+2}\Scal'(H)=-(d-2)b_0+\frac{5d-2}{d+2}\,\Box w
=-\frac{d-1}{d+2}\bigl((d+6)b_0-(5d-2)b_1\bigr) ,
\]
because $(d-2)(d+2)+5d-2=(d-1)(d+6)$. This is the claim for the family, and hence in general.
\end{proof}

\subsection{Fields whose linearised Ricci tensor is a small divergence}\label{A:birk}

We now bound $\ell(H)$ by the size of $\Ric'(H)$, measured in a weak sense. Two facts make this possible. The
functional $\ell$ is invariant under rotations about the axis of the diamond, so $H$ may be replaced by its
rotational average. For a rotationally
symmetric field in a suitable gauge, two components of the linearised Einstein tensor contain no time derivative and
can be integrated from the axis.
We first compute these components. For $d\ge3$ let
\[
n=d-2\ge1,\qquad t=x^0,\qquad r=|\bar x|,\qquad \hat x=\bar x/r\quad(r>0) .
\]
We write $f\,\dd t^2+c\,\dd r^2$ for the field with $H_{00}=f$, $H_{0i}=0$ and $H_{ij}=c\,\hat x_i\hat x_j$, where
$i,j$ are space indices. A prime on a function of $(t,r)$
is $\partial_r$.

\begin{lemma}[Two components of the linearised Einstein tensor]\label{A:einstein}
Let $d\ge3$, let $f,c$ be $C^2$ functions of $(t,r)$ on an open set in $\{r>0\}$, $H=f\,\dd t^2+c\,\dd r^2$ and
$E=\Ric'(H)-\frac12\Scal'(H)\,\eta$. Then
\begin{equation}\label{A:Ecomp}
E_{00}=\frac n2\,r^{-n}\,\partial_r\bigl(r^{n-1}c\bigr),\qquad
E_{rr}:=\hat x_i\hat x_jE_{ij}=-\frac n2\,\frac{f'}r-\frac{n(n-1)}2\,\frac c{r^2} .
\end{equation}
\end{lemma}

\begin{proof}
Let $P_{ij}=\hat x_i\hat x_j$ and $\Pi_{ij}=\delta_{ij}-\hat x_i\hat x_j$, for space indices; repeated space indices
are summed. The space $\R^{d-1}$ has
dimension $n+1$, and
\[
\partial_i\hat x_j=\frac1r\Pi_{ij},\qquad \partial_i\hat x_i=\frac nr,\qquad \hat x_i\partial_i\hat x_j=0 .
\]
For a function $\varphi(t,r)$ this gives
\[
\partial_i\partial_j\varphi=\varphi''P_{ij}+\frac{\varphi'}r\Pi_{ij},\qquad
\Delta\varphi:=\partial_i\partial_i\varphi=\varphi''+\frac nr\varphi' .
\]
Further $\Delta\hat x_i=\partial_j(\Pi_{ij}/r)=-\frac{\hat x_i}{r^2}-\bigl(\frac n{r^2}-\frac1{r^2}\bigr)\hat
x_i=-\frac n{r^2}\hat x_i$, and therefore
\[
\Delta P_{ij}=-\frac{2n}{r^2}P_{ij}+2\,\partial_l\hat x_i\,\partial_l\hat
x_j=-\frac{2n}{r^2}P_{ij}+\frac2{r^2}\Pi_{ij} .
\]
Since $\partial_lc\,\partial_lP_{ij}=c'\hat x_l\partial_lP_{ij}=0$,
\[
\Box H_{ij}=\Bigl(-\partial_t^2c+\Delta c-\frac{2n}{r^2}c\Bigr)P_{ij}+\frac{2c}{r^2}\Pi_{ij},\qquad \Box
H_{00}=-\partial_t^2f+\Delta f .
\]
The divergence $W_b=\partial^aH_{ab}$ has the components
\[
W_0=-\partial_tf,\qquad W_j=\partial_i(cP_{ij})=w\,\hat x_j,\quad w=c'+\frac nrc ,
\]
and $\partial_iW_j=w'P_{ij}+\frac wr\Pi_{ij}$. Finally $\tr H=-f+c$. We insert this in \eqref{A:ric}. The time
component is
\begin{equation}\label{A:R00}
2\Ric'(H)_{00}=-2\partial_t^2f+\partial_t^2f-\Delta f+\partial_t^2f-\partial_t^2c=-f''-\frac nrf'-\partial_t^2c .
\end{equation}
The space components are $2\Ric'(H)_{ij}=\rho_1P_{ij}+\rho_2\Pi_{ij}$ with
\begin{align*}
\rho_1&=2w'+\partial_t^2c-\Delta c+\frac{2n}{r^2}c-c''+f''\\
&=2c''+\frac{2n}rc'-\frac{2n}{r^2}c+\partial_t^2c-c''-\frac nrc'+\frac{2n}{r^2}c-c''+f''=\frac
nrc'+\partial_t^2c+f'',\\
\rho_2&=\frac{2w}r-\frac{2c}{r^2}-\frac{c'-f'}r=\frac{c'}r+\frac{2(n-1)}{r^2}c+\frac{f'}r .
\end{align*}
Since $\Pi$ has trace $n$,
\[
2\Scal'(H)=-2\Ric'(H)_{00}+\rho_1+n\rho_2=2f''+2\partial_t^2c+\frac{2n}rf'+\frac{2n}rc'+\frac{2n(n-1)}{r^2}c .
\]
As $\eta_{00}=-1$,
\[
2E_{00}=2\Ric'(H)_{00}+\Scal'(H)=\frac nrc'+\frac{n(n-1)}{r^2}c=n\,r^{-n}\bigl(r^{n-1}c\bigr)' ,
\]
\[
2E_{rr}=\rho_1-\Scal'(H)=-\frac nrf'-\frac{n(n-1)}{r^2}c .\qedhere
\]
\end{proof}

For $d=4$ these are the linearisations of the familiar equations for a metric
$-e^{2\phi}\dd t^2+e^{2\psi}\dd r^2+r^2\dd\Omega^2$.

\begin{lemma}[Linearised Birkhoff theorem with sources]\label{A:lem5}
Let $d\ge2$ and let $H$ be a field of class $C^1$ on $B_8$. Suppose that
\begin{equation}\label{A:source}
\Ric'(H)_{ij}=\partial_kA^k_{ij}+B_{ij}\qquad\text{in the sense of distributions on }\inter B_8 ,
\end{equation}
where $A^k_{ij}=A^k_{ji}$ and $B_{ij}=B_{ji}$ are continuous on $B_8$. Then
\[
|\ell(H)|\le C\,(|A|_0+|B|_0)
\]
with a constant $C$ that depends only on $d$.
\end{lemma}

The point is that no derivative of $A$ and no norm of $H$ appears on the right. In particular $\ell(H)=0$ if
$\Ric'(H)=0$.

\begin{proof}[Proof for $d\ge3$]
Put $a=|A|_0+|B|_0$. Let $B_*$ be the closed ball with centre $\frac12e_0$ and radius $\frac35$. It contains $\cl\EE$
in its interior, since
$|x-\frac12e_0|\le\frac12$ on $\cl\EE$.

\medskip\noindent\emph{Step 1: smooth and rotationally symmetric fields.}
Let $\rho_s$ be a standard mollifier. Since $\Ric'$ has constant coefficients, $H*\rho_s$, $A*\rho_s$, $B*\rho_s$
satisfy \eqref{A:source} on $B_7$ for
small $s$. The suprema of $A*\rho_s$ and $B*\rho_s$ on $B_7$ are at most $|A|_0$ and $|B|_0$, and
$\ell(H*\rho_s)\to\ell(H)$ by
\eqref{A:lbound}. So we may assume that $H,A,B$ are smooth in the interior of $B_7$, as long as the constants in our
bounds do not depend on derivatives
of $H,A,B$.

For $R\in O(n+1)$ let $R^*H$ be as in Lemma~\ref{A:lem3}, define $R^*B$ in the same way, and let
\[
(R^*A)^k_{ij}(x)=(R^{-1})^k_l\,A^l_{pq}(Rx)\,R^p_iR^q_j .
\]
Since $R$ preserves $\eta$, $\Ric'(R^*H)=R^*\Ric'(H)$, and $\partial_k(R^*A)^k_{ij}=(R^*(\partial_kA^k))_{ij}$. So
$R^*H$, $R^*A$, $R^*B$ satisfy
\eqref{A:source}. Euclidean norms of arrays are invariant under $R$. Now average over $O(n+1)$ with Haar measure. The
averages satisfy \eqref{A:source}, the
suprema do not increase, and $\ell$ of the average is $\ell(H)$ by Lemma~\ref{A:lem3}(a), since $\ell$ is given by
finite measures. So we may assume that
$R^*H=H$, $R^*A=A$, $R^*B=B$ for all $R\in O(n+1)$.

\medskip\noindent\emph{Step 2: the form of an invariant field.}
We claim that, for space indices $i,j$,
\begin{equation}\label{A:form}
H_{00}=a_0,\qquad H_{0i}=\beta\,x_i,\qquad H_{ij}=\alpha\,\delta_{ij}+\gamma\,x_ix_j ,
\end{equation}
where $a_0,\alpha,\beta,\gamma$ are smooth functions of $(t,r^2)$, in a neighbourhood of $B_*$.

Consider the points $z=(t,x_1,0,\dots,0)$. The reflections $x_j\mapsto-x_j$, $j\ge2$, and the permutations of the
axes $2,\dots,n+1$ fix $z$. So at $z$
we have $H_{0j}=H_{1j}=0$ for $j\ge2$, $H_{ij}=0$ for $i\neq j$, $i,j\ge2$, and $H_{22}=\dots=H_{n+1,n+1}$. The
reflection $x_1\mapsto-x_1$
shows that $H_{00},H_{11},H_{22}$ are even functions of $x_1$ and that $H_{01}$ is odd. At $x_1=0$ the whole group
fixes $z$, so $H_{11}=H_{22}$ there. Hence
\[
H_{00},\qquad H_{01}/x_1,\qquad H_{22},\qquad (H_{11}-H_{22})/x_1^2
\]
are smooth even functions of $x_1$ that depend smoothly on $t$. By Whitney's theorem \cite{Whitney}, a smooth even
function of $x_1$, depending smoothly on a parameter, is a smooth
function of $x_1^2$ and the parameter. This defines $a_0,\beta,\alpha,\gamma$, and \eqref{A:form} holds at the points
$z$. Both
sides of \eqref{A:form} are invariant under $O(n+1)$, and every orbit contains a point $z$. So \eqref{A:form} holds
everywhere.

\medskip\noindent\emph{Step 3: the gauge.}
If $(t,\bar x)$ lies in a ball about a point of the axis, so does $(t,\theta\bar x)$ for $0\le\theta\le1$. So we can
define near $B_*$ the covector field
\[
X_i=\tfrac12\alpha\,x_i,\qquad X_0(t,r)=\int_0^r\bigl(s\beta(t,s^2)-\tfrac s2\,\partial_t\alpha(t,s^2)\bigr)\,\dd s
=\frac12\int_0^{r^2}\bigl(\beta-\tfrac12\partial_t\alpha\bigr)(t,\sigma)\,\dd\sigma .
\]
The last expression shows that $X_0$ is a smooth function of $(t,r^2)$, so $X$ is smooth. We have
\begin{align*}
(\Lie_X\eta)_{00}&=2\partial_tX_0,\\
(\Lie_X\eta)_{0i}&=\tfrac12(\partial_t\alpha)x_i+\hat x_i\,\partial_rX_0=\tfrac12(\partial_t\alpha)x_i+\beta
x_i-\tfrac12(\partial_t\alpha)x_i=\beta x_i,\\
(\Lie_X\eta)_{ij}&=\alpha\delta_{ij}+\tfrac12(x_i\partial_j\alpha+x_j\partial_i\alpha)=\alpha\delta_{ij}+r\,\partial_r\alpha\;\hat x_i\hat x_j .
\end{align*}
Hence $H-\Lie_X\eta=f_1\,\dd t^2+c\,\dd r^2$ with $f_1=a_0-2\partial_tX_0$ and $c=\gamma r^2-r\partial_r\alpha$.
Since $\alpha$ is a smooth function of $(t,r^2)$,
$c=r^2\tilde c(t,r^2)$ with $\tilde c$ smooth. Let $X^{(2)}=\frac12\bigl(\int_{1/2}^tf_1(s,0)\,\dd s\bigr)\dd t$.
Then $\Lie_{X^{(2)}}\eta=f_1(t,0)\,\dd t^2$. Put
$f(t,r)=f_1(t,r)-f_1(t,0)$ and
\[
H_1=H-\Lie_X\eta-\Lie_{X^{(2)}}\eta=f\,\dd t^2+c\,\dd r^2 ,\qquad f(t,0)=0,\qquad c=O(r^2)\ \ (r\to0) .
\]
This field is smooth, also on the axis. By Lemma~\ref{A:lem3}(b) and \eqref{A:gaugeric},
\begin{equation}\label{A:same}
\ell(H)=\ell(H_1),\qquad \Ric'(H_1)=\Ric'(H) .
\end{equation}

\medskip\noindent\emph{Step 4: the equations.}
Let $E=\Ric'(H_1)-\frac12\Scal'(H_1)\eta$. By \eqref{A:source}, $E_{ij}=\partial_k\hat A^k_{ij}+\hat B_{ij}$ with
\[
\hat A^k_{ij}=A^k_{ij}-\tfrac12\eta_{ij}\eta^{pq}A^k_{pq},\qquad \hat B_{ij}=B_{ij}-\tfrac12\eta_{ij}\eta^{pq}B_{pq} .
\]
These arrays are smooth and invariant, and $|\hat A|+|\hat B|\le Ca$. A function on $B_*$ that is invariant under
$O(n+1)$ is a function of $(t,r)$. An
$\R^{n+1}$-valued function $v$ on $B_*$ with $v(Rx)=Rv(x)$ is a multiple of $\hat x$ for $r>0$, because the vectors
fixed by all $R$ with
$R\hat x=\hat x$ are the multiples of $\hat x$. This is the place where reflections are needed if $d=3$. So for $r>0$
we can define functions
$p_0,p_1,p_2,q_0,q_1,q_2,q_3$ of $(t,r)$ by
\begin{gather*}
\hat A^0_{00}=p_0,\qquad \hat A^l_{00}=p_1\hat x_l,\qquad \hat B_{00}=p_2,\\
\hat x_i\hat x_j\hat A^0_{ij}=q_0,\qquad \hat x_i\hat x_j\hat A^l_{ij}=q_1\hat x_l,\qquad \hat x_i\hat x_j\hat
B_{ij}=q_3,\qquad
q_2=-2\,\hat A^l_{ij}\,\Pi_{li}\,\hat x_j ,
\end{gather*}
with space indices $i,j,l$ and $\Pi_{li}=\delta_{li}-\hat x_l\hat x_i$. All of them are bounded by $Ca$. On the
points $(t,r,0,\dots,0)$, where $\hat x$ is the first
unit vector, they are components of $\hat A,\hat B$ or sums of such components. So each of them extends to a smooth
function of $(t,r)$ up to $r=0$. Since
$\partial_l(p\,\hat x_l)=p'+\frac nrp=r^{-n}(r^np)'$,
\begin{equation}\label{A:E00}
E_{00}=\partial_tp_0+r^{-n}\partial_r(r^np_1)+p_2 .
\end{equation}
For the radial component we use
$\hat x_i\hat x_j\partial_l\hat A^l_{ij}=\partial_l(\hat A^l_{ij}\hat x_i\hat x_j)-\hat A^l_{ij}\partial_l(\hat
x_i\hat x_j)$ and
$\hat A^l_{ij}\partial_l(\hat x_i\hat x_j)=\frac2r\hat A^l_{ij}\Pi_{li}\hat x_j=-\frac{q_2}r$. So
\begin{equation}\label{A:Err}
E_{rr}=\partial_tq_0+r^{-n}\partial_r(r^nq_1)+\frac{q_2}r+q_3 .
\end{equation}

\medskip\noindent\emph{Step 5: integration from the axis.}
By Lemma~\ref{A:einstein} and \eqref{A:E00},
\[
\frac n2\,\partial_r\bigl(r^{n-1}c\bigr)=r^nE_{00}=\partial_t(r^np_0)+\partial_r(r^np_1)+r^np_2 \qquad(r>0).
\]
We integrate from $0$ to $r$. Both $r^{n-1}c$ and $r^np_1$ tend to $0$ as $r\to0$, because $c=O(r^2)$, $p_1$ is
bounded and $n\ge1$. So there is no constant
of integration, and
\begin{equation}\label{A:c}
\begin{gathered}
c=\partial_t\Psi_c+\mathcal E_c,\\
\Psi_c=\frac2n\,r^{1-n}\int_0^rs^np_0(t,s)\,\dd s,\qquad
\mathcal E_c=\frac2n\Bigl(rp_1+r^{1-n}\int_0^rs^np_2(t,s)\,\dd s\Bigr) .
\end{gathered}
\end{equation}
(We may differentiate under the integral, since $p_0$ is smooth up to $r=0$.) Moreover
$\partial_r\Psi_c=\frac2n\bigl(rp_0-(n-1)r^{-n}\int_0^rs^np_0\,\dd s\bigr)$. Since $|p_i|\le Ca$ and $r\le1$,
\begin{equation}\label{A:cb}
|\Psi_c|\le Ca\,r^2,\qquad |\partial_r\Psi_c|\le Ca\,r,\qquad |\mathcal E_c|\le Ca\,r .
\end{equation}

The second equation in \eqref{A:Ecomp} reads $f'=-\frac2n\,rE_{rr}-(n-1)\frac cr$. Here $E_{rr}$ is bounded near the
axis, because $E$ is smooth, and $c/r=O(r)$. Since $f(t,0)=0$,
\[
f(t,r)=-\int_0^r\Bigl(\frac2n\,sE_{rr}(t,s)+(n-1)\frac{c(t,s)}s\Bigr)\dd s .
\]
Insert \eqref{A:Err} and \eqref{A:c}, and integrate by parts:
\[
\int_0^rs^{1-n}\partial_s(s^nq_1)\,\dd s=rq_1(t,r)+(n-1)\int_0^rq_1(t,s)\,\dd s .
\]
This gives $f=\partial_t\Psi_f+\mathcal E_f$ with
\begin{align*}
\Psi_f&=-\int_0^r\Bigl(\frac2n\,sq_0+(n-1)\frac{\Psi_c}s\Bigr)\dd s,\\
\mathcal E_f&=-\frac2n\Bigl(rq_1+(n-1)\int_0^rq_1\,\dd s+\int_0^r(q_2+sq_3)\,\dd s\Bigr)-(n-1)\int_0^r\frac{\mathcal
E_c}s\,\dd s ,
\end{align*}
and by \eqref{A:cb}
\begin{equation}\label{A:fb}
|\Psi_f|\le Ca\,r^2,\qquad |\partial_r\Psi_f|\le Ca\,r,\qquad |\mathcal E_f|\le Ca\,r .
\end{equation}

The functions $\partial_t\Psi_c$ and $\partial_t\Psi_f$ are $O(r^2)$ as $r\to0$; here the constant depends on
$\sup|\partial_t\hat A|$, and it is used only for continuity. So
\[
K=\partial_t\Psi_f\,\dd t^2+\partial_t\Psi_c\,\dd r^2\qquad\text{and}\qquad L=\mathcal E_f\,\dd t^2+\mathcal E_c\,\dd
r^2
\]
are continuous fields on $B_*$ if we put them equal to $0$ on the axis, and $H_1=K+L$. By \eqref{A:same},
\[
\ell(H)=\ell(K)+\ell(L),\qquad |\ell(L)|\le C\sup_{\cl\EE}|L|\le Ca .
\]
It remains to bound $\ell(K)$. We may use only the bounds for $\Psi$ and $\partial_r\Psi$ in \eqref{A:cb} and
\eqref{A:fb}, and no bound for $\partial_t\Psi$.

\medskip\noindent\emph{Step 6: the three kinds of terms in $\ell(K)$.}
By \eqref{A:Vp}--\eqref{A:ell} it is enough to bound the trace terms, the functions $u_0$ and $u_1$, and the function
$u(x,\bar y)$ for almost all
$(x,\bar y)$, for the field $K$.

\emph{Traces.} We have $\tr K=\partial_t\Psi$ with $\Psi=\Psi_c-\Psi_f$. Let $g=1$ or $g=G$; both are Lipschitz on
$\cl\EE$. For fixed $\bar x$ with $0<r<\frac12$ the section
of $\EE$ is the interval $r<t<1-r$, and
\[
\int_r^{1-r}g\,\partial_t\Psi\,\dd t=\bigl[g\,\Psi\bigr]_{t=r}^{t=1-r}-\int_r^{1-r}(\partial_tg)\,\Psi\,\dd t=O(a) .
\]
So $\int_{\EE}\frac12\tr K\,g\,\dd x=O(a)$.

\emph{Cones at the tips.} On the segment $\theta(1,\omega)$ we have $\hat x=\omega$, so $K(k,k)=\partial_t\Psi_+$
with $\Psi_+=\Psi_f+\Psi_c$. Since
$\frac{\dd}{\dd\theta}\Psi_+(\theta,\theta)=(\partial_t\Psi_++\partial_r\Psi_+)(\theta,\theta)$ and $\Psi_+(t,0)=0$,
\[
2u_0(\bar x)=\int_0^{|\bar x|}\partial_t\Psi_+(\theta,\theta)\,\dd\theta
=\Psi_+(|\bar x|,|\bar x|)-\int_0^{|\bar x|}\partial_r\Psi_+(\theta,\theta)\,\dd\theta=O(a) .
\]
On the segment $e_0-\theta k$, $k=(1,-\omega)$, the points are $(1-\theta,\theta\omega)$ and again
$K(k,k)=\partial_t\Psi_+$. Now
$\frac{\dd}{\dd\theta}\Psi_+(1-\theta,\theta)=(-\partial_t\Psi_++\partial_r\Psi_+)(1-\theta,\theta)$, and $u_1(\bar
x)=O(a)$ follows in the same way.

\emph{Pairs.} Let $x\in\EE$, $\varrho_0=|\bar y-\bar x|>0$, $\omega=(\bar y-\bar x)/\varrho_0$, and let the segment
$z(\theta)=x+\theta(1,\omega)$, $0\le\theta\le\varrho_0$, lie in
$\cl\EE$. Since $d-1\ge2$, the vectors $\bar x,\bar y$ are linearly independent for almost all $(x,\bar y)$, and then
the line $\bar x+\R\omega$ does not
meet $0$. For such a pair put
\[
\varrho(\theta)=|\bar z(\theta)|>0,\qquad \mu(\theta)=\omega\cdot\hat x(z(\theta))=\frac{\omega\cdot\bar
z(\theta)}{\varrho(\theta)} .
\]
Then $|\mu|\le1$, $\varrho'=\mu$ and $\mu'=(1-\mu^2)/\varrho$. Here a prime is the derivative in $\theta$. We have
$K(k,k)=\partial_t\Psi_f+\mu^2\partial_t\Psi_c$ along the segment. The functions $\Psi_f,\Psi_c$ are evaluated at
$(x^0+\theta,\varrho(\theta))$, and $\frac{\dd}{\dd\theta}\Psi=\partial_t\Psi+\mu\,\partial_r\Psi$. Therefore
\begin{align*}
\partial_t\Psi_f&=\frac{\dd}{\dd\theta}\Psi_f-\mu\,\partial_r\Psi_f,\\
\mu^2\partial_t\Psi_c&=\frac{\dd}{\dd\theta}\bigl(\mu^2\Psi_c\bigr)-2\mu\mu'\,\Psi_c-\mu^3\,\partial_r\Psi_c .
\end{align*}
By \eqref{A:cb}, $|2\mu\mu'\Psi_c|\le\frac2\varrho\,Ca\,\varrho^2\le Ca$. This is the only term in which a negative
power of $\varrho$ occurs. The other terms are
bounded by $Ca$, or are derivatives of functions bounded by $Ca$, by \eqref{A:cb} and \eqref{A:fb}. Since
$\varrho_0\le1$, integration over
$0\le\theta\le\varrho_0$ gives $|u(x,\bar y)|\le Ca$, with $C$ independent of the pair.

The domains of integration in \eqref{A:Vp} and \eqref{A:Jp} are bounded and the weights $G,\Phi_0$ are bounded. So
$|\ell(K)|\le Ca$, and the lemma is proved for
$d\ge3$.
\end{proof}

\begin{proof}[Proof for $d=2$]
Put again $a=|A|_0+|B|_0$. As in Step 1, by mollification we may assume that $H,A,B$ are smooth near $\cl\EE$. Write
$x=(t,x^1)$ and use the coordinates
$U=t-x^1$, $V=t+x^1$. Then $\eta=-\dd U\,\dd V$, and $\cl\EE$ is the square $\{0\le U\le1,\ 0\le V\le1\}$. Here $\dd
U\,\dd V$ is the
symmetric product, so $H=H_{UU}\dd U^2+2H_{UV}\dd U\,\dd V+H_{VV}\dd V^2$. We work on a slightly larger open square
$S$ on which $H,A,B$ are smooth.

\emph{The equation.} For $d=2$ every algebraic curvature tensor is a multiple of
$\eta_{ij}\eta_{ab}-\eta_{ib}\eta_{aj}$, so
$\Ric'(H)=\frac12\Scal'(H)\eta$. The trace of \eqref{A:source} is
\[
\Scal'(H)=\partial_k\mathsf A^k+\mathsf B,\qquad \mathsf A^k=\eta^{ij}A^k_{ij},\quad \mathsf B=\eta^{ij}B_{ij},\qquad
|\mathsf A|+|\mathsf B|\le Ca .
\]

\emph{The gauge.} The coordinates $U,V$ are linear, so $(\Lie_X\eta)_{UU}=2\partial_UX_U$,
$(\Lie_X\eta)_{VV}=2\partial_VX_V$ and
$(\Lie_X\eta)_{UV}=\partial_UX_V+\partial_VX_U$ for $X=X_U\dd U+X_V\dd V$. Take
\[
X_U=\frac12\int_0^UH_{UU}(s,V)\,\dd s,\qquad X_V=\frac12\int_0^VH_{VV}(U,s)\,\dd s .
\]
Then $H-\Lie_X\eta=-2w\,\dd U\,\dd V=2w\eta$ with a smooth function $w$ on $S$. By Lemma~\ref{A:lem3}(b) and
\eqref{A:gaugeric},
$\ell(H)=\ell(2w\eta)$ and $\Scal'(H)=\Scal'(2w\eta)$. By \eqref{A:conf} with $d=2$, which holds for every $C^2$
function $w$, and since $\Box=-4\partial_U\partial_V$,
\[
\Scal'(H)=-2\Box w=8\,\partial_U\partial_Vw .
\]
Hence $w=w_1+b(U)+\tilde b(V)$ with smooth $b,\tilde b$ and
\[
8w_1(U,V)=\int_0^U\!\!\int_0^V\bigl(\partial_k\mathsf A^k+\mathsf B\bigr)(U',V')\,\dd V'\,\dd U' .
\]
The fields $b(U)\eta$ and $\tilde b(V)\eta$ are of the form $\Lie_X\eta$: for the first take $X_U=0$,
$X_V=-\frac12\int_0^Ub(s)\,\dd s$, so that
$2(\Lie_X\eta)_{UV}=-b(U)$ and the other components vanish; the second is similar. By Lemma~\ref{A:lem3}(b),
$\ell(H)=\ell(2w_1\eta)$.

\emph{The bound.} The coordinates are linear, so $\partial_k\mathsf A^k=\partial_U\mathsf A^U+\partial_V\mathsf A^V$
with
$\mathsf A^U=\mathsf A^0-\mathsf A^1$, $\mathsf A^V=\mathsf A^0+\mathsf A^1$. Integrating once,
\begin{align*}
8w_1(U,V)={}&\int_0^V\bigl[\mathsf A^U(U,V')-\mathsf A^U(0,V')\bigr]\dd V'+\int_0^U\bigl[\mathsf A^V(U',V)-\mathsf
A^V(U',0)\bigr]\dd U'\\
&+\int_0^U\!\!\int_0^V\mathsf B\,\dd V'\,\dd U' .
\end{align*}
So $|w_1|\le Ca$ on $\cl\EE$, and $|\ell(H)|=|\ell(2w_1\eta)|\le Ca$ by \eqref{A:lbound}.
\end{proof}

\begin{remark}[No mass term]\label{A:mass}
For $E_{00}=0$ the first equation in \eqref{A:Ecomp} has the solutions $c=m(t)\,r^{1-n}$. For $d=4$ this is the term
$m/r$ of the linearised Schwarzschild metric; for
$d=3$ it is a constant $c$, a conical defect on the axis. In the proof $m=0$, because $H$ is $C^1$ and
\eqref{A:source} holds also across the axis.
The centre of the spherical average is the axis of the diamond, not the position of a mass. The linearised
Schwarzschild field of a mass whose world line does not meet $B_8$ satisfies $\Ric'(H)=0$ on $B_8$, and the lemma
gives $\ell(H)=0$.
\end{remark}

\begin{remark}[What the estimate uses]\label{A:uses}
The Ricci tensor of a metric that is only $C^1$ is the sum of first derivatives of continuous functions and a
continuous function. So a bound of $\ell(H)$ by the supremum of
$|\Ric'(H)|$ would not be enough for Proposition~\ref{V:unif}; the form \eqref{A:source} is needed. The tangential
components of $E$ contain $\partial_t^2c$
and are not used.
\end{remark}
\providecommand{\devL}{\varepsilon^{L}}          
\providecommand{\ET}{\mathcal{E}}                

\section{Order, volume and the Einstein equation}\label{sec:vacuum}

This section states and proves the equivalence of the vacuum equation with a condition on the ordering fraction of
small intervals, and the corresponding result with a cosmological constant. The direction from the equation to the
order uses the linear estimate of Lemma~\ref{A:lem5}, which holds for rough metrics. The converse uses averages over
the base point of an interval and distributional curvature. All metrics are of class $C^1$.

\subsection{Statements}\label{V:sec:statements}

Throughout the section $M$ is a connected smooth manifold of dimension $d\ge2$ with a time-oriented, strongly causal
metric $g$ of class $C^1$. The order is $\ll$, the measure is $\vol_g$, and $V$, $\pf$, $s_Q$, fat pairs, nested
pairs and $\dev_c(v)$ are as in Section~\ref{sec:oms}. In a nested pair $(p',q')$, $(p,q)$ we always require
$\vol_g((p,q))<\infty$; small intervals have this property.

\begin{theorem}[Vacuum]\label{V:thmV}
For a metric $g$ of class $C^1$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Ric(g)=0$ on $M$ in the sense of distributions.
\item Every $z\in M$ lies in an interval $(a,b)$ such that for every nested pair in $(a,b)$ and every $c>0$ we have
$\dev_c(v)\to0$ as $v\to0$.
\item For every $z\in M$ and every interval $(a,b)$ that contains $z$ there is a nested pair $(p',q')$, $(p,q)$ in
$(a,b)$ with $z\in(p',q')$ such that for every $c>0$ we have $\dev_c(v)\to0$ as $v\to0$.
\end{enumerate}
Suppose moreover that \textup{(i)} holds and that $g$ is of class $C^{1,\beta}$ with $0<\beta\le1$. Then the
intervals $(a,b)$ in \textup{(ii)} can be chosen such that for every nested pair in $(a,b)$ and every $c>0$ there is
a constant $C$ with
\[
|\pf(x,y)-\pf_d|\le C\,V(x,y)^{(2+2\beta)/d}
\]
for all $x\ll y$ in $(p',q')$ that are $c$-fat in $(p,q)$.
\end{theorem}

For a function $L:M\to\R$, a nested pair and $c,v>0$ let
\begin{equation}\label{V:eq:devL}
\devL_c(v)=\sup\Bigl|\frac{\pf(x,y)-\pf_d}{V(x,y)^{2/d}}-L(x)\Bigr| ,
\end{equation}
the supremum over the same pairs as in Definition~\ref{def:nested}.

\begin{theorem}[Cosmological constant]\label{V:thmE}
Let $d\ge3$ and let $g$ be of class $C^1$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a constant $\Lambda\in\R$ such that $\Ric(g)=\Lambda g$ on $M$ in the sense of distributions.
\item There is a function $L:M\to\R$ such that every $z\in M$ lies in an interval $(a,b)$ with the following
property: for every nested pair in $(a,b)$ and every $c>0$ we have $\devL_c(v)\to0$ as $v\to0$.
\item There is a function $L:M\to\R$ such that for every $z\in M$ and every interval $(a,b)$ that contains $z$ there
is a nested pair $(p',q')$, $(p,q)$ in $(a,b)$ with $z\in(p',q')$ such that for every $c>0$ we have $\devL_c(v)\to0$
as $v\to0$.
\end{enumerate}
If they hold, then the function $L$ in \textup{(ii)} and in \textup{(iii)} is constant, and
\begin{equation}\label{V:eq:Lvalue}
L=\frac{d^2\,\pf_d}{12(d+1)(d+2)\,\kd^{\,2}}\;\Lambda .
\end{equation}
\end{theorem}

With this sign convention $\Lambda>0$ for de Sitter space, whose small diamonds have a larger ordering fraction than
flat ones. The factor in \eqref{V:eq:Lvalue} depends on $d$ only, so $\Lambda$ can be computed from the order and the
volume.

The third theorem gives the second-order term of $\pf$. For a constant vector $T$ in a chart put
\begin{equation}\label{V:eq:ET}
\ET_T[g]=\Ric(g)(T,T)+\frac{2}{d+2}\,\Scal(g)\,g(T,T),\qquad c_d=\frac{d^2}{12(d+1)(3d+2)} .
\end{equation}
For a $C^1$ metric $\ET_T[g]$ is a distribution on the domain of the chart. It is a quadratic form in $T$. If
$\Ric(g)$ is continuous, it is a continuous function, and its value at $x$ is written $\ET_T[g](x)$.

\begin{theorem}[Uniform expansion]\label{V:thmC}
Let $g$ be of class $C^1$ and suppose that the distribution $\Ric(g)$ is a continuous tensor field on $M$. Every
$z\in M$ has arbitrarily small neighbourhoods $N$ that are intervals of $M$ and lie in the domain of one chart, with
the following property. Let $(p',q')$, $(p,q)$ be a nested pair in $N$ and let $c>0$. Then, with $D=y-x$ in the
coordinates of this chart,
\begin{equation}\label{V:eq:thmC}
\pf(x,y)=\pf_d\bigl(1-c_d\,\ET_D[g](x)\bigr)+o(|D|^2)
\end{equation}
as $V(x,y)\to0$, uniformly over the pairs $x\ll y$ in $(p',q')$ that are $c$-fat in $(p,q)$. For these pairs $|D|$ is
comparable with $V(x,y)^{1/d}$.
\end{theorem}

For a metric that is only $C^1$ the same expansion holds after averaging over $x$; this is Proposition~\ref{V:avg}.

\begin{remark}[What is order and volume, and what is assumed]\label{V:rem:order}
Conditions (ii) and (iii) of Theorems~\ref{V:thmV} and~\ref{V:thmE} are statements about the relation $\ll$, the
measure $\vol_g$, the integer $d$, which enters the definition of a fat pair and the exponent $2/d$, and the number
$\pf_d$, which depends on $d$ only. Intervals, nested pairs, fat pairs, $V$ and $\pf$ are defined from these data. No
coordinates, proper times, directions or curves occur in them. Theorem~\ref{V:thmV} needs the volume only up to a
constant factor: if $\vol_g$ is multiplied by a constant, then the fat pairs and $\pf$ do not change, and $\dev_c(v)$
changes only by a constant factor and a rescaling of $v$. Theorem~\ref{V:thmE} needs the volume itself, because $L$
has the dimension of an inverse length squared.

The following are standing assumptions on the spacetime and are not read from the order: $M$ is a connected smooth
manifold of dimension $d$, $g$ is a Lorentzian metric of class $C^1$ on it, $g$ is strongly causal, and $\ll$ and
$\vol_g$ are the order and the volume of $g$. Theorem~\ref{V:thmC} is a statement about a spacetime with a chart. It
is not a statement about order and volume alone, since $D$ and $\ET_D[g]$ are not.
\end{remark}

\begin{remark}[Earlier work on the expansion]\label{V:rem:RSS}
For a smooth metric the expansion \eqref{V:eq:thmC} at a point, with the constant $c_d$ and the combination
$\Ric(T,T)+\frac{2}{d+2}\Scal\,g(T,T)$, is due to Roy, Sinha and Surya \cite{RSS}. For a Poisson process of points in
a small diamond, in normal coordinates, they compute the mean number $\langle C_1\rangle$ of points and the mean
number $\langle C_2\rangle$ of related pairs, and expand $\langle C_2\rangle/\langle C_1\rangle^2$. This quotient is
$\frac12\pf$. What is added here is the uniformity over all fat pairs, the regularity $C^1$ of the metric, and the
two equivalences.
\end{remark}

\subsection{Conventions}\label{V:sec:conv}

We use the notation of Section~\ref{sec:linear}: the balls $B_s$, the norms $|H|_0$ and $|H|_{\Lip}$ of a field $H$
on $B_8$, the relation $\ll_H$ given by timelike curves of $\eta+H$ in $B_8$, its interval $I_H\subset B_{3/2}$ from
$0$ to $e_0$ and the ordering fraction $\pf[H]$ of this interval, the functional $\ell$, and the linearised
curvatures $\Ric'(H)$ and $\Scal'(H)$ of \eqref{A:ric}. Bounds for $|H|_{\Lip}$ are called $\epsilon$ here, because
the letter in $\dev_c(v)$ is taken. They are always so small that $\epsilon\le\varepsilon_0(d)$, as
Lemmas~\ref{A:lem1} and~\ref{A:lem2} require. We recall what is used. If $|H|_{\Lip}\le\epsilon$, then by
Lemma~\ref{A:lem2} and \eqref{A:lbound}
\begin{equation}\label{V:eq:lin}
\pf[H]=\pf_d+\ell(H)+O(\epsilon^2),\qquad |\ell(H)|\le C\sup_{\cl\EE}|H| ,
\end{equation}
and there are finite signed measures $\ell^{ij}$ on $\cl\EE$ with $\ell(H)=\int_{\cl\EE}H_{ij}\,\dd\ell^{ij}$ for
continuous $H$. If the components of $H$ are polynomials of degree at most $2$, then by Lemma~\ref{A:lem4}
\begin{equation}\label{V:eq:lem4}
\ell(H)=-c_d\,\pf_d\Bigl(\Ric'(H)_{00}-\frac{2}{d+2}\,\Scal'(H)\Bigr) .
\end{equation}
If $H$ is of class $C^1$ on $B_8$ and $\Ric'(H)_{ij}=\partial_kA^k_{ij}+B_{ij}$ in the sense of distributions on
$\inter B_8$, where $A$ and $B$ are continuous on $B_8$ and symmetric in $i,j$, then by Lemma~\ref{A:lem5}
\begin{equation}\label{V:eq:lem5}
|\ell(H)|\le C\bigl(|A|_0+|B|_0\bigr) .
\end{equation}

A \emph{timelike curve} is a future timelike piecewise $C^1$ curve. The product of a $C^1$ function $a$ and a
distribution $\partial_ku$ with $u$ continuous is $a\,\partial_ku=\partial_k(au)-(\partial_ka)u$. This product
depends only on the distribution $\partial_ku$, and $a(bS)=(ab)S$ for $C^1$ functions $a,b$ and a sum $S$ of such
distributions and locally bounded functions. Both facts follow by approximating $a$ and $b$ in $C^1$ by smooth
functions. The letter $C$ denotes constants that may change from line to line. They depend on $d$ and on the data
named in each statement.

The set $\{(x,y):x\ll y\}$ is open in $M\times M$. Indeed let $\gamma:[0,1]\to M$ be a timelike curve from $x$ to
$y$. Choose $u<1$ such that $\gamma([u,1])$ lies in one chart and $\gamma$ is $C^1$ there. For a small vector $w$ the
curve $\gamma(r)+\frac{r-u}{1-u}w$, $u\le r\le1$, is still timelike, by compactness, and it ends at $y+w$. The same
can be done near $x$. Therefore intervals are open, and by Tonelli's theorem $V$ is a Borel function on $M\times M$,
and $\pf$ is a Borel function on the set where $0<V<\infty$. If $x\ll y$, then $(x,y)$ is open and not empty, so
$V(x,y)>0$.

\subsection{Chart intervals}\label{V:sec:charts}

Let $z\in M$ and let $\delta_0=\delta_0(d)>0$ be small. Take a smooth chart onto a ball in which $z=0$, $g(0)=\eta$, $\partial_0$ is future directed and
$|g-\eta|\le\delta_0$. By strong causality there is an open neighbourhood $U$ of $z$ in the domain of the chart such that every timelike curve with both ends in $U$ stays in $U$. If
$\delta_0$ is small, then at every point of $U$:
\begin{itemize}
\item a future causal vector $v\neq0$ has $v^0>0$ and $|\bar v|\le1.1\,v^0$;
\item a vector with $v^0>0$ and $|\bar v|\le0.9\,v^0$ is future timelike;
\item $g(e_0,e_0)\le-\tfrac12$, and $g(e_0,v)\le-\tfrac12$ for every future causal $v$ with $v^0=1$.
\end{itemize}
Choose $\sigma>0$ with $B_{20\sigma}\subset U$ and let $N=N_\sigma$ be the interval $(-\sigma e_0,\sigma e_0)$ of
$M$. We call $N$ a \emph{chart interval} at $z$.

A timelike curve between two points of $N$, or from $-\sigma e_0$ to $\sigma e_0$, lies in $U$, and $x^0$ increases
along it. So
\[
N\subset\{x:|\bar x|\le1.1\min(x^0+\sigma,\,\sigma-x^0)\}\subset B_{2\sigma} .
\]
The interval $N$ is open and contains $z$. In particular $\vol_g(N)<\infty$. When $\sigma$ is small, $N_\sigma$ lies
in any given neighbourhood of $z$. So every point has chart intervals inside every given neighbourhood of it.
Moreover the following holds.
\begin{enumerate}[leftmargin=2.6em]
\item[(C)] Let $x,y\in B_{3\sigma}$. Then $x\ll y$ if and only if there is a timelike curve in $U$ from $x$ to $y$.
Every timelike curve from $x$ to $y$ is, after a change of parameter, of the form $t\mapsto(t,\bar\gamma(t))$. It
lies in $\{w:|w-x|\le2|y-x|\}$ and in $B_{15\sigma}$.
\end{enumerate}
Only the bounds need a line. If $w$ is on the curve, then $0\le w^0-x^0\le y^0-x^0$ and $|\bar w-\bar
x|\le1.1(w^0-x^0)$, so $|w-x|\le1.5\,|y-x|$, and $|y-x|\le6\sigma$.

From now on $z$, the chart, $U$, $\sigma$ and $N$ are fixed. Constants may depend on $\sigma$ and on the $C^1$ norm
of $g$ on $B_{20\sigma}$. The next lemma compares $g$ near a point with a nearly flat metric on $B_8$. It is used
twice, once with $b=0$.

\begin{lemma}[Rescaled charts]\label{V:resc}
For every $C_0\ge1$ there are $\rho_0>0$ and $C$ with the following property. Let $x\in N$, $0<\rho\le\rho_0$ and
$C_0^{-1}\le s\le C_0$. Let $\Theta$ be a linear map of $\R^d$ with $|\Theta|,|\Theta^{-1}|\le C_0$,
$g_x(\Theta\,\cdot,\Theta\,\cdot)=s^2\eta$ and $\Theta e_0$ future directed for $g_x$. Let $b:\R^d\times\R^d\to\R^d$
be bilinear and symmetric with $|b|\le C_0$. Put
\[
\Phi(\xi)=x+\rho\,\Theta\xi-\tfrac12\rho^2\,b(\Theta\xi,\Theta\xi),\qquad \xi\in B_8 .
\]
Then $\Phi$ is a diffeomorphism of $B_8$ onto a compact subset of $\{w:|w-x|\le C\rho\}\subset B_{3\sigma}$, and
\[
(s\rho)^{-2}\Phi^*g=\eta+H\quad\text{with }H\in C^1(B_8),\ H(0)=0,\ |H|_{\Lip}\le C\rho .
\]
For $\xi,\xi'\in B_{3/2}$ we have $\Phi(\xi)\ll\Phi(\xi')$ in $M$ if and only if $\xi\ll_H\xi'$. If $\Phi(\xi)\ll
w\ll\Phi(\xi')$, then $w=\Phi(\zeta)$ for some $\zeta\in B_8$ with $\xi\ll_H\zeta\ll_H\xi'$.
\end{lemma}

\begin{proof}
For $\xi,\xi'\in B_8$ we have $|\Phi(\xi)-\Phi(\xi')-\rho\,\Theta(\xi-\xi')|\le C\rho^2|\xi-\xi'|$. So $\Phi$ is
injective with invertible derivative if $\rho_0$ is small, and $|\Phi(\xi)-x|\le C\rho$. Further
\[
(s\rho)^{-2}(\Phi^*g)(\xi)=s^{-2}E(\xi)^{\mathsf T}\,g(\Phi(\xi))\,E(\xi),\qquad
E(\xi)=\rho^{-1}D\Phi(\xi)=\Theta-\rho\,b(\Theta\xi,\Theta\,\cdot\,) .
\]
At $\xi=0$ this is $s^{-2}\Theta^{\mathsf T}g(x)\Theta=\eta$. The maps $g\circ\Phi$ and $E$ are $C^1$ with first
derivatives bounded by $C\rho$. This gives the statement on $H$. The differential $D\Phi(\xi)$ maps future timelike
vectors of $\eta+H$ to future timelike vectors of $g$, as $D\Phi(\xi)e_0=\rho\,\Theta e_0+O(\rho^2)$ is future
directed.

If $\xi\ll_H\xi'$, then the image under $\Phi$ of a timelike curve in $B_8$ is a timelike curve in $M$, so
$\Phi(\xi)\ll\Phi(\xi')$.

Conversely let $\gamma$ be a timelike curve from $\Phi(\xi)$ to $\Phi(\xi')$, where $\xi,\xi'\in B_{3/2}$. By (C) it
lies within $C\rho$ of $x$. Consider the affine function $f(w)=\rho^{-1}\bigl(\Theta^{-1}(w-x)\bigr)^0$. For every
vector $v$ we have $\rho\,\dd f(v)=(\Theta^{-1}v)^0=-\eta(e_0,\Theta^{-1}v)=-s^{-2}g_x(\Theta e_0,v)$. This is
positive for the vectors $v\ne0$ that are future causal for $g_x$, and by homogeneity and compactness it is at least
$C^{-1}|v|$ for them. So for small $\rho_0$ it is positive for the nonzero future causal vectors of $g$ at all points
within $C\rho$ of $x$. Hence $f$ increases along $\gamma$. Also $f(\Phi(\zeta))=\zeta^0+O(\rho)$ on $B_8$.

Suppose that $\gamma$ is not contained in $\Phi(\inter B_8)$. Since $\Phi(B_8)$ is compact and $\Phi(\inter B_8)$ is
open, the first point of $\gamma$ outside $\Phi(\inter B_8)$ is $\Phi(\zeta)$ with $|\zeta|=8$. The part of $\gamma$
before this point pulls back to a timelike curve of $\eta+H$ in $B_8$ from $\xi$ to $\zeta$. So
$|\bar\zeta-\bar\xi|\le1.1(\zeta^0-\xi^0)$ if $\rho_0$ is small, and since $|\zeta-\xi|\ge6.5$ we get
$\zeta^0-\xi^0\ge6.5/1.5>4.3$ and $\zeta^0>2.8$. Then
\[
f(\Phi(\zeta))\ge2.8-C\rho>1.5+C\rho\ge f(\Phi(\xi')),
\]
which contradicts the monotonicity of $f$ along $\gamma$. So $\gamma$ lies in $\Phi(\inter B_8)$ and pulls back to a
timelike curve of $\eta+H$ in $B_8$ from $\xi$ to $\xi'$. This proves the equivalence. If $\Phi(\xi)\ll
w\ll\Phi(\xi')$, apply the argument to a timelike curve from $\Phi(\xi)$ through $w$ to $\Phi(\xi')$.
\end{proof}

\subsection{Fat pairs}\label{V:sec:fat}

The next lemma translates the notions of Definition~\ref{def:size} into coordinates. Recall that $s_Q$ is normalised
by the volume of $Q$. The lemma holds for every chart interval $N$, and by Section~\ref{V:sec:charts} these can be
taken inside any given neighbourhood of a given point.

\begin{lemma}[Fat pairs in a chart interval]\label{V:fat}
Let $(p',q')$, $Q=(p,q)$ be a nested pair in the chart interval $N$. For $x\ll y$ write $D=y-x$ and $l=|D|$. The
constants in \textup{(a)} and \textup{(d)} depend only on $d$, $N$ and $g$; those in \textup{(b)}, \textup{(c)},
\textup{(e)} and \textup{(f)} may depend also on the nested pair.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are $C_*,h_0>0$ such that for $w,x,y\in B_{2\sigma}$ with $0<h=|x-y|\le h_0$: if $w\ll y$, then
$w-C_*he_0\ll x$; if $y\ll w$, then $x\ll w+C_*he_0$.
\item There is $C$ with $s_Q(x,y)\le Cl$ for all $x\ll y$ in $Q$ with $l\le h_0$.
\item The closure of $(p',q')$ is a compact subset of $Q$. There are $c_1,l_0>0$ with $s_Q(x,y)\ge c_1\min(l,l_0)$
for all $x\ll y$ in $(p',q')$.
\item There are $C,l_1>0$ such that for all $x\ll y$ in $N$ with $l\le l_1$
\[
(1-Cl)\,\kd^{\,d}\bigl(-g_x(D,D)-Cl^3\bigr)_+^{d/2}\le V(x,y)\le(1+Cl)\,\kd^{\,d}\bigl(-g_x(D,D)+Cl^3\bigr)_+^{d/2} .
\]
For every $\delta>0$ there is $l(\delta)>0$ such that $x,y\in N$, $D=y-x$, $D^0>0$, $g_x(D,D)\le-\delta l^2$ and
$0<l\le l(\delta)$ imply $x\ll y$ and $V(x,y)=\kd^{\,d}(-g_x(D,D))^{d/2}(1+O(l))$, where the constant in $O(l)$
depends also on $\delta$.
\item Let $K\subset(p',q')$ and $\mathcal T\subset\R^d$ be compact and let $\delta>0$ be such that $T^0>0$ and
$g_x(T,T)\le-\delta$ for $x\in K$, $T\in\mathcal T$. Then there are $c,\tau_0,C>0$ such that for $x\in K$,
$T\in\mathcal T$ and $0<\tau\le\tau_0$ the point $y=x+\tau T$ lies in $(p',q')$, $x\ll y$, the pair is $c$-fat in
$Q$, and $C^{-1}\tau^d\le V(x,y)\le C\tau^d$.
\item For every $c>0$ there are $\delta,C,v_0>0$ such that every pair $x\ll y$ in $(p',q')$ that is $c$-fat in $Q$
and has $V(x,y)\le v_0$ satisfies $C^{-1}V(x,y)^{1/d}\le l\le C\,V(x,y)^{1/d}$ and $g_x(D,D)\le-\delta l^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $w\ll y$. The straight segment from $y$ to $x+4he_0$ has time component at least $3h$ and space component at
most $h$, so it is timelike. Hence there is a timelike curve $\gamma(t)=(t,\bar\gamma(t))$, $w^0\le t\le
t_1:=x^0+4h$, from $w$ to $x+4he_0$. Let
\[
\chi(t)=4h\,e^{C_2(t_1-t)},\qquad \tilde\gamma(t)=\gamma(t)-\chi(t)e_0 ,
\]
with a constant $C_2$ chosen below. As $-\chi'=C_2\chi$, we have $\tilde\gamma'=\gamma'+C_2\chi e_0$. If $h_0$ is
small, depending on $C_2$, then both curves stay in $B_{20\sigma}$. Write $\tilde g=g_{\tilde\gamma(t)}$. By the
Lipschitz bound for $g$ and $|\gamma'|\le1.5$,
\[
\tilde g(\tilde\gamma',\tilde\gamma')\le g_{\gamma(t)}(\gamma',\gamma')+C\chi+2C_2\chi\,\tilde g(e_0,\gamma')
+C_2^2\chi^2\,\tilde g(e_0,e_0) .
\]
Here $C$ does not depend on $C_2$. The first term is negative. The vector $\gamma'(t)$ is future causal at
$\gamma(t)$ and has time component $1$, so $\tilde g(e_0,\gamma')\le-\frac12+C\chi\le-\frac38$ for small $h_0$, and
$\tilde g(e_0,e_0)<0$. So the right side is less than $C\chi-\frac34C_2\chi$, which is negative for $C_2\ge2C$. The
time component of $\tilde\gamma'$ is positive. So $\tilde\gamma$ is a timelike curve. It ends at $x$ and starts at
$w-\chi(w^0)e_0$, and $\chi(w^0)\le C_*h$ with $C_*=4e^{5C_2\sigma}$ if $h_0\le\sigma/4$, because
$t_1-w^0\le4\sigma+4h$. If $\chi(w^0)<C_*h$, add the vertical segment from $w-C_*he_0$ to $w-\chi(w^0)e_0$. The
second statement is the first one for the reversed time orientation.

(b) Let $S=\{w\in Q:w\ll y,\ w\not\ll x\}$. Let $w_1,w_2\in S$ have the same space part and suppose
$w_1^0<w_2^0-C_*l$. By (a) $w_2-C_*le_0\ll x$. The vertical segment from $w_1$ to $w_2-C_*le_0$ is timelike, so
$w_1\ll x$, a contradiction. So for each space part the section of $S$ lies in an interval of length $C_*l$. Since
$S\subset B_{2\sigma}$ and the density of $\vol_g$ is bounded there, $\vol_g(S)\le Cl$. The set $\{w\in Q:x\ll w,\
y\not\ll w\}$ is treated in the same way. Divide by $\vol_g(Q)$.

(c) \emph{Compactness.} Let $w_j\in(p',q')$ and $w_j\to w$ with $w_j\neq w$. Then $w\in B_{2\sigma}$. By (a), applied
to $p'\ll w_j$, we have $p'-C_*|w-w_j|e_0\ll w$ for large $j$. Since $p\ll p'$ and $\ll$ is open, $p\ll
p'-C_*|w-w_j|e_0$ for large $j$. So $p\ll w$. In the same way $w\ll q$. So $\cl(p',q')$ is a closed bounded set
contained in $Q$. Let $\rho_1>0$ be such that all points at distance at most $\rho_1$ from $(p',q')$ lie in $Q$.

\emph{Set-up for the lower bound.} Let $x\ll y$ in $(p',q')$ and suppose first that $l\le l_0$, where $l_0$ is chosen
at the end. Gram--Schmidt orthogonalisation of $e_0,e_1,\dots,e_{d-1}$ with respect to $g_x$ gives a linear map
$\Theta$ with $g_x(\Theta\,\cdot,\Theta\,\cdot)=\eta$, $\Theta e_0$ a positive multiple of $e_0$, and
$|\Theta|,|\Theta^{-1}|\le C$. Use Lemma~\ref{V:resc} with this $\Theta$, $s=1$, $b=0$ and a small $\rho$ that will
depend only on the nested pair, $N$ and $g$. Then $\Phi(\xi)=x+\rho\,\Theta\xi$ and $|H|_{\Lip}\le\epsilon:=C\rho$.
We take $\rho$ so small that $\Phi(B_8)$ lies within $\rho_1$ of $x$, hence in $Q$. Let $y=\Phi(\hat y)$, $\hat
y=(\Delta t,\Delta x)$ and $\lambda=|\hat y|$. Then
\[
C^{-1}l/\rho\le\lambda\le Cl/\rho ,
\]
and $\lambda\le1/10$ if $l_0/\rho$ is small. By Lemma~\ref{V:resc} $0\ll_H\hat y$, so $|\Delta
x|\le(1+C\epsilon)\Delta t$ and $\Delta t\ge0.67\,\lambda$ for small $\epsilon$.

\emph{Claim.} Let $\omega_0\in\R^{d-1}$ be a unit vector with $\omega_0\cdot\Delta x\ge0$, let $\frac12\le h\le1$,
and let $t_*=T^-(0,h\omega_0)$, the supremum of the $t$ with $(t,h\omega_0)\ll_H0$ (see Lemma~\ref{A:lem1}). Then
$(t,h\omega_0)\ll_H\hat y$ and $(t,h\omega_0)\not\ll_H0$ for $t_*<t<t_*+\lambda/8$.

The second part is the definition of $t_*$. For the first part note that $t_*=-h+O(\epsilon)$ by \eqref{A:Tminus}.
Choose $z^0\in[t_*-\lambda^2,t_*]$ with $(z^0,h\omega_0)\ll_H0$, and a timelike curve $\gamma(t)=(t,\bar\gamma(t))$,
$z^0\le t\le0$, from this point to $0$. Let $D_0=-z^0$. Then $0.4\le D_0\le h+C\epsilon+\lambda^2$. Since
$|\bar\gamma'|\le1+C\epsilon$ and $\int\bar\gamma'\,\dd t=-h\omega_0$,
\begin{equation}\label{V:eq:dir}
\int_{z^0}^0|\bar\gamma'+\omega_0|^2\,\dd t=\int_{z^0}^0|\bar\gamma'|^2\,\dd t-2h+D_0\le(2+C\epsilon)D_0-2h
\le C(\epsilon+\lambda^2) .
\end{equation}
Consider the curve
\[
\tilde\gamma(t)=\bigl(t+\chi(t),\ \bar\gamma(t)+\psi(t)\Delta x\bigr),\qquad \psi(t)=\frac{t-z^0}{D_0},\qquad
\chi(0)=\Delta t ,
\]
which ends at $\hat y$. We choose $\chi$ below with $0\le\chi'\le1$ and $0\le\chi\le\lambda$. Put
$v=\tilde\gamma'=(1+\chi',\bar\gamma'+\Delta x/D_0)$ and $u=\gamma'=(1,\bar\gamma')$. Then $|v-u|\le
C(\chi'+\lambda)$, $|v|,|u|\le C$ and $|\tilde\gamma-\gamma|\le C\lambda$. Therefore
\[
|H(\tilde\gamma)(v,v)-H(\gamma)(u,u)|\le C\epsilon(\chi'+\lambda) .
\]
Subtract the inequality $-1+|\bar\gamma'|^2+H(\gamma)(u,u)<0$ from $(\eta+H)(v,v)$ and drop the term $-\chi'^2$:
\[
(\eta+H)(v,v)<-2\chi'+\frac{2\,\bar\gamma'\cdot\Delta x}{D_0}+\frac{|\Delta x|^2}{D_0^2}+C\epsilon(\chi'+\lambda) .
\]
Since $\omega_0\cdot\Delta x\ge0$, we have $\bar\gamma'\cdot\Delta x\le(\bar\gamma'+\omega_0)\cdot\Delta
x\le|\bar\gamma'+\omega_0|\lambda$. So, if $C\epsilon\le1$,
\[
(\eta+H)(v,v)<-\chi'+C_3\bigl(\epsilon\lambda+|\bar\gamma'+\omega_0|\lambda+\lambda^2\bigr)
\]
with a constant $C_3$ that depends only on $d$. Now put
\[
\chi'=C_3\bigl(\epsilon\lambda+|\bar\gamma'+\omega_0|\lambda+\lambda^2\bigr)+m ,
\]
where the constant $m$ is such that $\chi(z^0)=\lambda/4$. By \eqref{V:eq:dir} and the Cauchy--Schwarz inequality the
integral of the first part over $[z^0,0]$ is at most $C\lambda(\sqrt\epsilon+\lambda)$, and this is at most
$0.1\lambda$ if $\epsilon$ and $\lambda$ are small. So $mD_0\ge(0.67-0.25-0.1)\lambda>0$ and $0<m\le C\lambda$. Hence
$0\le\chi'\le C\lambda\le1$ for small $\lambda$, and $\chi$ increases from $\lambda/4$ to $\Delta t\le\lambda$, as
required. Therefore $(\eta+H)(v,v)<0$. The curve $\tilde\gamma$ lies in $B_8$, and it shows that
\[
\bigl(z^0+\tfrac14\lambda,\ h\omega_0\bigr)\ll_H\hat y .
\]
If $t_*<t<t_*+\lambda/8$ and $\lambda\le1/8$, then $t<z^0+\lambda^2+\lambda/8\le z^0+\lambda/4$. A vertical segment
gives $(t,h\omega_0)\ll_H\hat y$. This proves the claim.

\emph{Conclusion of \textup{(c)}.} Now fix $\rho$, and then $l_0$, so small that all the smallness conditions hold
for $l\le l_0$. The points $(t,h\omega_0)$ of the claim have norm less than $3/2$. By Lemma~\ref{V:resc} their images
$u$ under $\Phi$ satisfy $u\ll y$ and $u\not\ll x$, and they lie in $Q$. The vectors $h\omega_0$ with $\frac12\le
h\le1$ and $\omega_0\cdot\Delta x\ge0$ fill at least half of an annulus in $\R^{d-1}$. So by Fubini's theorem
\begin{equation}\label{V:eq:past}
\vol_g\{u\in Q:u\ll y,\ u\not\ll x\}\ge C^{-1}\rho^d\lambda\ge C^{-1}\rho^{d-1}l .
\end{equation}
Divide by $\vol_g(Q)$ to get $s_Q(x,y)\ge c_1l$.

If $l>l_0$, take a point $x'$ with $|x'-y|=l_0$ on a timelike curve from $x$ to $y$. Then $p'\ll x\ll x'\ll y\ll q'$,
so $x'\in(p',q')$. As $u\ll x$ implies $u\ll x'$, the set in \eqref{V:eq:past} contains the corresponding set for the
pair $x',y$. So $s_Q(x,y)\ge c_1l_0$.

(d) On $W=\{w:|w-x|\le3l\}$ we have $|g_w-g_x|\le Cl$. Let $|\cdot|^2$ be the Euclidean square and put $m_\pm=g_x\mp
C_4l\,|\cdot|^2$. If $C_4$ is large and $l\le l_1$ with $l_1$ small, then $m_\pm$ are constant Lorentzian metrics,
every vector that is timelike for $g$ at a point of $W$ is timelike for $m_+$, and every $m_-$-timelike vector is
timelike for $g$ at every point of $W$. By (C), a timelike curve of $g$ from $x$ to $y$ stays in $W$. So $(x,y)$ is
contained in the interval from $x$ to $y$ for the flat metric $m_+$. If $m_-(D,D)<0$, then the interval from $x$ to
$y$ for the flat metric $m_-$ lies in $W$, by the argument for (C), and straight segments show that it is contained
in $(x,y)$. A linear map carries a constant metric $m$ to $\eta$. So the Lebesgue volume of its interval from $x$ to
$y$ is
\[
\kd^{\,d}\,(-m(D,D))_+^{d/2}\,|\det m|^{-1/2} .
\]
Finally $m_\pm(D,D)=g_x(D,D)\mp C_4l^3$, $|\det m_\pm|=|\det g_x|(1+O(l))$, and on $W$ the density of $\vol_g$ is
$|\det g_x|^{1/2}(1+O(l))$. This proves the two inequalities. The lower one is trivial if $m_-(D,D)\ge0$.

If $g_x(D,D)\le-\delta l^2$ and $D^0>0$, then on the segment from $x$ to $y$ we have $g_w(D,D)\le-\delta l^2+Cl^3<0$
for small $l$. So $x\ll y$, and the last formula follows from the two inequalities.

(e) The points $x+\tau T$ are within $C\tau$ of the compact set $K$, so they are in the open set $(p',q')$ for small
$\tau$. The vectors in $\mathcal T$ satisfy $C^{-1}\le|T|\le C$, where the lower bound follows from
$\delta\le-g_x(T,T)\le C|T|^2$. By (d), applied with $\delta/C$ in place of $\delta$, $x\ll y$ and $C^{-1}\tau^d\le
V(x,y)\le C\tau^d$. By (b), $s_Q(x,y)\le C\tau$. Hence $V(x,y)/\vol_g(Q)\ge c\,s_Q(x,y)^d$ for some $c>0$.

(f) By fatness and (c), $V(x,y)\ge c\vol_g(Q)\,c_1^d\min(l,l_0)^d$. If $v_0<c\vol_g(Q)c_1^dl_0^d$, then $l<l_0$, and
$V(x,y)\ge c'l^d$ with $c'=c\vol_g(Q)c_1^d$. So $l\le C\,V(x,y)^{1/d}$, and $l\le l_1$ for small $v_0$. Let
$a=-g_x(D,D)/l^2$. The upper bound in (d) gives $c'l^d\le V(x,y)\le C(a+Cl)_+^{d/2}l^d$. So $a+Cl\ge c''$ with
$c''>0$ that depends on $c'$, and $a\ge c''/2=:\delta$ for small $v_0$. Since $a\le C$, the same bound gives
$V(x,y)\le Cl^d$.
\end{proof}

\subsection{The normalised metric}\label{V:sec:norm}

We now choose coordinates on a small interval in which the metric is $\eta+H$ with $H$ smaller than the size of the
interval. This is possible for a $C^1$ metric because the coordinates are quadratic polynomials that remove the first
derivatives at one point.

From here on $\omega$ is not a unit vector. Let $\omega$ be a modulus of continuity of the first derivatives
$\partial_cg_{ij}$ on $B_{15\sigma}$ such that $\omega$ is nondecreasing, $\omega(t)\to0$ as $t\to0$, $\omega(t)\ge
t$ for $0\le t\le1$, and $\omega(Ct)\le C'\omega(t)$ with $C'$ that depends on $C$. For example, take the least
concave majorant of the optimal modulus and add $t$. If $g$ is of class $C^{1,\beta}$, take $\omega(t)=Ct^\beta$.

On the open set of pairs $(m,T)$ of a Lorentzian matrix $m$ and a vector $T$ with $m(T,T)<0$ and $T^0>0$, we fix a
smooth map $(m,T)\mapsto\Theta(m,T)\in GL(d,\R)$ with
\begin{equation}\label{V:eq:Theta}
\Theta(m,T)e_0=T,\qquad m(\Theta\,\cdot,\Theta\,\cdot)=-m(T,T)\,\eta .
\end{equation}
It is obtained as follows. The vectors $T,e_1,\dots,e_{d-1}$ are linearly independent since $T^0\ne0$. Project
$e_1,\dots,e_{d-1}$ along $T$ to the $m$-orthogonal complement of $T$, on which $m$ is positive definite,
orthonormalise them by the Gram--Schmidt process and multiply by $(-m(T,T))^{1/2}$. On compact sets of pairs $(m,T)$
all derivatives of $\Theta$ and $|\Theta^{-1}|$ are bounded.

Let $K\subset N$ be compact and $\delta,C_T>0$. Let $\mathcal A=\mathcal A(K,\delta,C_T)$ be the set of pairs $(x,T)$
with $x\in K$, $|T|\le C_T$, $T^0>0$ and $g_x(T,T)\le-\delta$. In this set $T^0$ is bounded below by a positive
constant, so $\mathcal A$ is compact. For $(x,T)\in\mathcal A$ and $0<\tau\le\tau_0$, with $\tau_0$ small depending
on $K,\delta,C_T$, let $y=x+\tau T$. Let $\Gamma(x)$ be the Christoffel symbols of $g$ at $x$, regarded as a bilinear
map, and put
\begin{equation}\label{V:eq:G}
G_x(\zeta)=x+\tau\zeta-\tfrac12\tau^2\,\Gamma(x)(\zeta,\zeta) .
\end{equation}
By the implicit function theorem there is exactly one $\tilde T$ near $T$ with $\tilde T-\frac\tau2\Gamma(x)(\tilde
T,\tilde T)=T$. It depends continuously on $(x,T,\tau)$, and $\tilde T=T+O(\tau)$. By construction $G_x(\tilde T)=y$.
Put
\[
s=(-g_x(\tilde T,\tilde T))^{1/2},\qquad \Theta=\Theta(g(x),\tilde T),\qquad \Phi=G_x\circ\Theta\ \text{ on }B_8 .
\]
So $\Phi(0)=x$, $\Phi(e_0)=y$, and $s$, $s^{-1}$, $|\Theta|$, $|\Theta^{-1}|$ are bounded. Lemma~\ref{V:resc} applies
to $\Phi$ with $\rho=\tau$ and $b=\Gamma(x)$. Define $H=H_{x,T,\tau}$ on $B_8$ by
\[
(s\tau)^{-2}\,\Phi^*g=\eta+H .
\]

\begin{lemma}[Normalised metric]\label{V:norm}
The following hold uniformly for $(x,T)\in\mathcal A$, with constants that depend on $K,\delta,C_T$, $N$ and $g$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $H$ is $C^1$ on $B_8$ and $|H|_{\Lip}\le C\,\tau\,\omega(\tau)$.
\item $\pf(x,y)=\pf[H]=\pf_d+\ell(H)+O(\tau^2\omega(\tau)^2)$.
\item Let $W_x(\zeta)=\tau^{-2}(G_x^*g)(\zeta)-g(x)$, so that $H(\xi)=s^{-2}\,\Theta^{\mathsf
T}\,W_x(\Theta\xi)\,\Theta$. On bounded sets of $\zeta$, uniformly,
\begin{equation}\label{V:eq:W}
W_x(\zeta)_{ij}=\bigl[g_{ij}(x+\tau\zeta)-g_{ij}(x)-\tau\zeta^c\partial_cg_{ij}(x)\bigr]
+\tau^2\,\mathcal Q_x(\zeta)_{ij}+O(\tau^2\omega(\tau)) ,
\end{equation}
where, with all quantities on the right taken at $x$,
\[
\mathcal Q_x(\zeta)_{ij}=\zeta^a\zeta^b\Bigl(-\tfrac12\Gamma^c_{ab}\,\partial_cg_{ij}-\Gamma^k_{ia}\,\partial_bg_{kj}
-\Gamma^k_{ja}\,\partial_bg_{ik}+g_{kl}\,\Gamma^k_{ia}\Gamma^l_{jb}\Bigr) .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(c) The derivative of $G_x$ at $\zeta$ has the entries $\tau(\delta^k_i-\tau\Gamma^k_{ia}\zeta^a)$. So
\begin{equation}\label{V:eq:pull}
\tau^{-2}(G_x^*g)_{ij}(\zeta)=g_{kl}(G_x(\zeta))\,(\delta^k_i-\tau\Gamma^k_{ia}\zeta^a)(\delta^l_j-\tau\Gamma^l_{jb}\zeta^b) .
\end{equation}
Since $G_x(\zeta)$ and $x+\tau\zeta$ differ by $-\frac12\tau^2\Gamma(\zeta,\zeta)$, the mean value theorem gives
\[
g_{kl}(G_x(\zeta))=g_{kl}(x+\tau\zeta)-\tfrac12\tau^2\,\partial_cg_{kl}(x)\,\Gamma^c_{ab}\zeta^a\zeta^b+O(\tau^2\omega(\tau)) .
\]
Let $b_{kl}$ be the bracket in \eqref{V:eq:W}. Then $b=O(\tau\omega(\tau))$ and
$g_{kl}(x+\tau\zeta)=g_{kl}(x)+\tau\zeta^c\partial_cg_{kl}(x)+b_{kl}$. Insert this in \eqref{V:eq:pull}. The terms
linear in $\tau$, apart from $b$, are
\[
\tau\zeta^a\bigl(\partial_ag_{ij}-g_{kj}\Gamma^k_{ia}-g_{ik}\Gamma^k_{ja}\bigr)(x)=0 ,
\]
because the Levi-Civita connection is compatible with $g$. The products of $b$ with $\tau\Gamma\zeta$ are
$O(\tau^2\omega(\tau))$. The remaining terms of second order are $\tau^2\mathcal Q_x(\zeta)$, and the terms of higher
order are $O(\tau^3)$. The formula for $H$ follows from $(\Phi^*g)(\xi)=\Theta^{\mathsf
T}(G_x^*g)(\Theta\xi)\,\Theta$ and $\Theta^{\mathsf T}g(x)\Theta=s^2\eta$.

(a) Differentiate \eqref{V:eq:pull} in $\zeta^c$. On bounded sets
\[
\partial_cW_x(\zeta)_{ij}=\tau\bigl[\partial_cg_{ij}(G_x(\zeta))-(g_{kj}\Gamma^k_{ic}+g_{ik}\Gamma^k_{jc})(x)\bigr]+O(\tau^2)
=O(\tau\omega(\tau)) ,
\]
because $\partial_cg_{ij}(G_x(\zeta))=\partial_cg_{ij}(x)+O(\omega(\tau))$ and $\tau\le\omega(\tau)$. Also
$W_x(0)=0$. So $W_x$ is $O(\tau\omega(\tau))$ in $C^1$ on bounded sets, and the same follows for $H$.

(b) By Lemma~\ref{V:resc} the points $w$ with $x\ll w\ll y$ are exactly the points $\Phi(\zeta)$ with
$0\ll_H\zeta\ll_He_0$. So $(x,y)=\Phi(I_H)$. Since $I_H\subset B_{3/2}$, the same lemma shows that $\Phi$ preserves
the relation between points of $I_H$. The volume of $\eta+H$ is the constant multiple $(s\tau)^{-d}$ of the pull-back
of $\vol_g$. So $\pf(x,y)=\pf[H]$. Now use (a) and \eqref{V:eq:lin} with $\epsilon=C\tau\omega(\tau)$.
\end{proof}

\subsection{The averaged expansion}\label{V:sec:avg}

For a $C^1$ metric the second derivatives of $g$ are only distributions, and $\pf(x,x+\tau T)$ has in general no
expansion of second order at a single $x$. After integration over $x$ it has one.

\begin{proposition}[Averaged expansion]\label{V:avg}
Let $g$ be of class $C^1$. Let $\mathcal O$ be an open set whose closure is a compact subset of $N$. Let $T$ be a
constant vector and $\delta>0$ with $T^0>0$ and $g_x(T,T)\le-\delta$ for $x\in\cl\mathcal O$. Then for every
$\varphi\in C_c^\infty(\mathcal O)$
\[
\lim_{\tau\to0}\ \tau^{-2}\int\varphi(x)\bigl(\pf(x,x+\tau T)-\pf_d\bigr)\,\dd x=-c_d\,\pf_d\,\ip{\ET_T[g]}{\varphi} .
\]
\end{proposition}

\begin{proof}
\emph{Step 1: smoother frames.} Apply Section~\ref{V:sec:norm} with $K=\cl\mathcal O$. The matrix $\Theta(g(x),\tilde
T)$ is only known to be continuous in $x$. We replace it. Let $\Theta_0(x)=\Theta(g(x),T)$ and
$s_0(x)=(-g_x(T,T))^{1/2}$. These are $C^1$ near $\cl\mathcal O$, and the first derivatives of $\Theta_0$ have the
modulus of continuity $C\omega$. Let $\Theta_\tau=\Theta_0*\rho_\tau$, where $\rho_\tau$ is a standard mollifier with
support in $B_\tau$. Then
\[
|\Theta_\tau(x)-\Theta(g(x),\tilde T)|\le C\tau,\qquad |s-s_0(x)|\le C\tau .
\]
On bounded sets $|W_x|_{\Lip}\le C\tau\omega(\tau)$, by the proof of Lemma~\ref{V:norm}(a). So
\[
\sup_{\xi\in\cl\EE}\bigl|H(\xi)-s_0^{-2}\,\Theta_\tau^{\mathsf T}\,W_x(\Theta_\tau\xi)\,\Theta_\tau\bigr|\le
C\tau^2\omega(\tau) .
\]
By Lemma~\ref{V:norm}(b) and the bound on $\ell$ in \eqref{V:eq:lin}, uniformly for $x\in\supp\varphi$,
\begin{equation}\label{V:eq:step1}
\pf(x,x+\tau T)-\pf_d=\ell\bigl(s_0(x)^{-2}\,\Theta_\tau(x)^{\mathsf
T}\,W_x(\Theta_\tau(x)\,\cdot\,)\,\Theta_\tau(x)\bigr)+o(\tau^2) .
\end{equation}

\emph{Step 2: the limit exists.} Insert \eqref{V:eq:W}. The error term contributes $o(\tau^2)$. The term with
$\mathcal Q_x$, divided by $\tau^2$, converges uniformly in $x$ to $\ell(s_0^{-2}\Theta_0^{\mathsf T}\mathcal
Q_x(\Theta_0\,\cdot\,)\Theta_0)$. By Fubini's theorem the bracket in \eqref{V:eq:W} contributes to the integral
against $\varphi$ the sum over $i,j,k,l$ of $\int_{\cl\EE}Y_\tau(\xi)\,\dd\ell^{ij}(\xi)$, where
\[
Y_\tau(\xi)=\int a_\tau(x)\bigl[f(x+\tau v(x))-f(x)-\tau v^b(x)\,\partial_bf(x)\bigr]\dd x ,
\]
\[
f=g_{kl},\qquad v=v_\tau=\Theta_\tau(x)\xi,\qquad a_\tau=\varphi\,s_0^{-2}\,(\Theta_\tau)^k_i\,(\Theta_\tau)^l_j .
\]
Let $v_0$ and $a_0$ be the same expressions with $\Theta_0$ in place of $\Theta_\tau$. We claim that, uniformly for
$\xi\in\cl\EE$,
\begin{equation}\label{V:eq:Y}
\tau^{-2}\,Y_\tau(\xi)\longrightarrow-\tfrac12\int\partial_a\bigl(a_0\,v_0^a\,v_0^b\bigr)\,\partial_bf\,\dd x .
\end{equation}
First let $f$ be smooth. By Taylor's formula
\[
Y_\tau=\int_0^\tau(\tau-r)\,S(r)\,\dd r,\qquad S(r)=\int a_\tau\,v^a\,v^b\,(\partial_a\partial_bf)(x+rv(x))\,\dd x .
\]
Let $\mathsf N(x)$ be the inverse of the matrix $\delta^a_c+r\,\partial_cv^a(x)$; it exists for $r\le\tau$ and small
$\tau$. By the chain rule
\[
(\partial_a\partial_bf)(x+rv(x))=\mathsf N^c_a(x)\,\partial_c\bigl[(\partial_bf)(x+rv(x))\bigr] .
\]
The functions $v$ and $\mathsf N$ are smooth in $x$, and $a_\tau$ is $C^1$ with compact support. An integration by
parts gives
\begin{equation}\label{V:eq:S}
S(r)=-\int\partial_c\bigl(a_\tau\,v^a\,v^b\,\mathsf N^c_a\bigr)\,(\partial_bf)(x+rv(x))\,\dd x .
\end{equation}
The formula $Y_\tau=\int_0^\tau(\tau-r)S(r)\,\dd r$ with $S$ from \eqref{V:eq:S} contains only $f$ and its first
derivatives. For fixed $\tau$ both sides are continuous in $f$ with respect to $C^1$ convergence on compact sets. So
the formula holds for $f$ of class $C^1$, by approximation.

Now let $\tau\to0$. We have $\Theta_\tau\to\Theta_0$ in $C^1$ near $\supp\varphi$, so $a_\tau\to a_0$ and $v\to v_0$
in $C^1$. Since $\int\partial_b\rho_\tau=0$,
\[
|\partial_b\partial_c\Theta_\tau(x)|=\Bigl|\int\bigl[\partial_c\Theta_0(x-y)-\partial_c\Theta_0(x)\bigr]\,\partial_b\rho_\tau(y)\,\dd y\Bigr|
\le C\,\omega(\tau)/\tau .
\]
So for $r\le\tau$ we have $\mathsf N=\id+O(\tau)$ and $\partial\mathsf N=O(r\,|\partial^2v|)=O(\omega(\tau))$. Hence,
uniformly for $0\le r\le\tau$, $x$ and $\xi\in\cl\EE$,
\[
\partial_c(a_\tau v^av^b\mathsf N^c_a)\to\partial_a(a_0v_0^av_0^b),\qquad(\partial_bf)(x+rv(x))\to\partial_bf(x) .
\]
So $S(r)$ converges, uniformly for $r\le\tau$, to $-\int\partial_a(a_0v_0^av_0^b)\partial_bf\,\dd x$. As
$\int_0^\tau(\tau-r)\,\dd r=\tau^2/2$, this proves \eqref{V:eq:Y}.

For a Lorentzian matrix $m$ with $m(T,T)<0$ (recall $T^0>0$) put, with $\Theta=\Theta(m,T)$,
\[
\begin{aligned}
\mathcal C^{klab}(m)&=(-m(T,T))^{-1}\int_{\cl\EE}\Theta^k_i\,\Theta^l_j\,(\Theta\xi)^a(\Theta\xi)^b\,\dd\ell^{ij}(\xi),\\
q(m,\partial g)&=(-m(T,T))^{-1}\,\ell\bigl(\Theta^{\mathsf T}\mathcal Q(\Theta\,\cdot\,)\Theta\bigr) .
\end{aligned}
\]
Here $\mathcal Q$ is the expression in Lemma~\ref{V:norm}(c) for the metric value $m$ and the first derivatives
$\partial g$. Both $\mathcal C$ and $q$ are smooth functions of their arguments. The measures $\ell^{ij}$ are finite
and \eqref{V:eq:Y} is uniform in $\xi$. So the limit in the proposition exists and equals
\begin{align}
\mathcal L_\varphi(g)&:=-\tfrac12\int\partial_a\bigl(\varphi\,\mathcal C^{klab}(g)\bigr)\,\partial_bg_{kl}\,\dd x
+\int\varphi\,q(g,\partial g)\,\dd x\notag\\
&\phantom{:}=\ip{\tfrac12\,\mathcal C^{klab}(g)\,\partial_a\partial_bg_{kl}+q(g,\partial g)}{\varphi}
.\label{V:eq:limit}
\end{align}

\emph{Step 3: identification of the limit.} We show that $\mathcal L_\varphi(g)=-c_d\pf_d\ip{\ET_T[g]}{\varphi}$.
Both sides are defined for every $C^1$ metric with $g_x(T,T)<0$ near $\supp\varphi$, and both are continuous in $g$
with respect to $C^1$ convergence. For the left side this is seen from its definition. For the right side,
$\ip{\Ric(g)_{ij}}{\varphi}$ is by \eqref{eq:ric} an integral of continuous functions of $g$, $\partial g$, $\varphi$
and $\partial\varphi$, and the same is true for
$\ip{\Scal(g)g_{ij}}{\varphi}=\ip{\Ric(g)_{kl}}{g^{kl}g_{ij}\varphi}$. Mollification gives smooth metrics that
converge to $g$ in $C^1$ near $\supp\varphi$. So it is enough to treat smooth metrics, and for them it is enough to
prove at each point $x$
\begin{equation}\label{V:eq:jet}
\tfrac12\,\mathcal C^{klab}(g)\,\partial_a\partial_bg_{kl}+q(g,\partial g)=-c_d\,\pf_d\,\ET_T[g] .
\end{equation}
Fix $x$ and put $\Theta_0=\Theta(g(x),T)$, $s_0^2=-g_x(T,T)$ and
\[
\mathcal K(\zeta)=\tfrac12\,\zeta^a\zeta^b\,\partial_a\partial_bg(x)+\mathcal Q_x(\zeta),\qquad
H^\circ(\xi)=s_0^{-2}\,\Theta_0^{\mathsf T}\,\mathcal K(\Theta_0\xi)\,\Theta_0 .
\]
By the definitions of $\mathcal C$ and $q$ the left side of \eqref{V:eq:jet} is $\ell(H^\circ)$. Let $G^{(1)}$ be the
map \eqref{V:eq:G} for $\tau=1$, near $\zeta=0$, and let $\hat g=(G^{(1)})^*g$. The map \eqref{V:eq:G} is
$\zeta\mapsto G^{(1)}(\tau\zeta)$, so $\hat g(\tau\zeta)=g(x)+W_x(\zeta)$. For a smooth metric the bracket in
\eqref{V:eq:W} is $\frac12\tau^2\zeta^a\zeta^b\partial_a\partial_bg(x)+O(\tau^3)$ and the error term there is
$O(\tau^3)$. So
\[
\hat g(\tau\zeta)=g(x)+\tau^2\mathcal K(\zeta)+O(\tau^3) .
\]
Hence the first derivatives of $\hat g$ vanish at $0$, and $\mathcal K$ is the quadratic part of its Taylor
polynomial. By \eqref{eq:ric}, $\Ric(\hat g)(0)$ is then given by the formula \eqref{A:ric} applied to $\mathcal K$
with $g(x)$ in place of $\eta$. As $DG^{(1)}(0)=\id$, it is equal to $\Ric(g)(x)$. Formula \eqref{A:ric} is covariant
under linear changes of coordinates, and it does not change if the constant metric and $\mathcal K$ are multiplied by
the same constant. Since $\Theta_0^{\mathsf T}g(x)\Theta_0=s_0^2\eta$, this gives
\[
\Ric'(H^\circ)=\Theta_0^{\mathsf T}\,\Ric(g)(x)\,\Theta_0=:S .
\]
Here $S_{00}=\Ric(g)(T,T)$, and $\eta^{ij}S_{ij}=s_0^2\,\Scal(g)=-\Scal(g)\,g(T,T)$ because
$g(x)^{-1}=s_0^{-2}\Theta_0\eta^{-1}\Theta_0^{\mathsf T}$. By \eqref{V:eq:lem4}
\[
\ell(H^\circ)=-c_d\,\pf_d\Bigl(S_{00}-\frac2{d+2}\,\tr
S\Bigr)=-c_d\,\pf_d\Bigl(\Ric(g)(T,T)+\frac2{d+2}\,\Scal(g)\,g(T,T)\Bigr) .
\]
This is \eqref{V:eq:jet}.
\end{proof}

\subsection{The uniform expansion}\label{V:sec:unif}

If $\Ric(g)$ is zero or continuous, the expansion holds at every point and uniformly, although $g$ may have no second
derivatives. This is where Lemma~\ref{A:lem5} is used.

\begin{proposition}[Uniform expansion for bounded directions]\label{V:unif}
Let $K\subset N$ be compact, $\delta,C_T>0$, and let $\mathcal A=\mathcal A(K,\delta,C_T)$ be as in
Section~\ref{V:sec:norm}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\Ric(g)=0$ on $N$, then $\pf(x,x+\tau T)-\pf_d=O(\tau^2\omega(\tau)^2)$ as $\tau\to0$, uniformly for
$(x,T)\in\mathcal A$.
\item If $\Ric(g)$ is continuous on $N$, then $\pf(x,x+\tau T)-\pf_d=-c_d\,\pf_d\,\ET_T[g](x)\,\tau^2+o(\tau^2)$ as
$\tau\to0$, uniformly for $(x,T)\in\mathcal A$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\Phi$ and $H$ be as in Section~\ref{V:sec:norm} and put $\epsilon=C\tau\omega(\tau)\ge|H|_{\Lip}$. For small
$\tau$ we have $\Phi(B_8)\subset N$.

\emph{The quadratic terms of the curvature.} Write $h=\eta+H$. We claim that on the interior of $B_8$
\begin{equation}\label{V:eq:nonlin}
\Ric(\eta+H)_{ij}=\Ric'(H)_{ij}+\partial_kA^k_{ij}+B_{ij}
\end{equation}
with $A,B$ continuous, symmetric in $i,j$, and $|A|_0+|B|_0\le C\epsilon^2$. By definition
$\Gamma^k_{ij}(h)=\frac12h^{kl}(\partial_iH_{lj}+\partial_jH_{li}-\partial_lH_{ij})$. If $h^{kl}$ is replaced by
$\eta^{kl}$, the error is a continuous function $a^k_{ij}=O(|H|_0\,|\partial H|_0)=O(\epsilon^2)$, symmetric in
$i,j$. Similarly $\partial_j\log\sqrt{|\det h|}=\frac12h^{kl}\partial_jH_{kl}=\frac12\partial_j\tr H+n_j$ with $n_j$
continuous and $O(\epsilon^2)$. Since $n_j$ is the gradient of the $C^1$ function $\log\sqrt{|\det h|}-\frac12\tr H$,
we have $\partial_in_j=\partial_jn_i$, and
\[
\partial_in_j=\partial_k\,\tfrac12\bigl(\delta^k_i\,n_j+\delta^k_j\,n_i\bigr) .
\]
The products $\Gamma\Gamma$ in \eqref{eq:ric} are continuous and $O(\epsilon^2)$; their sum $B_{ij}$ is symmetric in
$i,j$, because $\Gamma^l_{kl}\Gamma^k_{ij}$ and $\Gamma^k_{il}\Gamma^l_{jk}$ are. The linear terms that remain are
$\Ric'(H)_{ij}$ by \eqref{A:ric}. So \eqref{V:eq:nonlin} holds with
$A^k_{ij}=a^k_{ij}-\frac12(\delta^k_in_j+\delta^k_jn_i)$.

The Ricci curvature transforms as a tensor under the smooth map $\Phi$ and does not change if the metric is
multiplied by a constant. So $\Ric(\eta+H)=\Phi^*\Ric(g)$.

(a) Here $\Ric(\eta+H)=0$, so $\Ric'(H)_{ij}=-\partial_kA^k_{ij}-B_{ij}$ and $|\ell(H)|\le C\epsilon^2$ by
\eqref{V:eq:lem5}. Use Lemma~\ref{V:norm}(b).

(b) Let $S=\Theta^{\mathsf T}\,\Ric(g)(x)\,\Theta$, a constant symmetric matrix, bounded uniformly on $\mathcal A$.
As $D\Phi=\tau(\Theta+O(\tau))$ and $\Ric(g)$ is uniformly continuous near $K$, we have
$\Phi^*\Ric(g)=\tau^2S+o(\tau^2)$ uniformly on $B_8$ and $\mathcal A$.

There is a field $H_0$ with homogeneous quadratic components, $\Ric'(H_0)=S$ and $|H_0|\le C|S|$ on $B_8$. This is
Lemma~\ref{A:quad}(c). Its hypothesis for $d=2$, that $S$ is a multiple of $\eta$, holds: for $d=2$ we have
$\Ric(g)=\frac12\Scal(g)\,g$, which is classical for smooth metrics and follows for $C^1$ metrics by mollification,
so $S=\frac12s^2\Scal(g)(x)\,\eta$.

By \eqref{V:eq:nonlin}
\[
\Ric'(H-\tau^2H_0)_{ij}=-\partial_kA^k_{ij}-B_{ij}+o(\tau^2) ,
\]
where the last term is a continuous symmetric matrix field that is uniformly $o(\tau^2)$. By \eqref{V:eq:lem5}
$\ell(H)=\tau^2\ell(H_0)+O(\epsilon^2)+o(\tau^2)$, and $\epsilon^2=C^2\tau^2\omega(\tau)^2=o(\tau^2)$. By
\eqref{V:eq:lem4}
\[
\ell(H_0)=-c_d\,\pf_d\Bigl(S_{00}-\frac2{d+2}\tr S\Bigr)=-c_d\,\pf_d\,\ET_{\tilde T}[g](x) ,
\]
because $S_{00}=\Ric(g)(\tilde T,\tilde T)$ and $\tr S=s^2\Scal(g)(x)=-\Scal(g)(x)\,g_x(\tilde T,\tilde T)$. Since
$\tilde T=T+O(\tau)$, we may replace $\tilde T$ by $T$ with an error $O(\tau)$. Now use Lemma~\ref{V:norm}(b).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{V:thmC}]
Let $N$ be a chart interval at $z$. Chart intervals at $z$ lie in any given neighbourhood of $z$. Let $(p',q')$,
$Q=(p,q)$ be a nested pair in $N$ and $c>0$. By Lemma~\ref{V:fat}(c) the set $K=\cl(p',q')$ is a compact subset of
$N$. Let $\delta,C,v_0$ be as in Lemma~\ref{V:fat}(f). A pair $x\ll y$ in $(p',q')$ that is $c$-fat in $Q$ and has
$V(x,y)\le v_0$ satisfies, with $\tau=|D|$ and $T=D/|D|$,
\[
(x,T)\in\mathcal A(K,\delta,1),\qquad C^{-1}V(x,y)^{1/d}\le\tau\le C\,V(x,y)^{1/d} .
\]
So $\tau\to0$ uniformly as $V(x,y)\to0$, and \eqref{V:eq:thmC} is Proposition~\ref{V:unif}(b), as
$\tau^2\,\ET_T[g]=\ET_D[g]$.
\end{proof}

\subsection{Proof of Theorem~\ref{V:thmV}}\label{V:sec:proofV}

\emph{\textup{(i)} implies \textup{(ii)}, and the rate.} Let $(a,b)=N$ be a chart interval at $z$. Let a nested pair
in $N$ and $c>0$ be given. As in the proof of Theorem~\ref{V:thmC}, the pairs of Definition~\ref{def:nested} with
$V(x,y)\le v\le v_0$ are of the form $(x,x+\tau T)$ with $(x,T)\in\mathcal A(K,\delta,1)$ and $\tau\le
CV(x,y)^{1/d}$. After a decrease of $v_0$, Proposition~\ref{V:unif}(a) gives
\[
|\pf(x,y)-\pf_d|\le C\tau^2\,\omega(\tau)^2\le C\,V(x,y)^{2/d}\,\omega(V(x,y)^{1/d})^2 .
\]
So $\dev_c(v)\le C\,\omega(v^{1/d})^2\to0$. If $g$ is of class $C^{1,\beta}$, then $\omega(t)=Ct^\beta$ and the bound
is $C\,V(x,y)^{(2+2\beta)/d}$. This is for $V(x,y)\le v_0$. For $V(x,y)>v_0$ the bound holds with a larger constant,
because $|\pf-\pf_d|\le1$.

\emph{\textup{(ii)} implies \textup{(iii)}.} Let $(a,b)$ be an interval that contains $z$, and let $(a_0,b_0)$ be the
interval of (ii) for $z$. Take a chart interval $N_\sigma$ at $z$. Since $\ll$ is open and $a,a_0\ll z\ll b,b_0$,
there is $r\in(0,\sigma)$ with $a,a_0\ll-re_0$ and $re_0\ll b,b_0$. Put
\[
p=-re_0,\qquad p'=-\tfrac12re_0,\qquad q'=\tfrac12re_0,\qquad q=re_0 .
\]
Vertical segments show $p\ll p'\ll z\ll q'\ll q$. Also $(p,q)\subset N_\sigma$ has finite volume. So this is a nested
pair in $(a,b)$ and also in $(a_0,b_0)$, and $z\in(p',q')$. By (ii), $\dev_c(v)\to0$ for it, for every $c>0$.

\emph{\textup{(iii)} implies \textup{(i)}.} Let $z\in M$ and let $N$ be a chart interval at $z$. Apply (iii) to
$(a,b)=N$. This gives a nested pair $(p',q')$, $(p,q)$ in $N$ with $z\in(p',q')$. Since $g_z(e_0,e_0)<0$, there are a
compact neighbourhood $\mathcal T$ of $e_0$ in $\R^d$, an open ball $\mathcal O$ around $z$ with $\cl\mathcal
O\subset(p',q')$, and $\delta>0$ such that $T^0>0$ and $g_x(T,T)\le-\delta$ for $x\in\cl\mathcal O$ and $T\in\mathcal
T$. By Lemma~\ref{V:fat}(e) there is one $c>0$ such that for small $\tau$ all pairs $(x,x+\tau T)$ with
$x\in\cl\mathcal O$, $T\in\mathcal T$ lie in $(p',q')$, are $c$-fat in $(p,q)$ and have $0<V(x,x+\tau T)\le C\tau^d$.
So
\[
\tau^{-2}\,|\pf(x,x+\tau T)-\pf_d|\le C\,\dev_c(C\tau^d)\to0\qquad\text{uniformly for }x\in\cl\mathcal O .
\]
By Proposition~\ref{V:avg}, $\ip{\ET_T[g]}{\varphi}=0$ for all $\varphi\in C_c^\infty(\mathcal O)$ and all $T$ in the
interior of $\mathcal T$. For fixed $\varphi$ this is a quadratic form in $T$ that vanishes on a nonempty open set.
So its coefficients vanish:
\begin{equation}\label{V:eq:trace}
\Ric(g)_{ij}+\frac2{d+2}\,\Scal(g)\,g_{ij}=0\qquad\text{in the sense of distributions on }\mathcal O .
\end{equation}
Multiply by the $C^1$ functions $g^{ij}$ and sum. By the rule $a(bS)=(ab)S$ of Section~\ref{V:sec:conv},
\[
\Bigl(1+\frac{2d}{d+2}\Bigr)\Scal(g)=0 .
\]
So $\Scal(g)=0$, and then $\Ric(g)=0$ on $\mathcal O$ by \eqref{V:eq:trace}. Since $z$ was arbitrary, and a
distribution that vanishes near every point vanishes, (i) follows.
\qed

\subsection{The Einstein case}\label{V:sec:einstein}

Here the limit of the quotient in \eqref{V:eq:devL} is allowed to depend on the point. The Bianchi identity shows
that it does not. For a $C^1$ metric this needs an argument, because the product of a Christoffel symbol and
$\Ric(g)$ is not defined in general. We mollify the metric and control the commutator. Commutator estimates of this
kind for $C^1$ metrics are used in the proof of singularity theorems in \cite{Graf}. In the next lemma $\rho_s$ is a
standard mollifier with support in $B_s$.

\begin{lemma}[Friedrichs]\label{V:fried}
Let $K'\subset\R^d$ be compact, and let $f$ be continuous and $a$ of class $C^1$ in a neighbourhood of $K'$. Then
$(a\,\partial_kf)*\rho_s-a\,\partial_k(f*\rho_s)\to0$ uniformly on $K'$ as $s\to0$.
\end{lemma}

\begin{proof}
Recall that $a\,\partial_kf=\partial_k(af)-(\partial_ka)f$. So the difference at $x\in K'$ is
\[
\int\bigl(a(y)-a(x)\bigr)f(y)\,(\partial_k\rho_s)(x-y)\,\dd y-\bigl((\partial_ka)f\bigr)*\rho_s(x) .
\]
Since $|a(y)-a(x)|\le Cs$ on the support of the integrand and $\int|\partial_k\rho_s|\le C/s$, it is bounded by
$C\,|f|_0$ for all small $s$, where $C$ depends on $a$ and $|f|_0$ is the supremum of $|f|$ on a compact
neighbourhood of $K'$. If $f$ is smooth, both $(a\,\partial_kf)*\rho_s$ and $a\,\partial_k(f*\rho_s)$ converge
uniformly to $a\,\partial_kf$, so the difference tends to $0$. Smooth functions are dense in the continuous
functions, and the difference is linear in $f$. The lemma follows.
\end{proof}

\begin{lemma}[Constancy]\label{V:const}
Let $d\ge3$, let $M$ be connected and let $g$ be of class $C^1$. Suppose that $\Ric(g)=\lambda g$ in the sense of
distributions, where $\lambda:M\to\R$ is measurable and locally bounded. Then $\lambda$ is constant almost
everywhere.
\end{lemma}

\begin{proof}
Work on a ball in a chart, with closure in the chart. Let $g_s=g*\rho_s$. For small $s$ it is a smooth Lorentzian
metric, $|g_s-g|\le Cs$, and $g_s\to g$ in $C^1$. All limits below are for $s\to0$, and $o(1)$ is a function that
tends to $0$ uniformly on the ball.

\emph{Comparison of curvatures.} By \eqref{eq:ric}, $\Ric(g)_{ij}$ is a sum of terms
$a(g)\,\partial_a\partial_bg_{kl}$ and a term $b(g,\partial g)$, where $a$ and $b$ are smooth functions. The function
$a(g)$ is $C^1$ and $\partial_bg_{kl}$ is continuous. By Lemma~\ref{V:fried}
\[
\bigl(a(g)\,\partial_a\partial_bg_{kl}\bigr)*\rho_s=a(g)\,\partial_a\partial_b(g_s)_{kl}+o(1) .
\]
Further $|a(g)-a(g_s)|\le Cs$, and $|\partial_a\partial_b(g_s)_{kl}|=o(1/s)$, since $\partial_bg_{kl}$ is uniformly
continuous and $\int\partial_a\rho_s=0$. So $a(g)$ may be replaced by $a(g_s)$. Also $b(g,\partial
g)*\rho_s-b(g_s,\partial g_s)=o(1)$. Hence
\[
\Ric(g_s)=\Ric(g)*\rho_s+o(1) .
\]
Let $\lambda_s=\lambda*\rho_s$. At a point $x$ we have $(\lambda
g)*\rho_s-\lambda_sg_s=\int\lambda(y)\,\bigl(g(y)-g_s(x)\bigr)\rho_s(x-y)\,\dd y=O(s)$. Therefore
\[
\Ric(g_s)=\lambda_s\,g_s+o(1),\qquad\Scal(g_s)=d\,\lambda_s+o(1),\qquad
S_s:=\Ric(g_s)-\tfrac1d\,\Scal(g_s)\,g_s=o(1) .
\]

\emph{Bianchi identity.} For the smooth metric $g_s$, with its own connection $\nabla$, the contracted Bianchi
identity $\nabla^i\Ric(g_s)_{ij}=\frac12\partial_j\Scal(g_s)$ gives
\[
\nabla^i(S_s)_{ij}=\Bigl(\frac12-\frac1d\Bigr)\partial_j\Scal(g_s) .
\]
The left side is $\partial_k\bigl(g_s^{ik}(S_s)_{ij}\bigr)$ plus products of $S_s$ with $g_s^{-1}$,
$\partial(g_s^{-1})$ and the Christoffel symbols of $g_s$. These factors are bounded uniformly in $s$ and $S_s=o(1)$.
So the left side tends to $0$ in the sense of distributions. On the right, $\Scal(g_s)=d\lambda_s+o(1)\to d\lambda$
in the sense of distributions. We obtain $\frac{d-2}2\,\partial_j\lambda=0$. As $d\ge3$, $\lambda$ is constant almost
everywhere on the ball. Since $M$ is connected, $\lambda$ is constant almost everywhere on $M$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{V:thmE}]
Write $L_\Lambda$ for the number on the right side of \eqref{V:eq:Lvalue}.

\emph{\textup{(i)} implies \textup{(ii)}, with the constant function $L=L_\Lambda$.} Let $(a,b)=N$ be a chart
interval at $z$. The tensor $\Ric(g)=\Lambda g$ is continuous and $\Scal(g)=d\Lambda$. So
\[
\ET_D[g]=\Lambda\Bigl(1+\frac{2d}{d+2}\Bigr)g(D,D)=\Lambda\,\frac{3d+2}{d+2}\,g(D,D) .
\]
Let a nested pair in $N$ and $c>0$ be given. For the $c$-fat pairs, as $V(x,y)\to0$, Theorem~\ref{V:thmC} gives
uniformly
\[
\pf(x,y)-\pf_d=c_d\,\pf_d\,\Lambda\,\frac{3d+2}{d+2}\,\bigl(-g_x(D,D)\bigr)+o(|D|^2) .
\]
By Lemma~\ref{V:fat}(f) and (d), $-g_x(D,D)\ge\delta|D|^2$ and
$V(x,y)^{2/d}=\kd^{\,2}\bigl(-g_x(D,D)\bigr)(1+O(|D|))$. So the quotient $(\pf(x,y)-\pf_d)/V(x,y)^{2/d}$ tends
uniformly to
\[
c_d\,\frac{3d+2}{d+2}\,\frac{\pf_d\,\Lambda}{\kd^{\,2}}=\frac{d^2\,\pf_d\,\Lambda}{12(d+1)(d+2)\,\kd^{\,2}}=L_\Lambda .
\]

\emph{\textup{(ii)} implies \textup{(iii)}, with the same function $L$.} The proof in Section~\ref{V:sec:proofV}
applies with $\devL_c$ in place of $\dev_c$.

\emph{\textup{(iii)} implies \textup{(i)}.} Let $z\in M$, and choose $N$, the nested pair, $\mathcal T$, $\mathcal
O$, $\delta$ and $c$ as in the proof that (iii) implies (i) in Section~\ref{V:sec:proofV}. For $T\in\mathcal T$ and
small $\tau$ let
\[
q_{T,\tau}(x)=\frac{\pf(x,x+\tau T)-\pf_d}{V(x,x+\tau T)^{2/d}},\qquad x\in\mathcal O .
\]
By (iii) $q_{T,\tau}\to L$ uniformly on $\mathcal O$ as $\tau\to0$. Each $q_{T,\tau}$ is a Borel function, and it is
bounded because $V(x,x+\tau T)\ge C^{-1}\tau^d$. So $L$ is bounded and Borel on $\mathcal O$. By
Lemma~\ref{V:fat}(d), $\tau^{-2}V(x,x+\tau T)^{2/d}\to-\kd^{\,2}g_x(T,T)$ uniformly on $\mathcal O$. Hence
\[
\tau^{-2}\bigl(\pf(x,x+\tau T)-\pf_d\bigr)\to-\kd^{\,2}\,L(x)\,g_x(T,T)\qquad\text{uniformly for }x\in\mathcal O .
\]
Compare with Proposition~\ref{V:avg}. For every $T$ in the interior of $\mathcal T$, in the sense of distributions on
$\mathcal O$,
\[
\ET_T[g]=L'\,g(T,T),\qquad L'=\frac{\kd^{\,2}}{c_d\,\pf_d}\,L .
\]
Both sides are quadratic forms in $T$, so $\Ric(g)_{ij}+\frac2{d+2}\Scal(g)\,g_{ij}=L'g_{ij}$ on $\mathcal O$.
Multiply by $g^{ij}$ and sum: $\frac{3d+2}{d+2}\Scal(g)=d\,L'$. So
\[
\Ric(g)=\lambda g,\qquad\lambda=\Bigl(1-\frac{2d}{3d+2}\Bigr)L'=\frac{d+2}{3d+2}\,\frac{\kd^{\,2}}{c_d\,\pf_d}\,L .
\]
The function $\lambda$ is a fixed multiple of $L$, so it is defined on all of $M$. It is Borel and locally bounded,
and $\Ric(g)=\lambda g$ holds near every point, hence on $M$. By Lemma~\ref{V:const} there is a constant $\Lambda$
with $\lambda=\Lambda$ almost everywhere. So $\Ric(g)=\Lambda g$ in the sense of distributions.

\emph{The value of $L$.} Let $L$ be a function as in (ii) or (iii). Since (ii) implies (iii) with the same function,
it is as in (iii). By what was proved, $\Ric(g)=\Lambda g$ with a constant $\Lambda$. Let $z\in M$ and take $N$ and
the nested pair as in the last step. The pairs $(z,z+\tau e_0)$ with small $\tau$ are $c$-fat for one $c>0$. Along
them the quotient tends to $L(z)$ by (iii), and to $L_\Lambda$ by the first step, which holds for every nested pair
in $N$. So $L(z)=L_\Lambda$ for every $z$.
\end{proof}

\subsection{Remarks}\label{V:sec:remarks}

\begin{remark}[What the two directions use]\label{V:rem:directions}
The proof that (iii) implies (i) uses only pairs whose directions are close to one timelike vector at each point, and
only averages over the base point. The proof that (i) implies (ii) is of a different kind. For a $C^1$ solution of
$\Ric(g)=0$ the second derivatives of $g$ need not be functions, so a Taylor expansion of the metric at a point is
not available. Lemma~\ref{A:lem5} replaces it: it bounds $\ell(H)$ by the size of the quadratic terms of the
curvature when these are written as first derivatives of small continuous functions.
\end{remark}

\begin{remark}[Fat pairs]\label{V:rem:thin}
The constants in all estimates depend on the fatness $c$. Nothing is claimed for families of pairs that are not
$c$-fat with a common $c$, such as diamonds that become thin along a light ray. For $d=4$ the statement seems to be false for them.
In the vacuum plane wave $g=-2\,\dd u\,\dd v+(x^2-y^2)\dd u^2+\dd x^2+\dd y^2$ the map $(u,v,x,y)\mapsto(u,\lambda^2v,\lambda x,\lambda y)$ multiplies $g$ by $\lambda^2$. So the
ordering fraction of the diamond from $0$ to $(L,v,0,0)$ does not depend on $v>0$, while the volume tends to $0$ with $v$; and numerically (ancillary file
\texttt{check\_thin.py}) it is smaller than $1/10$, for instance about $0.084$ for $L=2.5$. By Lemma~\ref{V:fat}(e) conditions
(ii) and (iii) are never empty: each nested pair in a chart interval contains $c$-fat pairs of arbitrarily small
volume for some $c>0$.
\end{remark}

\begin{remark}[Dimension two, matter]\label{V:rem:scope}
For $d=2$ every $C^1$ metric satisfies $\Ric(g)=\frac12\Scal(g)g$. So Theorem~\ref{V:thmV} characterises flat metrics
in this case, and the constancy in Theorem~\ref{V:thmE} fails, since $\Scal(g)$ can be any function.
Theorems~\ref{V:thmV} and~\ref{V:thmE} characterise the metrics that solve the vacuum equation, with or without a
cosmological constant. They do not say why an order should satisfy the condition, and they do not cover matter.
\end{remark}
\section{Orders that are flat at small scales: statement and charts}\label{sec:charts}

This section states the regularity theorem: an order that satisfies $\hR$ with an exponent $1<\alpha\le2$ is a
spacetime with
a metric of class $C^{1,\beta}$, $\beta<\alpha-1$. It proves a near converse and then the first half of the theorem.
Near almost every
point and at each small scale $t_k$ we build a chart whose error in position is $Ct_k^{1+\alpha}$. Points are
located by their
volumes to reference points that are far from their light cones, so no root of the error is lost. We then show that
two
such charts differ by a Poincar\'e map, up to an error of the same size, and we bound the boosts in these maps. The
charts are glued in
Section~\ref{sec:gluing}. The construction of the charts uses only $\alpha>0$. The condition $\alpha>1$ enters in
Section~\ref{sec:gluing}, where the second derivatives of the corrections, which are of size $t_k^{\alpha-1}$ up to powers of $k$, have to be
summed over the scales.

\subsection{The theorem and a near converse}\label{S:statement}

\begin{theorem}\label{S:thm}
Let $d\ge2$ be an integer and $1<\alpha\le2$. Let $(J,<,\mu)$ be an almost twin-free ordered measure space that
satisfies
$\hR$ with exponent $\alpha$ in dimension $d$, and $\hCh$ for the same numbers and intervals. Then almost every $z\in J$ lies in an interval
$J'=(x_0,y_0)$ of $J$, which can be chosen inside
$I_k(z)$ for any given $k\ge k_z$, with the following property. There are a Borel map $\Psi:J'\to\R^d$, defined
almost everywhere and injective off a null set, an open
set $U'\subset\R^d$ in which the image of $\Psi$ has full measure, and a strongly causal metric $g$ on $U'$,
of class $C^{1,\beta}$ for every $\beta<\alpha-1$, such that
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{S:thm1} $\Psi$ carries $\mu$ to $\vol_g$;
\item\label{S:thm2} for almost every pair $x,y$ of $J'$: $x<y$ if and only if $\Psi(x)\ll\Psi(y)$ in $(U',g)$;
\item\label{S:thm3} there are an open ball $B_0$ in $\R^d$ and an extension of $g$ to $B_0$ of class $C^{1,\beta}$
for every $\beta<\alpha-1$, with
$|g-\eta|\le1/2$ on $B_0$ and $e_0$ future timelike, and points $P_0\ll Q_0$ of $B_0$, such that $U'=\{X\in
B_0:P_0\ll X\ll Q_0\}$, where $\ll$ is the
relation of $(B_0,g)$, and the closure of $U'$ is a compact subset of $B_0$.
\end{enumerate}
Moreover:
\begin{enumerate}[label=\textup{(\arabic*)},resume]
\item\label{S:thm4} Let $\Psi:J'\to U'$ and $\hat\Psi:\hat J'\to\hat U'$, with metrics $g$ and $\hat g$, be two
charts given by the construction in the proof, for the same $K$, $t_0$ and intervals $I_k(w)$ in $\hR$, with any other choices made in it. If $J'\cap\hat J'$ has positive measure, there are open sets $O\subset U'$ and $\hat
O\subset\hat U'$ that contain $\Psi(u)$ and $\hat\Psi(u)$ for almost every
$u\in J'\cap\hat J'$, and a diffeomorphism $\vartheta:O\to\hat O$ that is, like its inverse, of class $C^{2,\beta}$ on compact subsets for every
$\beta<\alpha-1$, with $\hat\Psi=\vartheta\circ\Psi$ almost everywhere on
$J'\cap\hat J'$ and $\vartheta^*\hat g=g$.
\item\label{S:thm5} The Christoffel symbols of $g$ are functions of class $C^{0,\beta}$ for every
$\beta<\alpha-1$, and the Riemann, Ricci and scalar
curvature of $g$ are well-defined distributions, sums of first derivatives of continuous functions and of continuous
functions, which transform as tensors under the changes of coordinates in \ref{S:thm4}.
\end{enumerate}
Without $\hCh$ the following remains true. For almost every $z\in J$ there are a measurable set $G\subset J$ that
contains an
interval around $z$ up to a null set, a Borel map $\Psi:G\to\R^d$, injective off a null set, and a strongly causal
metric $g$, of class $C^{1,\beta}$ for every
$\beta<\alpha-1$, on an open ball in which the image of $\Psi$ has full measure, such that $\Psi$ carries $\mu$ on
$G$ to $\vol_g$, and for almost every pair $x,y$ of $G$ the relation
$\Psi(x)\ll\Psi(y)$ implies $x<y$.
\end{theorem}

\begin{theorem}[Near converse]\label{S:conv}
Let $1<\alpha\le2$ and let $g$ be a strongly causal metric of class $C^{1,\alpha-1}$ on a smooth manifold of dimension
$d\ge2$ (of class $C^{1,1}$ if $\alpha=2$). Then every point of the manifold lies in arbitrarily small intervals $J$
such that
$(J,\ll,\vol_g)$ is almost twin-free and satisfies $\hR$ with exponent $\alpha$ in dimension $d$, and $\hCh$.
\end{theorem}

In particular every strongly causal smooth spacetime satisfies, near every point, $\hR$ with $\alpha=2$. Metrics of class
$C^{1,\alpha-1}$ give, near every point, orders that satisfy the hypotheses of Theorem~\ref{S:thm}, and orders that satisfy these
hypotheses come, near almost every point, from metrics of class $C^{1,\beta}$ for all $\beta<\alpha-1$. So the two statements match up to the end
point $\beta=\alpha-1$.

\begin{remark}[The exponent]\label{S:sharp}
For $1<\alpha<2$ the exponent $\alpha-1$ cannot be improved in general, if the coordinates may be changed by maps of class $C^2$. Let $b=\alpha-1$, $f(x)=|x|^{1+b}$ and
$g=e^{2f(x)}(-\dd t^2+\dd x^2)+|\dd z|^2$ on a neighbourhood of $0$ in $\R^d$. This metric is of class $C^{1,b}$, so Theorem~\ref{S:conv}
applies. Its scalar curvature is the function $-2e^{-2f}f''$, with $f''=b(1+b)|x|^{b-1}$. So its mean over a ball of radius $r$ about $0$ is at most
$-cr^{b-1}$. Suppose that $g$ were of class $C^{1,\beta}$ with $\beta>b$ after a change of coordinates of class $C^2$. Then $\Scal(g)$ would be a
finite sum of terms $a\,\partial h$, with $a$ of class $C^1$ and $h$ of class $C^{0,\beta}$, and of a continuous function. Testing $a\,\partial(h-h(0))$ against a non-negative
bump function of integral $1$ at scale $r$ gives $O(r^{\beta}r^{-1})$. But $\Scal(g)$ is a negative integrable function, so in the new coordinates too its integral
against such a bump function is at most $-cr^{b-1}$, a contradiction for small $r$.
\end{remark}

\subsection{Proof of the near converse}\label{S:convproof}

In this subsection $b=\alpha-1\in(0,1]$, $M$ is the manifold, $o\in M$ is the given point, and $C,c>0$ are constants
that depend only on $d$, $\alpha$ and the metric
near $o$, and that may change from line to line. They do not depend on the numbers $K$, $t_0$ chosen below unless
this is said.

\paragraph{The interval $J$.} Take smooth coordinates near $o$ in which $o=0$, $g(0)=\eta$ and $e_0$ is future. Let
$R_0>0$ be so small that on $B(0,R_0)$
we have $|g-\eta|\le1/100$ and $|Dg|\le C$, and $Dg$ is H\"older continuous with exponent $b$ and constant $C$. If
$v$ is a future causal vector at a point of $B(0,R_0)$,
then $|\bar v|^2-(v^0)^2\le|v|^2/100$, so
\begin{equation}\label{S:eq:cone}
v^0>0,\qquad|\bar v|\le1.1\,v^0,\qquad|v|\le2v^0 .
\end{equation}
So the time coordinate increases along future causal curves in $B(0,R_0)$, and the length of such a curve is at most
twice the increase of the
time coordinate. By strong causality there is an open neighbourhood $U\subset B(0,R_0/2)$ of $o$ such that every
timelike curve with both ends in $U$ stays in $U$. Let
$h>0$ be so small that $B(0,6h)\subset U$, put $p=-he_0$, $q=he_0$, and let $J=\{z:p\ll z\ll q\}$ with the relation
$\ll$ of $M$ and the measure $\mu=\vol_g$.

The segment from $p$ to $q$ is timelike, so $o\in J$. A timelike curve from $p$ to $q$ stays in $U$ and has length
at most $4h$, so each of its points is
within $2h$ of $p$ or of $q$. So $J\subset\{|z|\le3h\}$, and $J$ is arbitrarily small. The set $J$ is open. If
$x,y\in J$, then every $z\in M$ with $x\ll z\ll y$ lies in $J$;
so the interval $(x,y)$ is the same in $J$ and in $M$, and timelike curves from $x$ to $y$ stay in $J$.

\paragraph{Coordinates at a point.} Let $w\in J$ and write $g_w$ for the matrix of $g$ at $w$. The matrix
$S=\eta^{-1}g_w$ satisfies $|S-1|\le1/100$ and
$\eta S=S^T\eta$. Let $E_w=S^{-1/2}$, defined by the power series. Then $\eta E_w=E_w^T\eta$ and $E_w$ commutes with
$S$, so
$E_w^Tg_wE_w=E_w^T\eta SE_w=\eta E_wSE_w=\eta$. Also $|E_w-1|\le1/10$, and $E_w$ is continuous in $w$. Let
$\Gamma_w$ be the
Christoffel symbols of $g$ at $w$, a symmetric bilinear map, let $B_w=-\Gamma_w(E_w\cdot,E_w\cdot)$, and put
\[
\mathsf n_w(X)=w+E_wX+\tfrac12B_w(X,X),\qquad g^w=\mathsf n_w^*g .
\]
There is a number $r_0>0$, independent of $w\in J$, such that for $|X|<r_0$ we have $|D\mathsf n_w(X)-1|\le1/5$ and
$\mathsf n_w(X)\in B(0,R_0)$. So $\mathsf n_w$ is a diffeomorphism of
$B(0,r_0)$ onto its image, with
\begin{equation}\label{S:eq:nbilip}
\tfrac45|X-X'|\le|\mathsf n_w(X)-\mathsf n_w(X')|\le\tfrac65|X-X'|,\qquad \mathsf n_w(B(0,r))\supset
B(w,\tfrac45r)\quad(r\le r_0).
\end{equation}
The map $\mathsf n_w$ is a polynomial with coefficients bounded independently of $w$. So $g^w$ is of class $C^{1,b}$
on $B(0,r_0)$ with bounds
independent of $w$. We have $g^w(0)=E_w^Tg_wE_w=\eta$. The Christoffel symbols of $g^w$ at $0$ are
$E_w^{-1}(\Gamma_w(E_w\cdot,E_w\cdot)+D^2\mathsf n_w(0))=0$, so $Dg^w(0)=0$.
Therefore
\begin{equation}\label{S:eq:gw}
|g^w(X)-\eta|=\Bigl|\int_0^1Dg^w(sX)X\,\dd s\Bigr|\le C|X|^{1+b}=C|X|^{\alpha},\qquad|Dg^w(X)|\le C|X|^{b}.
\end{equation}
We decrease $r_0$ so that $|g^w-\eta|\le1/100$ on $B(0,r_0)$. Then $e_0$ is timelike for $g^w$ there. It is future,
because $E_we_0$ is a timelike vector at $w$ within $1/10$ of $e_0$.

\paragraph{The intervals $I_k(w)$.} Three numbers are chosen in this order: a number $A\ge1$ that depends on $d$
only, then $K$, then $t_0$. The requirements on
them are stated where they arise. Let $t_k=t_0K^{-k}$, and for $w\in J$ let $k_w$ be the least integer $k\ge0$ for
which the closed ball of radius
$2At_k$ about $w$ lies in $J$. For $k\ge k_w$ put
\[
x_k(w)=\mathsf n_w(-\hh t_ke_0),\qquad y_k(w)=\mathsf n_w(\hh t_ke_0),\qquad I_k(w)=\{z:x_k(w)\ll z\ll y_k(w)\}.
\]
We ask that $A\ge2\hh+1$ and $At_0<r_0$. As $J$ is open, $k_w$ is finite. The set $\{w\in J:k_w\le k\}$ is open, and
the end points are continuous in $w$ on it. By \eqref{S:eq:nbilip} the points $\mathsf n_w(t_kZ)$, $|Z|\le A$, lie
in $J$.

Fix $w\in J$ and $k\ge k_w$, and use $Z=t_k^{-1}\mathsf n_w^{-1}(\cdot)$ as coordinate; we write $Z$ also for the
point with coordinate $Z$. Put $\varepsilon=t_k^\alpha$ and
$g_k(Z)=g^w(t_kZ)$; this is the metric $g$ in the coordinate $Z$, divided by $t_k^2$. By \eqref{S:eq:gw}, on $|Z|\le
A$,
\begin{equation}\label{S:eq:gk}
|g_k-\eta|\le C\varepsilon,\qquad|Dg_k|\le t_k\,C(At_k)^{b}\le1 ,
\end{equation}
where $C$ in the first bound depends also on $A$, hence on $d$, and $t_0$ is small. We also take $t_0$ so small that
$C\varepsilon\le1/100$ for the constants $C$ that occur. So \eqref{S:eq:cone} holds for future causal vectors of
$g_k$.

Let $\bar B=\{Z:|Z|\le2\hh+1\}$. Let $c$ be a timelike curve in $M$ between two points of $\bar B$. Its end points
lie in $J$, so it stays in $J$. In the coordinates of $M$ its length is at
most twice the difference of the time coordinates of its ends, hence at most $2\cdot\frac65\cdot2(2\hh+1)t_k$. By
\eqref{S:eq:nbilip} it stays in the region $|Z|\le A/2$ if $A$ is large.
So for $Z,Z'\in\bar B$ the relation $Z\ll Z'$ and the interval from $Z$ to $Z'$ can be computed in the region
$|Z|\le A/2$ with the metric $g_k$. We write $I_g(Z,Z')$ for this interval and
$I_\eta(Z,Z')=(Z+\inter F)\cap(Z'-\inter F)$ for the flat one.

\paragraph{Comparison of intervals.} Let $F_\pm=\{v:|\bar v|<(1\pm C_*\varepsilon)v^0\}$, and let $C_g$ be the
constant in the first bound of \eqref{S:eq:gk}. Take $C_*\ge4C_g$, and $t_0$ so small that $C_*\varepsilon\le1/10$.
If $v\in F_-$, then $|v|^2\le2(v^0)^2$ and
$g_k(v,v)<-C_*\varepsilon(v^0)^2+2C_g\varepsilon(v^0)^2<0$. If $v$ is future timelike for $g_k$, then $|\bar
v|^2<(v^0)^2+C_g\varepsilon|v|^2\le(1+4C_g\varepsilon)(v^0)^2$, so $v\in F_+$. Hence at
every point of $|Z|\le A$
\[
F_-\subset\{\text{future timelike vectors of }g_k\}\subset F_+ .
\]
Let $Z,Z'\in\bar B$. A point $Y$ with $Y-Z\in F_+$ and $Z'-Y\in F_+$ has $Z^0<Y^0<Z'^0$ and $|Y-Z|\le2(Y^0-Z^0)$, so
$|Y|\le5(2\hh+1)\le A/2$ if $A$ is large. If $Y-Z$ and $Z'-Y$ are in $F_-$, then the two segments $ZY$ and $YZ'$ are
timelike for
$g_k$. If $Y\in I_g(Z,Z')$, then $Y-Z$ and $Z'-Y$ are integrals of vectors of the convex cone $F_+$. So
\[
(Z+F_-)\cap(Z'-F_-)\ \subset\ I_g(Z,Z')\ \subset\ (Z+F_+)\cap(Z'-F_+),
\]
and $I_\eta(Z,Z')$ lies between the same two sets. A point $Y$ of the larger set that is not in the smaller one has
$|Y|\le A$ and $Y-Z\in F_+\setminus F_-$ or $Z'-Y\in F_+\setminus F_-$. The set of these points has volume at most
$C\varepsilon$. Hence
\begin{equation}\label{S:eq:sand}
|I_g(Z,Z')\sd I_\eta(Z,Z')|\le C\varepsilon\qquad\text{for all }Z,Z'\in\bar B .
\end{equation}
There is no condition on the position of $Z'$ relative to the light cone of $Z$.

Let $\DD'=I_g(-\hh e_0,\hh e_0)$; this is $I_k(w)$ in the coordinate $Z$. Since $\DD=\{|Y^0|+|\bar Y|<\hh\}$, and
the two sets above are now
$\{|\bar Y|<(1\pm C_*\varepsilon)(\hh-|Y^0|)\}$, we have
\begin{equation}\label{S:eq:dprime}
(1-C_*\varepsilon)\DD\subset\DD'\subset(1+C_*\varepsilon)\DD .
\end{equation}
In the coordinate $Z$ the measure $\mu$ is $t_k^d\,|\det g_k|^{1/2}\dd Z$, and $|\det g_k|^{1/2}=1+O(\varepsilon)$
on $|Z|\le A$.

\begin{lemma}\label{S:coupling}
Let $m$ be the normalised volume $\mu(\,\cdot\mid I_k(w))$, as a measure on $\DD'$. There is a coupling of $m$ and
Lebesgue measure on $\DD$ such that $|Z-\zeta|\le C\varepsilon$ for almost every pair $(Z,\zeta)$.
\end{lemma}

\begin{proof}
For a set $H$ and $r>0$ let $H^r=\{x:\dist(x,H)\le r\}$. We use Strassen's theorem \cite{Strassen}: if $m$ and
$\lambda$ are probability measures on a compact metric space and $m(H)\le\lambda(H^r)$ for all closed sets $H$, then
there is a coupling of $m$ and $\lambda$ for which the
distance is at most $r$ almost surely. Here the space is a large closed ball, and $\lambda$ is Lebesgue measure on
$\DD$.

\emph{Step 1. There is $c_0>0$, depending on $d$ only, such that for measurable $H\subset\DD$ and $0<r\le1$: if
$|H^r\cap\DD|\le3/4$, then $|H^r\cap\DD|\ge(1+c_0r)|H|$.}
We may assume $H\neq\emptyset$. The set $\DD$ is convex and has volume $1$. For a Lipschitz function $f$ and
$f_\DD=\int_\DD f$,
\begin{align*}
\int_\DD|f-f_\DD|&\le\int_\DD\!\int_\DD|f(x)-f(y)|\,\dd x\,\dd y\\
&\le\diam(\DD)\int_0^1\!\int_\DD\!\int_\DD|\nabla f(x+s(y-x))|\,\dd x\,\dd y\,\dd s\le2^d\diam(\DD)\int_\DD|\nabla
f| .
\end{align*}
For the last step substitute $x\mapsto x+s(y-x)$ for fixed $y$ when $s\le1/2$, with Jacobian $(1-s)^d\ge2^{-d}$, and
$y\mapsto x+s(y-x)$ for fixed $x$ when $s\ge1/2$.
Apply this to $f=\max(0,1-\dist(\cdot,H)/r)$. We have $f=1$ on $H$, $f=0$ off $H^r$, and $\nabla f=0$ almost
everywhere on $H$ and off $H^r$. So $f_\DD\le3/4$, the left side is at least $|H|/4$, and the right side is at most
$Cr^{-1}|(H^r\cap\DD)\setminus H|$ with $C$ depending on $d$ only. This is the claim.

\emph{Step 2. If $C'$ is a large constant and $r=C'\varepsilon\le1$, then $m(H)\le|H^r\cap\DD|$ for every closed
$H\subset\cl\DD'$.} By \eqref{S:eq:dprime} the density of $m$ on $\DD'$ is $1+O(\varepsilon)$. Let
$H'=(1+C_*\varepsilon)^{-1}(H\cap\DD')$. Then $H'\subset\DD$, $m(H)\le(1+C\varepsilon)|H'|$, and $H'$ lies in the
$C\varepsilon$-neighbourhood of $H$; so $(H')^{r/2}\subset H^r$ if $C'$ is large.

If $|H^r\cap\DD|\le3/4$, Step 1 gives $|H^r\cap\DD|\ge|(H')^{r/2}\cap\DD|\ge(1+c_0r/2)|H'|\ge m(H)$, if $c_0C'/2\ge
C$.

Let $|H^r\cap\DD|>3/4$, and let $E=\DD\setminus H^r$, so $|E|<1/4$. We may assume $E\ne\emptyset$. No point of $H$
has distance $\le r/2$ from $E$. Put $E'=(1-C_*\varepsilon)(E^{r/4}\cap\DD)$. By \eqref{S:eq:dprime}
$E'\subset\DD'$, and $E'\subset E^{r/2}$ if
$C'$ is large. So $E'\subset\DD'\setminus H$ and
\[
1-m(H)\ge m(E')\ge(1-C\varepsilon)|E^{r/4}\cap\DD| .
\]
If $|E^{r/4}\cap\DD|>3/4$, the right side is at least $1/4>|E|$. Otherwise Step 1 gives the lower bound
$(1-C\varepsilon)(1+c_0r/4)|E|\ge|E|$, if $c_0C'/4\ge2C$ and $C\varepsilon\le1/2$. In both cases
$m(H)\le1-|E|=|H^r\cap\DD|$.
\end{proof}

\paragraph{Proof of \hRiii.} Let $I=I_k(w)$. An interval of $J$ with end points in $I$ lies in $I$. So, for points
of $I$ with coordinates $Z,Z'\in\DD'\subset\bar B$, by \eqref{S:eq:sand}, \eqref{S:eq:dprime} and the bound on the
density,
\[
V_I(Z,Z')=m(I_g(Z,Z'))=|I_\eta(Z,Z')|+O(\varepsilon)=\Vf(Z,Z')+O(\varepsilon).
\]
Since $d\ge2$, $\Vf$ is Lipschitz on bounded sets. So for the coupling of Lemma~\ref{S:coupling},
$|V_I(Z,Z')-\Vf(\zeta,\zeta')|\le C\varepsilon$ for almost every two pairs $(Z,\zeta)$, $(Z',\zeta')$. Hence
$\dstar_d(I_k(w))\le Ct_k^\alpha$ for all $w\in J$ and $k\ge k_w$.

\paragraph{Proof of \hRi.} We have $\Vf(-\hh e_0,0)=\kd^{\,d}\hh^d=2^{-d}$. By \eqref{S:eq:sand}
$V(x_k(w),w)^{1/d}=t_k(\frac12+O(\varepsilon))$, the same for $V(w,y_k(w))^{1/d}$, and
$\mu(I_k(w))^{1/d}=t_k(1+O(\varepsilon))$. So \hRi{} holds if $K\ge3$ and $t_0$ is small. Also $w\in I_k(w)$.

\paragraph{Proof of \hRii.} By \eqref{S:eq:dprime} $I_k(w)$ contains the points with $|Z|\le\hh/4$ and lies in
$|Z|\le2\hh$. So by \eqref{S:eq:nbilip} $B(w,ct_k)\subset I_k(w)\subset B(w,Ct_k)$ with $c,C$ that depend on $d$
only. Let $w'\in I_{k+1}(w)$, where $w'=w$ is allowed, and $m\ge k+1$. Then $|w'-w|\le Ct_k/K$ and $t_m\le t_k/K$.
If $K$ is large, the closed
ball of radius $2At_m$ about $w'$ lies in the ball of radius $2At_k$ about $w$, hence in $J$, so $I_m(w')$ is
defined; and $I_m(w')\subset B(w',Ct_m)\subset B(w,ct_k)\subset I_k(w)$.

It remains to bound $s_{I_k(w)}(I_m(w'))$. \emph{Claim: for $Z_1,Z_2\in\bar B$ with $a=|Z_1-Z_2|\le1$ the set of
points $Y\in\bar B$ with $Y\ll Z_2$, $Y\not\ll Z_1$ has volume at most $Ca$, where $C$ depends on $d$ only.}

Let $a>0$, $\Delta=Z_1-Z_2$, and let $c$ be a future timelike curve from such a $Y$ to $Z_2$, parametrised by time,
$s=c^0(s)$, $s\in[s_0,s_1]$. It lies in $|Z|\le A/2$, $s_1-s_0\le2(2\hh+1)$, and $|c'|\le2$ by \eqref{S:eq:cone}.
Put
\[
\varkappa(s)=a\bigl(e^{4(s_1-s)}-1\bigr),\qquad\tilde c(s)=c(s)+\Delta-\varkappa(s)e_0 .
\]
Then $|\tilde c-c|\le a+\varkappa\le C$ with $C$ depending on $d$ only, so $\tilde c$ stays in $|Z|\le A$ if $A$ is
large. We have $\tilde c'=c'+\theta e_0$ with $\theta=-\varkappa'=4(a+\varkappa)>0$. For a vector $v$ with $v^0=1$,
$|v|\le2$ we have
$g_k(v,e_0)\le-1+|v|/100\le-1/2$ and $g_k(e_0,e_0)<0$, so $g_k(v+\theta e_0,v+\theta e_0)\le g_k(v,v)-\theta$. By
\eqref{S:eq:gk} $g_k$ is $1$-Lipschitz. So, at the point $\tilde c(s)$,
\[
g_k(\tilde c)(\tilde c',\tilde c')\le g_k(\tilde c)(c',c')-\theta\le g_k(c)(c',c')+4(a+\varkappa)-\theta<0 .
\]
So $\tilde c$ is a future timelike curve. It ends at $Z_2+\Delta=Z_1$, so $Y+\Delta-\varkappa(s_0)e_0\ll Z_1$. Here
$\varkappa(s_0)\le Ca$. If $C'$ is a large constant, depending on $d$ only, the vector
$\Delta+(C'a-\varkappa(s_0))e_0$ lies in $F_-$, so
$Y-C'ae_0\ll Y+\Delta-\varkappa(s_0)e_0\ll Z_1$, if $A$ is large. Now consider a line parallel to $e_0$. Segments in
the direction $e_0$ are timelike, so if a point of the line in the region $|Z|\le A$ is $\ll Z_1$, so are the
earlier points of the line in this region. Hence the points $Y$ of the set in question on
this line lie in an interval of length $C'a$. This proves the claim. By reversal of time the same bound holds for
the set of $Y\in\bar B$ with $Z_1\ll Y$, $Z_2\not\ll Y$.

Apply this to the coordinates $Z_1,Z_2$ of $x_m(w')$, $y_m(w')$. For $K$ large they lie in $\bar B$ and
$|Z_1-Z_2|\le Ct_m/t_k\le C/K\le1$. Since $I_k(w)$ lies in $\bar B$ and $\mu(I_k(w))\ge ct_k^d$, we get
$s_{I_k(w)}(I_m(w'))\le C''t_m/t_k$, where $C''$ depends on $d$ only.
So \hRii{} holds if $K\ge C''$. This completes the choice of $A$, $K$ and $t_0$, and the proof of \hR.

\paragraph{Proof of \hCh.} Let $x\ll y$ be any pair in $J$, and let $\gamma$ be a piecewise $C^1$ future timelike
curve from $x$ to $y$, parametrised by time. It stays in $J$, and $|\gamma'|\le2$. By compactness there is
$c_0\in(0,1/2)$ with
$g(\gamma',\gamma')\le-c_0$ along $\gamma$, for both one-sided derivatives at the break points. By compactness there
is also a neighbourhood of $\gamma$ on which $k_z$ is bounded; only $k$ larger than this bound are considered. Let
$\theta=\min(1,\hh/16)$, and let $c'>0$ be a small number, fixed below, which depends on $c_0$ and the metric only.
For $k$ large choose $n\ge2$ and times $s_0<\dots<s_n$ from $x=\gamma(s_0)$ to $y=\gamma(s_n)$ with $\theta t_k/2\le
s_i-s_{i-1}\le\theta t_k$. Let $x_0=x$, $x_n=y$, and for $0<i<n$ let $x_i$ be any point with $|x_i-\gamma(s_i)|\le
c't_k$. We show that $x_i\in I_k(x_{i-1})$ and $V(x_{i-1},x_i)\ge ct_k^d$, with $c>0$
depending on $x,y$ and $\gamma$ only. These chains form a set of positive $\mu^{n-1}$-measure, so this proves \hCh.

Fix $i$ and let $w=x_{i-1}$, $v_i=\gamma(s_i)-\gamma(s_{i-1})=\int_{s_{i-1}}^{s_i}\gamma'(s)\,\dd s$. For $s$ in
this range $|\gamma(s)-w|\le Ct_k$, so for $k$ large
\[
g_w(\gamma'(s),\gamma'(s))\le-\tfrac{c_0}2\le-\tfrac{c_0}8|\gamma'(s)|^2 .
\]
The quadratic form $g_w+\frac{c_0}8|\cdot|^2$ has signature $(-,+,\dots,+)$, so the future vectors on which it is
$\le0$ form a closed convex cone. Therefore $v_i$ lies in this cone. Its time component is at least $\theta t_k/2$,
and $|v_i|\le2\theta t_k$. So
$g_w(v_i,v_i)\le-\frac{c_0}{32}\theta^2t_k^2$. The vector $x_i-w$ differs from $v_i$ by at most $2c't_k$. So, if
$c'\le c\,c_0\theta$ with a small constant $c$,
\[
g_w(x_i-w,x_i-w)\le-\tfrac{c_0}{64}\theta^2t_k^2,\qquad|x_i-w|\le3\theta t_k,\qquad x_i-w\ \text{is future}.
\]
Let $t_kZ=\mathsf n_w^{-1}(x_i)$. Then $t_kZ=E_w^{-1}(x_i-w)+O(t_k^2)$ and $\eta(E_w^{-1}v,E_w^{-1}v)=g_w(v,v)$. So
for $k$ large $Z$ is future, $|Z|\le4\theta\le\hh/4$ and $Q(Z)\ge\frac{c_0}{128}\theta^2$. So $x_i\in I_k(w)$, as
was shown in the proof of
\hRii. By \eqref{S:eq:sand}
\[
V(w,x_i)\ge\tfrac12t_k^d\bigl(\Vf(0,Z)-C\varepsilon\bigr)\ge\tfrac12t_k^d\bigl(\kd^{\,d}(c_0\theta^2/128)^{d/2}-Ct_k^\alpha\bigr)\ge
ct_k^d
\]
for $k$ large. In particular $w\ll x_i$.

\paragraph{No twins.} Let $u,v\in J$ have the same past in $J$ up to a null set. The sets $I^-(u)=\{z\in J:z\ll u\}$
and $I^-(v)$ are open, because a timelike curve can be changed near its first point so that it starts at any nearby
point. So $I^-(u)\subset\cl I^-(v)$. As $u-se_0\in I^-(u)$ for small $s>0$, $u\in\cl I^-(v)$.
By \eqref{S:eq:cone} every $z\in I^-(v)$ satisfies $|v-z|\le2(v^0-z^0)$. So $|v-u|\le2(v^0-u^0)$. By symmetry
$|v-u|\le2(u^0-v^0)$. Hence $u=v$. This completes the proof of Theorem~\ref{S:conv}. \qed

\subsection{Conventions and regular pairs}\label{S:reg}

From here to the end of Section~\ref{sec:charts}, $(J,<,\mu)$ is an ordered measure space that satisfies $\hR$ with
exponent $\alpha$, $1<\alpha\le2$, in dimension $d$. Twin-freeness and $\hCh$ are not used in
this part. We may assume $C_0>0$. $C,c>0$ are constants that depend only on $d,K,C_0,\alpha,t_0$ and may change from
line to line; constants with an index are fixed. $O(\cdot)$ is meant with such constants. $|\cdot|$ is the Euclidean
norm, and the operator norm for linear maps. The standard basis of $\R^d$ is $e_0,\dots,e_{d-1}$.

Let $J_0$ be the set of $w\in J$ such that \hRi, \hRiii, \hRii{} with $w'=w$, and \hRii{} for almost every $w'\in
I_{k+1}(w)$ hold for all $k\ge k_w$. It has full measure. After removing a null set we may assume that $J_0$ is a Borel set and that
$k_w$, $x_k(w)$, $y_k(w)$ are Borel functions on it.

\begin{definition}[Regular pairs]\label{S:regdef}
$\Reg$ is the set of pairs $(w,u)\in J_0\times J_0$ such that $u=w$, or for every $k\ge k_w$ with $u\in I_{k+1}(w)$
and all $m\ge k+1$:
\[
I_m(u)\text{ is defined},\qquad I_m(u)\subset I_k(w),\qquad s_{I_k(w)}(I_m(u))\le K\,t_m/t_k .
\]
If $(w,u)\in\Reg$, we say that $u$ is \emph{$w$-regular}.
\end{definition}

The displayed conditions hold also for $u=w$, by \hRii{} with $w'=w$. So they hold for every $w$-regular $u\in
I_{k+1}(w)$, and the centre $w$ is always $w$-regular. This matters because $\{w\}$ may be a null set, and the
charts below are evaluated at their centres.

The set $\Reg$ depends on the order, the measure and the intervals $I_k(w)$ only, not on any coupling. It is
measurable for the completed product measure: it is given by countably many conditions, each of them Borel, except
the inclusions
$I_m(u)\subset I_k(w)$. The set of $(w,u)$ where such an inclusion fails is the projection of a Borel set of triples
$(w,u,z)$, hence analytic, hence measurable for the completion. By \hRii, for every $w\in J_0$ almost every $u$ is
$w$-regular. By Fubini's theorem, for almost every $u$ it is also true that $u$ is $w$-regular for
almost every $w$.

\subsection{One chart}\label{S:onechart}

Let $w\in J_0$ and $k\ge\max(k_w,k_*)$, where $k_*$ depends on the constants only and is enlarged finitely many
times. Put $I=I_k(w)$, $\nu=\mu(\,\cdot\mid I)$, $\varepsilon=2C_0t_k^\alpha$, and let $\pi$ be a coupling of $\nu$
with Lebesgue measure on $\DD$ such that
\begin{equation}\label{S:eq:pi}
|V_I(z,z')-\Vf(\zeta,\zeta')|\le\varepsilon\qquad\text{for }\pi\times\pi\text{-almost every }((z,\zeta),(z',\zeta')).
\end{equation}
It exists by \hRiii{} and the definition of $\dstar_d$. A pair $(z,\zeta)$ is called generic if it avoids a
$\pi$-null set that depends only on the objects already chosen. Since the second marginal of $\pi$ is Lebesgue
measure on $\DD$, there are generic pairs with $\zeta$ in any given non-empty open subset of $\DD$. We write
$p_\pm=\pm\hh e_0$ and
\begin{gather*}
a(u)=\nu\{z:z<u\},\qquad b(u)=\nu\{z:u<z\}\qquad(u\in I),\\
a_\DD(\zeta)=\Vf(p_-,\zeta),\qquad b_\DD(\zeta)=\Vf(\zeta,p_+)\qquad(\zeta\in\cl\DD).
\end{gather*}
Let $a_0=K^{-3d}$ and $\DD_*=\{\zeta\in\cl\DD:a_\DD(\zeta)\ge a_0/2,\ b_\DD(\zeta)\ge a_0/2\}$. This is a compact
subset of the open diamond $\DD$. It is convex, since $a_\DD^{1/d}=\kd\,Q(\cdot-p_-)^{1/2}$ is concave on $p_-+F$ by
the reversed triangle inequality, and likewise
$b_\DD^{1/d}$. We use throughout that $\Vf\le1$ on $\cl\DD\times\cl\DD$ and that $\Vf$ is Lipschitz there.

\begin{lemma}[Location]\label{S:loc}
Let $X,X'\in\DD_*$ and $\delta\ge0$. If $|\Vf(\zeta',X)-\Vf(\zeta',X')|\le\delta$ for all $\zeta'\in\DD$, or if
$|\Vf(X,\zeta')-\Vf(X',\zeta')|\le\delta$ for all $\zeta'\in\DD$, then $|X-X'|\le C\delta$.
\end{lemma}

\begin{proof}
Consider the first case; the second follows by reversal of time. As $q\to p_-$, $\Vf(q,X)\to a_\DD(X)\ge a_0/2$
uniformly for $X\in\DD_*$. So there is a ball $B_-\subset\DD$, which depends on $d$ and $a_0$ only, with
$\Vf(q,X)\ge a_0/4$ for $q\in B_-$, $X\in\DD_*$. Let $q_*$ be its centre and let $\rho>0$ be a constant such that
$B_-$ contains
the points $q_i=q_*+\rho e_i$, $i=0,\dots,d-1$. On $[a_0/4,1]$ the function $s\mapsto s^{2/d}$ is Lipschitz, and
$Q(X-q)=\kd^{-2}\Vf(q,X)^{2/d}$. So $|Q(X-q)-Q(X'-q)|\le C\delta$ for $q=q_*,q_0,\dots,q_{d-1}$. Since
\[
Q(X-q_i)-Q(X-q_*)=-2\rho\ip{X-q_*}{e_i}+\rho^2Q(e_i),
\]
subtraction gives $2\rho|\ip{X-X'}{e_i}|\le C\delta$ for all $i$. Up to sign $\ip{X-X'}{e_i}$ is the $i$-th
coordinate of $X-X'$.
\end{proof}

All reference points $q$ in this proof are uniformly timelike to $X$. Points near the light cone of $X$, from which
the distance cannot be recovered without a loss, are not used.

\paragraph{A first map.} Write $\pi=\int\pi_u\,\nu(\dd u)$ with probability measures $\pi_u$ on $\DD$, and let
$S_u\subset\cl\DD$ be the closed support of $\pi_u$. By \eqref{S:eq:pi}, Fubini's theorem and the continuity of
$\Vf$, for almost every $u\in I$ and every $\zeta\in S_u$
\begin{equation}\label{S:eq:raw}
|V_I(z',u)-\Vf(\zeta',\zeta)|\le\varepsilon\quad\text{and}\quad|V_I(u,z')-\Vf(\zeta,\zeta')|\le\varepsilon\qquad\text{for
$\pi$-almost every }(z',\zeta').
\end{equation}
(For almost every $u$ this holds for a countable dense set of $\zeta\in S_u$, with a common null set of pairs
$(z',\zeta')$, and the inequalities pass to limits in $\zeta$.)

For such $u$ and $\zeta$ we claim that
\begin{equation}\label{S:eq:ab}
\begin{gathered}
a_\DD(\zeta)\ge a(u)-\omega(\varepsilon),\qquad b_\DD(\zeta)\ge b(u)-\omega(\varepsilon),\\
\omega(\varepsilon):=\varepsilon+\max\bigl(|\{\zeta''\in\DD:a_\DD(\zeta'')\le2\varepsilon\}|,|\{\zeta''\in\DD:b_\DD(\zeta'')\le2\varepsilon\}|\bigr).
\end{gathered}
\end{equation}
Let $(z',\zeta')$ be generic. A point $z<u$ of $I$ satisfies $z'<z<u$ or $z'\not<z$. So $a(u)\le
V_I(z',u)+\nu\{z:z'\not<z\}$. By \eqref{S:eq:pi}, for almost every $(z,\zeta'')$ the inequality
$\Vf(\zeta',\zeta'')>\varepsilon$ implies $V_I(z',z)>0$, hence $z'<z$. Therefore
\[
a(u)\le\Vf(\zeta',\zeta)+\varepsilon+|\{\zeta''\in\DD:\Vf(\zeta',\zeta'')\le\varepsilon\}| .
\]
Here $\Vf(\zeta',\zeta)\le a_\DD(\zeta)$. Choose $\zeta'$ so close to $p_-$ that
$|\Vf(\zeta',\cdot)-a_\DD|\le\varepsilon$ on $\cl\DD$. Then the last set lies in $\{a_\DD\le2\varepsilon\}$, and the
first bound in \eqref{S:eq:ab} follows. The second follows by reversal of the order. We have
$\omega(\varepsilon)\to0$ as $\varepsilon\to0$, because $a_\DD,b_\DD>0$ on $\DD$.

Let $k_*$ be so large that $\omega(\varepsilon)\le a_0/4$. Let $u$ be as above with $a(u),b(u)\ge3a_0/4$. Then
$S_u\subset\DD_*$ by \eqref{S:eq:ab}. By \eqref{S:eq:raw}, for $\zeta_1,\zeta_2\in S_u$ we have
$|\Vf(\zeta',\zeta_1)-\Vf(\zeta',\zeta_2)|\le2\varepsilon$ for almost every, hence for every $\zeta'\in\DD$. So
$\diam S_u\le C\varepsilon$ by
Lemma~\ref{S:loc}. Put $\tilde\varphi(u)=\int\zeta\,\pi_u(\dd\zeta)$. This is a measurable function of $u$,
$\tilde\varphi(u)\in\DD_*$ because $\DD_*$ is convex, and $|\tilde\varphi(u)-\zeta|\le C\varepsilon$ for all
$\zeta\in S_u$. So \eqref{S:eq:raw} holds with $\tilde\varphi(u)$ in place of $\zeta$ and $C\varepsilon$ in place of
$\varepsilon$.

\paragraph{The chart.} Let $u\in I_{k+1}(w)$ be $w$-regular. By regularity $I_{k+1}(u)\subset I$. So by \hRi
\begin{equation}\label{S:eq:a0}
a(u)\ge\frac{V(x_{k+1}(u),u)}{\mu(I)}\ge\frac{(t_{k+1}/K)^d}{(Kt_k)^d}=a_0,\qquad b(u)\ge a_0 .
\end{equation}
Let $m=m(k)$ be the least integer $\ge k+1$ with $Kt_m/t_k\le\varepsilon$, and let $k_*$ be so large that
$\varepsilon\le a_0/4$. Let $v,v'\in I_m(u)$; the point $u$ itself is allowed, since it lies in $I_m(u)$. Then for
every $z\in I$
\begin{equation}\label{S:eq:avg}
\begin{aligned}
|V_I(z,v)-V_I(z,v')|&\le\varepsilon,&|V_I(v,z)-V_I(v',z)|&\le\varepsilon,\\
|a(v)-a(v')|&\le\varepsilon,&|b(v)-b(v')|&\le\varepsilon .
\end{aligned}
\end{equation}
Indeed a point $y\in I$ with $y<v$ and $y\not<v'$ satisfies $y<y_m(u)$, and $y\not<x_m(u)$ since $x_m(u)<v'$. So
$V_I(z,v)-V_I(z,v')$ and $a(v)-a(v')$ are at most $\nu\{y:y<y_m(u),\,y\not<x_m(u)\}\le s_I(I_m(u))\le
Kt_m/t_k\le\varepsilon$, by regularity. The other bounds follow by exchange of $v$ and $v'$ and by reversal of the
order.

By \eqref{S:eq:a0} and \eqref{S:eq:avg} $a(v),b(v)\ge3a_0/4$ for $v\in I_m(u)$, so $\tilde\varphi(v)$ is defined for
almost every $v\in I_m(u)$. For almost every $v,v'\in I_m(u)$, \eqref{S:eq:raw} for $\tilde\varphi$ and
\eqref{S:eq:avg} give $|\Vf(\zeta',\tilde\varphi(v))-\Vf(\zeta',\tilde\varphi(v'))|\le C\varepsilon$ for almost
every,
hence every $\zeta'\in\DD$. So $|\tilde\varphi(v)-\tilde\varphi(v')|\le C\varepsilon$ by Lemma~\ref{S:loc}. By
\hRi{} $\mu(I_m(u))>0$. Define
\[
\varphi(u)=\frac1{\mu(I_m(u))}\int_{I_m(u)}\tilde\varphi\,\dd\mu\ \in\DD_* .
\]
This is a measurable function of $u$, and $|\varphi(u)-\tilde\varphi(v)|\le C\varepsilon$ for almost every $v\in
I_m(u)$. Take one such generic $v$. By \eqref{S:eq:avg} and \eqref{S:eq:raw} for $v$, we obtain for \emph{every}
$w$-regular $u\in I_{k+1}(w)$, the centre $u=w$ included,
\begin{equation}\label{S:eq:chart}
\begin{gathered}
|V_I(z',u)-\Vf(\zeta',\varphi(u))|\le C\varepsilon\quad\text{and}\quad|V_I(u,z')-\Vf(\varphi(u),\zeta')|\le C\varepsilon\\
\text{for $\pi$-almost every }(z',\zeta').
\end{gathered}
\end{equation}
For almost every $u\in I_{k+1}(w)$ both \eqref{S:eq:raw} and \eqref{S:eq:chart} hold, and $S_u\subset\DD_*$. So by
Lemma~\ref{S:loc}
\begin{equation}\label{S:eq:supp}
|\zeta-\varphi(u)|\le C\varepsilon\quad\text{for all }\zeta\in S_u,\qquad\text{for almost every }u\in I_{k+1}(w).
\end{equation}

\begin{lemma}\label{S:chartlem}
Let $u,v\in I_{k+1}(w)$ be $w$-regular.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For almost every $v'\in I_{k+1}(w)$: $|V_I(u,v')-\Vf(\varphi(u),\varphi(v'))|\le C\varepsilon$ and
$|V_I(v',u)-\Vf(\varphi(v'),\varphi(u))|\le C\varepsilon$.
\item If $C$ is a large constant, $\Vf(\varphi(u),\varphi(v))\ge C\varepsilon$ implies $u<v$.
\item $V_I(u,v)\le\Vf(\varphi(u),\varphi(v))+C\varepsilon^{1/d}$.
\item If $u<v$, then $\varphi(v)-\varphi(u)\in F+B(0,\bar\omega(\varepsilon))$, where $\bar\omega$ is a function
that depends on the constants only and $\bar\omega(\varepsilon)\to0$ as $\varepsilon\to0$.
\item Let $m\ge k+1$, and let $w'=w$, or let $w'\in I_{k+1}(w)$ be $w$-regular. If $u,v\in I_m(w')$, then
$|\varphi(u)-\varphi(v)|\le C(t_m/t_k+\varepsilon)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \eqref{S:eq:chart} for $u$ and \eqref{S:eq:supp}, for almost every $v'$ there is $\zeta\in S_{v'}$ with
$|V_I(u,v')-\Vf(\varphi(u),\zeta)|\le C\varepsilon$ and $|\zeta-\varphi(v')|\le C\varepsilon$. As $\Vf$ is
Lipschitz, the first bound follows. The second is proved in the same way.

(b) Let $C_b$ be the large constant and $\Vf(\varphi(u),\varphi(v))\ge C_b\varepsilon$. Let $Z$ be the midpoint of
$\varphi(u)$ and $\varphi(v)$. It lies in $\DD_*$, hence in $\DD$, and
$\Vf(\varphi(u),Z)=\Vf(Z,\varphi(v))=2^{-d}\Vf(\varphi(u),\varphi(v))\ge2^{-d}C_b\varepsilon$. Take a generic pair
$(z',\zeta')$ with $|\zeta'-Z|\le\varepsilon$. By \eqref{S:eq:chart}
$V_I(u,z')\ge2^{-d}C_b\varepsilon-C\varepsilon>0$ and likewise $V_I(z',v)>0$, if $C_b$ is large. So $u<z'<v$.

(c) Let $C_c$ be a large constant and let $Z=\varphi(v)+\rho e_0$ with $(\kd\rho)^d=C_c\varepsilon$. The compact set
$\DD_*$ has a positive distance to the boundary of $\DD$, so $Z\in\DD$ for $k\ge k_*$. Also
$\Vf(\varphi(v),Z)=C_c\varepsilon$. For a generic pair $(z',\zeta')$ with $|\zeta'-Z|\le\varepsilon$,
\eqref{S:eq:chart} gives $V_I(v,z')\ge C_c\varepsilon-C\varepsilon>0$, so $v<z'$. Hence
\[
V_I(u,v)\le V_I(u,z')\le\Vf(\varphi(u),\zeta')+C\varepsilon\le\Vf(\varphi(u),\varphi(v))+C(\rho+\varepsilon),
\]
and $\rho\le C\varepsilon^{1/d}$.

(d) If $u<v$, then $V_I(z',u)\le V_I(z',v)$ for all $z'\in I$. So by \eqref{S:eq:chart} and continuity there is a
constant $C_d$ with $\Vf(\zeta',\varphi(v))\ge\Vf(\zeta',\varphi(u))-C_d\varepsilon$ for all $\zeta'\in\DD$. Let
\[
\bar\omega(\varepsilon)=\varepsilon+\sup\{\dist(Y-X,F):X,Y\in\DD_*,\
\Vf(\zeta',Y)\ge\Vf(\zeta',X)-C_d\varepsilon\text{ for all }\zeta'\in\DD\}.
\]
Then $\varphi(v)-\varphi(u)\in F+B(0,\bar\omega(\varepsilon))$. If $\bar\omega(\varepsilon)$ did not tend to $0$,
then, as $\DD_*$ is compact, there would be $X,Y\in\DD_*$ with $Y-X\notin F$ and $\Vf(\zeta',Y)\ge\Vf(\zeta',X)$ for
all $\zeta'\in\DD$. For small $\rho>0$ take $\zeta'=X-\rho e_0\in\DD$. Then $\Vf(\zeta',Y)\ge\Vf(\zeta',X)>0$, so
$Y-X+\rho e_0\in F$. As $\rho\to0$ we get $Y-X\in F$, a contradiction.

(e) As in the proof of \eqref{S:eq:avg}, $|V_I(z,u)-V_I(z,v)|\le s_I(I_m(w'))\le Kt_m/t_k$ for all $z\in I$, by the
regularity of $w'$. With \eqref{S:eq:chart}, $|\Vf(\zeta',\varphi(u))-\Vf(\zeta',\varphi(v))|\le
Kt_m/t_k+C\varepsilon$ for all $\zeta'\in\DD$. Apply Lemma~\ref{S:loc}.
\end{proof}

\begin{lemma}[The image is full near the centre]\label{S:full}
There is $c_1'>0$, depending on the constants only, such that for $\pi$-almost every $(z,\zeta)$: if
$|\zeta-\varphi(w)|\le c_1'$, then $z\in I_{k+1}(w)$.
\end{lemma}

\begin{proof}
The set $P=(x_{k+1}(w),w)$ lies in $I_{k+1}(w)$, and $\nu(P)\ge a_0$ by the computation in \eqref{S:eq:a0}. Let
$r=\bar\omega(\varepsilon)+C\varepsilon$. By Lemma~\ref{S:chartlem}(d) and \eqref{S:eq:supp}, for almost every $z\in
P$ every $\zeta\in S_z$ lies in $\varphi(w)-F+B(0,r)$. Let $c_1>0$. The set of $\zeta\in\DD$ of this kind with
$\Vf(\zeta,\varphi(w))<2c_1$ is contained in the union of
$\{\zeta\in\DD:\zeta\in\varphi(w)-F,\ \Vf(\zeta,\varphi(w))<2c_1\}$ and of the $r$-neighbourhood of the boundary of
$\varphi(w)-F$ within $\DD$. Its volume is less than $a_0/2$ if $c_1$ is small and $k$ is large, uniformly in
$\varphi(w)$. Fix such a $c_1$, depending on $d$ and $a_0$ only. So the pairs $(z,\zeta)$ with $z\in P$ and
$\Vf(\zeta,\varphi(w))\ge2c_1$ have positive $\pi$-measure. Let
$(z_1,\zeta_1)$ be a generic one. In the same way choose a generic $(z_2,\zeta_2)$ with $z_2\in(w,y_{k+1}(w))$ and
$\Vf(\varphi(w),\zeta_2)\ge2c_1$.

As $\Vf$ is Lipschitz, there is $c_1'>0$ with $\Vf(\zeta_1,\zeta)\ge c_1$ and $\Vf(\zeta,\zeta_2)\ge c_1$ whenever
$|\zeta-\varphi(w)|\le c_1'$. Let $k_*$ be so large that $c_1>\varepsilon$. By \eqref{S:eq:pi}, for almost every
$(z,\zeta)$ with $|\zeta-\varphi(w)|\le c_1'$ we have $V_I(z_1,z)>0$ and $V_I(z,z_2)>0$, so
$x_{k+1}(w)<z_1<z<z_2<y_{k+1}(w)$.
\end{proof}

We may decrease $c_1'$ so that $B(\varphi(w),2c_1')\subset\DD$ for all possible values $\varphi(w)\in\DD_*$.

\begin{proposition}[Summary: the charts $\Phi_{k,w}$]\label{S:A}
Let $w\in J_0$, $k\ge\max(k_*,k_w)$, and put $\Phi_{k,w}(u)=\mu(I_k(w))^{1/d}(\varphi(u)-\varphi(w))$ for the
$w$-regular points $u$ of $I_{k+1}(w)$. There are constants $C_\sigma,C\ge1$ and $c_2\in(0,1)$, which depend only on
$d,K,C_0,\alpha,t_0$, and numbers $\bar\omega_k\to0$, which depend on $k$ and the same data, such that with
\[
\sigma_k=C_\sigma t_k^\alpha
\]
the measurable map $\Phi=\Phi_{k,w}$ satisfies $\Phi(w)=0$, $|\Phi|\le Ct_k$, and the following.
\begin{enumerate}[label=\textup{(A\arabic*)},leftmargin=3.2em]
\item\label{S:A1} For every $w$-regular $u\in I_{k+1}(w)$ and almost every $v\in I_{k+1}(w)$:
\[
|V(u,v)-\Vf(\Phi(u),\Phi(v))|\le\sigma_kt_k^d,\qquad|V(v,u)-\Vf(\Phi(v),\Phi(u))|\le\sigma_kt_k^d .
\]
\item\label{S:A2} For all $w$-regular $u,v\in I_{k+1}(w)$: $u<v$ implies $\Phi(v)-\Phi(u)\in F+B(0,\bar\omega_kt_k)$.
\item\label{S:A3} For every Borel set $E\subset\R^d$ let $E^+=\{x:\dist(x,E)\le\sigma_kt_k\}$ and
$E^-=\{x:\dist(x,\R^d\setminus E)\ge\sigma_kt_k\}$. Then
\[
\mu\{u\in I_{k+1}(w):\Phi(u)\in E\}\le|E^+|,
\]
and $\mu\{u\in I_{k+1}(w):\Phi(u)\in E\}\ge|E^-|$ if $E\subset B(0,c_2t_k)$.
In particular every ball of radius $2\sigma_kt_k$ contained in $B(0,c_2t_k)$ contains $\Phi(u)$ for a set of
positive measure of $u\in I_{k+1}(w)$.
\item\label{S:A4} Let $m\ge k+1$, and let $w'=w$, or let $w'\in I_{k+1}(w)$ be $w$-regular. Then
$|\Phi(u)-\Phi(v)|\le C(t_m+\sigma_kt_k)$ for all $w$-regular $u,v\in I_{k+1}(w)\cap I_m(w')$.
\item\label{S:A5} For all $w$-regular $u,v\in I_{k+1}(w)$: $\Vf(\Phi(u),\Phi(v))\ge\sigma_kt_k^d$ implies $u<v$.
\item\label{S:A6} For all $w$-regular $u,v\in I_{k+1}(w)$: $V(u,v)\le\Vf(\Phi(u),\Phi(v))+Ct_k^{\alpha/d}t_k^d$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\lambda=\mu(I)^{1/d}$. By \hRi{} $t_k/K\le\lambda\le Kt_k$. We have $V=\lambda^dV_I$ and $\Vf(\lambda X,\lambda
Y)=\lambda^d\Vf(X,Y)$, and $\Vf$ is invariant under translations. So \ref{S:A1}, \ref{S:A2}, \ref{S:A4}, \ref{S:A6}
are parts (a), (d), (e), (c) of Lemma~\ref{S:chartlem} multiplied by the appropriate power of $\lambda$, with
$C_\sigma$ large and
$\bar\omega_k=K\bar\omega(2C_0t_k^\alpha)$. For \ref{S:A5}: $\Vf(\Phi(u),\Phi(v))\ge\sigma_kt_k^d$ implies
$\Vf(\varphi(u),\varphi(v))\ge\sigma_kt_k^d/\lambda^d\ge K^{-d}C_\sigma t_k^\alpha$, and part (b) applies if
$C_\sigma$ is large.

\ref{S:A3}: Let $E_1=\varphi(w)+\lambda^{-1}E$. Let $C_s$ be the constant in \eqref{S:eq:supp}, and let $C_\sigma$
be so large that $KC_s\varepsilon<\sigma_k$; then $\lambda C_s\varepsilon<\sigma_kt_k$. For almost every $(u,\zeta)$
we have $\zeta\in S_u$. If also $u\in I_{k+1}(w)$ and $\varphi(u)\in E_1$, then $\dist(\zeta,E_1)\le
C_s\varepsilon$. As the second marginal of $\pi$
is Lebesgue measure,
\[
\mu\{u\in I_{k+1}(w):\Phi(u)\in E\}\le\lambda^d|\{\zeta:\dist(\zeta,E_1)\le C_s\varepsilon\}|\le|E^+| .
\]
For the lower bound let $c_2=\min(c_1'/K,1/2)$ and $E\subset B(0,c_2t_k)$. Then $E_1\subset
B(\varphi(w),c_1')\subset\DD$. For a generic pair $(u,\zeta)$ with $\dist(\zeta,\R^d\setminus
E_1)\ge\sigma_kt_k/\lambda$ we have $\zeta\in E_1$, so $u\in I_{k+1}(w)$ by Lemma~\ref{S:full}, and
$|\zeta-\varphi(u)|\le C_s\varepsilon<\sigma_kt_k/\lambda$ by \eqref{S:eq:supp}, so $\varphi(u)\in E_1$. The set of
these $\zeta$ has volume
$\lambda^{-d}|E^-|$. If $E$ is a ball of radius $2\sigma_kt_k$, then $E^-$ contains a ball of radius $\sigma_kt_k$.
\end{proof}

The error in position is $\sigma_kt_k=C_\sigma t_k^{1+\alpha}$. It is the same for all points, whatever their
position relative to each other's light cones. Only \ref{S:A2} and \ref{S:A6} are weaker, and they are used only in
a qualitative way. From now on a coupling $\pi$, and with it the map $\Phi_{k,w}$, is fixed for each $w\in J_0$ and
$k\ge\max(k_*,k_w)$. No measurability of these choices in $w$ is claimed or used. Proposition~\ref{S:A} holds for every choice of the couplings, with the same constants.

\subsection{Transition maps}\label{S:transition}

Recall that a Poincar\'e map has the form $X\mapsto LX+b$ with $L\in\Lor$. For $L\in\Lor$ we have
$L^{-1}=\eta^{-1}L^T\eta$ and so $|L^{-1}|=|L|$.

\begin{lemma}[Transition]\label{S:trans}
Let $w,w'\in J_0$, $k\ge\max(k_*,k_w)$, $k'\in\{k,k+1\}$, $k'\ge k_{w'}$, and $G=I_{k+1}(w)\cap I_{k'+1}(w')$. Let
$X_*\in\R^d$ and $0<s\le1$ be such that every ball of radius $2\sigma_kt_k$ contained in $B(X_*,st_k)$ contains
$\Phi_{k',w'}(v)$ for a set of positive measure of $v\in G$. If $k\ge k_*(s)$, there is a Poincar\'e map $A$ with
linear part $L$, $|L|=|L^{-1}|\le C(s)$, such that
\[
|\Phi_{k,w}(v)-A\,\Phi_{k',w'}(v)|\le C(s)\,\sigma_kt_k
\]
for every $v\in G$ that is $w$-regular and $w'$-regular and satisfies $|\Phi_{k',w'}(v)-X_*|\le(s/40)t_k$. Here
$k_*(s)$ and $C(s)$ depend on $s$ and on $d,K,C_0,\alpha,t_0$ only.
\end{lemma}

\begin{proof}
Put $X(v)=t_k^{-1}\Phi_{k',w'}(v)$, $Y(v)=t_k^{-1}\Phi_{k,w}(v)$, $\sigma=\sigma_k$, and write $X_*$ for
$t_k^{-1}X_*$. Since $\sigma_{k'}t_{k'}^d\le\sigma_kt_k^d$, \ref{S:A1} gives in both charts
\begin{equation}\label{S:eq:two}
\Vf(Y(u),Y(v))=V(u,v)/t_k^d+O(\sigma)=\Vf(X(u),X(v))+O(\sigma),
\end{equation}
for every $u\in G$ that is $w$- and $w'$-regular and almost every $v\in G$, and the same with $u$ and $v$ exchanged.
We have $|X|,|Y|\le C$, so $|X_*|\le C$. In this proof the constants $C,c$, also those in $O(\cdot)$, may depend on
$s$, and $k\ge k_*(s)$ is used to make $\sigma$ small. A point is called available if it is $X(v)$ for a generic
$v\in G$. Every ball of radius
$2\sigma$ in $B(X_*,s)$ contains available points.

\emph{Step 1: almost every $v\in G$ with $|X(v)-X_*|\le s/10$.} Choose generic points $v_*,v_0,\dots,v_{d-1}$ of
$G$, one after the other, such that $X(v_*)$ is within $2\sigma$ of $X_*-\frac s2e_0$ and $X_i:=X(v_i)$ is within
$2\sigma$ of $X_*-\frac s2e_0+\frac s{20}e_i$. Write $X_\circ=X(v_*)$, $Y_\circ=Y(v_*)$, $Y_i=Y(v_i)$. If
$|X(v)-X_*|\le s/10$, then the
vectors $X(v)-X_\circ$ and $X(v)-X_i$ have time component at least $\frac s2-\frac s{20}-\frac s{10}-2\sigma\ge.34s$
and space component at most $\frac s{10}+\frac s{20}+2\sigma\le.16s$. So $\Vf(X_\circ,X(v))$ and $\Vf(X_i,X(v))$ are
at least a constant $c$. By \eqref{S:eq:two}, for almost every such $v$ and with $X=X(v)$, $Y=Y(v)$, also
$\Vf(Y_i,Y)\ge c/2$, so $Y-Y_i$ is
future timelike; and since $r\mapsto r^{2/d}$ is Lipschitz on $[c/2,C]$,
\[
Q(Y-Y_i)=Q(X-X_i)+O(\sigma),\qquad Q(Y-Y_\circ)=Q(X-X_\circ)+O(\sigma).
\]
Subtracting the last relation from the first we get
\begin{equation}\label{S:eq:lin}
\ip{Y}{Y_i-Y_\circ}=\ip{X}{X_i-X_\circ}+\gamma_i+O(\sigma),\qquad i=0,\dots,d-1,
\end{equation}
with numbers $\gamma_i$ that do not depend on $v$, $|\gamma_i|\le C$.

Let $\beta\in\R^d$ be a unit vector and $\delta=|\sum\beta_i(Y_i-Y_\circ)|$. By \eqref{S:eq:lin} the linear function
$X\mapsto\ip{X}{\sum\beta_i(X_i-X_\circ)}$ varies by at most $C(\delta+\sigma)$ on the available points of
$B(X_*,s/10)$. These meet every ball of radius $2\sigma$ in $B(X_*,s/10)$. Since $|\sum\beta_i(X_i-X_\circ)|\ge\frac
s{20}-C\sigma\ge\frac s{40}$, the variation is at least $c-C\sigma$. So
$\delta\ge c$ for all $\beta$: the matrix with columns $Y_i-Y_\circ$ is invertible with inverse bounded by $C$. So
\eqref{S:eq:lin} can be solved for $Y$. There are a matrix $L_0$ and a vector $b$ with $|L_0|,|b|\le C$ and
\begin{equation}\label{S:eq:affine}
Y(v)=L_0X(v)+b+O(\sigma)\qquad\text{for almost every $v\in G$ with }|X(v)-X_*|\le s/10 .
\end{equation}

Next we show that $L_0$ is almost a Lorentz map. Fix a generic $v'$ with $X(v')$ within $2\sigma$ of $X_*-\frac
s{80}e_0$, and let $v$ be generic with $X(v)\in B(X_*+\frac s{80}e_0,\frac s{800})$. The vector $\xi=X(v)-X(v')$ is
within $\frac s{800}+2\sigma$ of $\frac s{40}e_0$, so it is uniformly timelike and future. By \eqref{S:eq:two} and
\eqref{S:eq:affine}
\[
Q(L_0\xi)=Q(Y(v)-Y(v'))+O(\sigma)=Q(\xi)+O(\sigma).
\]
These vectors $\xi$ meet every ball of radius $4\sigma$ in $B(\frac s{40}e_0,\frac s{800})$. A quadratic form on
$\R^d$ is determined by its values at finitely many suitable points of an open set, and it depends linearly on these
values, with bounds that persist when the points are moved a little. Apply this to $\xi\mapsto Q(L_0\xi)-Q(\xi)$. So
\[
|L_0^T\eta L_0-\eta|\le C\sigma .
\]
Let $S=\eta^{-1}L_0^T\eta L_0=1+O(\sigma)$. Then $\eta S$ is symmetric, so $\eta S^{-1/2}=(S^{-1/2})^T\eta$ for the
square root given by the power series. Let $L=L_0S^{-1/2}$. Then $|L-L_0|\le C\sigma$ and $L^T\eta
L=(S^{-1/2})^T\eta S\,S^{-1/2}=\eta S^{-1/2}SS^{-1/2}=\eta$. With $\xi$ as above, $L\xi=Y(v)-Y(v')+O(\sigma)$, and
$Y(v)-Y(v')$ is future with $Q\ge c$; so $L\xi$ is future, and
$L\in\Lor$. Put $AX=LX+b$. Then $|L|\le C$ and $Y(v)=AX(v)+O(\sigma)$ for almost every $v$ of Step~1.

\emph{Step 2: every $w$- and $w'$-regular $v\in G$ with $|X(v)-X_*|\le s/40$}, for instance a centre. Choose
$v_*,v_0,\dots,v_{d-1}\in G$, generic with respect to $v$, such that $X_\circ=X(v_*)$ is within $2\sigma$ of
$X_*-\frac s{12}e_0$ and $X_i=X(v_i)$ is within $2\sigma$ of $X_*-\frac s{12}e_0+\frac s{200}e_i$. These points lie
in $B(X_*,s/10)$, so by Step~1
$Y_i:=Y(v_i)=AX_i+O(\sigma)$, and $Y_\circ:=Y(v_*)=AX_\circ+O(\sigma)$. The vectors $X(v)-X_i$, $X(v)-X_\circ$ have
time component at least $\frac s{12}-\frac s{200}-\frac s{40}-2\sigma\ge.05s$ and space component at most $\frac
s{40}+\frac s{200}+2\sigma\le.031s$. So they are uniformly timelike. By \eqref{S:eq:two}, which holds for $(v_i,v)$
because $v$ is regular and $v_i$ is generic,
\[
Q(Y(v)-Y_i)=Q(X(v)-X_i)+O(\sigma)=Q(AX(v)-AX_i)+O(\sigma)=Q(AX(v)-Y_i)+O(\sigma),
\]
and the same for $Y_\circ$. Subtraction gives $\ip{Y(v)-AX(v)}{Y_i-Y_\circ}=O(\sigma)$ for all $i$. The vectors
$Y_i-Y_\circ=L(X_i-X_\circ)+O(\sigma)$ form a matrix with bounded inverse, because $|L^{-1}|\le C$ and
$X_i-X_\circ=\frac s{200}e_i+O(\sigma)$. So $Y(v)=AX(v)+O(\sigma)$. Scale back by $t_k$.
\end{proof}

\begin{remark}[Two couplings]\label{S:couplings}
The proof uses only Proposition~\ref{S:A} for each of the two charts. So the lemma holds also if $\Phi_{k,w}$ and
$\Phi_{k',w'}$ are built from two different systems of couplings. In particular let $\Phi_{k,w}$ and
$\tilde\Phi_{k,w}$ be charts for the same $w$ and $k\ge\max(k_*,k_w)$, built from two couplings. With $w'=w$,
$k'=k$, $X_*=0$, $s=c_2$ and \ref{S:A3} we get a
Poincar\'e map $A$ with linear part bounded by $C$ and $|\Phi_{k,w}(v)-A\tilde\Phi_{k,w}(v)|\le C\sigma_kt_k$ for
all $w$-regular $v\in I_{k+1}(w)$ with $|\tilde\Phi_{k,w}(v)|\le(c_2/40)t_k$.
\end{remark}

\begin{lemma}[Same centre, or a nearby centre, at the next level]\label{S:same}
Let $w\in J_0$ and $k\ge\max(k_*,k_w)$. Let $u_*=w$, or let $u_*\in I_{k+2}(w)$ be $w$-regular. Then $k_{u_*}\le
k+1$, $I_{k+2}(u_*)\subset I_{k+1}(w)$, and there is a Poincar\'e map $A$ with linear part $L$, $|L|=|L^{-1}|\le
C_1$, such that
\begin{equation}\label{S:eq:same}
|\Phi_{k,w}(v)-A\,\Phi_{k+1,u_*}(v)|\le C\sigma_kt_k
\end{equation}
for all $v\in I_{k+2}(u_*)$ that are $w$-regular and $u_*$-regular with $|\Phi_{k+1,u_*}(v)|\le c_3t_{k+1}$. The
constants $c_3\in(0,c_2)$, $C_1\ge1$ and $C$ depend on $d,K,C_0,\alpha,t_0$ only. If $u_*=w$, then $|A(0)|\le
C\sigma_kt_k$.
\end{lemma}

\begin{proof}
We have $u_*\in I_{k+2}(w)\subset I_{k+1}(w)$, so the regularity of $u_*$ at level $k$ gives $k_{u_*}\le k+1$.
Regularity at level $k+1$ gives $I_{k+2}(u_*)\subset I_{k+1}(w)$. Apply Lemma~\ref{S:trans} with $k'=k+1$, $w'=u_*$,
$X_*=0$, $s=c_2/K$. Then $G=I_{k+2}(u_*)$ and $st_k=c_2t_{k+1}$. The assumption of Lemma~\ref{S:trans} is \ref{S:A3}
for $\Phi_{k+1,u_*}$, since
$\sigma_{k+1}t_{k+1}\le\sigma_kt_k$. We get \eqref{S:eq:same} with $c_3=c_2/40$. If $u_*=w$, take $v=w$, where both
charts vanish.
\end{proof}

\begin{lemma}[Converse inclusion]\label{S:incl}
There are constants $c_4\in(0,1)$ and $C$, depending on $d,K,C_0,\alpha,t_0$ only, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{S:incl1} Let $w$, $k\ge\max(k_*,k_w)$ and $u_*$ be as in Lemma~\ref{S:same}. If $v\in I_{k+1}(w)$ is
$w$-regular and $|\Phi_{k,w}(v)-\Phi_{k,w}(u_*)|\le c_4t_k$, then $v\in I_{k+2}(u_*)$. If $v$ is also $u_*$-regular,
then
\[
|\Phi_{k+1,u_*}(v)|\le C\bigl(|\Phi_{k,w}(v)-\Phi_{k,w}(u_*)|+\sigma_kt_k\bigr).
\]
\item\label{S:incl2} For each integer $n\ge1$ there are $c(n)\in(0,1)$, $C(n)\ge1$ and $k_*(n)$ such that for $w\in
J_0$, $k\ge\max(k_*(n),k_w)$ and every $w$-regular $v\in I_{k+1}(w)$:
\begin{equation}\label{S:eq:iter}
|\Phi_{k,w}(v)|\le c(n)t_k\ \Longrightarrow\ v\in I_{k+n}(w)\text{ and }|\Phi_{k+n-1,w}(v)|\le
C(n)\bigl(|\Phi_{k,w}(v)|+\sigma_kt_k\bigr).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{S:incl1} By \ref{S:A3} for $\Phi_{k+1,u_*}$ there are generic points $z_-,z_+\in I_{k+2}(u_*)$ with
$\Phi_{k+1,u_*}(z_\mp)$ within $2\sigma_{k+1}t_{k+1}$ of $\mp\frac{c_3}{10}t_{k+1}e_0$. Use \eqref{S:eq:same} at
$z_-$ and at $u_*$, where $\Phi_{k+1,u_*}(u_*)=0$:
\[
\Phi_{k,w}(u_*)-\Phi_{k,w}(z_-)=L\bigl(-\Phi_{k+1,u_*}(z_-)\bigr)+O(\sigma_kt_k).
\]
The first term on the right is $L$ of a future vector with $Q\ge ct_k^2$, and $|L|\le C_1$. So for $k\ge k_*$ the
left side is future with $Q\ge ct_k^2$, and its norm is at most $Ct_k$. If $c_4$ is small,
$\Phi_{k,w}(v)-\Phi_{k,w}(z_-)$ is also future with $Q\ge ct_k^2$, hence $\Vf(\Phi_{k,w}(z_-),\Phi_{k,w}(v))\ge
ct_k^d\ge\sigma_kt_k^d$ for $k\ge k_*$, and $z_-<v$ by
\ref{S:A5}. In the same way $v<z_+$. So $x_{k+2}(u_*)<z_-<v<z_+<y_{k+2}(u_*)$.

Let $v$ also be $u_*$-regular, and let $X=\Phi_{k+1,u_*}(v)$. By \ref{S:A2} in the chart $\Phi_{k+1,u_*}$, $X$ lies
in $\Phi_{k+1,u_*}(z_-)+F+B(0,\bar\omega_{k+1}t_{k+1})$ and in $\Phi_{k+1,u_*}(z_+)-F+B(0,\bar\omega_{k+1}t_{k+1})$.
A vector $P\in F+B(0,r)$ satisfies $|\bar P|\le P^0+2r$. So, with $r'=C(\sigma_{k+1}+\bar\omega_{k+1})t_{k+1}$,
$|X^0|\le\frac{c_3}{10}t_{k+1}+r'$ and
$|\bar X|\le\frac{2c_3}{10}t_{k+1}+r'$. For $k\ge k_*$ this gives $|X|\le c_3t_{k+1}$. Now \eqref{S:eq:same} holds
at $v$ and at $u_*$, so $\Phi_{k,w}(v)-\Phi_{k,w}(u_*)=LX+O(\sigma_kt_k)$, and $|L^{-1}|\le C_1$ gives the estimate.

\ref{S:incl2} For $n=1$ take $C(1)=1$ and $c(1)=1/2$. Let the statement hold for $n$, and let $c(n+1)\le c(n)$ be so
small and $k_*(n+1)\ge k_*(n)$ so large that $C(n)(c(n+1)+\sigma_k)t_k\le c_4t_{k+n-1}$ for $k\ge k_*(n+1)$. If
$|\Phi_{k,w}(v)|\le c(n+1)t_k$, then $v\in I_{k+n}(w)$ and $|\Phi_{k+n-1,w}(v)|\le c_4t_{k+n-1}$. Part~\ref{S:incl1}
at level $k+n-1$ with $u_*=w$ gives
$v\in I_{k+n+1}(w)$ and $|\Phi_{k+n,w}(v)|\le C(|\Phi_{k+n-1,w}(v)|+\sigma_{k+n-1}t_{k+n-1})$, which is at most
$C(n+1)(|\Phi_{k,w}(v)|+\sigma_kt_k)$ for a suitable $C(n+1)$.
\end{proof}

\begin{lemma}[Two centres, same level]\label{S:two}
There are constants $c_7\in(0,1)$ and $C$, depending on $d,K,C_0,\alpha,t_0$ only, with the following property. Let
$w,w'\in J_0$ and $k\ge\max(k_*,k_w,k_{w'})$. Let $u\in I_{k+2}(w)\cap I_{k+2}(w')$ be $w$-regular and $w'$-regular,
with $|\Phi_{k,w'}(u)|\le c_2t_k/2$. Then there is a Poincar\'e map $A'$ with linear part $L'$, $|L'|=|L'^{-1}|\le
C$, such that
\[
|\Phi_{k,w}(v)-A'\Phi_{k,w'}(v)|\le C\sigma_kt_k
\]
for all $v\in I_{k+1}(w)\cap I_{k+1}(w')$ that are $w$-regular and $w'$-regular and satisfy
$|\Phi_{k,w'}(v)-\Phi_{k,w'}(u)|\le c_7t_k$.
\end{lemma}

\begin{proof}
Let $s=\min(c_4,c_2/2)$ and $X_*=\Phi_{k,w'}(u)$. By Lemma~\ref{S:incl}\ref{S:incl1} for the centre $w'$ and
$u_*=u$, every $w'$-regular $v\in I_{k+1}(w')$ with $|\Phi_{k,w'}(v)-X_*|\le c_4t_k$ lies in $I_{k+2}(u)$. Since
$u\in I_{k+2}(w)$ is $w$-regular, $I_{k+2}(u)\subset I_{k+1}(w)$. So almost every such $v$ lies in $G=I_{k+1}(w)\cap
I_{k+1}(w')$.
As $B(X_*,st_k)\subset B(0,c_2t_k)$, \ref{S:A3} for $\Phi_{k,w'}$ shows that the assumption of Lemma~\ref{S:trans}
holds with $k'=k$. That lemma gives the claim with $c_7=s/40$.
\end{proof}

It is not assumed in Lemma~\ref{S:two} that one centre lies in an interval of the other.

\subsection{A bound on boosts}\label{S:boosts}

For $w\in J_0$ and $i\ge\max(k_*,k_w)$ let $\mathsf A_{i,w}$ be a map $A$ as in Lemma~\ref{S:same} at level $i$ with
$u_*=w$, fixed from now on, and let $L_i(w)\in\Lor$ be its linear part. So $|L_i(w)|\le C_1$ and $\mathsf A_{i,w}$ takes the chart
$\Phi_{i+1,w}$ to $\Phi_{i,w}$, up to the error in \eqref{S:eq:same}. For $m\ge k\ge\max(k_*,k_w)$ put
\[
L_{k,m}(w)=L_k(w)L_{k+1}(w)\cdots L_{m-1}(w),\qquad L_{k,k}(w)=1 .
\]
The bound $|L_{k,m}|\le C_1^{m-k}$ is not good enough, since it is a power of $t_k/t_m$. The next proposition gives
a power of $m/k$, that is, of a ratio of logarithms of scales. In Section~\ref{sec:gluing} the boosts drop out of
the metric, and it is shown afterwards that they are bounded (Proposition~\ref{G:bdd}).

\begin{proposition}[A priori bound on boosts]\label{S:boost}
There are constants $c_5,c_*\in(0,1)$ and $C_2,C_3,C,p\ge1$, depending on $d,K,C_0,\alpha,t_0$ only, with
$4c_5\le\min(c_2/2,c_3)$, such that for $w\in J_0$ and $m\ge k\ge\max(k_*,k_w)$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{S:boost1} if $m\le(1+c_*)k$, then $|L_{k,m}(w)|\le C_2$; and for every $w$-regular $v\in I_{m+1}(w)$
with $|\Phi_{m,w}(v)|\le4c_5t_m$
\begin{equation}\label{S:eq:chain}
|\Phi_{k,w}(v)-\mathsf A_{k,w}\mathsf A_{k+1,w}\cdots\mathsf A_{m-1,w}\Phi_{m,w}(v)|\le C_3^{\,m-k+1}\sigma_kt_k ;
\end{equation}
\item\label{S:boost2} $|L_{k,m}(w)|\le C(m/k)^p$.
\end{enumerate}
The bound \eqref{S:eq:chain} holds for all $m\ge k$. If $c_5$ is replaced by a smaller number, all statements remain
true with the same $c_*$, $C_2$, $C_3$, $C$, $p$.
\end{proposition}

\begin{proof}
Write $\Phi_i=\Phi_{i,w}$, $\mathsf A_i=\mathsf A_{i,w}$, $L_{k,m}=L_{k,m}(w)$. By \hRii{} with $w'=w$ the intervals
$I_i(w)$ decrease as $i$ increases.

\emph{Proof of \eqref{S:eq:chain}.} Let $n_1\ge1$ be an integer and $v\in I_{m+n_1}(w)$ be $w$-regular. For $k\le
i\le m$, \ref{S:A4} for $\Phi_i$ and the points $v,w\in I_{m+n_1}(w)$ gives
\[
|\Phi_i(v)|\le C(t_{m+n_1}+\sigma_it_i)\le C(K^{-n_1}+\sigma_i)t_i .
\]
Fix $n_1$, depending on the constants only, such that this is $\le c_3t_i$ for $i\ge k_*$. Choose $c_5$ with
$4c_5\le\min(c(n_1),c_2/2,c_3)$, and let $k_*\ge k_*(n_1)$. If $v\in I_{m+1}(w)$ is $w$-regular with
$|\Phi_m(v)|\le4c_5t_m$, then $v\in I_{m+n_1}(w)$ by \eqref{S:eq:iter} at level $m$. So for $i=k,\dots,m-1$ we have
$v\in I_{i+2}(w)$ and $|\Phi_{i+1}(v)|\le c_3t_{i+1}$, and
\eqref{S:eq:same} gives $|\Phi_i(v)-\mathsf A_i\Phi_{i+1}(v)|\le C\sigma_it_i$. The linear part of $\mathsf
A_k\cdots\mathsf A_{i-1}$ has norm at most $C_1^{i-k}$. Therefore
\begin{align*}
|\Phi_k(v)-\mathsf A_k\cdots\mathsf A_{m-1}\Phi_m(v)|&\le\sum_{i=k}^{m-1}\bigl|\mathsf A_k\cdots\mathsf
A_{i-1}\Phi_i(v)-\mathsf A_k\cdots\mathsf A_i\Phi_{i+1}(v)\bigr|\\
&\le\sum_{i=k}^{m-1}C_1^{i-k}C\sigma_it_i\le C_3^{\,m-k+1}\sigma_kt_k .
\end{align*}

\emph{Proof of \ref{S:boost1}.} Choose $c_*>0$ with $(C_3K)^{c_*}\le K^{\alpha/2}$. If $0\le m-k\le c_*k$, then
\[
C_3^{\,m-k+1}\sigma_kK^{m-k}\le C_3C_\sigma t_0^\alpha K^{-\alpha k}(C_3K)^{c_*k}\le C_3C_\sigma K^{-\alpha k/2}\le1
\]
for $k\ge k_*$. So
\begin{equation}\label{S:eq:win}
\sigma_kt_k\le C_3^{\,m-k+1}\sigma_kt_k\le K^{-(m-k)}t_k=t_m .
\end{equation}
By \ref{S:A3} at level $m$ there are $w$-regular $v,v'\in I_{m+1}(w)$ with $\Phi_m(v)$ within $2\sigma_mt_m$ of
$-2c_5t_me_0$ and $\Phi_m(v')$ within $2\sigma_mt_m$ of $2c_5t_me_0$. For $k\ge k_*$ both have norm $\le4c_5t_m$.
Every $L\in\Lor$ is a product of an orthogonal map that fixes $e_0$, a boost of some rapidity $\chi\ge0$, and
another orthogonal map that fixes $e_0$. So $|L|=e^\chi$ and
$|Le_0|=(\cosh2\chi)^{1/2}\ge|L|/2$. With \eqref{S:eq:chain} we get
\[
|\Phi_k(v')-\Phi_k(v)|\ge|L_{k,m}|(2c_5t_m-4\sigma_mt_m)-2C_3^{\,m-k+1}\sigma_kt_k\ge c_5|L_{k,m}|t_m-2t_m .
\]
If $m>k$, \ref{S:A4} at level $k$ for $v,v'\in I_{m+1}(w)$ gives $|\Phi_k(v')-\Phi_k(v)|\le
C(t_{m+1}+\sigma_kt_k)\le Ct_m$. So $|L_{k,m}|\le C_2$; for $m=k$ this is trivial. We take $C_2\ge2$.

\emph{Proof of \ref{S:boost2}.} Let $k_*\ge2/c_*$. Put $k_0=k$ and $k_{i+1}=\lfloor(1+c_*)k_i\rfloor$. Then
$k_{i+1}\ge(1+c_*)k_i-1\ge(1+c_*/2)k_i$. Let $m>k$ and let $n\ge1$ be the least index with $k_n\ge m$. Then
$n\le1+\log(m/k)/\log(1+c_*/2)$, and $L_{k,m}$ is the product of the matrices $L_{k_i,k_{i+1}}$, $0\le i\le n-2$,
and $L_{k_{n-1},m}$, all of norm $\le C_2$ by \ref{S:boost1}. So
$|L_{k,m}|\le C_2^{\,n}\le C_2(m/k)^p$ with $p=\max(1,\log C_2/\log(1+c_*/2))$.

The maps $L_{k,m}$ do not depend on $c_5$, and \eqref{S:eq:chain} for a smaller $c_5$ is a weaker statement. This
proves the last remark.
\end{proof}
\providecommand{\jb}{j^{\bullet}}                       
\providecommand{\Ph}[2]{\Phi^{(#1)}_{#2}}               
\providecommand{\Cs}{C_1^{*}}
\providecommand{\Css}{C_2^{*}}

\section{Gluing the charts}\label{sec:gluing}

This section assembles the charts of Section~\ref{sec:charts} into maps $\Psi_j$ of one fixed region into $\R^d$,
one for
each scale; $\Psi_{j+1}$ is obtained from $\Psi_j$ by a partition of unity. The maps $S_{j,w}$ that carry the chart
at $w$
to the common coordinates are not affine. Their second derivatives are measured by a tensor that does not see
Poincar\'e
maps, so the boosts between the charts do not enter. Their third derivatives are allowed to grow, but only like
$\tau_j^{\alpha-2}$ times a power of $j$. This growth is slow enough for the limit metric to have H\"older
continuous first
derivatives.

Throughout, $1<\alpha\le2$, and $(J,<,\mu)$ satisfies $\hR$ with exponent $\alpha$ in dimension $d$. The hypothesis
$\hCh$ and the absence of twins are used only where this is said. As before, $C,c>0$ are constants that depend on
$d,K,C_0,\alpha,t_0$ only and may change from line to line.

\subsection{What is used from Section~\ref{sec:charts}}\label{sec:G-used}

\begin{enumerate}[label=\textup{(F\arabic*)},ref=\textup{(F\arabic*)},leftmargin=3em]
\item\label{G:F1} \emph{Regular points} (Section~\ref{S:reg}). The set $J_0$ has full measure. If $w\in J_0$, then
$w$ is
$w$-regular, almost every $u$ is $w$-regular, and $I_m(w)\subset I_k(w)$ for $m\ge k\ge k_w$. For almost every $u$,
the point
$u$ is $w$-regular for almost every $w$. If $k\ge k_w$ and $u\in I_{k+1}(w)$ is $w$-regular, then for all $m\ge
k+1$ the
interval $I_m(u)$ is defined, $I_m(u)\subset I_k(w)$ and $s_{I_k(w)}(I_m(u))\le Kt_m/t_k$.
\item\label{G:F2} \emph{Charts} (Proposition~\ref{S:A}). For $w\in J_0$ and $k\ge\max(k_*,k_w)$ the chart
$\Phi_{k,w}$ is defined at all
$w$-regular points of $I_{k+1}(w)$; it is $\mu$-measurable, $\Phi_{k,w}(w)=0$, and \ref{S:A1} to \ref{S:A6} hold with
$\sigma_k=C_\sigma t_k^\alpha$.
\item\label{G:F3} \emph{Same centre, or a nearby centre} (Lemma~\ref{S:same}). Let $u_*=w$, or let $u_*\in
I_{k+2}(w)$ be
$w$-regular. There is a Poincar\'e map $M$ whose linear part has norm at most $C_1$, such that
$|\Phi_{k,w}(v)-M\Phi_{k+1,u_*}(v)|\le C\sigma_kt_k$ for every $v\in I_{k+2}(u_*)$ that is $w$- and $u_*$-regular
and satisfies
$|\Phi_{k+1,u_*}(v)|\le c_3t_{k+1}$.
\item\label{G:F4} \emph{Inclusion} (Lemma~\ref{S:incl}). Let $u_*$ be as in \ref{G:F3}. If $v\in I_{k+1}(w)$ is
$w$-regular and
$|\Phi_{k,w}(v)-\Phi_{k,w}(u_*)|\le c_4t_k$, then $v\in I_{k+2}(u_*)$; if $v$ is also $u_*$-regular, then
$|\Phi_{k+1,u_*}(v)|\le C(|\Phi_{k,w}(v)-\Phi_{k,w}(u_*)|+\sigma_kt_k)$. By iteration with $u_*=w$, for every
$n\ge1$ there are
$c(n)>0$, $C(n)$ and $k_*(n)$ such that, if $k\ge\max(k_*(n),k_w)$, $v\in I_{k+1}(w)$ is $w$-regular and
$|\Phi_{k,w}(v)|\le c(n)t_k$, then
\begin{equation}\label{G:iter}
v\in I_{k+n}(w)\qquad\text{and}\qquad |\Phi_{k+n-1,w}(v)|\le C(n)\bigl(|\Phi_{k,w}(v)|+\sigma_kt_k\bigr).
\end{equation}
\item\label{G:F5} \emph{Two centres, same level} (Lemma~\ref{S:two}, with the names of $w$ and $w'$ exchanged). Let
$w,w'\in J_0$, $k\ge\max(k_*,k_w,k_{w'})$, and let
$u\in I_{k+2}(w)\cap I_{k+2}(w')$ be $w$- and $w'$-regular with $|\Phi_{k,w}(u)|\le c_2t_k/2$. There is a
Poincar\'e map $A'$
whose linear part has norm at most $C$, such that $|\Phi_{k,w'}(v)-A'\Phi_{k,w}(v)|\le C\sigma_kt_k$ for all
$v\in I_{k+1}(w)\cap I_{k+1}(w')$ that are $w$- and $w'$-regular and satisfy
$|\Phi_{k,w}(v)-\Phi_{k,w}(u)|\le c_7t_k$.
\item\label{G:F6} \emph{Boosts} (Proposition~\ref{S:boost}). Let $\mathsf A_{i,w}$ be the map of \ref{G:F3} for
$u_*=w$ at level $i$, $L_i(w)$ its
linear part, and $L_{k,m}(w)=L_k(w)L_{k+1}(w)\cdots L_{m-1}(w)$. There are $c_*,c_5>0$, $C_2$ and $p\ge1$ such that
for
$m\ge k\ge\max(k_*,k_w)$: if $m\le(1+c_*)k$, then $|L_{k,m}(w)|\le C_2$ and
\[
|\Phi_{k,w}(v)-\mathsf A_{k,w}\cdots\mathsf A_{m-1,w}\Phi_{m,w}(v)|\le C^{\,m-k+1}\sigma_kt_k
\]
for all $w$-regular $v\in I_{m+1}(w)$ with $|\Phi_{m,w}(v)|\le4c_5t_m$; and $|L_{k,m}(w)|\le C(m/k)^p$ in all cases.
\end{enumerate}
In \ref{G:F6} the number $c_5$ may be decreased without changing $C_2$, $c_*$ or $p$. For $L\in\Lor$ we have
$L^{-1}=\eta^{-1}L^T\eta$, hence $|L^{-1}|=|L|$, and $|Le_0|\ge|L|/2$.

\subsection{Two tools}\label{sec:G-tools}

\begin{lemma}[Interpolation]\label{G:int}
There are $\theta_d>0$ and $C$ depending on $d$ only such that the following holds. Let $f$ be a $C^3$ map on a
ball $B$ of
radius $R$, $|D^3f|\le M$ on $B$, and $|f|\le\delta$ on a subset of $B$ that meets every ball of radius $\theta_dR$
contained
in $B$. Then
\[
|D^nf|\le C(\delta R^{-n}+MR^{3-n})\quad\text{on }B,\qquad n=0,1,2 .
\]
\end{lemma}
\begin{proof}
By scaling we may take $R=1$. Let $P$ be the quadratic Taylor polynomial of $f$ at the centre of $B$. Then
$|D^n(f-P)|\le CM$ on $B$ for $n=0,1,2$, and $|P|\le\delta+CM$ on the given subset $E$. Every point of $B$ has
distance at most
$2\theta_d$ from $E$. On quadratic polynomials $\sup_B|DP|\le C_d\sup_B|P|$, so
$\sup_B|P|\le\delta+CM+2\theta_dC_d\sup_B|P|$. With $\theta_d=1/(4C_d)$ this gives $\sup_B|P|\le2(\delta+CM)$. All
norms on
the space of quadratic polynomials are equivalent, so $|D^nP|\le C(\delta+M)$ on $B$.
\end{proof}

\begin{definition}\label{G:Hdef}
For a smooth injective local diffeomorphism $S$ between open sets of $\R^d$ let $H[S]$ be the field of symmetric
bilinear maps
on the image of $S$ given by
\[
H[S](S(X))(\xi,\zeta)=D^2S(X)\bigl(DS(X)^{-1}\xi,DS(X)^{-1}\zeta\bigr).
\]
If $S$ is a local diffeomorphism but injectivity is not known, the same expression is read as a function of $X$.
\end{definition}

Up to sign, $H[S]$ is the array of Christoffel symbols of the push-forward by $S$ of the flat connection.

\begin{lemma}\label{G:Hlem}
\textup{(i)} $H[S\circ A]=H[S]$ for every invertible affine map $A$.

\textup{(ii)} If $S_2=F\circ S_1$ and $H_n=H[S_n]$, then on the image of $S_1$
\begin{equation}\label{G:HF}
H_2(F)(DF\,\cdot,DF\,\cdot)=D^2F+DF\,H_1 ,
\quad\text{that is}\quad D^2F=H_2(F)(DF\,\cdot,DF\,\cdot)-DF\,H_1 ,
\end{equation}
\begin{multline}\label{G:HFF}
D^3F(\xi,\zeta,\chi)=\bigl(D_{DF\chi}H_2\bigr)(F)(DF\xi,DF\zeta)+H_2(F)(D^2F(\xi,\chi),DF\zeta)\\
+H_2(F)(DF\xi,D^2F(\zeta,\chi))-D^2F(H_1(\xi,\zeta),\chi)-DF\,(D_\chi H_1)(\xi,\zeta).
\end{multline}

\textup{(iii)} Let $S$ be a local diffeomorphism on a neighbourhood of the closed ball $\bar B(0,r)$, $|H[S]|\le1$
there, and
$4|DS(0)|r\le1$. Then $|DS(X)DS(0)^{-1}-1|\le4|DS(0)||X|$ for $|X|\le r$.
\end{lemma}
\begin{proof}
(i) If $L$ is the linear part of $A$, then $D^2(S\circ A)=D^2S(A)(L\,\cdot,L\,\cdot)$ and
$D(S\circ A)^{-1}=L^{-1}DS(A)^{-1}$.
(ii) $D^2S_2=D^2F(DS_1\,\cdot,DS_1\,\cdot)+DF\,D^2S_1$. Insert $DS_1^{-1}\xi$, $DS_1^{-1}\zeta$ and use
$DS_1^{-1}=DS_2^{-1}DF$. This is the first formula; the derivative of its second form in the direction $\chi$ is
\eqref{G:HFF}.
(iii) Put $P(t)=DS(tX)$, $0\le t\le1$. Then $P'(t)=D^2S(tX)(X,\cdot)=H(P(t)X,P(t)\,\cdot)$, so $|P'|\le|P|^2|X|$ and
$|P'P^{-1}|\le|P||X|$. With $b=|DS(0)|$ the first inequality gives $|P(t)|\le b/(1-b|X|t)\le2b$. The matrix
$U=PP(0)^{-1}$
solves $U'=(P'P^{-1})U$, $U(0)=1$, so $|U-1|\le e^{2b|X|}-1\le4b|X|$.
\end{proof}

\subsection{Scales, and the order in which the constants are chosen}\label{sec:G-const}

Let $N\ge2$ be an integer. Put
\[
\tau_j=t_{Nj},\qquad s_j=\tau_j^{\alpha},\qquad \Ph jw=\Phi_{Nj,w},\qquad
A_{j,w}=\mathsf A_{Nj,w}\mathsf A_{Nj+1,w}\cdots\mathsf A_{N(j+1)-1,w}.
\]
The chart $\Ph jw$ is defined at the $w$-regular points of $I_{Nj+1}(w)$. We write ``$|\Ph jw(u)|\le r$'' to
include the
statement that $u\in I_{Nj+1}(w)$ and $u$ is $w$-regular. If $j\ge1/c_*$, then $N(j+1)\le(1+c_*)Nj$, and by
\ref{G:F6} the
linear part of $A_{j,w}$ has norm at most $C_2$, a bound that does not depend on $N$; moreover
\begin{equation}\label{G:same}
|\Ph jw(u)-A_{j,w}\Ph{j+1}w(u)|\le C_Ns_j\tau_j\quad\text{if }|\Ph{j+1}w(u)|\le4c_5\tau_{j+1},\qquad
|A_{j,w}(0)|\le C_Ns_j\tau_j .
\end{equation}
The second inequality is the first one for $u=w$. Here and below $C_N$ and $C_N'$ are constants that may depend on $N$
besides $d,K,C_0,\alpha,t_0$; the second one depends on the first.

The constants are fixed in the following order. Each one depends only on those that precede it.
\begin{equation}\label{G:order}
\begin{array}{rl}
\text{(O1)}& \text{the constants of Section~\ref{sec:G-used}: }
C,c,\,c_2,c_3,c_4,c_7,\,C_1,C_2,\,c_*,\,p,\,k_*,\ c(n),C(n),k_*(n);\\[2pt]
\text{(O2)}& c_5,\ \text{decreased so that }4c_5\le\min\{c(4),c_2/2,c_3\};\qquad c'=\tfrac12\min\{c(4),c_2,1\};\\[2pt]
\text{(O3)}& C_b\ge1\ \text{from \eqref{G:Lbound}};\qquad q_0=p+3;\qquad q_1=p+3q_0+4;\\[2pt]
\text{(O4)}& N\ge2\ \text{with }K^{N-1}\ge100\,C_2,\quad K^N\ge2^{p+1},\quad K^N\ge100\,C_bc_5/c';\\[2pt]
\text{(O5)}& C_N\ge6,\ \text{large enough for \eqref{G:same}, Section~\ref{sec:G-start} and the use of }\delta_j;\\
& \text{then }C_N'\text{ of \eqref{G:lstep}};\\[2pt]
\text{(O6)}& \Cs=C_N+C\,C_b+1,\ \text{with the }C\ge1\text{ of \eqref{G:aerr}};\\[2pt]
\text{(O7)}& \Css=C_N'\Cs+1;\\[2pt]
\text{(O8)}& \text{the point }w_0\in J_0,\ \text{and last }j_0 .
\end{array}
\end{equation}
Given these, let for $j\ge j_0$
\begin{equation}\label{G:seq}
\begin{gathered}
k_0=N(j_0-1),\qquad \omega=c't_{k_0},\qquad b_j=C_b(j/j_0)^p,\\
r_j=\tau_{j+1}j^{-q_0},\qquad R_j=\tau_jj^{-q_0}=K^Nr_j,\qquad \rho_j=j^{-2}r_j,\\
e_j=\Cs j^ps_j,\qquad \delta_j=C_N(e_j+b_js_j),\qquad l_j=\Css j^{\,q_1+1}\tau_j^{\alpha-2},\\
\omega_{j_0}=\omega,\qquad \omega_{j+1}=\omega_j-5b_jc_5\tau_j .
\end{gathered}
\end{equation}

\emph{Powers of $j$.} We write $\jb$ for a factor that is at most $j^{q}$ for all $j\ge j_0$, where the exponent
$q$ depends
on $d$ and $p$ only; $q$ may change from one occurrence to the next. Constants that are fixed in (O1) to (O7) may
be absorbed
in $\jb$: raise $q$ by one and take $j_0$ larger. This happens finitely many times. The factors $\jb$ matter only
in the
combinations
\begin{equation}\label{G:bullet}
\jb s_j,\qquad \jb\tau_j,\qquad \jb\tau_j^{\alpha-1},
\end{equation}
which decrease exponentially in $j$ because $\alpha>1$. They, and their sums over $j\ge j_0$, are as small as we
like if $j_0$
is large. The unspecified exponents are never used in the definition of a constant in (O1) to (O7), nor in
$p,q_0,q_1$.
``For $j_0$ large'' refers to finitely many conditions of this kind, to $k_0\ge\max(k_*,k_{w_0})$, $k_0\ge k_*(n)$ for
$n\le N+4$ and $c_*(j_0-1)\ge1$, and to $j_0\ge C$ for finitely many constants $C$ that are fixed in (O1) to (O7).

We note some consequences. Since $((j+1)/j)^p\le2^p$ and $K^N\ge2^{p+1}$, we have
$b_{j+1}\tau_{j+1}\le\frac12b_j\tau_j$. As
$\tau_{j_0}=K^{-N}t_{k_0}$, the last condition in (O4) gives for all $j\ge j_0$
\begin{equation}\label{G:omega}
b_jc_5\tau_j\le\omega/100,\qquad \sum_{i\ge j_0}5b_ic_5\tau_i\le\omega/10,\qquad \omega_j\ge\omega/2 .
\end{equation}
Since $b_j\le C_bj^p$ and $q_0=p+3$,
\begin{equation}\label{G:br}
b_jr_j\le C_b\,j^{-3}\tau_{j+1}.
\end{equation}
Since $\alpha\le2$ and $\tau_j\le1$, we have $l_j\ge\Css j^{q_1+1}\ge j^5$. This is the only lower bound for $l_j$
that is used,
and it holds for $\alpha=2$ too, where $l_j=\Css j^{q_1+1}$. Finally, for $j_0$ large, $2e_j\le b_jc_5$,
$\delta_j\tau_j\le r_j/100$, and $3r_j\le R_j$.

\subsection{The induction hypothesis}\label{sec:G-hyp}

\begin{proposition}\label{G:prop}
There is an exponent $q_2$, depending on $d$ and $p$ only, with the following property. Put
\begin{equation}\label{G:hnu}
\begin{gathered}
h_{j_0}=0,\quad h_{j+1}=(1+j^{q_2}s_j)h_j+j^{q_2}\tau_j^{\alpha-1},\\
\nu_{j_0}=0,\quad \nu_{j+1}=\nu_j+j^{q_2}s_j .
\end{gathered}
\end{equation}
Let $w_0\in J_0$ and let $j_0$ be large. Then $h_j\le1$ and $\nu_j\le1/10$ for all $j\ge j_0$, and for all $j\ge
j_0$ there are
Borel sets $J^{(j)}\subset J_0$ of full measure, decreasing in $j$; measurable sets $G_j\subset I_{k_0+1}(w_0)\cap
J^{(j)}$;
measurable maps $\Psi_j:G_j\to\bar B(0,\omega_j)$; and, with
\[
G_j^\circ=\{w\in G_j:|\Psi_j(w)|\le\omega_j-2b_jc_5\tau_j\},
\]
for every $w\in G_j^\circ$ a smooth local diffeomorphism $S_{j,w}$ from a neighbourhood of the closed ball
$\bar B(0,c_5\tau_j)$ into $\R^d$. For every $w\in G_j^\circ$ the chart $\Ph jw$ is defined, and
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $u\in J^{(j)}$ and $|\Ph jw(u)|\le c_5\tau_j$ \textup{(}$u=w$ is allowed\textup{)}, then $u\in G_j$ and
$|\Psi_j(u)-S_{j,w}(\Ph jw(u))|\le e_j\tau_j$;
\item $DS_{j,w}(0)=T_{j,w}L_w^{(j)}$, where $L_w^{(j)}\in\Lor$, $|L_w^{(j)}|\le b_j/1.2$ and $|T_{j,w}-1|\le\nu_j$;
over
the ball $\bar B(0,c_5\tau_j)$ we have $|H[S_{j,w}]|\le h_j$ and $|DH[S_{j,w}]|\le l_j$;
\item if $u\in G_j^\circ$ is $w$-regular and $|\Psi_j(u)-\Psi_j(w)|\le R_j$, then $|\Ph jw(u)|\le c_5\tau_j$;
\item $G_{j+1}\subset G_j$, and $|\Psi_{j+1}-\Psi_j|\le\delta_j\tau_j$ on $G_{j+1}$.
\end{enumerate}
\end{proposition}

In (b), $DH[S_{j,w}]$ is the derivative of $H[S_{j,w}]$ as a field on the image; by the next lemma $S_{j,w}$ is
injective on
the ball. The bounds $h_j\le1$ and $\nu_j\le1/10$ follow from \eqref{G:hnu} for $j_0$ large, because
$\nu_j\le\sum_{i\ge j_0}i^{q_2}s_i$ and $h_j\le\exp(\sum_{i\ge j_0}i^{q_2}s_i)\sum_{i\ge
j_0}i^{q_2}\tau_i^{\alpha-1}$. The
last sum is where $\alpha>1$ is needed.

\begin{lemma}\label{G:dist}
Let $j_0$ be large, and let \textup{(b)}, without the bound for $DH$, hold for $w\in G_j^\circ$. Then on
$\bar B(0,c_5\tau_j)$
\begin{equation}\label{G:DS}
DS_{j,w}(X)=(1+O(b_j|X|))\,T_{j,w}L_w^{(j)},\qquad |DS_{j,w}|\le b_j,\quad|DS_{j,w}^{-1}|\le b_j,
\end{equation}
\begin{equation}\label{G:bilip}
|X-X'|/b_j\le|S_{j,w}(X)-S_{j,w}(X')|\le b_j|X-X'| ,
\end{equation}
so $S_{j,w}$ is injective there; and $S_{j,w}(B(X,r))\supset B(S_{j,w}(X),r/b_j)$ if $B(X,r)\subset B(0,c_5\tau_j)$.
\end{lemma}
\begin{proof}
We have $|DS_{j,w}(0)|\le1.1\,b_j/1.2$, and $b_j\tau_j$ is small for $j_0$ large, so Lemma~\ref{G:Hlem}(iii)
applies and gives
the first formula. As $|T_{j,w}^{-1}|\le1/0.9$ and $|(L_w^{(j)})^{-1}|=|L_w^{(j)}|$, the norms of $DS_{j,w}$ and of
its inverse
are at most $(1+O(b_j\tau_j))\,b_j\max(1.1,1/0.9)/1.2\le b_j$. Averaging the first formula over a segment gives
$S_{j,w}(X)-S_{j,w}(X')=(1+O(b_j\tau_j))DS_{j,w}(0)(X-X')$, hence \eqref{G:bilip}. For the last statement let
$|y-S_{j,w}(X)|<r/b_j$ and lift the segment from $S_{j,w}(X)$ to $y$ to a curve that starts at $X$. By
\eqref{G:bilip} the lift
stays at distance at most $b_j|y-S_{j,w}(X)|<r$ from $X$, so it exists up to the end.
\end{proof}

\subsection{Start of the induction}\label{sec:G-start}

Let $J^{(j_0)}$ be a Borel set of full measure contained in the set of $w_0$-regular points of $J_0$. We may take
$w_0\in J^{(j_0)}$. Put
\[
G_{j_0}=\{u\in I_{k_0+1}(w_0)\cap J^{(j_0)}:|\Phi_{k_0,w_0}(u)|\le\omega\},\qquad \Psi_{j_0}=\Phi_{k_0,w_0}.
\]
Let $w\in G_{j_0}$. Since $\omega=c't_{k_0}\le c(4)t_{k_0}$, \eqref{G:iter} with $n=4$ gives $w\in I_{k_0+4}(w_0)$. By
\ref{G:F1}, $k_w\le k_0+1$, and
\begin{equation}\label{G:inI}
I_m(w)\subset I_{k_0+1}(w_0)\qquad(m\ge k_0+2).
\end{equation}
Let $M_w$ be the Poincar\'e map of \ref{G:F3} for the centres $w_0$ and $u_*=w$ at level $k_0$, and $L_w^0$ its
linear part,
$|L_w^0|\le C_1$. Let $A''_w=\mathsf A_{k_0+1,w}\cdots\mathsf A_{Nj_0-1,w}$. Since $Nj_0=k_0+N\le(1+c_*)(k_0+1)$
for $j_0$ large, \ref{G:F6}
shows that the linear part of $A''_w$ has norm at most $C_2$ and that
$|\Phi_{k_0+1,w}(v)-A''_w\Ph{j_0}w(v)|\le C_Ns_{j_0}\tau_{j_0}$ if $|\Ph{j_0}w(v)|\le4c_5\tau_{j_0}$. For $v=w$
this bounds
$|A''_w(0)|$. So if $|\Ph{j_0}w(v)|\le c_5\tau_{j_0}$, then
\[
|\Phi_{k_0+1,w}(v)|\le C_2c_5K^{-(N-1)}t_{k_0+1}+C_Ns_{j_0}\tau_{j_0}\le c_3t_{k_0+1},
\]
and \ref{G:F3} applies to $v$ if $v$ is also $w_0$-regular. With the affine map $S_{j_0,w}=M_w\circ A''_w$ we
conclude that
\[
|\Psi_{j_0}(v)-S_{j_0,w}(\Ph{j_0}w(v))|\le C_Ns_{j_0}\tau_{j_0}\le e_{j_0}\tau_{j_0}
\qquad\text{if }v\in J^{(j_0)},\ |\Ph{j_0}w(v)|\le c_5\tau_{j_0},
\]
because $\Cs\ge C_N$. This is the estimate in (a).

\emph{\textup{(b)} at level $j_0$.} $H[S_{j_0,w}]=0$ and $T_{j_0,w}=1$. For all $j\ge j_0$ we define
\begin{equation}\label{G:Ldef}
L_w^{(j)}=L_w^0\,L_{k_0+1,Nj}(w).
\end{equation}
For $j=j_0$ this is the linear part of $S_{j_0,w}$. By \ref{G:F6}, for $j\ge j_0\ge2$,
\begin{equation}\label{G:Lbound}
\begin{gathered}
|L_w^{(j)}|\le C_1C\Bigl(\frac{Nj}{k_0+1}\Bigr)^p\le C_1C\Bigl(\frac{j}{j_0-1}\Bigr)^p\le2^pC_1C\,(j/j_0)^p
\le\frac{b_j}{1.2},\\
\text{with }C_b=1.2\cdot2^pC_1C+1 .
\end{gathered}
\end{equation}
This $C_b$ does not depend on $N$.

\emph{Membership in \textup{(a)}.} Let $w\in G_{j_0}^\circ$ and let $v$ be as in (a). Then
$v\in I_{Nj_0+1}(w)\subset I_{k_0+1}(w_0)$ by \eqref{G:inI}. By the estimate for $v$ and for $w$, \eqref{G:bilip}, and
$2e_j\le b_jc_5$, we have
$|\Psi_{j_0}(v)|\le|\Psi_{j_0}(w)|+b_{j_0}c_5\tau_{j_0}+2e_{j_0}\tau_{j_0}\le\omega$. So $v\in G_{j_0}$.

\emph{\textup{(c)} at level $j_0$.} Let $u,w\in G_{j_0}^\circ$, let $u$ be $w$-regular and
$|\Psi_{j_0}(u)-\Psi_{j_0}(w)|\le R_{j_0}$. Since $R_{j_0}\le c_4t_{k_0}$, \ref{G:F4} for the centres $w_0$ and $w$
gives
$u\in I_{k_0+2}(w)$ and $|\Phi_{k_0+1,w}(u)|\le C(R_{j_0}+\sigma_{k_0}t_{k_0})$. By \eqref{G:iter} with $k=k_0+1$
and $n=N$,
$u\in I_{Nj_0+1}(w)$ and $|\Ph{j_0}w(u)|\le C_N(R_{j_0}+s_{j_0}\tau_{j_0})$. This is at most $c_5\tau_{j_0}$ for
$j_0$ large,
because $R_{j_0}=\tau_{j_0}j_0^{-q_0}$.

\subsection{Locating points, and comparing two centres}\label{sec:G-compare}

In this subsection we assume that (a), (b), (c) hold at level $j$. Put
\[
G_j^+=\{w\in G_j:|\Psi_j(w)|\le\omega_j-4b_jc_5\tau_j\},\qquad
U_j=\{w\in G_j:|\Psi_j(w)|\le\omega_j-3b_jc_5\tau_j\}.
\]
So $G_j^+\subset U_j\subset G_j^\circ$.

\begin{lemma}[Location]\label{G:loc}
Let $j_0$ be large.

\textup{(i)} Let $w\in G_j^\circ$, $u\in J^{(j)}$ and $|\Ph{j+1}w(u)|\le4c_5\tau_{j+1}$. Then
$|\Ph jw(u)|\le c_5\tau_j/10$, $u\in G_j$, and
\begin{equation}\label{G:Psiu}
|\Psi_j(u)-S_{j,w}(A_{j,w}\Ph{j+1}w(u))|\le\tfrac13\delta_j\tau_j .
\end{equation}
If $w\in G_j^+$, then $u\in U_j$.

\textup{(ii)} Let $w,u\in G_j^\circ$, let $u$ be $w$-regular, and $|\Psi_j(u)-\Psi_j(w)|\le3r_j$. Then
\begin{equation}\label{G:locii}
|\Ph jw(u)|\le Cj^{-3}\tau_{j+1},\quad u\in I_{N(j+1)+4}(w),\quad
|\Ph{j+1}w(u)|\le C_Nj^{-3}\tau_{j+1}\le c_5\tau_{j+1},
\end{equation}
and \eqref{G:Psiu} holds.
\end{lemma}
\begin{proof}
(i) We have $u\in I_{N(j+1)+1}(w)\subset I_{Nj+1}(w)$. By \eqref{G:same} and $C_2\tau_{j+1}\le\tau_j/200$, both
$|\Ph jw(u)|$ and $|A_{j,w}\Ph{j+1}w(u)|$ are at most $4C_2c_5\tau_{j+1}+2C_Ns_j\tau_j\le c_5\tau_j/10$. By (a),
$u\in G_j$
and $|\Psi_j(u)-S_{j,w}(\Ph jw(u))|\le e_j\tau_j$. By \eqref{G:bilip} and \eqref{G:same}, $S_{j,w}(\Ph jw(u))$ and
$S_{j,w}(A_{j,w}\Ph{j+1}w(u))$ differ by at most $b_jC_Ns_j\tau_j$. This proves \eqref{G:Psiu} if the constant
$C_N$ in
$\delta_j$ is large. By (a) for $u$ and $w$, $|\Psi_j(u)-\Psi_j(w)|\le b_jc_5\tau_j/10+2e_j\tau_j\le b_jc_5\tau_j$
for $j_0$
large, which proves the last claim.

(ii) As $3r_j\le R_j$, (c) gives $|\Ph jw(u)|\le c_5\tau_j$. By (a) for $u$ and $w$ and \eqref{G:bilip},
$|\Ph jw(u)|\le b_j(3r_j+2e_j\tau_j)$. Here $b_jr_j\le Cj^{-3}\tau_{j+1}$ by \eqref{G:br}, and
$b_je_j\tau_j\le\jb s_j\tau_j\le j^{-3}\tau_{j+1}$ for $j_0$ large. Now use \eqref{G:iter} with $k=Nj$, once with
$n=N+4$ and
once with $n=N+1$. Finally \eqref{G:Psiu} follows from (i).
\end{proof}

\begin{lemma}[Comparison of two centres]\label{G:comp}
Let $j_0$ be large. Let $w\in G_j^+$ and $w'\in U_j$, and let $u\in J^{(j)}$ be $w$- and $w'$-regular with
\[
|\Ph{j+1}w(u)|\le2c_5\tau_{j+1},\qquad |\Psi_j(u)-\Psi_j(w')|\le3r_j .
\]
\textup{(i)} \ref{G:F5} applies at level $k=N(j+1)$ to $w,w',u$. Let $A'$ be the Poincar\'e map that it gives.

\textup{(ii)} The map (here and in Section~\ref{sec:G-step} the letter $F$, with or without an index, is a map and not the future cone)
\begin{equation}\label{G:Fdef}
F=S_{j,w'}\circ A_{j,w'}\circ A'\circ A_{j,w}^{-1}\circ S_{j,w}^{-1}
\end{equation}
is defined and smooth on $B(\Psi_j(w'),4r_j)$; on this ball $S_{j,w}^{-1}$ and $A_{j,w'}A'A_{j,w}^{-1}S_{j,w}^{-1}$
take values
in $\bar B(0,c_5\tau_j/2)$.

\textup{(iii)} The map $f=F-\id$ satisfies on $B(\Psi_j(w'),3r_j)$
\begin{equation}\label{G:fest}
|D^nf|\le C\bigl(\delta_j\tau_j\rho_j^{-n}+\rho_j^{3-n}l_j\bigr)\quad(n=0,1,2),\qquad |D^3f|\le C\,l_j ,
\end{equation}
where $C$ depends on $d,K,C_0,\alpha,t_0$ only. In particular
\begin{equation}\label{G:fweak}
|D^nf|\le\jb s_j\tau_j^{1-n}\quad(n=0,1,2),\qquad |D^2f|\le C .
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1: location of $u$, and \textup{(i)}.} By Lemma~\ref{G:loc}(i) for $w$, $|\Ph jw(u)|\le c_5\tau_j/10$ and
$u\in U_j\subset G_j^\circ$. So Lemma~\ref{G:loc}(ii) applies to the centre $w'$ and gives
\begin{equation}\label{G:uw'}
|\Ph j{w'}(u)|\le Cj^{-3}\tau_{j+1},\quad u\in I_{N(j+1)+4}(w'),\quad |\Ph{j+1}{w'}(u)|\le C_Nj^{-3}\tau_{j+1}.
\end{equation}
Since $2c_5\le c(4)$, \eqref{G:iter} with $k=N(j+1)$, $n=4$ gives $u\in I_{N(j+1)+4}(w)$. Since $2c_5\le c_2/2$, all
assumptions of \ref{G:F5} hold.

\emph{Step 2: domain.} Let $y\in B(\Psi_j(w'),4r_j)$. By (a) for $u$ and $w$,
$|y-S_{j,w}(\Ph jw(u))|\le7r_j+e_j\tau_j<8r_j$. By \eqref{G:br}, $B(\Ph jw(u),8b_jr_j)\subset B(0,c_5\tau_j/2)$ for
$j_0$
large, so Lemma~\ref{G:dist} gives $y=S_{j,w}(Z)$ with $|Z-\Ph jw(u)|\le8b_jr_j$. Put $X=A_{j,w}^{-1}Z$. By
\eqref{G:same}
and \eqref{G:br},
\begin{equation}\label{G:Xu}
|X-\Ph{j+1}w(u)|\le C_2(8b_jr_j+C_Ns_j\tau_j)\le Cj^{-3}\tau_{j+1},\qquad |X|\le3c_5\tau_{j+1}.
\end{equation}
By \ref{G:F5} at $v=u$, $|A'X-\Ph{j+1}{w'}(u)|\le Cj^{-3}\tau_{j+1}$, and then by \eqref{G:same} for $w'$ and
\eqref{G:uw'}
\[
|A_{j,w'}A'X|\le|\Ph j{w'}(u)|+Cj^{-3}\tau_{j+1}+C_Ns_j\tau_j\le c_5\tau_j/2 .
\]
So $F(y)=S_{j,w'}(A_{j,w'}A'X)$ is defined. This is (ii).

\emph{Step 3: $f$ is small on a fine set.} Let $y$ and $X$ be as in step 2. By \ref{S:A3} at level $N(j+1)$ there
is a generic
$v$ with $|\Ph{j+1}w(v)-X|\le2\sigma_{N(j+1)}\tau_{j+1}\le Cs_{j+1}\tau_{j+1}$. By \eqref{G:Xu},
$|\Ph{j+1}w(v)|\le4c_5\tau_{j+1}$ and
$|\Ph{j+1}w(v)-\Ph{j+1}w(u)|\le Cj^{-3}\tau_{j+1}\le\min(c_4,c_7)\tau_{j+1}$. By \ref{G:F4} for the centres $w$ and
$u$,
$v\in I_{N(j+1)+2}(u)$, and this interval lies in $I_{N(j+1)+1}(w')$ by \ref{G:F1}, since $u\in I_{N(j+1)+2}(w')$ is
$w'$-regular. So \ref{G:F5} applies to $v$:
\begin{equation}\label{G:vw'}
|\Ph{j+1}{w'}(v)-A'\Ph{j+1}w(v)|\le Cs_{j+1}\tau_{j+1}.
\end{equation}
The same inequality for $u$, together with \eqref{G:uw'}, gives
$|\Ph{j+1}{w'}(v)|\le C_Nj^{-3}\tau_{j+1}\le c_5\tau_{j+1}$. Put $y_v=S_{j,w}(A_{j,w}\Ph{j+1}w(v))$. Then
\[
|y_v-y|\le b_jC_2Cs_{j+1}\tau_{j+1}\le\jb s_j\tau_j ,
\]
and \eqref{G:Psiu} for $w$ and $v$ gives $|\Psi_j(v)-y_v|\le\frac13\delta_j\tau_j$. Lemma~\ref{G:loc}(i) also
applies to $w'$
and $v$: $|\Psi_j(v)-S_{j,w'}(A_{j,w'}\Ph{j+1}{w'}(v))|\le\frac13\delta_j\tau_j$. If $y_v\in B(\Psi_j(w'),4r_j)$, then
$F(y_v)=S_{j,w'}(A_{j,w'}A'\Ph{j+1}w(v))$, and by \eqref{G:vw'} and \eqref{G:bilip} this differs from
$S_{j,w'}(A_{j,w'}\Ph{j+1}{w'}(v))$ by at most $b_jC_2Cs_{j+1}\tau_{j+1}\le\frac13\delta_j\tau_j$, if $C_N$ in
$\delta_j$ is
large. Hence
\begin{equation}\label{G:fyv}
|f(y_v)|\le\delta_j\tau_j .
\end{equation}
The points $y_v$ of this kind meet every ball of radius $\jb s_j\tau_j$ contained in $B(\Psi_j(w'),4r_j)$. This
radius is less
than $\frac12\theta_d\rho_j=\frac12\theta_dK^{-N}j^{-q_0-2}\tau_j$ for $j_0$ large.

\emph{Step 4: derivatives.} By Lemma~\ref{G:Hlem}(i), the tensors
$H:=H[S_{j,w}]$ and $H':=H[S_{j,w'}]$ are also those of $S_{j,w}A_{j,w}$ and $S_{j,w'}A_{j,w'}A'$, and composition
with $F$ takes the first of these maps to the second. So \eqref{G:HF} and
\eqref{G:HFF} hold with $H_1=H$, $H_2=H'$, where $|H|,|H'|\le1$ and $|DH|,|DH'|\le l_j$ by (b) and (ii). From
\eqref{G:Fdef}
and \eqref{G:DS}, $|DF|\le Cb_j^2$. Then \eqref{G:HF} gives $|D^2F|\le Cb_j^4$ and \eqref{G:HFF} gives
$|D^3F|\le Cb_j^6l_j$, as $b_j,l_j\ge1$. Apply Lemma~\ref{G:int} to $f$ on balls of radius $r_j/2$ with centres in
$B(\Psi_j(w'),3.5r_j)$. With \eqref{G:fyv},
\[
|Df|\le C(\delta_j\tau_jr_j^{-1}+b_j^6l_jr_j^2)\le\jb s_j\le\tfrac12\quad\text{on }B(\Psi_j(w'),3.5r_j),
\]
because $\delta_j\le\jb s_j$ and $l_jr_j^2\le\jb\tau_j^{\alpha-2}\tau_j^2=\jb s_j$. So $|DF|\le2$ on this ball. We
insert this
in \eqref{G:HF} and \eqref{G:HFF} once more and get, now without powers of $j$,
\[
|D^2F|\le6,\qquad |D^3F|\le10\,l_j+30\le C\,l_j .
\]
Here $D^2F=D^2f$ and $D^3F=D^3f$. Lemma~\ref{G:int} on balls of radius $\rho_j$ with centres in
$B(\Psi_j(w'),3r_j)$ gives
\eqref{G:fest}. Finally $\delta_j\tau_j\rho_j^{-n}\le\jb s_j\tau_j^{1-n}$ and
$\rho_j^{3-n}l_j\le\jb\tau_j^{3-n+\alpha-2}=\jb s_j\tau_j^{1-n}$.
\end{proof}

\subsection{The step from \texorpdfstring{$j$}{j} to \texorpdfstring{$j+1$}{j+1}}\label{sec:G-step}

We assume that (a), (b), (c) hold at level $j$ and construct the objects at level $j+1$. If $U_j$ is empty, put
$J^{(j+1)}=J^{(j)}$ and $G_{j+1}=\emptyset$; there is nothing to prove. (In fact $U_j$ has positive measure, by
Lemma~\ref{G:Gprime}; this is not needed here.)

\emph{Net and partition of unity.} Choose $w_1,w_2,\dots$ in $U_j$ such that the points $a_i=\Psi_j(w_i)$ form a
maximal
$r_j/2$-separated subset of $\Psi_j(U_j)$. This set is finite, since $\Psi_j(U_j)$ is bounded. Let $J^{(j+1)}$ be a
Borel set
of full measure contained in the set of points of $J^{(j)}$ that are $w_i$-regular for all $i$. Let
$\psi:\R^d\to[0,1]$ be
smooth, $\psi=1$ on $B(0,1)$ and $\psi=0$ off $B(0,2)$, and let
\[
\psi_i(y)=\psi((y-a_i)/r_j),\qquad \chi_i=\psi_i\Big/\sum_l\psi_l\quad\text{on }V_j,
\]
where $V_j$ is the open $r_j/2$-neighbourhood of $\Psi_j(U_j)$. Every $y\in V_j$ has distance less than $r_j$ from
some $a_i$,
so $\sum_l\psi_l\ge1$ on $V_j$. At most $C$ of the $\chi_i$ are different from $0$ at a given point, and on $V_j$
\begin{equation}\label{G:chi}
\sum_i\chi_i=1,\quad \sum_iD\chi_i=0,\quad \sum_iD^2\chi_i=0,\quad |D^n\chi_i|\le Cr_j^{-n}\quad(n\le3).
\end{equation}

\emph{The new map, and \textup{(d)}.} Put
\begin{equation}\label{G:Psinew}
\Psi_{j+1}(u)=\sum_i\chi_i(\Psi_j(u))\,S_{j,w_i}\bigl(A_{j,w_i}\Ph{j+1}{w_i}(u)\bigr),\qquad u\in U_j\cap J^{(j+1)},
\end{equation}
\[
G_{j+1}=\{u\in U_j\cap J^{(j+1)}:|\Psi_{j+1}(u)|\le\omega_{j+1}\}.
\]
If $\chi_i(\Psi_j(u))\ne0$, then $|\Psi_j(u)-a_i|\le2r_j$, and Lemma~\ref{G:loc}(ii) applies to the centre $w_i$.
So the $i$th
summand is defined, and by \eqref{G:Psiu} its second factor differs from $\Psi_j(u)$ by at most
$\frac13\delta_j\tau_j$. Since
$\sum\chi_i=1$, (d) holds. We note the inclusion
\begin{equation}\label{G:incl+}
G_{j+1}^\circ\subset G_{j+1}\subset G_j^+ .
\end{equation}
It holds because
$|\Psi_j(w)|\le\omega_{j+1}+\delta_j\tau_j=\omega_j-5b_jc_5\tau_j+\delta_j\tau_j\le\omega_j-4b_jc_5\tau_j$ for
$w\in G_{j+1}$.

\emph{The new maps $S_{j+1,w}$.} Let $w\in G_{j+1}^\circ$. By \eqref{G:incl+} $w\in G_j^+$. For
$|X|<\frac32c_5\tau_{j+1}$ put
$y_X=S_{j,w}(A_{j,w}X)$; this is defined since $|A_{j,w}X|\le c_5\tau_j/10$. By \ref{S:A3} there is a generic
$u_X\in J^{(j+1)}$ with $|\Ph{j+1}w(u_X)-X|\le Cs_{j+1}\tau_{j+1}$. Then $|\Ph{j+1}w(u_X)|\le2c_5\tau_{j+1}$, so
$u_X\in U_j$ by
Lemma~\ref{G:loc}(i), and by \eqref{G:Psiu} and \eqref{G:bilip}
\begin{equation}\label{G:uX}
|\Psi_j(u_X)-y_X|\le\tfrac13\delta_j\tau_j+b_jC_2Cs_{j+1}\tau_{j+1}\le r_j/4 .
\end{equation}
Hence $B(y_X,r_j/4)\subset V_j$. Let $W_w$ be the union of these balls over $|X|<\frac32c_5\tau_{j+1}$, an open
subset of
$V_j$. Let $\mathcal N_w$ be the finite set of those $i$ for which there is an $X$ with $|X|<\frac32c_5\tau_{j+1}$ and
$|y_X-a_i|\le2.5r_j$. For each $i\in\mathcal N_w$ choose one such $X$ and put $u_i=u_X$. Then
$|\Psi_j(u_i)-a_i|\le3r_j$, and $u_i$ is $w$- and $w_i$-regular. So Lemma~\ref{G:comp} applies to $w$, $w'=w_i$ and
$u=u_i$.
Let $A'_i$, $F_i$ and $f_i=F_i-\id$ be the resulting maps. The estimates \eqref{G:fest}, \eqref{G:fweak} hold for
$f_i$ on
$B(a_i,3r_j)$.

If $y\in W_w$ and $\chi_i(y)\ne0$, then $|y-a_i|\le2r_j$ and $y\in B(y_X,r_j/4)$ for some $X$, so $i\in\mathcal
N_w$. We may
therefore define
\begin{equation}\label{G:Ydef}
\begin{gathered}
Y(y)=\sum_i\chi_i(y)F_i(y)=y+\sum_i\chi_i(y)f_i(y)\quad(y\in W_w),\\
S_{j+1,w}=Y\circ S_{j,w}\circ A_{j,w}\quad\text{on }B(0,\tfrac32c_5\tau_{j+1}).
\end{gathered}
\end{equation}

\emph{The estimate in \textup{(a)} at level $j+1$.} Let $u\in J^{(j+1)}$ with $|X|\le c_5\tau_{j+1}$, where
$X=\Ph{j+1}w(u)$; $u=w$ is allowed. Put $y=y_X$. By Lemma~\ref{G:loc}(i), $u\in U_j$ and
$|\Psi_j(u)-y|\le\frac13\delta_j\tau_j\le r_j/100$. Let $i$ be an index with $\chi_i(\Psi_j(u))\ne0$ or
$\chi_i(y)\ne0$. Then
$|y-a_i|\le2.5r_j$ and $|\Psi_j(u)-a_i|\le2.5r_j$. So $i\in\mathcal N_w$, and by Lemma~\ref{G:loc}(ii) for the
centre $w_i$,
$u\in I_{N(j+1)+4}(w_i)$. We claim that
\begin{equation}\label{G:uAi}
|\Ph{j+1}{w_i}(u)-A'_iX|\le Cs_{j+1}\tau_{j+1}.
\end{equation}
By \ref{G:F5} this holds if $|X-\Ph{j+1}w(u_i)|\le c_7\tau_{j+1}$. Now $|\Psi_j(u)-\Psi_j(u_i)|\le6r_j$, so by (a) and
\eqref{G:bilip} $|\Ph jw(u)-\Ph jw(u_i)|\le b_j(6r_j+2e_j\tau_j)$, and by \eqref{G:same}
\[
|X-\Ph{j+1}w(u_i)|\le C_2\bigl(6b_jr_j+2b_je_j\tau_j+2C_Ns_j\tau_j\bigr)\le Cj^{-3}\tau_{j+1}\le c_7\tau_{j+1}.
\]
This proves the claim. Since $F_i(y)=S_{j,w_i}(A_{j,w_i}A'_iX)$, \eqref{G:uAi} and \eqref{G:bilip} give
\[
|S_{j,w_i}(A_{j,w_i}\Ph{j+1}{w_i}(u))-F_i(y)|\le b_jC_2Cs_{j+1}\tau_{j+1}.
\]
We insert this in \eqref{G:Psinew} and subtract $S_{j+1,w}(X)=Y(y)=\sum_i\chi_i(y)F_i(y)$. As $\sum_i\chi_i=1$ at
both points,
\begin{equation}\label{G:noacc}
\Psi_{j+1}(u)-S_{j+1,w}(X)=O(b_js_{j+1}\tau_{j+1})+\sum_i\bigl[\chi_i(\Psi_j(u))-\chi_i(y)\bigr]f_i(y).
\end{equation}
By \eqref{G:chi} and \eqref{G:fweak} the sum is at most
\[
Cr_j^{-1}\,\delta_j\tau_j\cdot\jb s_j\tau_j\le\jb s_j^2\,\tau_{j+1}\le s_{j+1}\tau_{j+1},
\]
because $s_j^2/s_{j+1}=K^{N\alpha}s_j$ decreases exponentially. Since $b_j\le C_bj^p$,
\begin{equation}\label{G:aerr}
|\Psi_{j+1}(u)-S_{j+1,w}(X)|\le(C\,C_bj^p+1)s_{j+1}\tau_{j+1}\le\Cs(j+1)^ps_{j+1}\tau_{j+1}=e_{j+1}\tau_{j+1}
\end{equation}
by the choice of $\Cs$ in (O6). \emph{There is no term that contains $e_j$ linearly.} The error $e_j$ enters only
through
$\delta_j$ in the last sum, where it is multiplied by $\jb s_j$. So errors do not accumulate.

\emph{\textup{(b)} at level $j+1$: the tensor $H$.} All functions are taken at $y\in W_w$; only the indices $i$ with
$\chi_i\ne0$ near $y$ matter, and for them $|y-a_i|\le2r_j$. By \eqref{G:chi}, \eqref{G:fweak} and
$r_j^{-1}\le\jb\tau_j^{-1}$,
\begin{equation}\label{G:Y}
\begin{aligned}
DY&=1+\sum_i(\chi_iDf_i+f_i\otimes D\chi_i)=1+O(\jb s_j),\\
D^2Y&=\sum_i\bigl(\chi_iD^2f_i+2D\chi_i\odot Df_i+f_i\,D^2\chi_i\bigr)=O(\jb\tau_j^{\alpha-1}),
\end{aligned}
\end{equation}
where $2(D\chi\odot Df)(\xi,\zeta)=D\chi(\xi)Df\zeta+D\chi(\zeta)Df\xi$. So $Y$ is a smooth local diffeomorphism,
and so is
$S_{j+1,w}$. Let $H=H[S_{j,w}]$ and $H_i=H[S_{j,w_i}]$. Since $S_{j+1,w}=Y\circ(S_{j,w}A_{j,w})$, \eqref{G:HF} gives
\begin{equation}\label{G:Mdef}
H[S_{j+1,w}](Y(y))(DY\,\cdot,DY\,\cdot)=D^2Y+DY\,H=:\mathcal M(y).
\end{equation}
(Until injectivity is known, the left side is read as in Definition~\ref{G:Hdef}.) Also by \eqref{G:HF}, applied to
$F_i$,
\begin{equation}\label{G:Ti}
\mathcal T_i:=H_i(F_i)(DF_i\,\cdot,DF_i\,\cdot)=D^2F_i+DF_i\,H=D^2f_i+H+Df_i\,H .
\end{equation}
Since $DY=\sum_i(\chi_iDF_i+f_i\otimes D\chi_i)$, \eqref{G:Y} and \eqref{G:Ti} give
\begin{equation}\label{G:M}
\mathcal M=\sum_i\chi_i\mathcal T_i+\mathcal E,\qquad
\mathcal E=\sum_i\bigl(f_i\,D\chi_i(H)+2D\chi_i\odot Df_i+f_i\,D^2\chi_i\bigr),
\end{equation}
where $f\,D\chi(H)(\xi,\zeta)=D\chi(H(\xi,\zeta))f$. The values of $F_i$ lie in $S_{j,w_i}(\bar B(0,c_5\tau_j))$ by
Lemma~\ref{G:comp}(ii), so $|\mathcal T_i|\le(1+|Df_i|)^2h_j$. Hence the first sum in \eqref{G:M} is an average of
tensors of
norm at most $(1+\jb s_j)h_j$, and $|\mathcal E|\le\jb\tau_j^{\alpha-1}$ by \eqref{G:fweak}. Since $DY^{-1}=1+O(\jb
s_j)$,
\begin{equation}\label{G:hstep}
|H[S_{j+1,w}]|\le(1+\jb s_j)h_j+\jb\tau_j^{\alpha-1}.
\end{equation}
Let $q_2$ be the largest of the exponents hidden in \eqref{G:hstep} and in \eqref{G:Tstep} below. They depend on
$d$ and $p$
only. Then $|H[S_{j+1,w}]|\le h_{j+1}$.

\emph{\textup{(b)} at level $j+1$: the linear part.} Let $L$ be the linear part of $A_{j,w}$, so
$L_w^{(j+1)}=L_w^{(j)}L$ by
\eqref{G:Ldef}. Put $y_0=S_{j,w}(A_{j,w}0)$. By $|A_{j,w}0|\le C_Ns_j\tau_j$, \eqref{G:Y} and \eqref{G:DS},
\begin{equation}\label{G:Tstep}
DS_{j+1,w}(0)=DY(y_0)\,DS_{j,w}(A_{j,w}0)\,L=(1+O(\jb s_j))\,T_{j,w}L_w^{(j)}L=T_{j+1,w}L_w^{(j+1)},
\end{equation}
where $T_{j+1,w}=(1+O(\jb s_j))T_{j,w}$. The new factors stand on the left and the Lorentz maps on the right, so
the boosts do
not enter $T$. We get $|T_{j+1,w}-1|\le\nu_j+j^{q_2}s_j=\nu_{j+1}$. The bound for $L_w^{(j+1)}$ is
\eqref{G:Lbound}. So
Lemma~\ref{G:dist} applies at level $j+1$, and $S_{j+1,w}$ is injective on $\bar B(0,c_5\tau_{j+1})$.

\emph{\textup{(b)} at level $j+1$: the derivative of $H$.} By \eqref{G:Ti} and $\sum_iD\chi_i=0$,
\begin{equation}\label{G:DM}
D\Bigl(\sum_i\chi_i\mathcal T_i\Bigr)=\sum_i\chi_iD\mathcal T_i+\sum_iD\chi_i\otimes(D^2f_i+Df_i\,H).
\end{equation}
The term $H$ in $\mathcal T_i$, which is not small, has dropped out of the last sum. We have
$|D\mathcal T_i|\le|DF_i|^3l_j+2|H_i||D^2F_i||DF_i|\le(1+\jb s_j)l_j+C$. Differentiating $\mathcal E$ and using
$|H|\le1$,
$|DH|\le l_j$, $r_j\le1$, we find
\begin{equation}\label{G:DMbound}
|D\mathcal M|\le(1+\jb s_j)l_j+C
+C\max_i\bigl(r_j^{-1}|D^2f_i|+r_j^{-2}|Df_i|+r_j^{-3}|f_i|+r_j^{-1}|f_i|\,l_j\bigr).
\end{equation}
Now the sharp form \eqref{G:fest} is used. As $\rho_j=j^{-2}r_j$,
\[
r_j^{-1}|D^2f_i|+r_j^{-2}|Df_i|+r_j^{-3}|f_i|\le C\bigl(j^4\delta_j\tau_jr_j^{-3}+j^{-2}l_j\bigr).
\]
Since $\delta_j\le C_N(\Cs+C_b)j^ps_j\le2C_N\Cs j^ps_j$ and $r_j^{-3}=K^{3N}j^{3q_0}\tau_j^{-3}$,
\[
j^4\delta_j\tau_jr_j^{-3}\le 2C_NK^{3N}\Cs\,j^{\,p+3q_0+4}\,s_j\tau_j^{-2}=2C_NK^{3N}\Cs\,j^{\,q_1}\tau_j^{\alpha-2}.
\]
The constant $C_N'$ is a multiple of $C_NK^{3N}$ with a factor from (O1); it depends neither on $\Cs$ nor on $\Css$. Further $r_j^{-1}|f_i|\le\jb s_j\le j^{-2}$. Let
$B=DY^{-1}$.
By \eqref{G:Mdef}, $H[S_{j+1,w}](Y)=\mathcal M(B\,\cdot,B\,\cdot)$, and $|DB|\le|B|^2|D^2Y|\le C$, $|\mathcal M|\le
C$.
Differentiating, we get $|DH[S_{j+1,w}]|\le(1+\jb s_j)|D\mathcal M|+C$. All terms $C$ are at most $Cj^{-2}l_j$, since
$l_j\ge j^5$, and $\jb s_j\le j^{-2}$. Altogether
\begin{equation}\label{G:lstep}
\begin{aligned}
|DH[S_{j+1,w}]|&\le(1+Cj^{-2})\,l_j+C_N'\Cs\,j^{\,q_1}\tau_j^{\alpha-2}\\
&=\Css\Bigl[j^{\,q_1+1}+Cj^{\,q_1-1}+\frac{C_N'\Cs}{\Css}\,j^{\,q_1}\Bigr]\tau_j^{\alpha-2}.
\end{aligned}
\end{equation}
Here $C$ comes from (O1), $C_N'$ from (O5), and $\Css\ge C_N'\Cs$ by (O7). If $j_0\ge C$, the bracket is at most
$j^{q_1+1}+2j^{q_1}\le(j+1)^{q_1+1}$, because $q_1+1\ge2$. Since $\alpha\le2$,
$\tau_j^{\alpha-2}\le\tau_{j+1}^{\alpha-2}$.
Hence
\begin{equation}\label{G:lclose}
|DH[S_{j+1,w}]|\le\Css(j+1)^{q_1+1}\tau_{j+1}^{\alpha-2}=l_{j+1}.
\end{equation}

\emph{The case $\alpha=2$.} Then $\tau_j^{\alpha-2}=1$ for all $j$, and this factor gives no growth. Estimate
\eqref{G:lstep}
reads
\[
|DH[S_{j+1,w}]|\le\Css\bigl[j^{q_1+1}+Cj^{q_1-1}+j^{q_1}\bigr]\le\Css(j+1)^{q_1+1},
\]
and the induction closes through the exponent alone: the increment of $j^{q_1+1}$ is at least $(q_1+1)j^{q_1}$.
This is why
$l_j$ carries the power $q_1+1$ and not $q_1$. The bound for the third derivatives is then a power of $j$, that is,
a power of
$\log(1/\tau_j)$.

So (b) holds at level $j+1$.

\emph{Membership in \textup{(a)} at level $j+1$.} Let $u$ be as in (a) at level $j+1$. By \eqref{G:aerr} for $u$
and $w$ and
\eqref{G:bilip} at level $j+1$,
$|\Psi_{j+1}(u)-\Psi_{j+1}(w)|\le b_{j+1}c_5\tau_{j+1}+2e_{j+1}\tau_{j+1}\le2b_{j+1}c_5\tau_{j+1}$. As $w\in
G_{j+1}^\circ$,
$|\Psi_{j+1}(u)|\le\omega_{j+1}$; and $u\in U_j\cap J^{(j+1)}$ was shown above. So $u\in G_{j+1}$.

\emph{\textup{(c)} at level $j+1$.} Let $u,w\in G_{j+1}^\circ$, let $u$ be $w$-regular and
$|\Psi_{j+1}(u)-\Psi_{j+1}(w)|\le R_{j+1}$. By \eqref{G:incl+}, $u,w\in G_j^\circ$. Since
$R_{j+1}=\tau_{j+1}(j+1)^{-q_0}\le r_j$, (d) gives $|\Psi_j(u)-\Psi_j(w)|\le r_j+2\delta_j\tau_j\le3r_j$. By
Lemma~\ref{G:loc}(ii), $|\Ph{j+1}w(u)|\le c_5\tau_{j+1}$.

This completes the induction and the proof of Proposition~\ref{G:prop}.\qed

\section{The limit metric, the measure and the order}\label{sec:G-limit}

We keep the notation of Section~\ref{sec:gluing}, with $w_0\in J_0$ and $j_0$ large. We show that the image of the
limit map
$\Psi$ fills a ball, that the push-forwards of $\eta$ under the maps $S_{j,w}$ converge to a metric $g$ of class
$C^{1,\beta}$,
and that $\Psi$ carries the measure and the order of $J$ to those of $g$. This proves the first three parts of
Theorem~\ref{S:thm}.

\subsection{The limit map has dense image}\label{sec:G-dense}

Let $J^{(\infty)}=\bigcap_jJ^{(j)}$, a set of full measure, and
\[
G'=\{u\in G_{j_0}\cap J^{(\infty)}:|\Psi_{j_0}(u)|\le\omega/3\},\qquad B_0=B(0,\omega/4).
\]

\begin{lemma}\label{G:Gprime}
Let $j_0$ be large.

\textup{(i)} On $G_j$ we have $|\Psi_j-\Psi_{j_0}|\le\omega/400$. The set $G'$ is contained in $G_j^+$ for every
$j\ge j_0$.
The limit $\Psi=\lim_j\Psi_j$ exists on $G'$, and there
\begin{equation}\label{G:Psilim}
|\Psi-\Psi_j|\le\jb s_j\tau_j,\qquad |\Psi-\Psi_{j_0}|\le\omega/400 .
\end{equation}

\textup{(ii)} Let $w\in G'$, and let $u\in G'$ be $w$-regular with $|\Psi(u)-\Psi(w)|\le2r_j$. Then \eqref{G:locii}
holds. If
$u\in G'$ and $|\Ph jw(u)|\le c_5\tau_j$, then
\begin{equation}\label{G:PsiS}
|\Psi(u)-S_{j,w}(\Ph jw(u))|\le\jb s_j\tau_j .
\end{equation}

\textup{(iii)} Let $w\in G'$, $|\Psi_{j_0}(w)|\le\omega/3-\omega/20$ and $|a-\Psi(w)|\le4r_j$. Almost every $u$ with
$|\Ph jw(u)|\le c_5\tau_j$ and $|S_{j,w}(\Ph jw(u))-a|\le r_j$ lies in $G'$, and the set of $u\in G'$ with
$|\Psi(u)-a|<r_j/8$ has positive measure.

\textup{(iv)} For every non-empty open set $W\subset B_0$ the set of $u\in G'$ with $\Psi(u)\in W$ has positive
measure. So if
$G''$ is a subset of full measure of $G'$, then $\Psi(G'')\cap B_0$ is dense in $B_0$.
\end{lemma}
\begin{proof}
(i) By (d), $|\Psi_j-\Psi_{j_0}|\le\sum_{i\ge j_0}\delta_i\tau_i\le\omega/400$ on $G_j$ for $j_0$ large, since
$\omega=c'K^N\tau_{j_0}$ and $\delta_i\le i^{\bullet}s_i$. Let $u\in G'\cap G_j$. Then
$|\Psi_j(u)|\le\omega/3+\omega/400\le\omega/2-4\omega/100\le\omega_j-4b_jc_5\tau_j$ by \eqref{G:omega}, so $u\in
G_j^+$. Hence
$u\in U_j\cap J^{(j+1)}$, and $|\Psi_{j+1}(u)|\le\omega/3+\omega/400+\delta_j\tau_j\le\omega_{j+1}$, so $u\in
G_{j+1}$. By induction
$G'\subset G_j^+$ for all $j$. The sums $\sum_{i\ge j}\delta_i\tau_i$ are at most $\jb s_j\tau_j$.

(ii) For $j_0$ large, \eqref{G:Psilim} gives $|\Psi_j(u)-\Psi_j(w)|\le3r_j$, and $u,w\in G_j^\circ$. Use
Lemma~\ref{G:loc}(ii).
The second claim is (a) with \eqref{G:Psilim}, as $e_j\le\jb s_j$.

(iii) By (a) for $u=w$, $|S_{j,w}(0)-a|\le5r_j$. As $b_jr_j\le Cj^{-3}\tau_{j+1}$, Lemma~\ref{G:dist} shows that
$B(a,r_j)$ lies
in the image of $\bar B(0,c_5\tau_j/2)$. Let $u\in J^{(\infty)}$ with $|\Ph jw(u)|\le c_5\tau_j$ and
$|S_{j,w}(\Ph jw(u))-a|\le r_j$. By (a),
$u\in G_j\subset G_{j_0}$ and $|\Psi_j(u)-a|\le r_j+e_j\tau_j$. With (i),
\[
|\Psi_{j_0}(u)|\le|\Psi_j(u)|+\tfrac{\omega}{400}\le|\Psi(w)|+6r_j+\tfrac{\omega}{400}\le|\Psi_{j_0}(w)|+6r_j+\tfrac{\omega}{200}\le\tfrac\omega3
\]
for $j_0$ large, since $r_j\le\tau_{j_0}j_0^{-q_0}$. So $u\in G'$. Let $X=S_{j,w}^{-1}(a)$. By \ref{S:A3} the set
of $u$ with
$|\Ph jw(u)-X|\le C s_j\tau_j$ has positive measure. For almost all of them $u\in G'$, and
$|\Psi(u)-a|\le b_jCs_j\tau_j+\jb s_j\tau_j<r_j/8$ by \eqref{G:PsiS} and \eqref{G:bilip}.

(iv) Let $\Sigma$ be the closed support of the image under $\Psi$ of the measure $\mu$ restricted to $G'$. We show
$B_0\subset\Sigma$. By \ref{S:A3} for $\Phi_{k_0,w_0}$ and $\omega\le c_2t_{k_0}/2$, the set of $u\in G'$ with
$|\Psi_{j_0}(u)|\le\omega/100$ has positive measure. So $\Sigma$ contains a point $a_*$ with $|a_*|\le\omega/50$.
Suppose that some
$a\in B_0$ is not in $\Sigma$. On the segment from $a$ to $a_*$, which lies in $B_0$, the function
$\dist(\cdot,\Sigma)$ is
continuous, positive at $a$ and $0$ at $a_*$. So for some large $j$ there is a point $a'$ on it with
$\dist(a',\Sigma)=r_j/2$.
Let $a_1\in\Sigma$ with $|a'-a_1|=r_j/2$; then $|a_1|\le\omega/4+r_j$. There is $w\in G'$ with
$|\Psi(w)-a_1|\le r_j/8$, and then $|\Psi_{j_0}(w)|\le\omega/4+2r_j+\omega/400\le\omega/3-\omega/20$. As
$|a'-\Psi(w)|\le r_j$, (iii) shows that $B(a',r_j/8)$ contains $\Psi(u)$ for a set of positive measure of $u\in
G'$. So its closure
meets $\Sigma$, a contradiction to $\dist(a',\Sigma)=r_j/2$.
\end{proof}

\subsection{The push-forwards of the flat metric}\label{sec:G-pushforward}

For $w\in G'$ let
\[
g_{j,w}=(DR)^T\eta\,DR,\qquad R=S_{j,w}^{-1},
\]
on the image of $\bar B(0,c_5\tau_j)$ under $S_{j,w}$. This is the push-forward of $\eta$ by $S_{j,w}$.

\begin{lemma}\label{G:gj}
Let $j_0$ be large and $w\in G'$. The metric $g_{j,w}$ is defined on a neighbourhood of $\bar B(\Psi(w),4r_j)$. On
its domain
\begin{equation}\label{G:gjbounds}
|g_{j,w}-\eta|\le\tfrac12,\qquad |Dg_{j,w}|\le C,\qquad |D^2g_{j,w}|\le\jb s_j/\tau_j^2 .
\end{equation}
\end{lemma}
\begin{proof}
By (a) and \eqref{G:Psilim}, $|S_{j,w}(0)-\Psi(w)|\le\jb s_j\tau_j$, and $b_jr_j$ is small compared with $\tau_j$,
so the first claim
follows from Lemma~\ref{G:dist}. By \eqref{G:DS}, $DR=(L_w^{(j)})^{-1}T_{j,w}^{-1}(1+O(b_j\tau_j))$. Since
$(L^{-1})^T\eta L^{-1}=\eta$ for $L\in\Lor$,
\begin{equation}\label{G:cancel}
g_{j,w}=(1+O(b_j\tau_j))^T\,(T_{j,w}^{-1})^T\eta\,T_{j,w}^{-1}\,(1+O(b_j\tau_j)).
\end{equation}
The Lorentz factor $L_w^{(j)}$ has cancelled. From $|T_{j,w}-1|\le1/10$ we get $|T_{j,w}^{-1}-1|\le1/9$, so the
middle term differs from
$\eta$ by at most $2/9+1/81<1/4$, and $|g_{j,w}-\eta|\le1/2$ for $j_0$ large. Differentiating $R\circ S_{j,w}=\id$
twice gives
$D^2R=-DR\,H$ with $H=H[S_{j,w}]$. Hence
\begin{equation}\label{G:Dg}
D_\zeta g_{j,w}(\xi,\xi')=-g_{j,w}(H(\xi,\zeta),\xi')-g_{j,w}(\xi,H(\xi',\zeta)).
\end{equation}
With $|H|\le1$ and $|DH|\le l_j$ this gives $|Dg_{j,w}|\le C$ and
$|D^2g_{j,w}|\le C(l_j+1)\le\jb\tau_j^{\alpha-2}=\jb s_j/\tau_j^2$.
\end{proof}

\begin{lemma}\label{G:limpt}
Let $j_0$ be large. \textup{(i)} For $w\in G'$ the limit $g_w=\lim_jg_{j,w}(\Psi(w))$ exists, and
$|g_w-g_{j,w}(\Psi(w))|\le\jb s_j$.

\textup{(ii)} Let $w,w'\in G'$, let $w'$ be $w$-regular and $|\Psi(w)-\Psi(w')|\le2r_j$. Then
$|g_{w'}-g_{j,w}(\Psi(w'))|\le\jb s_j$.
\end{lemma}
\begin{proof}
(i) We have $w\in G_{j+1}^\circ$. By \eqref{G:Ydef}, $S_{j+1,w}=Y\circ S_{j,w}\circ A_{j,w}$ near $0$, and
$A_{j,w}$ preserves $\eta$. So
$g_{j+1,w}(Y(y))(DY\,\cdot,DY\,\cdot)=g_{j,w}(y)$. Take $y=S_{j,w}(A_{j,w}0)$. Since $|A_{j,w}0|\le C_Ns_j\tau_j$,
(a) for $u=w$ at the
levels $j$ and $j+1$ and \eqref{G:Psilim} show that $y$ and $Y(y)=S_{j+1,w}(0)$ are within $\jb s_j\tau_j$ of
$\Psi(w)$. Also
$|DY-1|\le\jb s_j$ by \eqref{G:Y}. With \eqref{G:gjbounds},
$|g_{j+1,w}(\Psi(w))-g_{j,w}(\Psi(w))|\le\jb s_j$. Sum over the levels from $j$ on.

(ii) By Lemma~\ref{G:Gprime}(ii), $|\Ph{j+1}w(w')|\le c_5\tau_{j+1}$. We have $w\in G_j^+$ and $w'\in U_j$. So
Lemma~\ref{G:comp} applies to $w$, $w'$ and $u=w'$. The map $F$ in \eqref{G:Fdef} satisfies
\[
g_{j,w'}(F(y))(DF\,\cdot,DF\,\cdot)=g_{j,w}(y),
\] since Poincar\'e maps preserve $\eta$. Take $y=\Psi_j(w')$. By
\eqref{G:fweak}
$|F(y)-y|\le\jb s_j\tau_j$ and $|DF(y)-1|\le\jb s_j$, so with \eqref{G:gjbounds} and \eqref{G:Psilim}
$|g_{j,w'}(\Psi(w'))-g_{j,w}(\Psi(w'))|\le\jb s_j$. Use (i) for $w'$.
\end{proof}

\subsection{A criterion for H\"older continuous derivatives}\label{sec:G-camp}

The following lemma is used with $m=1$ for the metric and with $m=2$ for the changes of coordinates. It is a
criterion of
Campanato type on a dense set. In its proof we verify the compatibility conditions of Whitney's extension theorem.
On an open ball
they give the regularity directly, and the extension theorem itself is not needed.

\begin{lemma}\label{G:camp}
Let $m\in\{1,2\}$. Let $B\subset\R^d$ be an open ball of radius $\varrho$, $Z\subset B$, $\mathcal V$ a
finite-dimensional normed space and
$f:Z\to\mathcal V$. For $z\in Z$ let $Z_z\subset Z$ be such that $z\in Z_z$ and $Z_z\cap Z_{z'}$ is dense in $B$
for all $z,z'\in Z$. Let
$j_1\ge j_0$, $2r_{j_1}\le\varrho$, $q\ge0$, $M<\infty$, and suppose that for all $z\in Z$ and $j\ge j_1$ there is
a polynomial
$P_{j,z}$ of degree at most $m$ with
\begin{equation}\label{G:camphyp}
|f-P_{j,z}|\le\kappa_j:=j^q\tau_j^{\,m-1+\alpha}\quad\text{on }Z_z\cap B(z,2r_j),
\end{equation}
and $|D^nP_{j_1,z}(z)|\le M$ for $n\le m$. Then $f$ extends to a map in $C^{m,\beta}(B)$ for every
$\beta<\alpha-1$. Its $C^{m,\beta}$ norm is
finite, and for $z\in Z$, $j\ge j_1$, $n\le m$,
\begin{equation}\label{G:campconv}
|D^nf(z)-D^nP_{j,z}(z)|\le C_\beta r_j^{\,m+\beta-n}.
\end{equation}
Here $C_\beta$ does not depend on $z$ and $j$.
\end{lemma}
\begin{proof}
Fix $\beta\in(0,\alpha-1)$. In this proof $C_\beta$ may depend on everything except points of $B$ and $j$. Since
$r_j=K^{-N}j^{-q_0}\tau_j$, we have $\kappa_j\le C_\beta r_j^{m+\beta}$, and $r_j\le2^{q_0}K^Nr_{j+1}$.

If $a\in B$ and $0<r\le\varrho$, then $B\cap B(a,r)$ contains a ball of radius $r/2$: move $a$ by $r/2$ towards the
centre of $B$, or to
the centre if that is nearer. All norms on the space of polynomials of degree at most $m$ are equivalent. So, by
scaling, if $P$ is such a polynomial and $|P|\le\kappa$ on a dense subset of
$B\cap B(a,r)$, then
\begin{equation}\label{G:markov}
|D^nP|\le C\kappa r^{-n}\quad\text{on }B(a,r),\qquad n\le m .
\end{equation}

\emph{Step 1: the jets.} Let $z\in Z$ and $j\ge j_1$. On $Z_z\cap B(z,2r_{j+1})$ we have
$|P_{j+1,z}-P_{j,z}|\le\kappa_j+\kappa_{j+1}$. By \eqref{G:markov},
$|D^n(P_{j+1,z}-P_{j,z})(z)|\le C_\beta r_j^{m+\beta-n}$. The exponent is at least $\beta>0$ and $r_j$ decreases
geometrically, so the limits
$a^n(z)=\lim_jD^nP_{j,z}(z)$ exist, $n\le m$, with
\begin{equation}\label{G:jets}
|a^n(z)-D^nP_{j,z}(z)|\le C_\beta r_j^{\,m+\beta-n},\qquad |a^n(z)|\le M+C_\beta .
\end{equation}
Since $z\in Z_z$, $a^0(z)=f(z)$. Let $T_z$ be the polynomial of degree at most $m$ with $D^nT_z(z)=a^n(z)$ for
$n\le m$. Expanding
$T_z-P_{j,z}$ at $z$ we get from \eqref{G:jets}
\begin{equation}\label{G:TP}
|D^n(T_z-P_{j,z})|\le C_\beta r_j^{\,m+\beta-n}\quad\text{on }B(z,2r_j),\qquad n\le m .
\end{equation}

\emph{Step 2: the compatibility conditions.} We claim that for all $z,z'\in Z$ and $n\le m$
\begin{equation}\label{G:whitney}
|D^nT_z(z')-a^n(z')|\le C_\beta|z-z'|^{\,m+\beta-n}.
\end{equation}
If $|z-z'|>r_{j_1}$, this follows from the bound in \eqref{G:jets}. Otherwise, for $z\ne z'$, let $j\ge j_1$ with
$r_{j+1}<|z-z'|\le r_j$. Then $B(z',r_j)\subset B(z,2r_j)$, and on the set $Z_z\cap Z_{z'}\cap B(z',r_j)$, which is
dense in
$B\cap B(z',r_j)$, $|P_{j,z}-P_{j,z'}|\le2\kappa_j$. By \eqref{G:markov}
$|D^n(P_{j,z}-P_{j,z'})(z')|\le C_\beta r_j^{m+\beta-n}$. With \eqref{G:TP} at the point $z'$ for $z$, and
\eqref{G:jets} for $z'$, the left
side of \eqref{G:whitney} is at most $C_\beta r_j^{m+\beta-n}$, and $r_j\le2^{q_0}K^N|z-z'|$.

\emph{Step 3: extension.} By \eqref{G:whitney} and the bound in \eqref{G:jets} the functions $a^n$, $n\le m$, are
uniformly
continuous on $Z$: $|a^n(z')-a^n(z)|\le C_\beta|z-z'|$ for $n<m$ and $|a^m(z')-a^m(z)|\le C_\beta|z-z'|^\beta$.
Extend them
continuously to $B$, and define $T_z$ for $z\in B$ with the extended functions. Then \eqref{G:whitney} holds for all
$z,z'\in B$. For $n=0$ it reads $a^0(z')=a^0(z)+a^1(z)(z'-z)+\dots+O(|z-z'|^{m+\beta})$, so $a^0$ is differentiable
in $B$ with derivative $a^1$. If $m=2$, \eqref{G:whitney} for $n=1$ reads
$a^1(z')=a^1(z)+a^2(z)(z'-z)+O(|z-z'|^{1+\beta})$, so $a^1$ is differentiable with derivative $a^2$.
Since $a^m$ is bounded and H\"older continuous with exponent $\beta$, $a^0\in C^{m,\beta}(B)$. It extends $f$, and
\eqref{G:campconv} is
\eqref{G:jets}. The extension does not depend on $\beta$.
\end{proof}

\subsection{The metric}\label{sec:G-metric}

\begin{proposition}\label{G:metric}
Let $j_0$ be large. There is a unique continuous $g$ on $B_0$ with $g(\Psi(w))=g_w$ for all $w\in G'$ with
$\Psi(w)\in B_0$. It is of class $C^{1,\beta}(B_0)$ for every
$\beta<\alpha-1$, $|g-\eta|\le1/2$, so $g$ is a Lorentzian metric, and $e_0$ is timelike. For $w\in G'$ with
$\Psi(w)\in B_0$
\begin{equation}\label{G:ggj}
|g-g_{j,w}|\le\jb s_j\qquad\text{on }B(\Psi(w),2r_j)\cap B_0 .
\end{equation}
\end{proposition}
\begin{proof}
\emph{$g_w$ depends on $\Psi(w)$ only.} Let $w_1,w_2\in G'$ and $\Psi(w_1)=\Psi(w_2)=a\in B_0$. Let
$0<\epsilon\le2r_j$. By
Lemma~\ref{G:Gprime}(iv) there is $w'\in G'$ that is $w_1$- and $w_2$-regular with $|\Psi(w')-a|\le\epsilon$. By
Lemma~\ref{G:limpt} and
\eqref{G:gjbounds}, for $n=1,2$,
\[
|g_{w'}-g_{w_n}|\le|g_{w'}-g_{j,w_n}(\Psi(w'))|+C\epsilon+|g_{j,w_n}(a)-g_{w_n}|\le\jb s_j+C\epsilon .
\]
Hence $|g_{w_1}-g_{w_2}|\le\jb s_j+C\epsilon$. Let first $\epsilon\to0$ and then $j\to\infty$.

\emph{Regularity.} Let $Z=\Psi(G')\cap B_0$ and $f(\Psi(w))=g_w$. For each $z\in Z$ choose one $w(z)\in G'$ with
$\Psi(w(z))=z$, and let
\[
Z_z=\{z\}\cup\{\Psi(u):u\in G'\text{ is }w(z)\text{-regular}\}\cap B_0 .
\]
For $z,z'\in Z$ almost every $u\in G'$ is both $w(z)$- and $w(z')$-regular, so $Z_z\cap Z_{z'}$ is dense in $B_0$ by
Lemma~\ref{G:Gprime}(iv). Let $P_{j,z}$ be the first Taylor polynomial of $g_{j,w(z)}$ at $z$. On $B(z,2r_j)$, by
\eqref{G:gjbounds},
\begin{equation}\label{G:taylor1}
|g_{j,w(z)}-P_{j,z}|\le\jb\frac{s_j}{\tau_j^2}\,r_j^2\le\jb s_j .
\end{equation}
With Lemma~\ref{G:limpt}(ii), and (i) at $z$ itself, $|f-P_{j,z}|\le\jb s_j=\jb\tau_j^{\alpha}$ on $Z_z\cap
B(z,2r_j)$. This is
\eqref{G:camphyp} with $m=1$ and $j_1=j_0$. Also $|P_{j,z}(z)|,|DP_{j,z}(z)|\le C$ by \eqref{G:gjbounds}. So
Lemma~\ref{G:camp} gives the extension
$g\in C^{1,\beta}(B_0)$. It is the only continuous one since $Z$ is dense, and $|g-\eta|\le1/2$ by continuity. Then
$g(e_0,e_0)\le-1/2$ and $g(v,v)\ge|v|^2/2$ for
$v\perp e_0$, so $g$ has signature $(-,+,\dots,+)$. Finally \eqref{G:ggj} holds on the dense subset $Z_z\cap
B(z,2r_j)$ for $w=w(z)$, and $w(z)$ may be any
given $w$ with $\Psi(w)=z$; so it holds on $B(\Psi(w),2r_j)\cap B_0$ by continuity.
\end{proof}

The step \eqref{G:taylor1} is the one where the bound for the third derivatives of $S_{j,w}$ enters. The condition $\alpha>1$ is used in two places: in
the summability of $j^{q_2}\tau_j^{\alpha-1}$ in \eqref{G:hnu}, and in Lemma~\ref{G:camp}, which needs an exponent $\beta\in(0,\alpha-1)$. We orient
$(B_0,g)$ in time by $e_0$.

\subsection{The measure}\label{sec:G-measure}

\begin{lemma}\label{G:measure}
Let $j_0$ be large. On $B_0$ the image under $\Psi$ of the restriction of $\mu$ to $G'$ is $\vol_g$, where
$\vol_g=|\det g|^{1/2}\dd X$.
\end{lemma}
\begin{proof}
Let $a\in B_0$ and let $j$ be so large that $5r_j\le\omega/100$. By Lemma~\ref{G:Gprime}(iv) there is $w\in G'$
with $\Psi(w)\in B_0$ and
$|\Psi(w)-a|\le s_j\tau_j$. Put $S=S_{j,w}$ and
$\mathcal D_j=\{u\in G':|\Psi(u)-a|<r_j\}$. For almost every $u\in\mathcal D_j$, Lemma~\ref{G:Gprime}(ii) gives
$|\Ph jw(u)|\le c_5\tau_j$ and \eqref{G:PsiS}.
Conversely, by Lemma~\ref{G:Gprime}(iii), almost every $w$-regular $u$ with $S(\Ph jw(u))\in B(a,r_j)$ lies in $G'$
and satisfies \eqref{G:PsiS}. So there is
$\epsilon_j\le\jb s_j\tau_j$ such that, up to null sets,
\[
\{u:\Ph jw(u)\in S^{-1}B(a,r_j-\epsilon_j)\}\subset\mathcal D_j\subset\{u:\Ph jw(u)\in S^{-1}B(a,r_j+\epsilon_j)\}.
\]
These sets $S^{-1}B$ lie in $B(0,c_5\tau_j)\subset B(0,c_2\tau_j)$. By \ref{S:A3} and \eqref{G:bilip},
$\mu(\mathcal D_j)$ lies between the volumes of $S^{-1}B(a,r_j-\epsilon_j')$ and $S^{-1}B(a,r_j+\epsilon_j')$, with
$\epsilon_j'=\epsilon_j+Cb_js_j\tau_j\le\jb s_j\tau_j$. Since $|\det DS^{-1}|=|\det g_{j,w}|^{1/2}$, these volumes
are integrals of
$|\det g_{j,w}|^{1/2}$ over the balls $B(a,r_j\mp\epsilon_j')$. By \eqref{G:gjbounds} and \eqref{G:ggj},
$|\det g_{j,w}(y)|^{1/2}=|\det g(a)|^{1/2}+o(1)$ on $B(a,2r_j)$ as $j\to\infty$, uniformly in $a$ (compare both
sides at $\Psi(w)$). Since $\epsilon_j'/r_j\to0$,
\begin{equation}\label{G:dens}
\mu(\mathcal D_j)=|B(a,r_j)|\,\bigl(|\det g(a)|^{1/2}+o(1)\bigr),\quad\text{uniformly in }a\in B_0 .
\end{equation}
Let $m$ be the image measure on $B_0$. If $r_{j+1}\le r<r_j$ and $j$ is large, \eqref{G:dens} gives
$m(B(a,r)\cap B_0)\le\mu(\mathcal D_j)\le Cr_j^d\le C'r^d$ with $C'$ depending on $N$, because
$r_j\le2^{q_0}K^Nr_{j+1}$. A null set in $B_0$ can be covered by
balls with centres in $B_0$ and arbitrarily small total volume, so $m$ is absolutely continuous. By Lebesgue's
differentiation theorem its density at almost every
$a\in B_0$ is $\lim_jm(B(a,r_j))/|B(a,r_j)|=|\det g(a)|^{1/2}$.
\end{proof}

\subsection{The order}\label{sec:G-order}

We collect some simple facts on $(B_0,g)$. If $v$ is causal for $g$ at some point, then $0\ge
g(v,v)\ge\eta(v,v)-|v|^2/2$, so $|\bar v|^2\le3(v^0)^2$ and
\begin{equation}\label{G:cone2}
|v|\le2|v^0| .
\end{equation}
If $|\bar v|\le|v^0|/2$, $v\ne0$, then $g(v,v)\le-\frac12(v^0)^2+\frac32|\bar v|^2<0$, so $v$ is timelike. Hence
$X^0$ is a time function; a timelike curve can be parametrised by $X^0$, and its Euclidean
length is at most twice the difference of $X^0$ at its ends. The relation $\ll$ of $(B_0,g)$ is open: given a
timelike curve $\gamma$ from $a$ to $b$ one can
replace a short piece at each end by a segment to $a'$ near $a$, $b'$ near $b$. Moreover $(B_0,g)$ is strongly
causal. For $a\in B_0$ and small $\epsilon>0$
let $W=\{X:a-\epsilon e_0\ll X\ll a+\epsilon e_0\}$. This is an open neighbourhood of $a$, contained in
$B(a,5\epsilon)$ by \eqref{G:cone2}, and
a timelike curve with both ends in $W$ stays in $W$ by transitivity.

Put $G_\infty=\{u\in G':\Psi(u)\in B_0\}$.

\begin{lemma}[Reading displacements]\label{G:read}
Let $w,v\in G_\infty$ and $|X|\le c_5\tau_j$, where $X=\Ph jw(v)$. Let $\Delta=\Psi(v)-\Psi(w)$. Then
\begin{equation}\label{G:readeq}
|\Delta|\le\jb\tau_j,\qquad |g_{\Psi(w)}(\Delta,\Delta)+Q(X)|\le\jb\tau_j^3 ,
\end{equation}
where $g_a$ is the value of $g$ at $a$. For every $q\ge0$ there is $j(q)$, independent of $w$ and $v$, such that if
$j\ge j(q)$ and $Q(X)\ge j^{-q}\tau_j^2$, then $X\in\inter F$ if and only if $\Delta^0>0$.
\end{lemma}
\begin{proof}
By \eqref{G:PsiS} for $v$ and for $w$, $\Delta=S_{j,w}(X)-S_{j,w}(0)+O(\jb s_j\tau_j)$. By \eqref{G:DS}, averaged
over the segment from $0$ to $X$,
\begin{equation}\label{G:DeltaX}
\Delta=(1+O(b_j|X|))\,DS_{j,w}(0)X+O(\jb s_j\tau_j).
\end{equation}
Here $|DS_{j,w}(0)X|\le b_jc_5\tau_j$, and $g_{j,w}(S_{j,w}(0))(DS_{j,w}(0)X,DS_{j,w}(0)X)=\eta(X,X)=-Q(X)$. By
Lemma~\ref{G:limpt}(i) and \eqref{G:gjbounds},
$|g_{j,w}(S_{j,w}(0))-g_{\Psi(w)}|\le\jb s_j$. Inserting \eqref{G:DeltaX}, the error in \eqref{G:readeq} is at most
$\jb(\tau_j^3+s_j\tau_j^2)$, and $s_j=\tau_j^\alpha\le\tau_j$.

Let $Q(X)\ge j^{-q}\tau_j^2$. Then $\varepsilon X\in\inter F$ with $\varepsilon=1$ or $\varepsilon=-1$. Put
$\xi=\varepsilon L_w^{(j)}X\in\inter F$. Then
$|\xi|\le\sqrt2\,\xi^0$ and $|\xi|\ge|X|/b_j\ge j^{-q/2}\tau_j/b_j$. As $|T_{j,w}-1|\le1/10$,
$(T_{j,w}\xi)^0\ge(1-\sqrt2/10)\xi^0$, and $|T_{j,w}\xi|\le2\xi^0$. By
\eqref{G:DeltaX}, $\varepsilon\Delta^0\ge\frac12\xi^0-\jb s_j\tau_j$ for $j$ large, which is positive for $j$
large. So $\varepsilon$ is the sign of $\Delta^0$.
\end{proof}

\begin{lemma}\label{G:order1}
For almost every pair $x,y$ in $G_\infty$: $\Psi(x)\ll\Psi(y)$ in $(B_0,g)$ implies $x<y$. Hypothesis $\hCh$ is not
used.
\end{lemma}
\begin{proof}
Let $\gamma:[0,T]\to B_0$ be a future timelike piecewise $C^1$ curve from $\Psi(x)$ to $\Psi(y)$, parametrised by
$X^0$ up to a constant. By compactness $g(\gamma',\gamma')\le-c_\gamma<0$, for
both one-sided derivatives at the break points. Let $j$ be large, $h=r_j/10$, and choose nodes
$0=\theta_0<\dots<\theta_n=T$, $n\ge2$, with spacings in $[h/2,h]$, that include
the break points. On each $[\theta_i,\theta_{i+1}]$ the derivative $\gamma'$ is uniformly continuous, uniformly in
$i$, so the chord
$\Delta_i=\gamma(\theta_{i+1})-\gamma(\theta_i)$ satisfies, for $j$ large,
\begin{equation}\label{G:chord}
g_{\gamma(\theta_i)}(\Delta_i,\Delta_i)\le-\tfrac18c_\gamma h^2,\qquad \Delta_i^0\ge h/2,\qquad |\Delta_i|\le2h .
\end{equation}
Choose $u_0=x$, $u_1,\dots,u_{n-1}$, $u_n=y$, one after the other, such that $u_i\in G_\infty$,
$|\Psi(u_i)-\gamma(\theta_i)|\le s_j\tau_j$ and $u_{i+1}$ is $u_i$-regular. This is possible for almost every pair
$x,y$: by
Lemma~\ref{G:Gprime}(iv) each $u_i$, $0<i<n$, can be chosen from a set of positive measure; almost every choice is
$u_{i-1}$-regular; and for almost every $y$ the point $y$ is $u_{n-1}$-regular for almost every
$u_{n-1}$, by \ref{G:F1}.

Let $0\le i<n$ and $\Delta=\Psi(u_{i+1})-\Psi(u_i)$. Then $|\Delta-\Delta_i|\le2s_j\tau_j$ and $|\Delta|\le r_j$.
By Lemma~\ref{G:Gprime}(ii) $X=\Ph j{u_i}(u_{i+1})$ is defined and
$|X|\le c_5\tau_j$. By \eqref{G:readeq}, \eqref{G:chord} and the Lipschitz continuity of $g$,
\[
Q(X)\ge-g_{\Psi(u_i)}(\Delta,\Delta)-\jb\tau_j^3\ge\tfrac18c_\gamma h^2-C(s_j\tau_jh+s_j\tau_j
h^2)-\jb\tau_j^3\ge\tfrac1{16}c_\gamma h^2
\]
for $j$ large, because $h=\frac1{10}K^{-N}j^{-q_0}\tau_j$. This is at least $j^{-2q_0-1}\tau_j^2$ for $j$ large,
and $\Delta^0>0$, so $X\in\inter F$ by
Lemma~\ref{G:read}. Hence $\Vf(0,X)=\kd^{\,d}Q(X)^{d/2}\ge j^{-d(q_0+1)}\tau_j^d\ge\sigma_{Nj}\tau_j^d$ for $j$
large. Since $\Ph j{u_i}(u_i)=0$, \ref{S:A5} for the chart at $u_i$ gives $u_i<u_{i+1}$. So
$x=u_0<u_1<\dots<u_n=y$.
\end{proof}

\begin{lemma}\label{G:order2}
Assume $\hCh$. If $j_0$ is large, there is an integer $m_0\ge k_0+2$, $m_0\ge k_{w_0}$, such that almost every
point of $I_{m_0}(w_0)$ lies in $G_\infty$ with $|\Psi|<\omega/32$, and for almost every pair $x<y$ in
$I_{m_0}(w_0)$ we have
$\Psi(x)\ll\Psi(y)$ in $(B_0,g)$.
\end{lemma}
\begin{proof}
By \ref{S:A4} for $\Phi_{k_0,w_0}$ and the points $u$ and $w_0$, $|\Psi_{j_0}(u)|\le
C(t_{m_0}+\sigma_{k_0}t_{k_0})$ for $w_0$-regular $u\in I_{m_0}(w_0)$. Let $m_0-k_0$ be a large constant, depending
on $c'$ and the constants
in (O1), and then $j_0$ large; the right side is at most $\omega/64$. So almost every $u\in I_{m_0}(w_0)$ lies in
$G'$, and $|\Psi(u)|\le\omega/64+\omega/400$.

For almost every pair $x<y$ in $I_{m_0}(w_0)$ there are $c>0$, infinitely many $k$, and for each of them a set of
positive measure of chains $x=x_0<\dots<x_n=y$ as in Definition~\ref{def:Ch}. All $x_i$ lie in
$I_{m_0}(w_0)$, because $x$ and $y$ do. For almost every pair $x,y$ and almost every such chain, all $x_i$ lie in
$G_\infty$ and $x_i$ is $x_{i-1}$-regular, $1\le i\le n$, by \ref{G:F1} and Fubini's theorem. Fix such a chain for
a large $k$ and put $u=x_{i-1}$, $v=x_i$, so $v\in I_k(u)$ and
$V(u,v)\ge ct_k^d$.

Let $n_2\ge1$ be a constant and $j$ the largest integer with $Nj+n_2\le k$. By \ref{S:A4} for the chart at $u$ of
level $Nj$ and the points $v,u\in I_k(u)$, $X=\Ph ju(v)$ satisfies
$|X|\le C(t_k+\sigma_{Nj}\tau_j)\le C(K^{-n_2}+\sigma_{Nj})\tau_j\le c_5\tau_j$, if $n_2$ is large, depending on
$C$ and $c_5$ only, and $k$ is large. Also $t_k\ge K^{-(n_2+N)}\tau_j$. By \ref{S:A6},
\[
\Vf(0,X)\ge V(u,v)-C\tau_j^{\alpha/d}\tau_j^d\ge\bigl(cK^{-d(n_2+N)}-C\tau_j^{\alpha/d}\bigr)\tau_j^d .
\]
So for $k$ large $X\in\inter F$ and $Q(X)\ge c''\tau_j^2$, where $c''>0$ depends on $c$, $N$ and the constants, but
not on $k$. By Lemma~\ref{G:read}, for $k$ large, $\Delta=\Psi(v)-\Psi(u)$ satisfies $\Delta^0>0$ and
$g_{\Psi(u)}(\Delta,\Delta)\le-c''\tau_j^2/2$, $|\Delta|\le\jb\tau_j$. Along the segment from $\Psi(u)$ to
$\Psi(v)$ the metric differs from $g_{\Psi(u)}$ by at most $C|\Delta|$, which changes the value on
$(\Delta,\Delta)$ by at most $C|\Delta|^3\le\jb\tau_j^3$. So for $k$ large this segment is a future timelike curve.
It lies in $B(0,\omega/32)$. The segments for $i=1,\dots,n$ form a future timelike piecewise $C^1$ curve from
$\Psi(x)$ to $\Psi(y)$.
\end{proof}

\subsection{Injectivity}\label{sec:G-inj}

\begin{lemma}\label{G:inj}
Let $(J,<,\mu)$ be almost twin-free. There is a null set off which $\Psi$ is injective on $G_\infty$. Hypothesis
$\hCh$ is not used.
\end{lemma}
\begin{proof}
For $z'\in J$ let
\[
A_{z'}=\{u\in G_\infty:z'<u\},\qquad O_{z'}=\{a\in B_0:\mu\{u_1\in A_{z'}:\Psi(u_1)\ll a\}>0\}.
\]
Since $\ll$ is open, $a\mapsto\mu\{u_1\in A_{z'}:\Psi(u_1)\ll a\}$ is lower semicontinuous by Fatou's lemma, so
$O_{z'}$ is open. We show
\begin{equation}\label{G:futures}
A_{z'}=\{u\in G_\infty:\Psi(u)\in O_{z'}\}\quad\text{up to a null set, for every }z'\in J .
\end{equation}

Let $u\in G_\infty$ with $\Psi(u)\in O_{z'}$. Off a null set of $u$, Lemma~\ref{G:order1} holds for $(u_1,u)$ for
almost every $u_1$. So there is $u_1\in A_{z'}$ with $\Psi(u_1)\ll\Psi(u)$ and $u_1<u$.
Then $z'<u_1<u$, and $u\in A_{z'}$.

Conversely, for almost every $u\in A_{z'}$ the point $\Psi(u)$ lies in the support of the image of $\mu|_{A_{z'}}$.
Let $a=\Psi(u)+\epsilon e_0\in B_0$. The set $\{b\in B_0:b\ll a\}$ is an open neighbourhood of $\Psi(u)$, so
$a\in O_{z'}$. Let $\epsilon\to0$: $\Psi(u)\in\cl O_{z'}$. It remains to see that $\partial O_{z'}\cap B_0$ is a
Lebesgue null set, because then, by Lemma~\ref{G:measure}, $\Psi(u)\in O_{z'}$ for almost every $u\in A_{z'}$. Let
$F'=\{v:|\bar v|<v^0/2\}$. Vectors in $F'$ are future timelike for $g$, and $B_0$ is convex, so $a\in O_{z'}$
implies $(a+F')\cap B_0\subset O_{z'}$. If $a\in\partial O_{z'}\cap B_0$, then there are points of $O_{z'}$ as near
to $a$ as we like, so $(a+F')\cap B_0\subset O_{z'}$. Two points of
$\partial O_{z'}\cap B_0$ on a line parallel to $e_0$ would differ by a vector of $F'$, and the later one would lie
in the open set $O_{z'}$, which is disjoint from $\partial O_{z'}$. So each such line meets $\partial O_{z'}\cap
B_0$ in at most one point, and this set is null by Fubini's theorem. This proves \eqref{G:futures}.

The set $\{(z',a):a\in O_{z'}\}$ is measurable by Fubini's theorem. So \eqref{G:futures} implies: off a null set of
$u\in G_\infty$, for almost every $z'\in J$, $z'<u$ if and only if $\Psi(u)\in O_{z'}$. By reversal of time there
are open sets
$O^-_{z'}$ such that, off a null set of $u$, for almost every $z'$, $u<z'$ if and only if $\Psi(u)\in O^-_{z'}$.
Let $u,v$ be outside these null sets with $\Psi(u)=\Psi(v)$. Then $u$ and $v$ have the same past and the same
future in $J$ up to null sets. Since $J$ is almost
twin-free, $u=v$ off a further null set.
\end{proof}

\subsection{End of the proof of Theorem~\ref{S:thm}, parts (1) to (3)}\label{sec:G-end}

Let $z\in J_0$; almost every point of $J$ is of this kind. Carry out the construction with $w_0=z$. Let $k\ge k_z$
be given, and let $m_0$ be as in Lemma~\ref{G:order2}. Put $m=\max(m_0,k)$. By \hRi{} the intervals $(x_m(z),z)$
and $(z,y_m(z))$ have positive measure. Choose generic points $x_0$ in the first and
$y_0$ in the second one, and let
\[
J'=(x_0,y_0),\qquad P_0=\Psi(x_0),\quad Q_0=\Psi(y_0),\qquad U'=\{X\in B_0:P_0\ll X\ll Q_0\}.
\]
Then $z\in J'\subset I_m(z)\subset I_k(z)\cap I_{m_0}(z)$, and almost every point of $J'$ lies in $G_\infty$. As
$(x_0,y_0)$ is a generic pair in $I_{m_0}(z)$ with $x_0<y_0$, Lemma~\ref{G:order2} gives $P_0\ll Q_0$.

\emph{Compactness.} We have $|P_0|,|Q_0|<\omega/32$. If $X\in U'$, a timelike curve from $P_0$ through $X$ to $Q_0$
has Euclidean length at most $2(Q_0^0-P_0^0)\le\omega/8$ by \eqref{G:cone2}. So
$|X|\le\omega/32+\omega/8<\omega/6$, and the closure of $U'$ is a compact subset of
$B_0=B(0,\omega/4)$.

\emph{The metric on $U'$.} $U'$ is open, since $\ll$ is open, and not empty, since $P_0\ll Q_0$. A timelike curve
in $B_0$ between two points of $U'$ stays in $U'$, so the relation $\ll$ of $(U',g)$ is the restriction of that of
$(B_0,g)$, and $(U',g)$ is strongly causal. With Proposition~\ref{G:metric} this proves \ref{S:thm3}.

\emph{The set $J'$.} For almost every $u\in G_\infty$ we have $u\in J'$ if and only if $\Psi(u)\in U'$. Indeed, if
$u\in J'$, then $u\in I_{m_0}(z)$ and $\Psi(u)\in U'$ by Lemma~\ref{G:order2}, because $x_0,y_0$ are generic; if
$\Psi(u)\in U'$, then $x_0<u<y_0$ by Lemma~\ref{G:order1}. By
Lemma~\ref{G:measure}, $\Psi$ carries $\mu|_{J'}$ to $\vol_g$ on $U'$. This is \ref{S:thm1}. In particular
$\mu(J')=\vol_g(U')>0$. Lemmas~\ref{G:order1} and~\ref{G:order2} give \ref{S:thm2}. The map $\Psi$ is measurable
for the completion of $\mu$, hence Borel after removal of a null set, and by Lemma~\ref{G:inj}
injective after removal of a null set. The image of a Borel set under an injective Borel map is a Borel set, so the
image of $\Psi$ contains a Borel set of full measure in $U'$.

\emph{Without $\hCh$.} Take $G=G_\infty$ and the metric $g$ on $B_0$. By the first paragraph of the proof of
Lemma~\ref{G:order2}, which does not use $\hCh$, $G_\infty$ contains the interval $I_{m_0}(z)$ up to a null set.
Lemmas~\ref{G:measure}, \ref{G:order1} and~\ref{G:inj} give the remaining
claims. This proves Theorem~\ref{S:thm} except for \ref{S:thm4} and \ref{S:thm5}, which are proved in
Propositions~\ref{G:coord} and~\ref{G:curv}.\qed

\section{Boosts, coordinate changes, curvature}\label{sec:G-compl}

This section completes the proof of Theorem~\ref{S:thm}. We show that the boosts between the charts at one point
are bounded, that
two charts of the construction differ by a map of class $C^{2,\beta}$, and that the curvature of $g$ is a
well-defined distribution.
Throughout, $J$ satisfies all hypotheses of Theorem~\ref{S:thm}, including $\hCh$, and $\Psi:J'\to U'$, $g$, $B_0$,
$z=w_0$, $m_0$ are as in Section~\ref{sec:G-end}.

\subsection{Small intervals and small balls}

\begin{lemma}\label{G:inside}
For almost every $w\in J'$ there is $m_1(w)$ with $I_m(w)\subset J'$ for all $m\ge m_1(w)$. Moreover, for every
$w\in G_\infty$:

\textup{(i)} for every $n\ge k_w$ there is $\epsilon>0$ such that almost every $u\in G_\infty$ with
$|\Psi(u)-\Psi(w)|<\epsilon$ lies in $I_n(w)$;

\textup{(ii)} the essential supremum of $|\Psi(u)-\Psi(w)|$ over $u\in I_m(w)$ tends to $0$ as $m\to\infty$.
\end{lemma}
\begin{proof}
For almost every $w\in J'$ we have $P_0\ll\Psi(w)\ll Q_0$, and $w$ is $z$-regular. The set of $\zeta\in U'$ with
$P_0\ll\zeta\ll\Psi(w)$ is open and not empty. By Lemma~\ref{G:measure} and \ref{S:thm2} $V(x_0,w)>0$. We have
$J'\subset I_{m_0}(z)\subset\mathcal Q:=I_{m_0-1}(z)$. For $m\ge m_0$ a point $u$ with $x_0<u<w$ that does not
satisfy $u<x_m(w)$ lies in $\mathcal Q$, and $u<y_m(w)$. So by \ref{G:F1}
\[
V(x_0,w)-V(x_0,x_m(w))\le\mu(\mathcal Q)\,s_{\mathcal Q}(I_m(w))\le\mu(\mathcal Q)\,Kt_m/t_{m_0-1}.
\]
For $m$ large $V(x_0,x_m(w))>0$, hence $x_0<x_m(w)$. In the same way $y_m(w)<y_0$. So $I_m(w)\subset J'$.

(i) Take $j$ with $Nj+1\ge n$ and $\epsilon=2r_j$. For almost every such $u$, Lemma~\ref{G:Gprime}(ii) shows that
$\Ph jw(u)$ is defined, so $u\in I_{Nj+1}(w)\subset I_n(w)$.
(ii) Let $j$ be given. By \ref{S:A4} there is $n_2$ with $|\Ph jw(u)|\le C(t_m+\sigma_{Nj}\tau_j)\le c_5\tau_j$ for
all $w$-regular $u\in I_m(w)$, $m\ge Nj+n_2$, if $j$ is large. By (a), \eqref{G:bilip}, and Lemma~\ref{G:Gprime}(i)
in the form $|\Psi-\Psi_j|\le\jb s_j\tau_j$, we get
$|\Psi(u)-\Psi(w)|\le\jb\tau_j$ for almost every such $u$. (Almost every such $u$ lies in $G'$: $\Psi_j(u)$ is
within $\jb\tau_j$ of $\Psi_j(w)$, and $|\Psi_{j_0}(u)|\le|\Psi_j(u)|+\omega/400\le\omega/3$ for $j$ large, as
$|\Psi(w)|<\omega/4$.)
\end{proof}

\subsection{The boosts are bounded}

\begin{proposition}\label{G:bdd}
Under the hypotheses of Theorem~\ref{S:thm}, for almost every $w\in J'$ and every $k\ge\max(k_*,k_w)$
\[
\sup_{m\ge k}|L_{k,m}(w)|<\infty .
\]
\end{proposition}

So the power of $m/k$ in Proposition~\ref{S:boost} is an artefact of the a priori argument. The cancellation in
\eqref{G:cancel} is what makes it harmless before this is known. The proposition is not used elsewhere in the proof.

\begin{proof}
Let $w\in J'$ be generic, $m_1=m_1(w)$ from Lemma~\ref{G:inside}, and $I=I_{m_1}(w)\subset J'$. In this proof
$C_w,c_w>0$ depend on $w$ and the whole construction, and $C,c$ on $d$ and on the $C^1$ norm of $g$ on $B_0$
(Proposition~\ref{G:metric}).

\emph{Claim.} There is $C_w$ such that for all large $m$ and almost every pair $u<v$ in $I_m(w)$,
$|\Psi(u)-\Psi(v)|\le C_wt_m$.

\emph{Reduction to volumes.} Let $u<v$ be a generic pair in $I_m(w)$, $m>m_1$, $a=\Psi(u)$, $b=\Psi(v)$. Then $a\ll
b$ by \ref{S:thm2}. A point $\zeta'\in I$ with $\zeta'<v$, $\zeta'\not<u$ satisfies $\zeta'<y_m(w)$,
$\zeta'\not<x_m(w)$. By \ref{G:F1} with $u=w$, and by \ref{S:thm1}, \ref{S:thm2},
\begin{equation}\label{G:sweep}
\vol_g\{\zeta\in\Psi(I):\zeta\ll b,\ \zeta\not\ll a\}=\mu\{\zeta'\in I:\zeta'<v,\ \zeta'\not<u\}\le\mu(I)Kt_m/t_{m_1}.
\end{equation}
By Lemma~\ref{G:inside}(i), $\Psi(I)$ contains a ball $B(\Psi(w),c_w)\subset U'$ up to a null set.

\emph{Coordinates.} Since $|\eta^{-1}g_{\Psi(w)}-1|\le1/2$, the matrix $(\eta^{-1}g_{\Psi(w)})^{-1/2}$ is defined
by the power series; it and its inverse have norm at most $C$, and it is self-adjoint for $\eta$, so it carries
$\eta$ to $g_{\Psi(w)}$. It is within $\sqrt2-1$ of the
identity, so it maps $e_0$ to a future vector. In the corresponding affine coordinates $\Psi(w)=0$, $g(0)=\eta$,
and $e_0$ is future timelike. We use these coordinates from now on. Let $0<\ell\le1$ be small; it will be fixed
depending on $w$. By Lemma~\ref{G:inside}(ii) we may take $m$ so large that
$|a|,|b|\le\ell^2$. A timelike curve between two points of $B(0,5\ell)$ has length at most $C\ell$ by
\eqref{G:cone2}. So it stays in a ball $B(0,C\ell)\subset U'$, on which $|g-\eta|\le C\ell$. On this ball future
timelike vectors satisfy
$|\bar v|\le(1+C\ell)v^0$, and vectors with $|\bar v|<(1-C\ell)v^0$ are future timelike.

\emph{Graphs.} For $|\xi|\le2\ell$, $\xi\in\R^{d-1}$, let $f_a(\xi)=\sup\{s\in[-4\ell,4\ell]:(s,\xi)\ll a\}$, and
define $f_b$ in the same way. By the bounds for the cones, with $|a|\le\ell^2$,
\begin{equation}\label{G:fa}
|f_a(\xi)+|\xi||\le C\ell^2,\qquad |f_b(\xi)+|\xi||\le C\ell^2 .
\end{equation}
Since $e_0$ is timelike and $\ll$ is open, for $|s|\le4\ell$ we have $(s,\xi)\ll a$ if and only if $s<f_a(\xi)$,
and $f_a$ is lower semicontinuous. Since $a\ll b$, $f_a\le f_b$. Let $\mathcal A=\{|\xi|<\ell\}$. The points
$(s,\xi)$ with $\xi\in\mathcal A$ and $f_a(\xi)\le s<f_b(\xi)$ are $\ll b$ and not $\ll a$, and they lie in
$B(0,2\ell)$, which for $\ell\le\ell_0(w)$ lies in
$\Psi(I)$ up to a null set. By \eqref{G:sweep}
\begin{equation}\label{G:intf}
\int_{\mathcal A}(f_b-f_a)\,\dd\xi\le C_wt_m .
\end{equation}

\emph{Shift.} Let $\Delta=b-a$, so $|\Delta|\le2\ell^2$. We claim that for $|\xi|\le\ell+2\ell^2$
\begin{equation}\label{G:shift}
f_b(\xi+\bar\Delta)\ge f_a(\xi)+\Delta^0-C\ell|\Delta| .
\end{equation}
Let $s<f_a(\xi)$ be close to $f_a(\xi)$, and let $\gamma$ be a timelike curve from $(s,\xi)$ to $a$, parametrised
by time, $\theta\in[s,a^0]$. Then $|\gamma'|\le2$ and $a^0-s\le C\ell$. Put
$\varkappa(\theta)=C_4|\Delta|(a^0-\theta)$ and $\tilde\gamma=\gamma+\Delta-\varkappa e_0$. Then
$|\tilde\gamma-\gamma|\le(1+C_4C\ell)|\Delta|$ and $\tilde\gamma'=\gamma'+C_4|\Delta|e_0$. For $\ell$ small
$g(\gamma',e_0)\le-\frac12$ near $0$, $g(e_0,e_0)<0$, and $g$ is Lipschitz. So
\[
g_{\tilde\gamma}(\tilde\gamma',\tilde\gamma')\le g_{\tilde\gamma}(\gamma',\gamma')-C_4|\Delta|\le
g_\gamma(\gamma',\gamma')+C(1+C_4C\ell)|\Delta|-C_4|\Delta|<0,
\]
if $C_4$ is a large constant and then $\ell$ is small. So $\tilde\gamma$ is future timelike. It ends at
$a+\Delta=b$ and starts at $(s+\Delta^0-\varkappa(s),\xi+\bar\Delta)$, and $\varkappa(s)\le C\ell|\Delta|$. Let
$s\to f_a(\xi)$.

\emph{Conclusion of the claim.} For $\xi\in\mathcal A$ use \eqref{G:shift} at $\xi-\bar\Delta$:
\[
\int_{\mathcal A}(f_b-f_a)\,\dd\xi\ge|\mathcal A|(\Delta^0-C\ell|\Delta|)+\int_{\mathcal
A}\bigl(f_a(\xi-\bar\Delta)-f_a(\xi)\bigr)\dd\xi .
\]
The last integral is $\int_{\mathcal A_1}f_a-\int_{\mathcal A_2}f_a$ with $\mathcal A_1=(\mathcal
A-\bar\Delta)\setminus\mathcal A$ and $\mathcal A_2=\mathcal A\setminus(\mathcal A-\bar\Delta)$. These sets have
equal volume, at most $C|\Delta|\ell^{d-2}$, and lie in
$\{||\xi|-\ell|\le2\ell^2\}$, where $f_a=-\ell+O(\ell^2)$ by \eqref{G:fa}. So the main terms cancel, and the
integral is at least $-C\ell^2|\Delta|\ell^{d-2}$. Since $a\ll b$, $\Delta^0\ge|\Delta|/2$ for $\ell$ small; and
$|\mathcal A|=c\ell^{d-1}$. Hence
\[
\int_{\mathcal A}(f_b-f_a)\,\dd\xi\ge c\,\ell^{d-1}|\Delta|\bigl(\tfrac12-C\ell\bigr)-C\ell^{d}|\Delta|\ge
c\,\ell^{d-1}|\Delta|
\]
for $\ell$ small. Fix such an $\ell=\ell(w)$. With \eqref{G:intf}, $|\Delta|\le C_wt_m$. This is the claim, in the
original coordinates too.

\emph{The boosts.} Let $j$ be large. By \ref{S:A3} there are generic $w$-regular $u,v\in I_{Nj+1}(w)$ with $\Ph
jw(u)$ and $\Ph jw(v)$ within $Cs_j\tau_j$ of $-\frac14c_5\tau_je_0$ and $\frac14c_5\tau_je_0$. By \ref{S:A5}
$u<v$. By \eqref{G:PsiS} and \eqref{G:DS}, averaged over a segment,
\[
|\Psi(v)-\Psi(u)|\ge\tfrac12|DS_{j,w}(0)e_0|\,\tfrac12c_5\tau_j-\jb s_j\tau_j\ge c\,c_5|L_w^{(j)}|\tau_j-\jb
s_j\tau_j,
\]
since $|T_{j,w}^{-1}|\le2$ and $|L_w^{(j)}e_0|\ge|L_w^{(j)}|/2$. By the claim with $m=Nj+1$ the left side is at
most $C_w\tau_j$. So $|L_w^{(j)}|\le C_w$ for all $j\ge j_0$. By \eqref{G:Ldef},
$L_{k_0+1,Nj}(w)=(L_w^0)^{-1}L_w^{(j)}$ is bounded in $j$. Any $L_{k,m}(w)$ with $k$ fixed
differs from such a product by a fixed finite number of factors, and fewer than $N$ further ones, each of norm at
most $C_1$ and with inverse of norm at most $C_1$. So $\sup_m|L_{k,m}(w)|<\infty$.
\end{proof}

\subsection{Coordinate changes}

Let $\Psi:J'\to U'$ and $\hat\Psi:\hat J'\to\hat U'$ be two charts given by the construction, for the same family
of intervals $I_k(w)$. All choices may be different: the base points, the integers $N$ and $\hat N$, the starting
levels and all other constants, the couplings
that define the charts $\Phi_{k,w}$, the maps $\mathsf A_{i,w}$, the nets and the partitions of unity. Objects of
the second construction carry a hat.

\begin{proposition}\label{G:coord}
Suppose that $E=J'\cap\hat J'$ has positive measure. There are open sets $O\subset U'$, $\hat O\subset\hat U'$ such
that, up to null sets,
\[
E=\{u\in J':\Psi(u)\in O\},\qquad \hat\Psi(u)\in\hat O\ \text{ for }u\in E ,
\]
and a diffeomorphism $\vartheta:O\to\hat O$ such that $\hat\Psi=\vartheta\circ\Psi$ almost everywhere on $E$ and
$\vartheta^*\hat g=g$. For every $\beta<\alpha-1$, $\vartheta$ and $\vartheta^{-1}$ are of class $C^{2,\beta}$ on
balls whose closure lies in $O$, respectively $\hat O$.
\end{proposition}

\begin{proof}
\emph{Step 1: the domain.} Almost every $w\in E$ has the following property: $I_m(w)\subset J'\cap\hat J'=E$ for
large $m$, by Lemma~\ref{G:inside} for both charts, and $\Psi(w)\in U'$; so by Lemma~\ref{G:inside}(i) there is a
ball $B(\Psi(w),\epsilon_w)\subset U'$ such that almost every $u\in G_\infty$ with $\Psi(u)$ in this ball lies in
$E$. Let
$O$ be the union of these balls over all such $w$. It is open and a countable union of such balls, so almost every
$u\in G_\infty$ with $\Psi(u)\in O$ lies in $E$; and $\Psi(u)\in O$ for almost every $u\in E$. Let $E_1\subset E$
be a set of full measure in $E$ such that all $u\in E_1$ lie in
$G_\infty\cap\hat G_\infty$, $\Psi(u)\in O$ and $\hat\Psi(u)\in\hat U'$, and both $\Psi$ and $\hat\Psi$ are
injective on $E_1$ (Lemma~\ref{G:inj}). By Lemma~\ref{G:measure}, $\Psi(E'')$ is dense in $O$ for every $E''\subset
E_1$ of full measure. Define $f:\Psi(E_1)\to\R^d$ by $f(\Psi(u))=\hat\Psi(u)$.

\emph{Step 2: levels.} For $j\ge j_0$ let $\hat\jmath$ be the least integer with $\hat N\hat\jmath\ge Nj$, and put
$k=Nj$, $\hat k=\hat N\hat\jmath$. So $0\le\hat k-k<\hat N$ and
\begin{equation}\label{G:hatlevels}
K^{-\hat N}\tau_j\le\hat\tau_{\hat\jmath}=t_{\hat k}\le\tau_j,\qquad \hat\jmath\le Cj .
\end{equation}
In this proof $j\ge j_1$, where $j_1$ is large depending on both constructions, and $\jb$ may absorb the constants
of both. By \eqref{G:hatlevels}, powers of $\hat\jmath$ are $\jb$, $\hat s_{\hat\jmath}\le s_j$, and
$\hat\tau_{\hat\jmath}^{\alpha-2}\le\jb\tau_j^{\alpha-2}$.

Let $w\in E_1$. Put $\mathsf D_{j,w}=\mathsf A_{k,w}\cdots\mathsf A_{\hat k-1,w}$, with the maps of the first
construction. For $j_1$ large $\hat k\le(1+c_*)k$, so by \ref{G:F6} its linear part and the inverse of the linear
part have norm at most $C_2$, and
\begin{equation}\label{G:D1}
|\Phi_{k,w}(v)-\mathsf D_{j,w}\Phi_{\hat k,w}(v)|\le\jb s_j\tau_j\quad\text{if }|\Phi_{\hat k,w}(v)|\le4c_5t_{\hat k}.
\end{equation}
By Remark~\ref{S:couplings} at level $\hat k$, for the two systems of couplings, there is a Poincar\'e map $\mathsf
M_{j,w}$ whose linear part has norm at most $C$, with
\begin{equation}\label{G:D2}
|\hat\Phi_{\hat k,w}(v)-\mathsf M_{j,w}\Phi_{\hat k,w}(v)|\le Cs_j\tau_j\quad\text{if }|\Phi_{\hat
k,w}(v)|\le(c_2/40)t_{\hat k}.
\end{equation}
With $v=w$ we get $|\mathsf D_{j,w}(0)|,|\mathsf M_{j,w}(0)|\le\jb s_j\tau_j$. Define
\begin{equation}\label{G:Theta}
\Theta_{j,w}=\hat S_{\hat\jmath,w}\circ\mathsf M_{j,w}\circ\mathsf D_{j,w}^{-1}\circ S_{j,w}^{-1}\quad\text{on
}B(\Psi(w),3r_j).
\end{equation}
This is defined: if $y\in B(\Psi(w),3r_j)$, then $|S_{j,w}^{-1}(y)|\le b_j(3r_j+\jb s_j\tau_j)\le Cj^{-3}\tau_j$ by
\eqref{G:bilip} and \eqref{G:br}, so $\mathsf M_{j,w}\mathsf D_{j,w}^{-1}S_{j,w}^{-1}(y)$ has norm at most
$Cj^{-3}\tau_j+\jb s_j\tau_j\le\hat c_5\hat\tau_{\hat\jmath}/2$ for $j_1$ large, by
\eqref{G:hatlevels}.

\emph{Step 3: derivatives of $\Theta_{j,w}$.} By \eqref{G:DS} for both constructions $|D\Theta_{j,w}|\le\hat
b_{\hat\jmath}\,CC_2\,b_j\le\jb$. Poincar\'e maps do not change the tensors $H$. So \eqref{G:HF} and \eqref{G:HFF}
hold with $F=\Theta_{j,w}$, $H_1=H[S_{j,w}]$, $H_2=H[\hat S_{\hat\jmath,w}]$, where
$|H_1|,|H_2|\le1$, $|DH_1|\le l_j\le\jb\tau_j^{\alpha-2}$ and $|DH_2|\le\hat
l_{\hat\jmath}\le\jb\tau_j^{\alpha-2}$. Hence
\begin{equation}\label{G:Theta3}
|D\Theta_{j,w}|\le\jb,\qquad |D^2\Theta_{j,w}|\le\jb,\qquad |D^3\Theta_{j,w}|\le\jb\tau_j^{\alpha-2}.
\end{equation}
Powers of $j$ are harmless here. In particular no bound for the quotient of the boosts $L_w^{(j)}$ and $\hat
L_w^{(\hat\jmath)}$ is needed.

\emph{Step 4: approximation.} Let $w,u\in E_1$, let $u$ be $w$-regular ($u=w$ is allowed), and
$|\Psi(u)-\Psi(w)|\le2r_j$. We claim
\begin{equation}\label{G:hatapp}
|\hat\Psi(u)-\Theta_{j,w}(\Psi(u))|\le\jb s_j\tau_j .
\end{equation}
By Lemma~\ref{G:Gprime}(ii) $|\Phi_{k,w}(u)|\le Cj^{-3}\tau_{j+1}$. By \eqref{G:iter} with $n=\hat k-k+1\le\hat N$,
for $j_1$ large, $u\in I_{\hat k+1}(w)$ and $|\Phi_{\hat k,w}(u)|\le\hat C(j^{-3}+s_j)\tau_j$, with $\hat C$
depending on both constructions. This is as small a multiple of $t_{\hat k}$ as we like if $j_1$ is large. So
\eqref{G:D1} and \eqref{G:D2} apply to $u$, and $\hat X:=\hat\Phi_{\hat k,w}(u)$ satisfies
\[
|\hat X|\le\hat c_5\hat\tau_{\hat\jmath}/2,\qquad |\hat X-\mathsf M_{j,w}\mathsf D_{j,w}^{-1}\Phi_{k,w}(u)|\le\jb
s_j\tau_j .
\]
By \eqref{G:PsiS} for the second construction, $|\hat\Psi(u)-\hat S_{\hat\jmath,w}(\hat X)|\le\jb s_j\tau_j$. By
\eqref{G:PsiS} for the first one, $S_{j,w}(\Phi_{k,w}(u))$ is within $\jb s_j\tau_j$ of $\Psi(u)$, so it lies in
$B(\Psi(w),3r_j)$, and
\[
\hat S_{\hat\jmath,w}(\mathsf M_{j,w}\mathsf D_{j,w}^{-1}\Phi_{k,w}(u))=\Theta_{j,w}(S_{j,w}(\Phi_{k,w}(u))).
\]
Since $|D\hat S_{\hat\jmath,w}|,|D\Theta_{j,w}|\le\jb$, \eqref{G:hatapp} follows.

\emph{Step 5: regularity.} Let $B$ be a ball with $B\subset O$. Apply Lemma~\ref{G:camp} with $m=2$ to $f$ on
$Z=\Psi(E_1)\cap B$. For $z\in Z$ let $w(z)\in E_1$ be the point with $\Psi(w(z))=z$, and
\[
Z_z=\{z\}\cup\{\Psi(u):u\in E_1\text{ is }w(z)\text{-regular}\}\cap B .
\]
Two of these sets have a dense intersection, because almost every $u$ is regular for both centres. Let $P_{j,z}$ be
the second Taylor polynomial of $\Theta_{j,w(z)}$ at $z$. By \eqref{G:Theta3},
$|\Theta_{j,w(z)}-P_{j,z}|\le\jb\tau_j^{\alpha-2}r_j^3\le\jb\tau_j^{1+\alpha}$ on $B(z,2r_j)$. With
\eqref{G:hatapp} and $s_j\tau_j=\tau_j^{1+\alpha}$,
\[
|f-P_{j,z}|\le\jb\tau_j^{1+\alpha}\quad\text{on }Z_z\cap B(z,2r_j),
\]
which is \eqref{G:camphyp} for $m=2$. At the first level $j_1=j_1(B)$ the derivatives $D^nP_{j_1,z}(z)$, $n\le2$,
are bounded uniformly in $z$ by \eqref{G:Theta3}. So $f$ extends to a map in $C^{2,\beta}(B;\R^d)$ for every
$\beta<\alpha-1$; the compatibility conditions are \eqref{G:whitney} for $m=2$, $n=0,1,2$. On the intersection of
two balls the
extensions agree, since $\Psi(E_1)$ is dense in $O$. We get a map $\vartheta:O\to\R^d$, of class $C^{2,\beta}$ on
every ball in $O$, with $\vartheta(\Psi(u))=\hat\Psi(u)$ for $u\in E_1$; and by \eqref{G:campconv}
\begin{equation}\label{G:Dtheta}
D\Theta_{j,w}(\Psi(w))\to D\vartheta(\Psi(w))\qquad(j\to\infty),\quad w\in E_1 .
\end{equation}

\emph{Step 6: $\vartheta$ is an isometry.} The maps $\mathsf M_{j,w}$ and $\mathsf D_{j,w}$ preserve $\eta$. So by
\eqref{G:Theta}
\[
\hat g_{\hat\jmath,w}(\Theta_{j,w}(y))(D\Theta_{j,w}\,\cdot,D\Theta_{j,w}\,\cdot)=g_{j,w}(y),\qquad y\in
B(\Psi(w),3r_j).
\]
Let $w\in E_1$, $y=\Psi(w)$, $j\to\infty$. By \eqref{G:hatapp} $|\Theta_{j,w}(y)-\hat\Psi(w)|\le\jb s_j\tau_j$.
With Lemma~\ref{G:limpt}(i) and \eqref{G:gjbounds} for both constructions, and \eqref{G:Dtheta}, we get
$\hat g_{\hat\Psi(w)}(D\vartheta\,\cdot,D\vartheta\,\cdot)=g_{\Psi(w)}$. The values of $\vartheta$ lie in $\cl\hat
U'$, a compact subset of $\hat B_0$, where $\hat g$ is defined and continuous. By density and continuity
\begin{equation}\label{G:iso}
\hat g_{\vartheta(y)}(D\vartheta(y)\,\cdot,D\vartheta(y)\,\cdot)=g_y\qquad\text{for all }y\in O .
\end{equation}

\emph{Step 7: $\vartheta$ is a diffeomorphism.} By \eqref{G:iso} $\det D\vartheta\ne0$ on $O$, so $\vartheta$ is a
local diffeomorphism, it is open, and its local inverses are of class $C^{2,\beta}$. Suppose
$\vartheta(y_1)=\vartheta(y_2)$ with $y_1\ne y_2$. There are disjoint open sets $W_1\ni y_1$, $W_2\ni y_2$ in $O$ that
$\vartheta$ maps diffeomorphically onto the same open set $W$. Since $\Psi(E_1)$ has full measure in $O$, the sets
$\vartheta(\Psi(E_1)\cap W_n)$, $n=1,2$, have full measure in $W$. So they intersect: there are $u_1,u_2\in E_1$
with $\Psi(u_n)\in W_n$ and $\hat\Psi(u_1)=\hat\Psi(u_2)$. Then $u_1=u_2$ because $\hat\Psi$ is injective on
$E_1$, and $\Psi(u_1)\in W_1\cap W_2$, a contradiction. So $\vartheta$ is injective. Let $\hat O=\vartheta(O)$, an
open set that contains $\hat\Psi(E_1)$.

It remains to show $\hat O\subset\hat U'$. Let $y\in\hat O$. Almost every point of $\hat O$ is $\hat\Psi(u)$ with
$u\in E_1$, hence almost every point of $\hat O$ lies in $\hat U'$. The sets of points $y'\in\hat O$ with $y'\ll
y$, and with $y\ll y'$, in $(\hat B_0,\hat g)$ are open and not empty. So there are
$y',y''\in\hat U'$ with $y'\ll y\ll y''$. Since $\hat P_0\ll y'$ and $y''\ll\hat Q_0$, $y\in\hat U'$.
\end{proof}

This proves \ref{S:thm4}.

\subsection{Curvature}

\begin{proposition}\label{G:curv}
Let $g$ be a metric of class $C^1$ on an open set $O\subset\R^d$. Its Christoffel symbols are continuous, and of class
$C^{0,\beta}$ if $g$ is of class $C^{1,\beta}$, $0<\beta<1$. The expressions
\begin{equation}\label{G:riem}
\Riem(g)^i{}_{jkl}=\partial_k\Gamma^i_{jl}-\partial_l\Gamma^i_{jk}+\Gamma^i_{km}\Gamma^m_{jl}-\Gamma^i_{lm}\Gamma^m_{jk},
\end{equation}
$\Ric(g)_{jl}=\Riem(g)^k{}_{jkl}$ and $\Scal(g)=g^{jl}\Ric(g)_{jl}$ are well-defined distributions, sums of first
derivatives of continuous functions and of continuous functions. If $\vartheta:O\to\hat O$ is a diffeomorphism that
is of class $C^{2}$ together with its inverse, and $g=\vartheta^*\hat g$ for a metric
$\hat g$ of class $C^1$ on $\hat O$, then
\begin{equation}\label{G:tensor}
\Riem(g)^i{}_{jkl}=(D\vartheta^{-1}\circ\vartheta)^i{}_a\,\partial_j\vartheta^b\,\partial_k\vartheta^c\,\partial_l\vartheta^e\;\bigl(\Riem(\hat g)^a{}_{bce}\circ\vartheta\bigr),
\end{equation}
and the corresponding formulas hold for $\Ric$ and $\Scal$.
\end{proposition}
\begin{proof}
\emph{Definition.} $g^{-1}$ has the same regularity as $g$, and $\Gamma$ is $g^{-1}$ times first derivatives of $g$. So
\eqref{G:riem} is a sum $T=\partial_kA^k+B$ with continuous $A^k,B$. Such a $T$ extends to test functions
$\varphi\in C^1_c$ by $\langle T,\varphi\rangle=\int(-A^k\partial_k\varphi+B\varphi)$; the extension does not
depend on the choice of $A^k$, $B$, since every $\varphi\in C^1_c$ is a limit in $C^1$ of functions in $C^\infty_c$
with supports in a fixed compact set. For
$\phi\in C^1$ the product is $\langle\phi T,\varphi\rangle=\langle T,\phi\varphi\rangle$, and $\phi
T=\partial_k(\phi A^k)-A^k\partial_k\phi+\phi B$ has the same form. So the contraction with $g^{jl}\in C^1$ is
defined. The contraction of \eqref{G:riem} agrees with \eqref{eq:ric}, because
$\Gamma^k_{jk}=\partial_j\log\sqrt{|\det g|}$. If $\vartheta$ and $\vartheta^{-1}$ are of class $C^2$, the composition
$T\circ\vartheta$ is defined by
\begin{equation}\label{G:pull}
\langle T\circ\vartheta,\varphi\rangle=\langle T,(\varphi\circ\vartheta^{-1})\,|\det D\vartheta^{-1}|\rangle ,
\end{equation}
where the test function on the right is of class $C^1_c$. The factors in front of $\Riem(\hat g)\circ\vartheta$ in
\eqref{G:tensor} are of class $C^1$, so the right side of \eqref{G:tensor} is defined.

\emph{Transformation.} For smooth $\hat g$ and $\vartheta$, \eqref{G:tensor} is the usual formula. In general both
$\hat g$ and $\vartheta$ have to be smoothed. Let $W$ be open with compact closure in $O$. For small $\epsilon>0$
let $\vartheta_\epsilon$ and $\hat g_\epsilon$ be convolutions with a smooth kernel of radius $\epsilon$. Then
$\vartheta_\epsilon\to\vartheta$ in
$C^2(\cl W)$, and $\hat g_\epsilon\to\hat g$ in $C^1$ on compact subsets of $\hat O$. For small $\epsilon$,
$\vartheta_\epsilon$ is a diffeomorphism of $W$ onto its image: it is a local diffeomorphism, and if
$\vartheta_\epsilon(y)=\vartheta_\epsilon(y')$ with $y\ne y'$ for a sequence $\epsilon\to0$, then $y$ and $y'$
converge, after passing to a subsequence, to points with the same image under $\vartheta$, hence to the
same point, near which $\vartheta_\epsilon$ is injective on a fixed ball. The metrics
$g_\epsilon=\vartheta_\epsilon^*\hat g_\epsilon$ involve $\vartheta_\epsilon$, $D\vartheta_\epsilon$ and $\hat
g_\epsilon\circ\vartheta_\epsilon$ only, so $g_\epsilon\to\vartheta^*\hat g=g$ in $C^1(\cl W)$. Therefore the
Christoffel symbols of $g_\epsilon$ converge uniformly on $W$ to those of $g$, and
$\Riem(g_\epsilon)\to\Riem(g)$ as distributions on $W$.

Formula \eqref{G:tensor} holds for $g_\epsilon$, $\hat g_\epsilon$, $\vartheta_\epsilon$. Test its right side with
$\varphi\in C_c^\infty(W)$. By \eqref{G:pull} we get finitely many terms $\langle\Riem(\hat
g_\epsilon)^a{}_{bce},\varphi_\epsilon\rangle$, where
\[
\varphi_\epsilon=\bigl[(D\vartheta_\epsilon^{-1}\circ\vartheta_\epsilon)^i{}_a\,\partial_j\vartheta_\epsilon^b\,\partial_k\vartheta_\epsilon^c\,\partial_l\vartheta_\epsilon^e\,\varphi\bigr]\circ\vartheta_\epsilon^{-1}\;|\det D\vartheta_\epsilon^{-1}| .
\]
For small $\epsilon$ the functions $\varphi_\epsilon$ have support in one compact subset of $\hat O$ and converge
in $C^1$ to the corresponding function for $\vartheta$, because $\vartheta_\epsilon\to\vartheta$ and
$\vartheta_\epsilon^{-1}\to\vartheta^{-1}$ in $C^2$ there. Also $\Riem(\hat
g_\epsilon)=\partial_kA^k_\epsilon+B_\epsilon$ with $A_\epsilon^k\to A^k$, $B_\epsilon\to B$ locally uniformly. So
the terms converge to those for $\hat g$ and
$\vartheta$. This proves \eqref{G:tensor} on $W$, and $W$ is arbitrary. Contraction with $C^1$ factors gives the
formulas for $\Ric$ and $\Scal$.
\end{proof}

By Proposition~\ref{G:metric}, Proposition~\ref{G:coord} and Proposition~\ref{G:curv}, \ref{S:thm5} holds. This
completes the proof of Theorem~\ref{S:thm}.\qed

\subsection{Two remarks}

\begin{remark}\label{G:endpoint}
Only powers of $j$, that is, of $\log(1/\tau_j)$, are lost in the construction, through $b_j$, $r_j$ and $\rho_j$.
This is the reason for the strict inequality $\beta<\alpha-1$. We do not claim $\beta=\alpha-1$.
\end{remark}

\begin{example}[The role of $\hCh$]\label{G:slab}
In the last part of Theorem~\ref{S:thm}, where $\hCh$ is not assumed, the implication need not be reversible: here is a space with a
chart that has all the properties stated there, for which it is not. Let $1<\alpha\le2$, let $J\subset\R^d$ be an open ball with a small radius $\varrho$, with Lebesgue
measure, and
\[
x<y\quad\text{if}\quad y^0-x^0>f(|\bar y-\bar x|),\qquad f(r)=r-r^{1+\alpha}.
\]
For $\varrho$ small $f$ is increasing and concave on $[0,2\varrho]$ with $f(0)=0$, hence subadditive, so $<$ is
transitive; and $f$ is $1$-Lipschitz. Since $f(r)\le r$, $x\ll y$ implies $x<y$.

\emph{$\hR$ holds.} Let $I_k(w)$ have the end points $w\mp\hh t_ke_0$, where $k\ge k_w$ and $k_w$ is the least
$k\ge0$ such that the ball of radius $At_k$ about $w$ lies in $J$; $A$ is a large constant, then $K$ is large and
then $t_0$ small. In the coordinate $Z$ with $y=w+t_kZ$ the order reads
$\Delta^0>|\bar\Delta|-\varepsilon|\bar\Delta|^{1+\alpha}$, with $\varepsilon=t_k^\alpha$. For $|\Delta|\le A$ this
region lies between $\inter F$ and $\{|\bar\Delta|<(1+C\varepsilon)\Delta^0\}$. So \eqref{S:eq:sand} and
\eqref{S:eq:dprime} hold for the order $<$ in place of that of $g_k$, with density $1$. The proof of
Lemma~\ref{S:coupling} uses only
\eqref{S:eq:dprime} and the bound for the density, and $\hRiii$, $\hRi$ and the inclusions in $\hRii$ follow as in
Section~\ref{S:convproof}. For the last part of $\hRii$ let $Z_1,Z_2$ be the coordinates of two points. On each
line parallel to $e_0$ the set of $Y$ with $Y<Z_2$ and $Y\not<Z_1$ is an interval of length at most
$|Z_1-Z_2|+|\bar Z_1-\bar Z_2|$, as $f$ is $1$-Lipschitz; so $s_{I_k(w)}(I_m(w'))\le Ct_m/t_k$. Finally, if the
pasts of $u$ and $v$ agree up to a null set, they have the same closure, because they are open. The point $u$ lies
in the closure of its past, and all other points of this closure have a smaller time coordinate, as $f(r)>0$ for
$r>0$. So $u=v$.

\emph{The conclusion.} The identity map with $g=\eta$ has all properties in the last part of Theorem~\ref{S:thm}.
But if $f(|\bar y-\bar x|)<y^0-x^0\le|\bar y-\bar x|$, then $x<y$ and not $x\ll y$, and the set of these pairs has
positive measure. Hypothesis $\hCh$ fails for them. Indeed, if $v\in I_k(u)$ and $\Delta=v-u\notin\inter F$, then
the interval $(u,v)$ lies in the flat interval from
$u-\epsilon e_0$ to $v+\epsilon e_0$ with $\epsilon=Ct_k^{1+\alpha}$, and $Q(\Delta+2\epsilon
e_0)\le4\epsilon\Delta^0+4\epsilon^2\le Ct_k^{2+\alpha}$, so $V(u,v)\le Ct_k^{d(2+\alpha)/2}$, which is less than
$ct_k^d$ for $k$ large. So for large $k$ all steps of a chain in $\hCh$ are in $\inter F$, and the chain gives
$x\ll y$.
\end{example}
\section{From the order to Einstein's equation}\label{sec:joins}

We now combine Theorem~\ref{S:thm}, which produces a metric from the order, with Theorems~\ref{V:thmV} and~\ref{V:thmE}, which
read the vacuum equation from the ordering fraction. Three points need care. Theorem~\ref{S:thm} identifies the order only
for almost every pair, while Theorem~\ref{V:thmV} speaks of all pairs. Single end points of intervals are null
sets. And the curvature of a metric that is only $C^{1,\beta}$ can be carried by a null set, so a condition at almost every point is
not enough; Example~\ref{J:cantor} shows that this really happens.

\subsection{The conditions on the order}

\begin{definition}[Vacuum condition, Einstein condition]\label{J:vac}
Let $J'$ be an interval of an ordered measure space $(J,<,\mu)$. It satisfies the \emph{vacuum condition} if for every null
set $N\subset J'^4$ and almost every pair $a<b$ in $J'$ there are finitely many quadruples $(p_i,p_i',q_i',q_i)\in J'^4\setminus N$ with
$p_i<p'_i<q'_i<q_i$ such that the inner intervals $(p'_i,q'_i)$ cover $(a,b)$ up to a null set, and such that for
every $i$ and every $c>0$
\begin{equation}\label{J:eqvac}
\esssup\frac{|\pf(x,y)-\pf_d|}{V(x,y)^{2/d}}\longrightarrow0\qquad(v\to0),
\end{equation}
the essential supremum over the pairs $x<y$ in $(p'_i,q'_i)$ that are $c$-fat in $(p_i,q_i)$ and have $0<V(x,y)\le v$.
It satisfies the \emph{Einstein condition} if the same holds with one Borel function $L:J'\to\R$, the same for all $a,b,i,c$, and with
$|(\pf(x,y)-\pf_d)V(x,y)^{-2/d}-L(x)|$ in place of the quotient in \eqref{J:eqvac}.
\end{definition}

Both conditions use the order, volumes, the integer $d$ and the number $\pf_d$, and nothing else. In words, the vacuum condition
says that in small intervals, in whatever direction they are tilted, the chance that two random events are related is the flat
one up to an error smaller than the order of curvature.

\begin{theorem}\label{J:thm}
Let $d\ge2$ be an integer and $1<\alpha\le2$. Let $(J,<,\mu)$ be an almost twin-free ordered measure space that satisfies
\hR\ with exponent $\alpha$ in dimension $d$, and \hCh. Almost every point of $J$ lies in an interval $J'$ with the
following properties.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item There are a connected open set $U'\subset\R^d$, a strongly causal Lorentzian metric $g$ on $U'$ of class $C^{1,\beta}$ for every
$\beta<\alpha-1$, and a Borel map $\Psi:J'\to U'$, defined almost everywhere, injective off a null set, with image of full measure, that carries
$\mu$ to $\vol_g$ and satisfies $x<y\iff\Psi(x)\ll\Psi(y)$ for almost every pair.
\item $\Ric(g)=0$ on $U'$ if and only if $J'$ satisfies the vacuum condition.
\item If $d\ge3$, then $\Ric(g)=\Lambda g$ on $U'$ for a constant $\Lambda$ if and only if $J'$ satisfies the Einstein condition. In
that case $L$ is almost everywhere constant, and
\[
L=\frac{d^2\,\pf_d}{12(d+1)(d+2)\,\kd^2}\,\Lambda .
\]
\end{enumerate}
\end{theorem}

Item (1) is Theorem~\ref{S:thm} together with Lemma~\ref{J:conn} below. We fix $J'$, $U'$, $\Psi$, $g$ and the ball $B_0$ and the points $P_0\ll Q_0$ of
Theorem~\ref{S:thm}(3). So $g$ is a $C^1$ metric on $B_0$, $\cl U'\subset B_0$ is compact, and
\[
U'=\{X\in B_0:\ P_0\ll X\ll Q_0\}.
\]
Write $t=X^0$. Since $|g-\eta|\le\frac12$, a future causal vector $v$ satisfies $|v|\le2v^0$, so $t$ increases along future
causal curves, which we parametrise by $t$. If $X\ll Y\ll Z$ with $X,Z\in U'$ then $Y\in U'$; hence the intervals of $(U',g)$ are those of $(B_0,g)$ between
points of $U'$, and $I(X,Y)$ denotes the interval from $X$ to $Y$. Constants $C$ depend on $d$, $g$ and $B_0$, $U'$.

\subsection{Lemmas on the order of \texorpdfstring{$(U',g)$}{(U',g)}}

\begin{lemma}[Shifts]\label{J:shift}
There are $C_1\ge1$ and $s_0>0$ such that for $0<s\le s_0$ and $X,Y\in\cl U'$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $Y$ is reached from $X$ by a future timelike curve in $\cl U'$, then $X+se_0\ll Y+C_1se_0$ and $X-C_1se_0\ll Y-se_0$ in $B_0$;
\item if $|X-X'|\le s$ then $X'\ll X+C_1se_0$ and $X-C_1se_0\ll X'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) The vector $X+C_1se_0-X'$ has time component at least $(C_1-1)s$ and space component at most $s$, so for $C_1$ large it is
timelike for every metric with $|g-\eta|\le\frac12$, and the segment is a timelike curve in $B_0$ if $s_0$ is small.

(a) Let $\gamma(t)$, $t_1\le t\le t_2$, be the curve, $\gamma'=(1,\sigma')$, $|\gamma'|\le2$, and let
$\chi(t)=se^{C_2(t-t_1)}$ with a constant $C_2$. Put $\tilde\gamma=\gamma+\chi e_0$. Then $\tilde\gamma'=\gamma'+C_2\chi e_0$, and by the
Lipschitz bound of $g$
\[
g(\tilde\gamma',\tilde\gamma')\le g(\gamma',\gamma')|_{\gamma}+C\chi+2C_2\chi\,g(e_0,\gamma')+C_2^2\chi^2g(e_0,e_0),
\]
where the values of $g$ without indication are taken at $\tilde\gamma$. The first term is negative, and $g(e_0,e_0)<0$. For a metric with $|g-\eta|\le\frac12$
the number $g(e_0,\cdot)$ is at most $-c<0$ on the compact set of its future causal vectors $v$ with $v^0=1$, and $\gamma'$
is, up to $C\chi$, such a vector at $\tilde\gamma$. So the sum is negative if $C_2$ is large and then $s_0$ small. The curve $\tilde\gamma$ runs from $X+se_0$ to
$Y+\chi(t_2)e_0$, and it stays in $B_0$ for small $s_0$. A vertical segment, if needed, leads to $Y+C_1se_0$. The second claim is the first one with time
reversed.
\end{proof}

\begin{lemma}[Continuity]\label{J:cont}
Extend $V$ by $0$ to pairs that are not related. The function $V$ is continuous on $U'\times U'$, and
$V(X,Y)>0$ if and only if $X\ll Y$. The ordering fraction $\pf$ is
continuous on $\{X\ll Y\}$, and for $P\ll Q$ in $U'$ the function $s_{I(P,Q)}$ is continuous on $U'\times U'$, with
$s_{I(P,Q)}(X,Y)\le C_{P,Q}|X-Y|$.
\end{lemma}

\begin{proof}
For $X\in U'$ let $I^+(X)=\{Z\in U':X\ll Z\}$. Let $|X-X'|\le s$ with $s$ small. If $Z\in I^+(X)$, then
$X'\ll X+C_1se_0\ll Z+Cse_0$ by the two parts of Lemma~\ref{J:shift}. So on every vertical line $I^+(X)$ and $I^+(X')$, which are intersections of
the line with sets that are closed under moving up inside $U'$, differ in a set of length at most $Cs$. Since the intersection of $U'$ with a vertical line is an
interval, the symmetric difference of $I^+(X)$ and $I^+(X')$ has volume at most $Cs$. The same holds for pasts. This gives the continuity of $V$
and the statement on $s_{I(P,Q)}$. The interval of a related pair is open and not empty, so its volume is positive. Finally
\[
\pf(X,Y)=\frac{2}{V(X,Y)^2}\int_{I(X,Y)}V(Z,Y)\,\dd\!\vol_g(Z),
\]
and the integrand is bounded and continuous in $(Z,Y)$, while the domain changes by a set of volume $O(s)$.
\end{proof}

\begin{lemma}\label{J:conn}
If $P\ll Q$ in $B_0$ and the set $I(P,Q)$ has compact closure in $B_0$, then $I(P,Q)$ is connected. In particular $U'$ is connected. If $A\ll B$ are
points of $U'$, the closure of $I(A,B)$ is a compact subset of $U'$.
\end{lemma}

\begin{proof}
Let $X\in I(P,Q)$ and let $c$ be a timelike curve from $P$ to $X$. Apart from $P$ it lies in $I(P,Q)$. Let $\epsilon>0$ be so small that every point
$Z$ with $P\ll Z$ and $t(Z)\le t(P)+2\epsilon$ satisfies $Z\ll Q$, and $\epsilon<t(X)-t(P)$; this is possible because such points lie within $4\epsilon$ of $P$ and
the past of $Q$ is open. Let $R$ be the point of $c$ with $t(R)=t(P)+\epsilon$. For a point $c(s)$ of $c$ between $P$ and $R$ the point
$c(s)+(t(R)-t(c(s)))e_0$ is later than $c(s)$, so it belongs to $I(P,Q)$. As $c(s)$ runs from $R$ back to $P$ these points
form a path in $I(P,Q)$ from $R$ to points arbitrarily close to $P+\epsilon e_0\in I(P,Q)$. So $X$ is joined to $P+\epsilon e_0$ inside the open set
$I(P,Q)$. The number $\epsilon$ depends on $X$, but for two values of it the points $P+\epsilon e_0$ are joined by a vertical segment in $I(P,Q)$. So $I(P,Q)$ is connected.

Let $Y_n\in I(A,B)$, $Y_n\to Y\in\cl U'$. Since $P_0\ll A$ and the relation is open, $P_0\ll A-C_1se_0$ for some small $s>0$. By Lemma~\ref{J:shift}(a),
$A-C_1se_0\ll Y_n-se_0$, and for large $n$ we have $Y_n-se_0\ll Y$, because the difference is almost $se_0$. Hence $P_0\ll Y$. In the same way $Y\ll Q_0$.
\end{proof}

\begin{lemma}[Transfer]\label{J:transfer}
There is a null set $N_0\subset J'^4$ such that for every quadruple $(p,p',q',q)\notin N_0$ we have $p<p'<q'<q$ if and only if
$\Psi(p)\ll\Psi(p')\ll\Psi(q')\ll\Psi(q)$. In this case $\Psi$ maps $(p',q')$ onto $I(\Psi(p'),\Psi(q'))$ up to null sets; and for almost all $x,y\in(p',q')$ the
numbers $V(x,y)$, $\pf(x,y)$ and $s_{(p,q)}(x,y)$ are equal to those of $\Psi(x),\Psi(y)$ in $(U',g)$.
\end{lemma}

\begin{proof}
By Theorem~\ref{S:thm}(2) and Fubini, for almost every $p\in J'$ the sets $\{u\in J':p<u\}$ and $\Psi^{-1}(I^+(\Psi(p)))$ agree up to
a null set, and so do the corresponding pasts. Since $J'$ is an interval, $(x,y)\subset J'$ for $x,y\in J'$. Let $N_0$ consist of the quadruples with a
coordinate in the exceptional null set or with a pair of coordinates in the exceptional null set of pairs. All three numbers are
measures of sets built from such pasts and futures, and $\Psi$ preserves the measure; for $\pf$ one uses the null set of pairs once more.
\end{proof}

\begin{lemma}[All pairs and almost all pairs]\label{J:sup}
Let $P\ll P'\ll Q'\ll Q$ in $U'$, $c>0$, and let $f$ be a continuous function on $\{(X,Y)\in I(P',Q')^2:X\ll Y\}$. Then
\[
\sup\{|f|:\ c\text{-fat in }I(P,Q),\ V\le v\}\le\esssup\{|f|:\ \tfrac c2\text{-fat in }I(P,Q),\ V\le2v\},
\]
both over pairs $X\ll Y$ in $I(P',Q')$.
\end{lemma}

\begin{proof}
If $(X,Y)$ is $c$-fat with $V(X,Y)\le v$, then by Lemma~\ref{J:cont} all pairs near it are $\frac c2$-fat and have $V\le2v$, and they
form a set of positive measure on which $|f|$ is close to $|f(X,Y)|$.
\end{proof}

\begin{lemma}[Curvature on thin sets]\label{J:thin}
Let $O\subset\R^d$ be open and let $T=\partial_kA^k+B$ on $O$ with continuous $A^k$ and locally bounded measurable $B$. Let $S\subset O$ be closed
in $O$ and contained in a finite union of graphs of Lipschitz functions over pieces of a hyperplane. If $T=0$ on $O\setminus S$, then $T=0$ on $O$.
\end{lemma}

\begin{proof}
Let $\varphi$ be a test function. For small $\epsilon>0$ the compact set $S\cap\supp\varphi$ is covered by $n\le C\epsilon^{1-d}$ balls
$B(x_i,\epsilon)$. Take smooth functions $\chi_i\ge0$ with support in $B(x_i,2\epsilon)$, $|\dd\chi_i|\le C/\epsilon$, and $\sum\chi_i=1$ near
$S\cap\supp\varphi$; such functions exist if the balls are chosen with bounded overlap. Then $(1-\sum\chi_i)\varphi$ is supported off $S$, and since
$\int\partial_k(\chi_i\varphi)=0$,
\[
\langle T,\varphi\rangle=\sum_i\Bigl(-\int(A^k-A^k(x_i))\,\partial_k(\chi_i\varphi)+\int B\chi_i\varphi\Bigr).
\]
With a modulus of continuity $\omega$ of $A$ near $\supp\varphi$ each term is at most $C(\omega(2\epsilon)\epsilon^{d-1}+\epsilon^d)$. The sum is
at most $C(\omega(2\epsilon)+\epsilon)\to0$.
\end{proof}

\subsection{Proof of Theorem~\ref{J:thm}}

\emph{The equation implies the condition.} Let $\Ric(g)=0$ on $U'$. Let $N\subset J'^4$ be null and let $a<b$ be a pair
with $A=\Psi(a)\ll B=\Psi(b)$ such that $(a,b)$ corresponds to $I(A,B)$; almost every pair has these properties. By Lemma~\ref{J:conn} the
closure $\bar I$ of $I(A,B)$ is a compact subset of $U'$. By Theorem~\ref{V:thmV}, (i)$\Rightarrow$(ii), every $Z\in\bar I$ lies in an interval such that for
every nested pair in it, and every $c>0$, $\dev_c(v)\to0$. The quadruples $P\ll P'\ll Q'\ll Q$ in this interval with
$P'\ll Z\ll Q'$ form a non-empty open set. Finitely many of these open sets of quadruples, for points $Z_1,\dots,Z_n$, can be chosen together with quadruples in them
whose inner intervals cover $\bar I$; the covering is stable under small changes of the quadruples, because $\bar I$ is compact and the inner intervals are open and
vary continuously. So we may change the quadruples slightly and take them outside the null set $\Psi^{\otimes4}(N\cup N_0)$ and in
the image of $\Psi^{\otimes4}$, which has full measure. Their preimages have the required properties by Lemma~\ref{J:transfer}, since an
essential supremum is at most the supremum. If $d\ge3$ and $\Ric(g)=\Lambda g$, the same argument with
Theorem~\ref{V:thmE} gives the Einstein condition, with the constant $L$ of that theorem.

\emph{The condition implies the equation.} Let $J'$ satisfy the vacuum condition. We use it with $N=N_0$. Let $a<b$ be a pair as in
Definition~\ref{J:vac} for which $(a,b)$ corresponds to $I(A,B)$, and let $P_i,P'_i,Q'_i,Q_i$ be the images of the quadruples and
$W_i=I(P'_i,Q'_i)$, $K_i=I(P_i,Q_i)$. By Lemmas~\ref{J:transfer} and~\ref{J:sup}, with $f=(\pf-\pf_d)V^{-2/d}$, for every $i$ and $c>0$
\begin{equation}\label{J:supW}
\sup\{|f(X,Y)|:\ X\ll Y\text{ in }W_i,\ c\text{-fat in }K_i,\ V(X,Y)\le v\}\longrightarrow0\qquad(v\to0).
\end{equation}

We claim that $\Ric(g)=0$ on $W_i$. We apply Section~\ref{sec:vacuum} to the manifold $W_i$, whose intervals are intervals of $U'$; distances in a chart of Lemma~\ref{V:fat} and in the
coordinates of $U'$ are comparable on compact sets. Let $Z\in W_i$. By Lemma~\ref{V:fat} there is an interval $I_Z\subset W_i$ containing $Z$, as small as we like, such that for
every nested pair in $I_Z$, with outer interval $K$ and inner interval $W$, and every $c>0$ there are $c'>0$ and $v_0>0$ with
$V(X,Y)\ge c'|X-Y|^d$ for all pairs $X\ll Y$ in $W$ that are $c$-fat in $K$ and have $V(X,Y)\le v_0$. By Lemma~\ref{J:cont},
$s_{K_i}(X,Y)\le C|X-Y|$. So such a pair is $c''$-fat in $K_i$ with a constant $c''>0$, and \eqref{J:supW} with $c''$ gives $\dev_c(v)\to0$ for every nested
pair in $I_Z$. This is condition (ii) of Theorem~\ref{V:thmV} for the manifold $W_i$, which is connected by Lemma~\ref{J:conn} and strongly causal. So $\Ric(g)=0$ on $W_i$.

Let $O=I(A,B)$ and $S=O\setminus\bigcup_iW_i$. The set $S$ is closed in $O$ and null. So $\bigcup W_i$ is dense in $O$, and every point of $S$ lies on
the boundary of one of the finitely many $W_i$. Inside $U'$ the boundary of $I(P'_i,Q'_i)$ is contained in the union of the boundaries of the future of
$P'_i$ and of the past of $Q'_i$. By Lemma~\ref{J:shift} each of these meets a vertical line in at most one point. Two points of it cannot be joined by a segment with $|\bar v|\le|v^0|/2$, which would be timelike, and $B_0$ is convex; so it
is the graph of a Lipschitz function over a subset of the hyperplane $X^0=0$. By \eqref{eq:ric} each component of
$\Ric(g)$ has the form $\partial_kA^k+B$ with continuous $A^k$ and $B$. Lemma~\ref{J:thin} gives $\Ric(g)=0$ on $O$. The sets
$I(\Psi(a),\Psi(b))$ for such pairs $a<b$ cover $U'$: for $Z\in U'$ the pairs $A\ll Z\ll B$ form an open non-empty set of pairs, which has positive measure. So
$\Ric(g)=0$ on $U'$. This proves (2).

\emph{The Einstein case.} Let $d\ge3$ and let $J'$ satisfy the Einstein condition with the function $L$. We write $L$ also for the function
$L\circ\Psi^{-1}$, which is defined almost everywhere on $U'$. Keep the notation above and fix $i$. Put $f=(\pf-\pf_d)V^{-2/d}$, a continuous function on the related
pairs of $W_i$, and let $\varepsilon_c(v)$ be the essential supremum of $|f(X,Y)-L(X)|$ over the pairs that are $c$-fat in $K_i$ with $V\le v$; it tends to
$0$ for every $c>0$. By Fubini, for almost every $X\in W_i$ and all rational $c,v>0$ we have $|f(X,Y)-L(X)|\le\varepsilon_{c/2}(2v)$ for almost every $Y$ with $(X,Y)$ $\frac c2$-fat and
$V(X,Y)\le2v$, and since $f(X,\cdot)$ is continuous,
\begin{equation}\label{J:EE}
|f(X,Y)-L(X)|\le\varepsilon_{c/2}(2v)\quad\text{for every }Y\in W_i\text{ with }(X,Y)\ c\text{-fat in }K_i,\ V(X,Y)\le v .
\end{equation}
Here $c$ and $v$ are rational; for real $c,v$ we use this below with rational numbers in $[\frac c2,c)$ and $(v,2v]$.
Let $Z\in W_i$. By Lemmas~\ref{V:fat} and~\ref{J:cont} there are $c>0$, $\tau_0>0$ and a ball $B\subset W_i$ around $Z$ such that
$(X,X+\tau e_0)$ is a $c$-fat pair of $W_i$ for $X\in B$, $0<\tau\le\tau_0$, and $V(X,X+\tau e_0)\le C\tau^d$. By \eqref{J:EE} the continuous functions $X\mapsto f(X,X+\tau e_0)$
converge to $L$ uniformly on a set of full measure in $B$, as $\tau\to0$. Being continuous, they converge uniformly on $B$. So $L$ agrees almost everywhere on $W_i$ with a
continuous function $L_i$, and by continuity of $f$ and of $L_i$, and because fatness and the bound on the volume are stable under small changes of the pair,
$|f(X,Y)-L_i(X)|\le\varepsilon_{c/4}(4v)$ for \emph{every} pair $X\ll Y$ in $W_i$ that is $c$-fat in $K_i$ with
$V(X,Y)\le v$. As in the vacuum case this gives condition (ii) of Theorem~\ref{V:thmE} on $W_i$, with the function $L_i$. So $\Ric(g)=\Lambda_ig$ on $W_i$ with
a constant $\Lambda_i$, and $L_i$ is the constant that belongs to $\Lambda_i$.

Let $\lambda=\Lambda_i$ on $W_i$ and $\lambda=0$ on $S$. This is well defined, because $W_i\cap W_j$ is open and $\Lambda_i=\Lambda_j$ if it is not empty, and $\lambda$ is
bounded and measurable. Lemma~\ref{J:thin}, applied to the components of $\Ric(g)-\lambda g$, gives $\Ric(g)=\lambda g$ on $I(A,B)$. On the overlap of two such sets the
functions $\lambda$ agree almost everywhere, so $\Ric(g)=\lambda g$ on $U'$ with a locally bounded measurable function $\lambda$. Since $U'$ is connected and $d\ge3$,
Lemma~\ref{V:const} shows that $\lambda$ is almost everywhere equal to a constant $\Lambda$. Then $L$ is almost everywhere the constant of Theorem~\ref{V:thmE}. This proves (3) and the theorem. \qed

\subsection{Self-similarity at small scales}

In \hRiii\ the flat diamond is put in by hand. The theorem of \cite{F} allows us to replace it by a description in terms of the
order. We recall the terms. An ordered probability space is \emph{self-similar} if, for every $m$, the order of $m$ random points of an
interval has the same law for almost every interval of positive volume. \emph{Events are points} if two unrelated random
points can be told apart by their pasts and by their futures, and the space is \emph{isotropic} if, in the completed model of an interval, two points with the same
volume of past and the same volume of future are carried one to the other by an automorphism. All three are properties of the sample laws; the
precise forms are in \cite{F}. A self-similar space has a \emph{dimension} $d\in[1,\infty)$ \cite[Theorem~3.2]{P}.

\begin{corollary}\label{J:selfsim}
Let $(J,<,\mu)$ be an almost twin-free ordered measure space. Let $S$ be a self-similar ordered probability space whose events are points, which is isotropic, and
whose dimension is $d>1$, and let $Q$ be a typical interval of $S$ with its normalised measure. Assume \hRi, \hRii\ with this $d$, \hCh, and, in place of \hRiii, that
\[
\dstar(I_k(w);Q)\le C_0t_k^\alpha
\]
for almost every $w$ and all $k\ge k_w$, with some $1<\alpha\le2$. Then $d$ is a whole number, \hRiii\ holds, and Theorem~\ref{J:thm} applies.
\end{corollary}

\begin{proof}
By \cite[Theorem~1.1]{F} the dimension $d$ is a whole number, so $d\ge2$, and the typical interval $Q$ has the sample laws of the diamond $\DD$ with $\ll$ and Lebesgue measure. Two spaces
with the same sample laws need not be isomorphic, because of twins, but there is a measure-preserving map $\sigma:Q\to\DD$ with
$z<z'\iff\sigma(z)\ll\sigma(z')$ for almost every pair: both spaces have such a map onto the canonical almost twin-free model of their common law
\cite[Theorem~3.12]{P}, and for $\DD$, which has no twins, this map is an isomorphism off null sets. By Fubini $V_Q(z,z')=\Vf(\sigma(z),\sigma(z'))$ for almost every pair. Let $I$ be an
interval of $J$ with normalised measure $\nu$. A coupling of $\nu$ with the measure of $Q$ is pushed forward by $\id\times\sigma$ to a coupling of $\nu$ with
Lebesgue measure on $\DD$, and the essential supremum in Definition~\ref{def:dstar} does not change. Conversely let $\pi$ be a coupling of $\nu$ and Lebesgue measure, with conditional laws
$\pi_\zeta$ on $I$. Then $\pi_{\sigma(q)}(\dd i)\,Q(\dd q)$ is a coupling of $\nu$ with the measure of $Q$, with the same essential supremum. Hence
$\dstar(I;Q)=\dstar_d(I)$ for every $I$.
\end{proof}

The proof shows that the spaces $S$ and $Q$ may depend on $w$ and $k$, as long as its dimension does not. The condition $d>1$ excludes the chain, whose
intervals are those of a line.

\begin{corollary}[Dimension four]\label{J:four}
In the situation of Corollary~\ref{J:selfsim} suppose in addition that the cone of the law of $S$ satisfies the rule for links \textup{(L0)}, \textup{(L1)}, \textup{(L2)}
of \cite[Section~7]{C}. Then $d=4$.
\end{corollary}

\begin{proof}
By \cite[Theorem~1.1]{F} the law of $S$ is that of the Lorentz cone in $\R^d$. By the theorem on links in \cite[Section~7]{C} a closed pointed
generating convex cone in $\R^n$, $n\ge2$, with \textup{(L0)}, \textup{(L1)}, \textup{(L2)} is the Lorentz cone with $n=4$.
\end{proof}

In words, the rule says that one light signal out and one back span a stretch of positive volume, and that the normalised number of links below a step
followed by a light-like probe does not depend on how the step was divided into light-like pieces. It is an additional assumption; nothing else in this paper singles out a dimension.

\subsection{Two examples}\label{sec:examples}

\begin{example}[Curvature on a null set]\label{J:cantor}
Let $\mathcal C:[0,1]\to[0,1]$ be the Cantor function, extended by constants, let $A(0)=1$, $A'=\epsilon\,\mathcal C$ with $\epsilon>0$, and let
\[
g=-\dd t^2+A(t)^2\dd x^2+|\dd y|^2\qquad(y\in\R^{d-2}).
\]
The Cantor function is H\"older continuous with exponent $b=\log2/\log3$, so $g$ is of class $C^{1,b}$, and by Theorem~\ref{S:conv} small intervals satisfy all
hypotheses of Theorem~\ref{J:thm} with $\alpha=1+b$. Off the null set $\{t\in\text{Cantor set}\}$ the function $A$ is locally affine and $g$ is flat. So every point off this null
set has an interval in which $\pf(x,y)=\pf_d$ for all pairs. But $\Ric(g)_{tt}=-A''/A$ is $-\epsilon/A$ times the Cantor measure in $t$, and it is not zero. So the vacuum equation cannot be read from
a condition at almost every point. In Definition~\ref{J:vac} finitely many inner intervals must cover $(a,b)$ up to a null set, and a Cantor set in time cannot be avoided in this way.
\end{example}

\begin{example}[Null coordinates lose a derivative]\label{J:rough}
Let $d=2$, let $W$ be a function of class $C^{0,\alpha-1}$ on an interval, $1<\alpha<2$, that is not of class $C^{0,\beta}$ on any subinterval for
$\beta>\alpha-1$, and consider near a point with $0<v<\pi$ the product order, $(u,v)\ll(u',v')$ if $u<u'$ and $v<v'$, with the measure
$e^{W(u)\cos v}\,\dd u\,\dd v$. Put
\[
X_1=\int_0^ue^{W(s)\cos v}\,\dd s,\qquad X_2=v,\qquad B=\sin v\int_0^uW(s)e^{W(s)\cos v}\,\dd s .
\]
Then $e^{W(u)\cos v}\,\dd u\,\dd v=\dd X_1\,\dd X_2+B\,\dd X_2^2$, so this order with this measure is that of the metric $-(\dd X_1\dd X_2+B\,\dd X_2^2)$ up to a constant
factor of the volume. Here $\partial B/\partial X_1=W(u)\sin v$, and $B$ is of class $C^{1,\alpha-1}$ in the coordinates $X$. So by
Theorem~\ref{S:conv} the hypotheses hold with exponent $\alpha$. But there are no null coordinates in which the density of the volume is $C^1$. Every pair of null coordinates
is, up to order, of the form $\tilde u(u),\tilde v(v)$. If the density $\tilde f$ in such coordinates were $C^1$ and positive, then
$\log\tilde f(\tilde u,\tilde v_1)-\log\tilde f(\tilde u,\tilde v_2)=W(u)(\cos v_1-\cos v_2)+\text{const}$ would make $W$ a $C^1$ function of $\tilde u$; the relation
$\tilde f\,\tilde u'(u)\,\tilde v'(v)=e^{W(u)\cos v}$ makes $\tilde u$ a $C^1$ function of $u$; so $W$ would be $C^1$. This is why the charts in
Theorem~\ref{S:thm} cannot be taken to be the obvious ones.
\end{example}
\section{How the proofs were found and checked}\label{sec:status}

AI systems found, wrote and refereed the proofs in this paper. No human expert has read them, and nothing here is checked by a proof assistant. The work was done on 3 January 2027.

\emph{The source write-ups.} The proofs of Sections~\ref{sec:linear} and~\ref{sec:vacuum} and those of Sections~\ref{sec:charts} to~\ref{sec:G-compl} were first written by two AI systems. Two others, which saw only the text, re-derived
them and reported no error in the theorems, and four small gaps in the second part, which were repaired. The first version of Theorem~\ref{J:thm} asked for the vacuum condition only at almost every event. A referee found that
this is false and gave Example~\ref{J:cantor} as a counterexample, and it gave the condition used now. Example~\ref{J:rough} is also due to a referee, who found it in an attempt to refute Theorem~\ref{S:thm}.

\emph{The text of this paper.} Sections~\ref{sec:linear} to~\ref{sec:G-compl} were written out from these sources by four AI systems, and the other sections by a fifth, which also read the four. The typeset text was then given to two new
AI referees without the earlier reports. One of them read Sections~\ref{sec:charts} to~\ref{sec:G-compl} and found no false step. It asked for a more exact statement of \hR, \hCh\ and part~\ref{S:thm4} of Theorem~\ref{S:thm}, for a proof that the curvature is a tensor under changes of
coordinates of class $C^{2}$, and for the example in Remark~\ref{S:sharp}. The other read the rest, re-derived the proofs of Sections~\ref{sec:linear}, \ref{sec:vacuum} and
\ref{sec:joins} and found no error in Theorems~\ref{V:thmV}, \ref{V:thmE} and~\ref{J:thm}. It found that Corollary~\ref{J:selfsim} was false as then stated, with the whole self-similar space in place of an interval of it, and that
the introduction claimed too much about frames; both are corrected, as are its smaller points. The corrections made after these reports were checked only by the AI system that made them.

\emph{Numerical tests.} Theorem~\ref{V:thmV} was tested in dimension four on a Kasner spacetime and on a plane wave whose profile jumps, with radiation and non-vacuum waves as controls. In the vacuum cases no term of the order of
curvature was seen, within errors of about one per cent of the size $\pf_4=1/10$ or less, while in the controls it had the predicted sign and size. The size of the remainder in vacuum was not resolved by this test. The constants of Section~\ref{sec:linear} were
checked in exact arithmetic for $2\le d\le100$. For thin diamonds in a plane wave the deviation in Remark~\ref{V:rem:thin} was found by two independent programs. The programs of the authoring systems are in the ancillary files. They prove nothing in general.

The results taken from the companion papers \cite{P,F,C} were themselves checked only by AI systems.


\begin{thebibliography}{99}

\bibitem{BD} D.~M.~T.~Benincasa and F.~Dowker, Scalar curvature of a causal set, \emph{Phys.\ Rev.\ Lett.} \textbf{104} (2010), 181301.

\bibitem{BLMS} L.~Bombelli, J.~Lee, D.~Meyer and R.~D.~Sorkin, Space-time as a causal set, \emph{Phys.\ Rev.\ Lett.} \textbf{59} (1987), 521--524.

\bibitem{CC} J.~Cheeger and T.~H.~Colding, On the structure of spaces with Ricci curvature bounded below.~I, \emph{J.\ Differential Geom.} \textbf{46} (1997), 406--480.

\bibitem{C} S.~Vemprala, One counting rule picks out the light cone and complex quantum theory, preprint, hexagon:2701.03148v1, January 2027.

\bibitem{F} S.~Vemprala, A self-similar order with no preferred direction is flat spacetime, preprint, hexagon:2701.03183v1, January 2027.

\bibitem{Gack} C.~Gackstatter, The algebraic core of causal-diamond volume rigidity, preprint, hexagon:2701.00828, January 2027.

\bibitem{GS} G.~W.~Gibbons and S.~N.~Solodukhin, The geometry of small causal diamonds, \emph{Phys.\ Lett.\ B} \textbf{649} (2007), 317--324.

\bibitem{Graf} M.~Graf, Singularity theorems for $C^1$-Lorentzian metrics, \emph{Comm.\ Math.\ Phys.} \textbf{378} (2020), 1417--1450.

\bibitem{GV} N.~Gigli and I.~Y.~Violo, Notes on the Cheeger and Colding version of the Reifenberg theorem for metric spaces, preprint, arXiv:2406.13771.

\bibitem{HKM} S.~W.~Hawking, A.~R.~King and P.~J.~McCarthy, A new topology for curved space-time which incorporates the causal, differential, and conformal structures, \emph{J.\ Math.\ Phys.} \textbf{17} (1976), 174--181.

\bibitem{HV} \texttt{mengqilu26-ops}, \emph{When does a rough spacetime have a smooth approximation?}, working note in the repository \texttt{github.com/mengqilu26-ops/causal-set-hauptvermutung}, public since 25 December 2026.

\bibitem{Madsen} N.~Madsen, Reconstruction of the Riemann tensor from causal order and element counts, preprint, arXiv:2610.36695.

\bibitem{Malament} D.~B.~Malament, The class of continuous timelike curves determines the topology of spacetime, \emph{J.\ Math.\ Phys.} \textbf{18} (1977), 1399--1404.

\bibitem{Meyer} D.~A.~Meyer, \emph{The dimension of causal sets}, Ph.D.\ thesis, Massachusetts Institute of Technology, 1988.

\bibitem{MoSu} A.~Mondino and S.~Suhr, An optimal transport formulation of the Einstein equations of general relativity, \emph{J.\ Eur.\ Math.\ Soc.} \textbf{25} (2023), 933--994.

\bibitem{Myrheim} J.~Myrheim, Statistical geometry, preprint CERN-TH-2538, 1978.

\bibitem{MyrheimSlides} J.~Myrheim, Causal sets: a minimalistic theory of gravitation, slides of a seminar, 12 February 2020.

\bibitem{P} S.~Vemprala, A self-similar order in the plane is a chain or flat two-dimensional spacetime, preprint, hexagon:2701.02358v1, January 2027.

\bibitem{RSS} M.~Roy, D.~Sinha and S.~Surya, The discrete geometry of a small causal diamond, \emph{Phys.\ Rev.\ D} \textbf{87} (2013), 044046.

\bibitem{Strassen} V.~Strassen, The existence of probability measures with given marginals, \emph{Ann.\ Math.\ Statist.} \textbf{36} (1965), 423--439.

\bibitem{Wang} J.~Wang, Geometry of small causal diamonds, \emph{Phys.\ Rev.\ D} \textbf{100} (2019), 064020.

\bibitem{Whitney} H.~Whitney, Differentiable even functions, \emph{Duke Math.\ J.} \textbf{10} (1943), 159--160.

\end{thebibliography}
\end{document}